\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[a4paper,textwidth=157mm,top=26mm,bottom=26mm,headheight=15pt,headsep=6mm,footskip=13mm]{geometry}
\usepackage{booktabs,array,enumitem,xcolor,fancyhdr,tikz}
\definecolor{ink}{HTML}{132F4D}
\definecolor{link}{HTML}{0E5167}
\usepackage[unicode,colorlinks,linkcolor=link,citecolor=link,urlcolor=link,bookmarksnumbered]{hyperref}
\usepackage{bookmark}
\ifdefined\pdfglyphtounicode
\begingroup
\def\mapsizes#1#2{%
  \pdfglyphtounicode{#1big}{#2}\pdfglyphtounicode{#1Big}{#2}%
  \pdfglyphtounicode{#1bigg}{#2}\pdfglyphtounicode{#1Bigg}{#2}}
\def\mapop#1#2{%
  \pdfglyphtounicode{#1display}{#2}\pdfglyphtounicode{#1text}{#2}}
\mapsizes{parenleft}{0028}
\mapsizes{parenright}{0029}
\mapsizes{bracketleft}{005B}
\mapsizes{bracketright}{005D}
\mapsizes{floorleft}{230A}
\mapsizes{floorright}{230B}
\mapsizes{ceilingleft}{2308}
\mapsizes{ceilingright}{2309}
\mapsizes{braceleft}{007B}
\mapsizes{braceright}{007D}
\mapsizes{angbracketleft}{27E8}
\mapsizes{angbracketright}{27E9}
\mapsizes{slash}{002F}
\mapsizes{radical}{221A}
\mapop{circlemultiply}{2A02}
\mapop{circleplus}{2A01}
\mapop{product}{220F}
\mapop{summation}{2211}
\mapop{integral}{222B}
\mapop{intersection}{22C2}
\mapop{union}{22C3}
\mapop{logicaland}{22C0}
\mapop{logicalor}{22C1}
\pdfglyphtounicode{vextendsingle}{007C}
\pdfglyphtounicode{vextenddouble}{2016}
\pdfglyphtounicode{hatwide}{005E}
\pdfglyphtounicode{hatwider}{005E}
\pdfglyphtounicode{hatwidest}{005E}
\pdfglyphtounicode{tildewide}{007E}
\pdfglyphtounicode{tildewider}{007E}
\pdfglyphtounicode{tildewidest}{007E}
\pdfglyphtounicode{bracelefttp}{23A7}
\pdfglyphtounicode{braceleftmid}{23A8}
\pdfglyphtounicode{braceleftbt}{23A9}
\pdfglyphtounicode{braceex}{23AA}
\pdfglyphtounicode{bracerighttp}{23AB}
\pdfglyphtounicode{bracerightmid}{23AC}
\pdfglyphtounicode{bracerightbt}{23AD}
\pdfglyphtounicode{parenlefttp}{239B}
\pdfglyphtounicode{parenleftbt}{239D}
\pdfglyphtounicode{parenrighttp}{239E}
\pdfglyphtounicode{parenrightbt}{23A0}
\endgroup
\fi
\hypersetup{pdftitle={Self-affine projections and their fibres},pdfauthor={Axel Hu (sponsor)},pdfsubject={Density, changes of measure and conditional spectra},
  bookmarksopen=true,bookmarksopenlevel=0}
\newcommand{\runningtitle}{Self-affine projections and their fibres}
\newcounter{division}
\counterwithin{section}{division}
\counterwithin{equation}{division}
\counterwithin{table}{division}
\counterwithin{figure}{division}

\setlist{itemsep=2pt,topsep=4pt,parsep=1pt}
\fancypagestyle{main}{%
\fancyhf{}\fancyhead[L]{\small\sffamily\color{ink}\runningtitle}%
\fancyhead[R]{\small\sffamily\color{ink}\thepage}}
\allowdisplaybreaks[2]
\newtheorem{thm}{Theorem}[division]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{defn}[thm]{Definition}
\newtheorem{ex}[thm]{Example}
\newtheorem{rem}[thm]{Remark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\arX}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\paperhead}[1]{%
  \thispagestyle{plain}
  \begingroup\centering
  {\LARGE\bfseries\color{ink}#1\par}
  \vskip 7pt
  {\normalsize Sponsored by \textbf{Axel Hu}\enspace\textperiodcentered\enspace
    30 December 2026\par}
  \vskip 3pt
  {\small\sffamily\color{ink}Research, writing and Lean formalization by OpenAI Codex\par}
  \endgroup\vskip 1.5mm}

\newcommand{\E}{\mathbb E}
\newcommand{\SL}{\mathrm{SL}}

\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\ind}{\mathbf 1}

\newcommand{\N}{\mathcal N}

\newcommand{\base}{https://github.com/AxelHu/entropy-and-tensors}
\newcommand{\pinned}{718c7450b1c71325da75f55ed386fa8d35541c4d}

\newcommand{\eps}{\varepsilon}

\newcommand{\dist}{\operatorname{dist}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\GL}{\mathrm{GL}}

\newcommand{\cF}{\mathcal F}

\newcommand{\dd}{\,\mathrm d}

\renewcommand{\N}{\mathbb N}
\newcommand{\PP}{\mathbb P}
\newcommand{\Var}{\operatorname{Var}}

\newcommand{\Gr}{\operatorname{Gr}}

\newcommand{\hl}[1]{\textcolor{ink}{\textbf{#1}}}

\newcommand{\diff}{\mathrm d}

\newcommand{\cl}{\operatorname{cl}}

\newcommand{\cH}{\mathcal H}
\newcommand{\cA}{\mathcal A}
\newcommand{\prj}{\mathbb P}
\newcommand{\Law}{\operatorname{Law}}

\newcommand{\up}{\overline}
\newcommand{\lw}{\underline}
\newcommand{\TV}{\mathrm{TV}}

\newcommand{\Prob}{\mathsf P}

\newcommand{\Gl}{\mathcal G}
\newcommand{\hd}{\dim_{\mathrm H}}

\newcommand{\ii}{\mathrm i}
\newcommand{\cP}{\mathcal P}

\newcommand{\Lip}{\operatorname{Lip}}

\newcommand{\Leb}{\mathcal L}
\newcommand{\td}{\widetilde}
\newcommand{\addr}{\mathsf{P}}

\newcommand{\Dstar}{D_{\ast}}
\newcommand{\cod}{\pi}
\newcommand{\acp}{\ll_{\mathrm{pow}}}
\newcommand{\kl}{\operatorname{KL}}
\newcommand{\vphi}{\varphi}
\newcommand{\pk}{\dim_{\mathrm P}}

\newcommand{\emp}{\mathfrak e}
\newcommand{\Mcal}{\mathcal{M}}
\newcommand{\cK}{\mathcal K}
\newcommand{\ha}{h_{\mathrm a}}
\newcommand{\cost}{\mathcal A}

\newcommand{\ar}{\mathcal R}
\newcommand{\sat}{\mathcal S}

\newcommand{\code}[1]{\texttt{\small #1}}
\newcommand{\C}{\mathbb C}

\makeatletter
\renewcommand*\toclevel@part{0}
\renewcommand*\@pnumwidth{2.3em}
\renewcommand*\@tocrmarg{3.3em}
\renewcommand*\l@part[2]{%
  \addpenalty{-60}\addvspace{6pt plus 1pt}%
  \@dottedtocline{0}{0pt}{2.2em}{\sffamily\bfseries\color{ink}#1}{\bfseries #2}%
  \nobreak}
\renewcommand*\l@section[2]{%
  \@dottedtocline{1}{2.2em}{3em}{#1}{#2}}
\makeatother
\newcommand{\division}[3]{%
  \clearpage
  \renewcommand{\runningtitle}{#2}%
  \refstepcounter{division}\label{ch:#1}%
  \addcontentsline{toc}{part}{\protect\numberline{\thedivision}#3}%
  \noindent{\large\sffamily\bfseries\color{link}Chapter \thedivision}\par
  \vspace{4pt}
  {\raggedright\LARGE\bfseries\color{ink}#3\par}\nobreak
  \vspace{8pt}\noindent\ignorespaces}
\newcommand{\readingmap}{%
  \clearpage
  \renewcommand{\runningtitle}{Contents}%
  \pdfbookmark[0]{Contents}{contents}
  \begingroup\linespread{1.04}\normalsize\tableofcontents\endgroup}
\begin{document}

\renewcommand{\runningtitle}{Self-affine projections and their fibres}
\paperhead{Self-affine projections and their fibres}

\begin{abstract}
For a planar self-affine measure with strongly irreducible
and proximal transposed linear parts, dimension greater than one implies
absolute continuity of every line projection and of the distance
law at every centre. The densities have a common positive
fractional Sobolev order with integrability exponent greater
than one. They have a common negative moment on the respective
images. We impose no separation condition.

In arbitrary dimension we study real analytic observations of
rank $r$ under Zariski density. Above dimension $r$ we obtain
Sobolev densities, compare the observed laws of different
weights and compute conditional dimensions on typical fibres.
For an independent reference law of point dimension $D_p>r$
we also treat stationary ergodic sources of sufficiently small
relative entropy rate to that law. Their images have dimension $r$, and finite mutual information between past and future
suffices for absolute continuity and continuity in variation
as the observation changes. A conditional version allows a common
random environment. Even arbitrarily small values of both information
quantities do not guarantee a prescribed superlinear integrability gain.

Returning to independent letters, we prove that the conditional
word pressure on a typical fibre near order one is independent
of the observation. We determine local information spectra.
Our global formulas distinguish addresses from the affine
maps they represent. For some upper bounds and simplifications
we specify additional inputs on flags and exact products.
\end{abstract}

\subsection*{One observation, two questions}
Let $X$ be a random point of a self-affine set $K$ and $Y=f(X)$.
For a distance, $Y$ records the radius of the circle through
$X$ about a chosen centre. How much of the set of radii carries
probability? And once a radius has been given, which points and
which addresses remain possible?

A dimension formula for $Y$ alone does not answer the first
question. Even absolute continuity in one direction of
comparison leaves open the possibility of a positive-length
set in the image carrying no probability. The second question
has a similar distinction. Even with the same set of possible
addresses, two conditional laws can be mutually singular.

We start with projections in all directions. The proof compares
the ratio of successive singular values with the distribution
of mass across one more coordinate. Together
they give decay in frequency. To return from a random row
space to a specified map we keep the curvature on the long
axes of a cylinder. To go from upper bounds to lower bounds
for the density we will instead look at how often a small
part of a fibre passes a mass test.

\medskip
\noindent{\small Chapter~\ref{ch:results} gives the precise
statements and a guide to the separate hypotheses. We use
natural logarithms. All exceptional sets of observed values
refer to a fixed observation unless expressly stated otherwise.}

\readingmap

\division{results}{Projection and conditional laws}{Projection and conditional laws}
We begin with a quantitative form of exact dimensionality.
The next two results concern line projections and more general
observations. We then explain how the information on individual
fibres fits together with the regularity of the projection.

\section{Main results}\label{proj:sec:main}

For a probability $\rho$ and a sample $x$ from it, write
$B(x,h)$ for the open ball of radius $h$. All logarithms
are natural. Exact dimension $D$ means that
$\log\rho B(x,h)/\log h\to D$ almost surely. We will use
the following one-sided strengthening. For every $\eps>0$
there are $C,c>0$ such that
\begin{equation}\label{proj:eq:mass}
 \rho\{x:\rho B(x,h)>h^{D-\eps}\}\le Ch^c
                    \qquad(0<h<1).
\end{equation}
The constants may depend on $\eps$. Define
$\lw D_q,\up D_q$, for $q>1$, using the liminf and limsup of
\[
 \frac{\log\int\rho B(x,h)^{q-1}\dd\rho(x)}
                         {(q-1)\log h}
                    \qquad(h\downarrow0).
\]
These agree with the definitions by cube sums in Euclidean
coordinates, by bounded neighbour counts and H\"older's
inequality. We use the usual angular metric on projective
space and the operator distance of orthogonal projections
on Grassmannians.

\begin{thm}\label{proj:thm:main}
The following laws are exact dimensional, satisfy
\eqref{proj:eq:mass} with their exact dimension $D$, and have
\begin{equation}\label{proj:eq:right}
       \lim_{q\downarrow1}\lw D_q=\lim_{q\downarrow1}\up D_q=D .
\end{equation}
\begin{enumerate}[label=(\roman*)]
\item The law of the convergent series
\[
           X=b_1+A_1 b_2+A_1 A_2 b_3+\cdots
\]
for iid invertible affine maps on $\R^d$ with negative
top linear Lyapunov exponent.
\item The law of the limiting first left singular line
of $A_1\cdots A_n$ for iid invertible real matrices with
simple top exponent. There is no assumption on its sign.
\end{enumerate}
In both cases we assume
$\E(\|A_1\|+\|A_1^{-1}\|+|b_1|)^\tau<\infty$
for some $\tau>0$, with $b_1=0$ in (ii).
In particular (i) applies to every finite self-affine
system of invertible strict contractions with arbitrary
translations and weights.

The same conclusions hold with a stationary irreducible
finite-state Markov chain in place of independent sampling.
The matrices and translations may be sampled independently
given the chain with a fixed Borel law for each transition.
\end{thm}

No separation or irreducibility of the matrices is needed.
A state chain can have a period, and different states
may carry identical maps. Part (ii) also applies to
exterior powers and tensor products. Thus the conclusions
hold for any joint list of limiting planes at gaps in
the Lyapunov spectrum, and we can include an affine point
contracting on average in the same list. We give the
details in Section~\ref{proj:sec:conclude}.

\subsection{The projection problem}

We now fix a self-affine system
\begin{equation}\label{proj:eq:finite}
   S_i x=b_i+A_i x,\qquad A_i\in\GL_d(\R),\quad
   \|A_i\|<1,\quad p_i>0,\quad
   1\le i\le M,\quad\sum_i p_i=1.
\end{equation}
Use iid letters of law $p$. Write $\mu$ for the law of
$X$, $K$ for its compact support and $D$ for its dimension.
The following result applies at the given translations.

\begin{thm}\label{proj:thm:plane}
Let $d=2$ and suppose the transposed matrices are strongly
irreducible and proximal. That is, they preserve no nonempty
finite set of projective points and some product has a
simple dominant eigenvalue in modulus.
If $D>1$, the image of $\mu$ under every orthogonal line
projection and every distance map $x\mapsto|x-y|$,
$y\in\R^2$, has a density in $W^{s,t}(\R)$ with some
$s>0$, $t>1$. Both exponents and a bound on the norms
can be chosen in common. In particular the lengths of
all the projected sets and all the pinned distance sets
of $K$ are bounded below by a single positive constant.
\end{thm}

Let $\nu$ be the stationary law of the transposed
matrices on the projective line. Algom, Rodriguez Hertz
and Wang \cite[Theorem~1.3]{ARW} obtained absolute
continuity in every direction assuming finite $u$-energy
and $u+\dim_{\rm Fr}\nu>2$. Here $\dim_{\rm Fr}$ is the
supremum of exponents for which all balls obey a uniform
mass bound. They ask in the discussion of (1.13) and
(1.14) on page 8 about \eqref{proj:eq:right} for self-affine
measures and whether $D+\dim_{\rm Fr}\nu>2$ suffices.
Theorems~\ref{proj:thm:main} and~\ref{proj:thm:plane} give affirmative
answers. The second theorem requires no lower bound on
the dimension of $\nu$. Section~\ref{proj:sec:example} gives
an example even with $D+\hd\nu<2$.

\subsection{Analytic images and conditioning}

Let $1\le r<d$ and assume that the semigroup generated
by the $A_i$ in \eqref{proj:eq:finite} is Zariski dense in
$\GL_d(\R)$. This means that any polynomial in matrix
entries vanishing on all words vanishes identically.
Write $\nu_j$ for the stationary law on $\Gr(j,d)$
for $P\mapsto A_i^{\mathsf T}P$ with probabilities $p_i$.
For $0<s<1$, $1<t<\infty$ we use $W^{s,t}$ defined by
the $L^t$ norm and the usual double integral of
$|g(u)-g(v)|^t/|u-v|^{r+st}$ on $\R^r\times\R^r$.

\begin{thm}\label{proj:thm:image}
Let $f$ be a real analytic map from a neighbourhood of
$K$ to $\R^r$ for which $\wedge^r df$ has nonzero germ
at every point of $K$.
\begin{enumerate}[label=(\roman*)]
\item The law of $f(X)$ is exact dimensional of dimension
$\min(D,r)$ and satisfies \eqref{proj:eq:mass} and
\eqref{proj:eq:right} with this dimension.
\item If $D>r$, the law has a $W^{s,t}$ density for
some $s>0$, $t>1$. The density depends real analytically
in this space on the probability vector near $p$.
\end{enumerate}
For polynomial maps of bounded degree with bounded
coefficients and coefficient norm of $\wedge^r df$
bounded away from zero, the constants in \eqref{proj:eq:mass}
can be taken in common, as can the Sobolev exponents,
a complex neighbourhood of $p$ and a bound on the
norms there in (ii). The same holds for a family of
submersions on a fixed neighbourhood with uniformly
bounded derivatives through a sufficiently high fixed
order and smallest stretch onto the target bounded below
by a positive constant.
\end{thm}

For the attractor itself, even if no suitable measure
is given, upper box dimension greater than one suffices
for positive length in every direction and at every
distance centre. We prove this in
Section~\ref{proj:sec:sets} by selecting a separated
subsystem and retaining the matrix group.

Sections~\ref{proj:sec:nested} and~\ref{proj:sec:borel} extend
the method to intermediate conditional measures and
to Borel distributions of affine maps contracting
on average. This also gives an absolute continuity
theorem for Markov sources under a condition on the
matrices along loops.

The germ assumption permits critical points, provided
the maximal rank in every neighbourhood is $r$.
The distance conclusion of Theorem~\ref{proj:thm:plane}
holds in every dimension under the Zariski density
hypothesis and $D>1$, by applying (ii) to suitably
normalized squared distances. The conclusions about
length do not assert an interval. Part (i) extends
to distance as well, since a ball for distance maps
into a ball of comparable radius for normalized squared
distance on the bounded support.

We use the following standing hypotheses for the results
on fibres, in addition to the matrix and map assumptions
of Theorem~\ref{proj:thm:image}:
\begin{equation}\label{proj:eq:threshold}
                             D>r .
\end{equation}
Let $\Prob$ denote the iid address law, $\Prob_y$ a regular
conditional law given $f(X)=y$. A restriction on finitely
many positions $S$ will be denoted by $\omega_S=u$.

\begin{thm}\label{proj:thm:sparse}
Under \eqref{proj:eq:threshold} there
are $\kappa,b>0$ such that for almost every $y$ in the
image law, simultaneously for all $n\ge1$,
\begin{equation}\label{proj:eq:sparse}
 \left|\frac{\Prob_y\{\omega_S=u\}}
                 {\prod_{i\in S}p_{u_i}}-1\right|
                     \le C_y e^{-bn}
\end{equation}
for all words $u$ on all finite sets
$S\subset[n,\infty)\cap\N$ satisfying
$|S\cap[1,N]|\le\kappa N$ for every $N\ge1$.
\end{thm}

In particular a consecutive string of length
$\lfloor\kappa n\rfloor$ starting at $n$ is allowed.
There is no claim of independence of the entire tail.
We will also compare the masses of balls on the fibres
with the original masses and prove a conditional functional
central limit theorem.

\subsection{Proof strategy and context}

The dimension argument has two parts. A fine cell containing
the sample permits a prediction of the next letter once a
prefix is known. The required information depends on which
singular values are still visible at that scale. For the
reverse inequality we divide the prefix into intervals on
each of which a single exact projection suffices. At any
intermediate time the same projection is available in new
coordinates. This gives a pointwise upper bound by the
information densities of the exact observations.
Both comparisons work with arbitrary Borel steps.

The resulting dimension formula on projective space is
the one of Rapaport \cite[Theorem~1.3]{Rap}, in the case
of his finite strongly irreducible proximal walks.
For the affine series the entropies agree with those
of Feng \cite[Theorems~1.2 and 1.3]{Feng} for finite
ergodic sources. See also Ledrappier and Lessa
\cite{LL,LLD} for flags and Brown and Rodriguez Hertz
\cite{BRH} and Brown and Lee \cite{BL} for general
stationary systems. Exact dimensionality alone does not
give \eqref{proj:eq:mass}. The additional estimate here uses
a finite approximation at most times with exponentially
small probability of failure for the whole interval.
All our dimension arguments use the actual distribution
of the observations. No value of a random walk entropy
needs to be computed from the products.

For the second part of the proof take a stationary
row flag independently of $X$. Write $a_j$ for the
dimension of the projection onto its first $j$ rows.
The conditional dimensions are $d_j=a_j-a_{j-1}$
by \cite{Feng}. Li, Pan and Zhang
\cite[Theorem~1.3]{LPZ} proved that $a_j=\min(D,j)$
without separation. We give another proof of this
formula, in a form suited to the density problem.
More precisely, we prove the implication
\[
                d_{j+1}>0 \quad\Longrightarrow\quad d_j=1.
\]
The argument uses the Fourier decay theorem of
Li \cite{Li} on flags. Two independent flags to which
the same long word is applied have nearly the same
$j$-plane. At an appropriate scale the essential
change in the plane is a scalar times a single matrix
unit. We divide the projected measure according to
both its coarse position and an initial word.
On one block the change in its last coordinate is
almost a translation. Between blocks with different
translations the Fourier theorem gives cancellation.
The positive conditional dimension pays for the
remaining pairs. To control Fourier energy within
each block we compare the information in its prefix
at two different resolutions. The prefix cost cancels.

For $D>r$ this argument becomes quantitative. Frequencies
near the first $r-1$ rows require a separate estimate.
On a cylinder the last coordinate is then close enough
to a linear function of the other rows at the resolution
in use. Induction on $r$ handles this part.
Finally we put an independent stationary row space
after a long affine prefix. An oblique projection
compares the resulting maps in physical coordinates
and keeps their curvature on the long axes.
The argument allows products of different probability
rows, which leads to \eqref{proj:eq:sparse}.

For other mechanisms for absolute continuity of
projections see \cite{SS,ARW,JS}. For all-direction
dimension results, including the measure theorem
under exponential separation, see \cite{BKK}.
Our proof uses the actual dimension of the point law.
It does not require a formula for the asymptotic entropy
of exact affine products.

\section{Reading the results on a fibre}\label{guide:sec:intro}

\subsection{Three different ways to change the law}

Theorem~\ref{proj:thm:image} varies the independent probabilities
and differentiates the resulting density in a function space.
The proof for a specified $f$ is in Chapter~\ref{ch:prescribed}.
Section~\ref{proj:sec:example} gives a planar system where even
adding the Hausdorff dimension of the direction law to that
of the point law gives less than two.

Chapter~\ref{ch:weighted} allows the new source to be stationary
and ergodic. Let $p$ be the original independent row of weights
and $D_p>r$. If the relative entropy per letter to this source
is small enough, full dimension in the target persists. When
past and future share only finitely much information, absolute
continuity persists as well. See Theorem~\ref{source:th:main}.
The proof uses a single prefix length over a segment of scales.
The decrease in information on replacing the two sides of a
cut by short adjacent words pays for the errors at those scales.
The initial masses also give continuity in variation under
changes of the map (Proposition~\ref{source:prop:continuity}).
If both halves determine a common random parameter the shared
information can be infinite. Theorem~\ref{source:th:relative}
allows one to give the parameter first and pay for the resulting
loss of letter entropy.
For a hidden chain with finitely many states this information
is finite. For Markov chains there is also a result without a
closeness hypothesis under the assumptions on loops in
Corollary~\ref{proj:cor:markov}.

A different question is what two \emph{independent} rows $p,q$
above the threshold have in common, however far apart they are.
In the scalar case the entire image $F=f(K)$ carries both densities
in the following strong sense. For some $b>0$ one has
\[
                         \int_F g_p^{-b}\dd y<\infty .
\]
This includes distances, with a bound uniform over the centres
for fixed $p$. In higher rank we obtain power inequalities
between the two observed laws. Theorems~\ref{cls:th:scalar}
and~\ref{cls:th:compare} specify the two conclusions. The second
does not identify the measure class with volume on $F$.

\subsection{Addresses and points}

Fix the independent law $p$ with $D_p>r$ and write $p_y$ for
the conditional address law. For an initial word $v$ write
$G_v$ for its linear part and $\Pi_r(v)$ for the product of the
first $r$ singular values. Two formulas from
Theorem~\ref{proj:thm:fibre} will recur throughout the volume.
\begin{align*}
 \log p_Y[\omega|n]&=\log p_{\omega|n}-\log\Pi_r(\omega|n)
                                      +O_{\exp}(1),\\
 \log\mu_Y B(X,h)&=\log\mu B(X,h)-r\log h+O_{\exp}(1).
\end{align*}
Here $\mu_y$ is the conditional point law, and the errors have
uniform exponential tails under the joint sampling. In particular
the spatial conditional dimension is $D_p-r$. For a scalar
observation Theorem~\ref{cls:th:slices} bounds the exceptional
values even for a lower dimension requirement in every nonempty
open part of the slice. The bound depends on the requirement.
The common set of typical values for different weights is
constructed in Theorem~\ref{cls:th:common}.

The pressure problem starts at Chapter~\ref{ch:pressure}. Near
$q=1$, the exponential growth rate of $\sum_v p_y[v]^q$ is that
of $\sum_v p_v^q\Pi_r(v)^{1-q}$. The normalized sums have
holomorphic asymptotics. This part and the local Hausdorff
and packing spectra of information require no separation.
For empirical limits over the entire space of processes we
give two versions. The first uses \eqref{cp:eq:loss} and
can be checked, for example, by a multiplicity bound on
distinct maps. The second uses limits of independent blocks
and records separately the extra information identities needed
for upper bounds. The example of Section~\ref{cp:sec:example}
shows why a word count can give a wrong answer in space.

There is a related question for random sets. Gladden~\cite{Gladden}
studies distances to tuples of centres in a random integer-base
construction with bounded offspring. The fibre results there
also include Hausdorff and packing dimensions for empirical
histories, even at critical histories. Here we fix the affine
system and the observation and keep track of the multiplicity
with which distinct addresses can represent one affine map.

\subsection{Logical dependencies}

The starting input is always the actual dimension of the point
law. The stationary projection formula can be taken directly
from \cite[Theorem~1.3]{LPZ}, or proved by
Section~\ref{proj:sec:dim}. The independent-row proof in
Chapter~\ref{ch:prescribed} uses induction on the rank. An
alternative in Chapter~\ref{ch:weighted} averages all frequencies
of a fixed weighted measure at once. It uses the transverse box
bound but no induction on lower ranks.

We state separately the hypotheses imported from the companion
manuscript~\cite{Flag}. All three can be read as explicit
conditions in this volume. Theorems~1.4 and~1.5 there are on
p.~7. The former supplies \eqref{cp:eq:flag}, used in
Theorem~\ref{cp:th:intrinsic} for the spatial upper bounds and,
in rank greater than one, for the other upper bounds and
necessity. The latter gives input~\ref{cp:it:exact} of
Section~\ref{cp:sec:exact}. Input~\ref{cp:it:approx} uses both
Theorem~14.2 (p.~184) and its construction (p.~189). To convert
binary logarithms, multiply entropies and logarithmic growth
rates by $\log 2$. Divide rates per block by the block length
when passing to rates per letter.
The projection theorems, positivity, stationary perturbations,
conditional pressure near one and the local spectrum are
independent of all three inputs.

\division{stationary}{The mass of a small ball}{The mass of a small ball}
For a typical point we need to control all the scales
at which the mass of a ball could be too large. A prediction
using a fixed window of the past gives exponential bounds even
when the point does not determine its address.

\section{The information seen in a line}\label{proj:sec:line}

Let $(\omega_n)_{n\in\Z}$ be any stationary ergodic
process on a standard Borel alphabet, $\theta$ the shift,
$\cH_n=\sigma(\omega_i:i\le n)$, and
$G_n=A_1\cdots A_n$, $G_0=I$, where $A_i=A(\omega_i)$
on a Euclidean space $V$ of dimension $l\ge2$.
In dimension one the projective space is a singleton
and all asserted conclusions for a line hold with
dimension zero. For $l\ge2$ we need only
\begin{equation}\label{proj:eq:log}
  \E\log(\|A_1\|+\|A_1^{-1}\|)<\infty,\qquad
         \lambda_1>\lambda_2\ge\cdots\ge\lambda_l.
\end{equation}
Here $\lambda_i=\lim n^{-1}\log\sigma_i(G_n)$ almost
surely, with singular values in decreasing order.
We use $\prj(V)$ for the lines of $V$. Representatives
are taken of norm one when their norm matters.

\subsection{Past and future spaces}

Use the invertible multiplicative ergodic theorem for
the cocycle carrying the fibre at $n$ to that at $n-1$
by $A_n$. Let $Z_n$ be its fastest line at time $n$,
determined by the future, and for each index
$j=l$ or $\lambda_j>\lambda_{j+1}$ let $B_j(n)$ be the
past slow subspace, of dimension $l-j$, for exponents
strictly below $\lambda_j$. In particular $B_l(n)=0$.
Write $P_j(n)$ for orthogonal projection onto $B_j(n)^\perp$.
Thus
\begin{equation}\label{proj:eq:equiv}
     A_n Z_n=Z_{n-1},\qquad A_n B_j(n)=B_j(n-1),
       \qquad Z_n\not\subset B_1(n).
\end{equation}
More explicitly, $B_j(n)$ is defined by the growth
rates under $A_{n-k+1}\cdots A_n$ as $k\to\infty$.
The fastest line is the slowest space for the inverse
cocycle. In particular one has almost surely
\begin{align}
 \|G_n z_n\|&=\exp((\lambda_1+o(1))n)
                             &&([z_n]=Z_n,\ |z_n|=1),\label{proj:eq:growth}\\
 \|G_n|_{B_j(n)}\|&\le\exp((\lambda_{j+1}+o(1))n)
                             &&(j<l).\label{proj:eq:slow}
\end{align}
To see \eqref{proj:eq:slow} along the moving endpoints, apply
the theorem to $G_n^{-1}$ on the fixed starting space
$B_j(0)$. Its least singular value there has exponent
$-\lambda_{j+1}$ by the invariant splitting. Equivalently,
use bases adapted to the splitting, whose condition numbers
at time $n$ grow subexponentially after normalization.
For the same reason the restriction to $Z_0$ has exponent
$-\lambda_1$.

Denote by $V_j(n)$ the orthogonal projection onto a
leading right $j$-space of $G_n$. Choose measurable
singular vectors, breaking ties measurably. For $j<l$,
\[
 \|V_j(n)-P_j(n)\|
  =\|V_j(n)|_{B_j(n)}\|
  \le \|G_n|_{B_j(n)}\|/\sigma_j(G_n).
\]
The equality follows by principal angles. Thus the
distance is exponentially small along almost every path.
The first left singular line tends to $Z_0$. Indeed
$G_n z_n$ lies in $Z_0$ and its component perpendicular
to the first left singular line has norm at most
$\sigma_2(G_n)$, so use \eqref{proj:eq:growth}. These limit
descriptions also display the respective one-sided
measurabilities.

\subsection{A conditional dimension formula}

Let $\mathcal J$ consist of the above indices except 1.
For $j\in\mathcal J$ put
\[
  a_j=\lambda_1-\lambda_j,\qquad
  d_j=\frac1{a_j}-\frac1{a_{j^+}},\qquad
  Y_j(n)=[P_j(n) z_n],
\]
where $j^+$ is the next index in $\mathcal J$ and
$1/a_{l^+}=0$. These $a_j$ are strictly positive and
strictly increasing. Define
\[
  I_j=I(\omega_1;Y_j(0)\mid\cH_0),\qquad
  \Delta=\sum_{j\in\mathcal J}d_j I_j.
\]
Conditional information is the mean relative entropy
between the conditional law of the pair and the product
of its conditional marginals. It may initially be infinite.
We do not subtract infinite letter entropies.

\begin{thm}\label{proj:thm:conditional}
Under \eqref{proj:eq:log} all the $I_j$ are finite.
Almost surely the conditional law of $Z_0$ given $\cH_0$
is exact dimensional of dimension $\Delta$.
The unconditional law has the same conclusion if the
future is independent of the past, if the past influences
the future only through a finite state, or if the process
has a countable alphabet of finite one-letter entropy.
\end{thm}

Conditioning on the past in the general statement is
important. A nonatomic letter can itself encode the
whole future. For a finite-state chain with random marks
we include the arrival state in each letter, and may
include the departure state as well. The latter is
already known from the past. The conditional transition
laws then fall into a finite list.

\begin{rem}\label{proj:rem:cost}
For the usual notation with distinct exponents
$\lambda_1>\lambda_{j_1}>\cdots>\lambda_{j_u}$, write
$j_0=1$ and $I_1=0$. Summation by parts gives
\[
    \Delta=\sum_{b=1}^u
      \frac{I_{j_b}-I_{j_{b-1}}}{\lambda_1-\lambda_{j_b}}.
\]
The orthogonal projections here are the projectivized
quotients by the past spaces. They are essential even
when the original matrix law has finite support.
\end{rem}

\section{Prediction from a cell}\label{proj:sec:predict}

We write $p(L\mid\cF)$ for the conditional probability
of a countable label at its sampled value. All conditional
laws below are regular versions, and all statements at
sampled values are almost sure statements.

\subsection{Two elementary estimates}

\begin{lem}\label{proj:lem:bet}
For each possible label $u$ let $M_n(u)\ge0$ be
$\cH_{n+1}$-measurable with
$\E(M_n(u)\mid\cH_n)=1$. For a countable label $L$,
a deterministic length $N$ and $v>0$,
\[
 \Prob\left\{-\log p(L\mid\cH_0)<
          \sum_{n<N}\log M_n(L)-v\right\}\le e^{-v},
\]
where all products and sums over $n<N$ start at zero.
\end{lem}
\begin{proof}
Each product at a fixed label has conditional expectation
one given $\cH_0$. Bound the product at the true label
times $p(L\mid\cH_0)$ by the sum over all labels weighted
by their conditional probabilities and use Markov's
inequality.
\end{proof}

\begin{lem}\label{proj:lem:neighbour}
Let $L,L'$ be countable labels in a relation having at
most $C$ neighbours at each vertex on either side.
On the event that the labels are related, the two sampled
log probabilities given any $\cF$ differ by at most $v$
except on a set of probability at most $2Ce^{-v}$.
\end{lem}
\begin{proof}
Condition on $\cF$. On pairs for which the first
probability is less than $e^{-v}$ times the second,
bound the joint probability by the first and sum over
neighbours of each second label. Interchange the labels
for the other inequality.
\end{proof}

Embed a line as the matrix of orthogonal projection onto
it. Euclidean distance on these matrices is comparable
to angular distance. A half-open grid of mesh $e^{-T}$
in the ambient space gives a label $L_T$ for $Z_0$
and a representative line $z(u)$ in each nonempty cell.
Use integer $T$. Cells within any fixed multiple of
$e^{-T}$ have bounded neighbour counts. By
Lemma~\ref{proj:lem:neighbour}, or its proof summing over
neighbours of the sampled cell itself, a ball of radius
$C_0 e^{-T}$ about the sample has conditional mass at most
$C_1 e^v p(L_T\mid\cF)$ except with probability
$C_1 e^{-v}$. Indeed sum the sampled cell probabilities
when some neighbour has more than $e^v$ times that mass.
A sufficiently large such ball contains the whole cell.
These comparisons apply as well without conditioning.
They pass almost sure exponents to all real radii by
monotonicity.

\subsection{Positive tests}

For $j\in\mathcal J$ and any finite $u_j<I_j$ we may choose
a positive bounded function
\[
                M_j(h,y,a),\qquad
                \int M_j(h,y,a)\,K_h(\mathrm da)=1 ,
\]
where $h$ denotes a past, $K_h$ is its next-letter kernel,
$y\in\prj(V)$ and $a$ is a letter. Its logarithm is bounded
and uniformly Lipschitz in $y$ and
\begin{equation}\label{proj:eq:test}
       \E\log M_j(\omega_{\le0},Y_j(0),\omega_1)>u_j .
\end{equation}
The constant function one suffices for $I_j=0$.
If the kernel depends only on a finite state and the
future is independent of the rest of the past given that
state, the test may depend on the past just through the
state \emph{and the projection} $P_j(0)$. In this case
we take its logarithm uniformly Lipschitz also in the
projection.

For clarity, take the joint law of past, observation and
letter, and the law obtained by resampling the letter from
$K_h$. Their relative entropy is $I_j$. The bounded-test
formula for relative entropy gives a bounded $F$ with
joint mean of $F$ minus log resampled mean of $e^F$
larger than $u_j$. One may obtain the formula first on
finite partitions by the log sum inequality and then by
refining. Approximate $F$ in both laws by bounded finite
sums of products, using Lipschitz functions on compact
metric factors and measurable indicators on the other
factors, truncating to a fixed bound. This uses regularity
on the compact factors and approximation by rectangles.
Divide $e^F$ by its integral in $a$ at fixed $(h,y)$.
Jensen's inequality improves the lower bound on the
expected logarithm. For the finite-state assertion, the
conditional joint law of observation and letter depends
on the past only through the indicated pair. Apply the
same argument with that smaller conditioning variable.

\subsection{Decoding}

Use times in the disjoint intervals
\begin{equation}\label{proj:eq:bands}
 (1-\eps)T/a_{j^+}\ \le n<(1-\eps)T/a_j ,
                         \qquad 0<\eps<1 .
\end{equation}
At a proposed label $u$ compute
\[
       \widehat Y_j(n,u)=[V_j(n)G_n^{-1}z(u)] ,
\]
using any fixed line if the vector vanishes. We
identify $z(u)$ here with a unit representative.
For the true label choose the sign close to
$G_n z_n/\|G_n z_n\|$. Before projectivizing,
multiplying the estimated vector by $\|G_n z_n\|$
gives error from $P_j(n)z_n$ at most
\begin{equation}\label{proj:eq:decode}
  \|V_j(n)-P_j(n)\|+
          C e^{-T}\frac{\sigma_1(G_n)}{\sigma_j(G_n)} .
\end{equation}
For $n\ge\eta T$ in the indicated bands, both terms
tend uniformly to zero along almost every sample, for
each $\eta>0$. For $j=l$ the first term vanishes.
On $\|P_j(n)z_n\|\ge\delta>0$ the resulting angular
error is at most a constant times \eqref{proj:eq:decode}
divided by $\delta$. By \eqref{proj:eq:equiv} and the ergodic
theorem the proportion of other times has upper limit
tending to zero with $\delta$. The first $\eta T$ times
also have arbitrarily small relative cost.

In Lemma~\ref{proj:lem:bet} use the chosen tests with history
shifted to time $n$, observation $\widehat Y_j(n,u)$
and letter $\omega_{n+1}$. For a fixed proposal everything
except this last letter is predictable. Boundedness,
the Lipschitz estimate and the preceding paragraph
permit replacement of the estimates at the true label
by $Y_j(n)$ at total logarithmic cost $o(T)$.
Birkhoff's theorem on each band, obtained by subtraction
of two initial sums, now gives almost surely
\[
  \liminf_{T\to\infty}\frac{-\log p(L_T\mid\cH_0)}{T}
                \ \ge\ (1-\eps)\sum_{j\in\mathcal J}d_j u_j .
\]
Here we used $v=\eta T$, Borel--Cantelli and then
$\eta\downarrow0$. The number of cells grows at most
exponentially in $T$, so the left side is finite almost
surely, by discarding cells of probability below a
sufficiently small exponential. Since all $d_j>0$,
all $I_j$ are finite. Take countably many tests with
$u_j\uparrow I_j$ and then $\eps\downarrow0$. This
proves the lower bound $\Delta$.

\section{Reversing the comparison}\label{proj:sec:upper}

One cannot infer a pointwise upper bound merely by
reversing Jensen's inequality in the prediction argument.
Here the exact projected tail at the start of an interval
will give the whole information for that interval.

\subsection{An information inequality}

Let $\cF$ be a conditioning field generated by a random
element, $U$ a further observation and $W$ another random
variable. Suppose the conditional law of $W$ given
$(\cF,U)$ has density $R$ relative to its law given
$\cF$, evaluated at the sample $W$. If a countable
label $L'$ is measurable with respect to $(\cF,U)$,
then
\begin{equation}\label{proj:eq:data}
 \log\frac{p(L'\mid\cF,W)}{p(L'\mid\cF)}
                 \le\log R+v
                  \quad\text{except with probability } e^{-v}.
\end{equation}
In fact the left side is the log density $R'$ of $W$
given $(\cF,L')$ relative to its law given $\cF$.
Conditional on $(\cF,U)$ the expectation of $R'/R$
is at most one, by integration on the set where
the density $R$ is positive. This proves \eqref{proj:eq:data}
also when conditional densities vanish on large sets.

Let $R_j$ be the density of the law of $\omega_1$
given $(\cH_0,Y_j(0))$ relative to that given $\cH_0$,
at the actual letter. It exists by finiteness of $I_j$.
Its logarithm has expectation $I_j$ and is integrable,
since the negative part is integrable by $-x\log x\le 1/e$
for $0\le x\le1$.
For $0\le n<m$ take $\cF=\cH_n$,
$U=Y_j(n)$, $W=(\omega_{n+1},\ldots,\omega_m)$.
Then
\begin{equation}\label{proj:eq:interval}
                  \log R=\sum_{i=n}^{m-1}\log R_j\circ\theta^i .
\end{equation}
Indeed, given $\cH_i$ with $n\le i\le m$, the lines
$Y_j(n)$ and $Y_j(i)$ determine each other.
By \eqref{proj:eq:equiv} the product
$A_{n+1}\cdots A_i$ is an isomorphism of the two
quotients by $B_j(i)$ and $B_j(n)$, and their orthogonal
representatives are known. Thus the chain rule for the
successive conditional densities gives \eqref{proj:eq:interval}.
One can verify the rule directly by integrating a bounded
function of the letters one kernel at a time.

\subsection{The time intervals}

Replace $1-\eps$ by $1+\eps$ in \eqref{proj:eq:bands}. In
one such band let $n$ and $m$ be the left and right
endpoints rounded up. Take for $L'$ the cell of
\[
                   [G_n P_j(n)z_n].
\]
It is measurable given $(\cH_n,Y_j(n))$. In the first
band $j=l$ this is exactly $L_T$. For every other band,
the relative vector error compared with $G_n z_n$ is at most
\[
 \frac{\|G_n|_{B_j(n)}\|}{\|G_n z_n\|}
 \le \exp\big(-a_{j^+}n+o(n)\big)
 =\exp\big(-(1+\eps)T+o(T)\big),
\]
by \eqref{proj:eq:growth}--\eqref{proj:eq:slow}. Hence the cells
are eventually neighbours almost surely. Apply
Lemma~\ref{proj:lem:neighbour} at both endpoints and then
\eqref{proj:eq:data}--\eqref{proj:eq:interval} with $v=\eta T$.
For all sufficiently large $T$ almost surely,
\[
 \log p(L_T\mid\cH_m)-\log p(L_T\mid\cH_n)
       \le \sum_{i=n}^{m-1}\log R_j\circ\theta^i+3\eta T .
\]
The label on the left is the same in every band.
At the last endpoint $N$ the first left singular line
of $G_N$ is within $\exp(-(1+\eps)T+o(T))$ of $Z_0$
by \eqref{proj:eq:growth}. Its cell is $\cH_N$-measurable.
Another use of Lemma~\ref{proj:lem:neighbour} gives
$-\log p(L_T\mid\cH_N)=o(T)$ almost surely.
Sum the inequalities, apply the ergodic theorem to
\eqref{proj:eq:interval}, and send $\eta$ and $\eps$ to zero.
This proves the upper bound $\Delta$. The cell and ball
comparisons and disintegration give the conditional
assertion of Theorem~\ref{proj:thm:conditional}.

\subsection{Removing the past}

Independence is immediate. Suppose dependence on
the past factors through a finite state. With prior
state weights $\pi_s>0$ and state laws $\rho_s$ for the
line, the marginal is $\sum_s\pi_s\rho_s$. Given the
past, the mixture weights can change, even when the
state is hidden, but the new mixture is bounded by
$(\min_s\pi_s)^{-1}$ times the marginal. In the other
direction, at the sampled cell the marginal exceeds
the conditional probability by a factor $e^{\eta T}$
with probability at most $e^{-\eta T}$ by summation
given the past.

For a countable alphabet of finite entropy, the latter
one-sided probability bound still holds on averaging
over pasts. For the opposite inequality let $W$ be
the first $N$ letters with $N$ as above. By
Shannon--McMillan--Breiman and the ergodic theorem
for the one-letter information given the past,
\begin{equation}\label{proj:eq:smb}
        \log\frac{p(W\mid\cH_0)}{p(W)}=o(T)
                           \quad\text{almost surely}.
\end{equation}
For a countable label $L$ the ratio of the sampled
posterior probabilities $p(W\mid L)/p(W\mid L,\cH_0)$
has expectation at most one, by summing in $W$ given
$(L,\cH_0)$. Bayes' rule therefore gives, almost surely
eventually for $L=L_T$,
\[
 \frac{p(L_T\mid\cH_0)}{p(L_T)}
 \ \le\
 \frac{p(W\mid\cH_0)}{p(W)}\,
 \frac{e^{\eta T}}{p(L_T\mid W)} .
\]
As before the first left line of $G_N$ predicts the
label up to bounded neighbours, so the denominator has
logarithm $o(T)$. Use \eqref{proj:eq:smb} and let $\eta$
decrease to zero. This proves Theorem~\ref{proj:thm:conditional}.
\qed

\begin{rem}
Only the lower information estimate will be made
exponentially likely. The unrestricted information
densities in \eqref{proj:eq:interval} need only be integrable
and are used in the almost sure upper estimate.
\end{rem}

\section{Exponential estimates for products}\label{proj:sec:products}

From here through Section~\ref{proj:sec:conclude} use the
finite-state setting of Theorem~\ref{proj:thm:main}, which
includes iid steps as a one-state case. Write $s_i$ for
the state at time $i$. Given the state path, independent
marks are drawn on the successive edges. We take a
letter to record the states on its edge and the mark.
Assume
\begin{equation}\label{proj:eq:moment}
          \E(\|A_1\|+\|A_1^{-1}\|)^\tau<\infty
\end{equation}
for some $\tau>0$. All transition laws on allowed edges
then satisfy the bound with common constants.

\begin{lem}\label{proj:lem:product}
For every $\delta>0$ there are $C,c>0$ such that for
all $n\ge1$ and all initial states
\begin{equation}\label{proj:eq:product}
 \Prob\left\{\max_i|\log\sigma_i(G_n)-n\lambda_i|
                       >\delta n\right\}\le C e^{-cn}.
\end{equation}
The top exponent need not be simple in this lemma.
\end{lem}

\begin{proof}
We give details to address reducibility and the period
of the chain. It suffices to treat log norms on exterior
powers and take differences. The moment hypothesis
persists with a possibly smaller power.

\smallskip\noindent\hl{Independent steps.}
Write $\chi$ for the top exponent in a fixed representation.
For the upper bound choose a fixed block length $b$ with
$\E\log\|G_b\|< b(\chi+\delta/3)$.
Apply submultiplicativity and the exponential moment
bound to the independent blocks. More explicitly, for
small $t>0$ the mean of
$\exp(t(\log\|G_b\|-b(\chi+2\delta/3)))$ is less than
one, and a remainder of length less than $b$ has a
bounded exponential moment. This proves the upper bound.

For an irreducible action the lower bound is also a
block estimate. The Furstenberg--Kifer theorem, in
the form \cite[Theorem~2.2 and Remark~2.3]{AG}, gives
\[
   \int\!\!\int \log(\|A v\|/\|v\|)\dd\Law(A)\dd\zeta([v])
                                      =\chi
\]
for every stationary probability $\zeta$ on the
projective space. The inner integral is bounded and
continuous by dominated convergence. The expected
log stretch divided by the length, with new matrices
multiplied on the left, tends to $\chi$ uniformly in
the starting line. Indeed every weak limit of the
averages of the first $b$ marginal laws, even from
varying initial lines, is stationary by the Feller
property. Apply the preceding identity to any such
limit. Choose $b$ giving expected stretch in logarithms
at least $b(\chi-\delta/3)$ for every unit vector.
By a Taylor estimate with uniform exponential moment
of the absolute log stretch, for small $t>0$
\[
 \sup_{\|v\|=1}
 \E\exp\big(t(b(\chi-2\delta/3)-\log\|A_b\cdots A_1v\|)\big)<1 .
\]
Condition successively on the starting line of each
block. The remainder has a bounded inverse moment.
The stretch on one vector bounds the norm from below,
and reversal does not change the law of an iid product.

For completeness pass to a composition series of
invariant subspaces. In an adapted orthonormal basis
the matrices are block upper triangular with irreducible
diagonal actions. Put $\chi_*$ equal to the largest
top exponent of these actions. The full norm dominates
every diagonal norm. Conversely, except with probability
$C e^{-cn}$, every diagonal product over every
subinterval of $[1,n]$ of length $u$ has log norm at
most $\chi_*u+\eta n$ for an arbitrary fixed $\eta>0$.
For $u\ge c_0 n$ use the upper estimate already proved
and a union bound. For $u<c_0 n$ use the exponential
moment of $\sum\log^+\|A_i\|$ on that interval and
take $c_0$ small compared to $\eta/(1+|\chi_*|)$.
The same bound with cost $\eta n$ holds for each
single off-diagonal factor. A term in the block
expansion changes diagonal level at most a bounded
number of times, so there are only polynomially many
terms and their log norms are at most
$\chi_* n+O(\eta n)+O(1)$. This proves $\chi=\chi_*$
by letting $\eta$ decrease, and the lower bound now
follows from a maximizing quotient. The same block
and cocycle arguments underlie the deviation estimates
of Benoist and Quint \cite[\S\S3--4]{BQ}.

\smallskip\noindent\hl{Return times.}
Start the chain at a fixed state and take successive
first return cycles to it, including the returning
edge. The cycle lengths and products form iid pairs.
Lengths have an exponential tail since there is a
uniform positive probability of visiting the state
within a fixed number of steps from every starting
state. If
$L_i=\log(\|A_i\|+\|A_i^{-1}\|)$, the sum of the $L_i$
over one cycle has an exponential moment. To see this,
condition on the state path and use the maximum of the
edge moment generating functions, which tends to one
at zero. Thus the iid product argument applies to cycles.

If $b_0$ is the mean return time, the exponent per
cycle is $b_0\chi$ by the strong law and the original
multiplicative ergodic theorem. After $\lfloor n/b_0\rfloor$
cycles the time differs from $n$ by more than $\eta n$
with exponentially small probability. Otherwise the
change in log norm is at most the sum of $L_i$ in the
deterministic window of radius $\eta n+2$ around $n$,
by the inverse norm inequality as well as
submultiplicativity. Conditioning on states as above
makes a cost greater than $\delta n/2$ exponentially
unlikely for small enough $\eta$. This proves the
claim for the given state, and there are finitely many.
\end{proof}

We will also use the following elementary fact. For
each \emph{fixed} finite window, a bounded measurable
function of the letters in the window has exponentially
small deviations of its time average from its stationary
mean at every fixed positive tolerance, on intervals
whose lengths tend to infinity. Indeed replace it by
its conditional mean given the states. Conditional on
the state path the differences are independent and
centred within residue classes modulo the window length.
The conditional means are functions of a finite irreducible
chain of allowed state windows. For such a chain with
transition operator $Q$ every mean-zero function is
$(I-Q)g$ for a bounded $g$, by the one-dimensionality
of the eigenspace at one. Sum, telescope and use the
bounded martingale difference inequality. No aperiodicity
is used.

\section{A fixed window for most times}\label{proj:sec:memory}

The direction of a product can be well approximated at
one time with high probability. A union bound over a
growing number of times would lose the exponent if one
kept the approximating window fixed. We use the following
interval argument instead.

\begin{lem}\label{proj:lem:intervals}
Suppose each finite interval $I$ of consecutive integer
letter positions has an event measurable in that interval
with conditional probability at most $C e^{-c|I|}$ given
all the preceding letters. Call $I$ bad when this event
occurs. Call a time marked if it is an endpoint of a bad
interval of length at least $b$, or within distance one
of such an endpoint. For $B,\eta>0$ fixed and every
sufficiently large fixed $b$, the probability of more
than $\eta T$ marked times in $[0,BT]$ is at most
$C' e^{-c'T}$.
\end{lem}
\begin{proof}
Intervals of length greater than $T$ with an endpoint
in the enlarged range are handled by summing a geometric
tail. All remaining intervals are in a box of length at
most $(B+4)T$ for large $T$. Select a longest interval,
discard all that meet it, and repeat. The selected
intervals are disjoint and their triples, extended by
one position at each end, cover the marked times. Thus
the total selected length is at least $\eta T/5$ in the
event in question. For a fixed ordered disjoint family
of $k$ intervals of total length $L$, conditioning
successively gives probability at most
$C^k e^{-cL}$. Here $k\le (B+4)T/b$. The logarithm of
the number of possible families is at most
$O_B(T\log b/b)+O_B(\log T)$ by choosing the $2k$
endpoints in increasing order, taking $b\ge2$.
First choose $b$ large and then sum.
\end{proof}

\subsection{Singular spaces}

For a matrix $G$ and an index at a gap, adjoining a
matrix $A$ on the left changes its top right $j$-space
in projection distance by at most
\begin{equation}\label{proj:eq:turn}
            \|A\|\|A^{-1}\|\,\sigma_{j+1}(G)/\sigma_j(G).
\end{equation}
Indeed every unit vector in the bottom right space of
$G$ has image of length at most $\|A\|\sigma_{j+1}(G)$
under $AG$. Project it onto the top right space of
$AG$ and use $\sigma_j(AG)\ge\sigma_j(G)/\|A^{-1}\|$.
The transposed assertion concerns the leading left
spaces when adjoining on the right.

At time $n$ let $P_j^b(n)$ be the leading right
projection for $A_{n-b+1}\cdots A_n$, and $Z^b_n$
the leading left line for $A_{n+1}\cdots A_{n+b}$.
In the next lemma distance between lines is denoted
by $\dist$.

\begin{lem}\label{proj:lem:memory}
There is $\gamma>0$ such that for any $B,\eta>0$
and sufficiently large fixed $b$, except on an event of
probability at most $C e^{-cT}$, the following inequalities
hold at all but $\eta T$ times $b\le n\le BT$:
\begin{equation}\label{proj:eq:window}
 \max_{j\in\{1\}\cup\mathcal J}
 \big(\|P_j^b(n)-P_j(n)\|+\|P_j^b(n)-V_j(n)\|\big)
        +\dist(Z_n^b,Z_n)\le C_0 e^{-\gamma b}.
\end{equation}
At any single time the approximations to the infinite
past and future have this accuracy with failure
probability at most $C_0e^{-c_0 b}$.
\end{lem}
\begin{proof}
Choose $\gamma$ so that $4\gamma$ is smaller than every
positive consecutive gap, including the first.
Declare an interval of length $u+1$ bad if the condition
number of either end letter is greater than $e^{\gamma u}$,
or if deleting either end gives a product with ratio
$\sigma_{j+1}/\sigma_j>e^{-3\gamma u}$ at any gap.
The moment bound and Lemma~\ref{proj:lem:product} give the
required conditional estimate of Lemma~\ref{proj:lem:intervals}.
Off the marked times each continuation from length $b$
has total turning at most $\sum_{u\ge b}e^{-2\gamma u}$
by \eqref{proj:eq:turn}. The infinite limits are the stated
spaces. For the past this follows also by applying
the slow space definition at the fixed endpoint and
dividing by the $j$th singular value of the past product.
For $j=l$ there is no change to estimate. Length $n$
is among the past continuations when $n\ge b$.
For a single time one simply sums the bad interval
probabilities.
\end{proof}

\subsection{From windows to the tests}

We detail the use of this lemma near the kernel of a
projective projection. Put
$B_j^*(n)=\|P_j(n) z_n\|$. Its law has no
atom at zero by \eqref{proj:eq:equiv}. Given any small
$\eta>0$ choose $\delta>0$ so that for each $j$
the probability of $B_j^*(0)\le4\delta$ is less
than $\eta$. With $b$ fixed sufficiently large,
$\|P_j^b(n) z_n^b\|\le 3\delta$ then has probability
less than $2\eta$, by the single-time estimate for
unit representatives. The finite-window concentration
after Lemma~\ref{proj:lem:product} bounds the number of
such occurrences in $[0,BT]$ by $3\eta BT+O(1)$
except with exponentially small probability.
Together with \eqref{proj:eq:window} this controls all the
near-kernel times needed for decoding.

For a bounded log test of Section~\ref{proj:sec:predict}
in the finite-state setting, use the fixed-window
substitute
\[
   \log M_j\big((s_n,P_j^b(n)),[P_j^b(n)z_n^b],\omega_{n+1}\big),
\]
with a fixed convention on a zero vector. Its expectation
can be made arbitrarily close to that of the true test
by the single-time estimate and the small-neighbourhood
choice at the kernel. Its empirical average on every
one of the finitely many bands has exponentially small
deviation probabilities at any fixed tolerance.

Finally on the bands with $n\ge\eta T$ the second term
in \eqref{proj:eq:decode} is at most $C e^{-\eps T/2}$
except on a set of exponentially small probability, by
Lemma~\ref{proj:lem:product} with sufficiently small tolerance
and a union bound over these times. Outside the discarded
times the angular error between the decoded and the
fixed-window observation is at most
$C(e^{-\gamma b}+e^{-\eps T/2})/\delta$.
The tests in Lemma~\ref{proj:lem:bet} may use the true past
projection, since it is predictable. Their logarithms
at the actual label thus differ from the fixed-window
substitutes by an arbitrarily small amount at the
retained times, with a fixed bound at all other times.
Choose the proportion tolerance first, then $\delta$,
then $b$, then take $T$ large. We have proved the
exponential version of the lower prediction estimate
without imposing regularity on a conditional letter law
as a function of the observed line.

\section{The mass estimate and the moment dimensions}\label{proj:sec:conclude}

\begin{proof}[Proof of Theorem~\ref{proj:thm:main}]
We first prove (ii). For given $\xi>0$ choose the
finitely many tests, the band tolerance and all the
error tolerances in Section~\ref{proj:sec:memory} so that the
loss in the sum of log tests is at most $\xi T/3$
from $\Delta T$, except with exponentially small
probability. Lemma~\ref{proj:lem:bet}, with $v=\xi T/3$,
gives
\[
    \Prob\{-\log p(L_T\mid\cH_0)<(\Delta-2\xi/3)T\}
                                             \le C e^{-cT}.
\]
The marginal cell probability exceeds the sampled
conditional one by more than $e^{\xi T/6}$ with probability
at most $e^{-\xi T/6}$, by summing at fixed past.
Using the ball comparison in Section~\ref{proj:sec:predict}
with a further small loss gives \eqref{proj:eq:mass}, after
adjusting $\xi$ and rounding scales. The exact dimension
was identified in Theorem~\ref{proj:thm:conditional}.

For (i) use the homogeneous matrices
\[
                   \begin{pmatrix}1&0\\b_i&A_i\end{pmatrix}.
\]
They and their inverses have a positive power moment.
Negative top exponent and subexponential growth of
$|b_i|$ almost surely imply convergence of the series.
The products of the homogeneous matrices tend to the
rank-one map $(t,u)\mapsto(t,tX)$, with the linear block
exponentially small. In particular their norm exponent
is zero and their second singular value is at most
$\|G_n\|$ by rank-one approximation. The top line is
$[1:X]$. The chart $x\mapsto[1:x]$ is globally Lipschitz
and locally bi-Lipschitz. Thus exact dimension transfers
in both directions, and the global upper bound on image
radii transfers \eqref{proj:eq:mass} to $\R^d$, also for
unbounded support.

For any of these laws and $0<\eps<D$ the moment integral
is at most
$h^{(q-1)(D-\eps)}+C h^c$. For $q-1$ small this gives
$\lw D_q\ge D-\eps$. The reverse bound $\up D_q\le D$
follows from exact dimension, since the mass is at least
$h^{D+\eps}$ with probability tending to one. For $D=0$
only this last argument and nonnegativity are needed.
\end{proof}

\subsection{Simultaneous observations of several planes}

For each gap $j$ the leading left $j$-plane maps to
the leading line in $\wedge^j V$, with a simple top
exponent there. For any list of these planes take the
tensor product of the corresponding representations.
Its top exponent is again simple, since singular values
multiply in tensor products. The limiting line is the
tensor of the limiting exterior lines. The map from the
product of the Grassmannians to this projective space
is bi-Lipschitz onto its image. For example, the absolute
inner product of two unit representatives is the product
of the cosines of all the relevant principal angles.
Writing $u,v$ for the tensor representatives,
$1-|\ip{u}{v}|^2$ is comparable to the sum of their
squared sines. Hence both the exact dimension and
\eqref{proj:eq:mass} apply to the joint law. We can include
the homogeneous affine representation as a further
factor by the chart argument above. This gives
\eqref{proj:eq:right} for mixed point and flag distributions.

\division{angles}{Stationary row spaces}{Stationary row spaces}
We introduce an independent flag and follow its row spaces
under a long product. The first task is to control bad angles.
The second is to relate entropy to the cost of revealing an
initial word. A particular change of coordinates in the flag
will then isolate one source of cancellation.

\section{Stationary planes and angles}\label{proj:sec:angles}

From now on we work with \eqref{proj:eq:finite}, $d\ge2$,
and Zariski dense linear semigroup. Additional dimension
conditions will be indicated where needed.
Set $\lambda=\max_i\|A_i\|$ and
$\lambda_-=\min_i\|A_i^{-1}\|^{-1}$.
For a word $v$ let $S_v x=b_v+G_v x$ denote its affine
composition in the order of occurrence, first letter on
the left. Write
$\Pi_j(v)=\|\wedge^j G_v\|=\prod_{i=1}^j\sigma_i(G_v)$.
We write $c_i$ for the negatives of the ordered
linear Lyapunov exponents, so $0<c_1<\cdots<c_d$.

\subsection{Group facts}

We use simplicity of the spectrum for a Zariski dense
product, as recalled in \cite[\S1.1]{LL}. To reduce
to determinant one, if necessary take successive
returns to positive determinant. These have exponential
length tails. The positive determinant words are
Zariski dense in $\GL_d$ by the finite translate
argument and split into such returns. Their determinant
normalizations are Zariski dense in $\SL_d$, since
the group they generate contains all commutators
of the unnormalized group. Here the Zariski closure
of a matrix semigroup is a group
\cite[Remark~4.12]{BQ}. Simplicity passes from returns
to ordinary products by the strong law, since scalar
normalization preserves gaps and the exponents of
the unnormalized returns are those of the ordinary
products multiplied by the mean return time.
The same applies to transposes. Every exterior power
is irreducible by Zariski density (diagonals isolate
basis vectors and permutations move them). The
limiting exterior lines for original and transposed
products have the respective unique stationary laws
by \cite[Theorem~2.4]{AG}.

In particular the transposed law on $r$-planes
is precisely $\nu_r$, and \eqref{proj:eq:mass} holds for
both $\mu$ and $\nu_r$ by Theorem~\ref{proj:thm:main} and
Section~\ref{proj:sec:conclude}. If $P$ is an orthonormal
row frame for a $\nu_r$-plane and $U$ is any fixed
orthonormal $r$-column frame, then
\begin{equation}\label{proj:eq:rowangle}
    \Prob_P\{\sigma_r(PU)\le h\}\le C h^\alpha ,
                              \qquad 0<h<1 .
\end{equation}
Indeed the event implies $|\det(PU)|\le h$, a
hyperplane condition on the exterior line. Use the
uniform negative moment estimate of
\cite[Theorem~2.12]{AG} and Markov's inequality.

\begin{lem}\label{proj:lem:plane}
In the planar setting of Theorem~\ref{proj:thm:plane} the
linear semigroup is Zariski dense in $\GL_2(\R)$.
\end{lem}
\begin{proof}
It suffices to work with the transposed semigroup.
Its group closure contains a proximal element $g$
with real eigenvalues $\alpha,\beta$ in order of
decreasing modulus. Use its eigenbasis. Some word
has first column with both coordinates nonzero,
since the orbit of the first line is infinite.
Likewise some word has first row with both entries
nonzero. Indeed a finite invariant family in the
dual gives one in the original space by taking
annihilators, as each invertible matrix permutes
a finite invariant family. Putting a large power
of $g$ between these two words gives a matrix $h$
with all entries nonzero, by the rank-one limit
after dividing by the dominant eigenvalue power.

Put $D_t=\diag(t,1)$. The Zariski closure contains
the commutator $hD_t h^{-1}D_t^{-1}$ for every
$t\ne0$, since it contains it for
$t=(\alpha/\beta)^n$ and the entries are Laurent
polynomials. At $t=1$ its derivative has both
off-diagonal entries nonzero. Conjugating by powers
of $g$ and taking linear combinations isolates the
two off-diagonal matrix units, since $1,\alpha/\beta$
and $\beta/\alpha$ are distinct. Their bracket gives
the traceless diagonal direction. Thus the Lie algebra
of the closed subgroup contains $\mathfrak{sl}_2$
and it contains the connected group $\SL_2(\R)$.
Powers of the determinant of $g$ give infinitely many
determinant values since the maps contract. The
corresponding cosets of $\SL_2$ are Zariski dense
in $\GL_2$, by applying the one-variable polynomial
identity to $D_t$ times a fixed element of $\SL_2$.
\end{proof}

\subsection{The joint law of a point and a plane}

Write $F$ for the limiting $r$-plane of the original
product, with unit exterior representative $e_F$.
The angle between $df_X$ and $F$ involves dependent
quantities. We prove a uniform estimate on polynomial
covectors first. In this subsection assume
$D>0$, so there is no common affine fixed point.

\begin{lem}\label{proj:lem:affine}
The affine semigroup is Zariski dense in the full
affine group.
\end{lem}
\begin{proof}
We include an elementary argument. Write $(G,z)$
for an affine word. If a nonzero polynomial relation
holds among these data, choose the least possible
degree $m$ in the translation variables $z$. It is
positive by linear Zariski density. We may use coefficients
rational in $G$, clearing denominators. Identities on
a nonempty principal open condition on $G$ suffice,
since one may multiply by its defining polynomial
to obtain an identity on all words.

Over the field $\R(G)$ take the subspace $W(G)$
of possible homogeneous degree $m$ parts of relations
of degree at most $m$. It defines a rational map
to a Grassmannian, by choosing a basis over this
field. Substitution of a right product with a word
$(A,b)$ sends $(G,z)$ to $(GA,z+Gb)$, so
$W(GA)\subset W(G)$ generically. The dimensions agree.
Clearing denominators in the equality of subspaces,
for example using their minors, extends this identity
to generic $G,A$ by linear Zariski density. Thus $W(G)$ is
constant, since $G,GA$ can be chosen independently.
Substituting left products shows that this fixed
nonzero space is invariant under $z\mapsto Az$ for
all invertible $A$. It contains every homogeneous
form of degree $m$. Indeed diagonal substitutions
isolate a monomial, elementary shears and extraction
of coefficients give a pure power, and powers of
linear forms span by polarization.

In particular choose a relation with leading form
$z_i^m$ for each $i$. Its lower terms are unique over
$\R(G)$ by minimality. Write $-m b_i^*(G)$ for the
coefficient of $z_i^{m-1}$. The above right substitution
and uniqueness imply
\[
                    b^*(GA)=b^*(G)+G b
\]
as a rational identity in $G$ for every word $(A,b)$.
Fixing a regular value $G_0$ for evaluation of $b^*$
gives a rational expression
$T(A)=G_0^{-1}(b^*(G_0 A)-b^*(G_0))$ for $b$ whenever
$G_0 A$ is in its domain. For any two choices of
$G_0$ these expressions agree by density of words
where both are defined. They therefore glue on
$\GL_d(\R)$, since for any given $A$ one can choose
$G_0$ with both arguments in the domain. We obtain
$T(AC)=T(A)+A T(C)$ for all invertible matrices,
by density on pairs. Comparing the two products
with $2I$ gives $T(A)=(A-I)T(2I)$. This would give
a common fixed point $-T(2I)$.
\end{proof}

For an exterior covector field $L$ with polynomial
entries of degree at most $J$, use the Euclidean norm
of its coefficients.

\begin{lem}\label{proj:lem:poly}
For fixed $J$ there are $C,\alpha>0$ such that for
all such $L\ne0$ and $0<h<1$,
\[
             \Prob\{|L(X)e_F|\le h\|L\|_{\rm coeff}\}
                                                    \le C h^\alpha .
\]
\end{lem}
\begin{proof}
Take $J\ge1$. Consider the representation
\[
   (G,b)\longmapsto
     \operatorname{Sym}^J\begin{pmatrix}1&0\\ b&G\end{pmatrix}
           \otimes\wedge^r G
    \quad\text{on}\quad
   \operatorname{Sym}^J(\R^{d+1})\otimes\wedge^r\R^d .
\]
Its top exponent is simple. This follows from the
singular value products and the simple top exponents
in the two factors, as in Section~\ref{proj:sec:conclude}.
Its top stationary line is represented by
$(1,X)^{\otimes J}\otimes e_F$, by the same product
limit. It avoids the exceptional slow subspace in
\cite[Theorem~2.4]{AG}: projection of the first factor
to the constant coordinate gives an irreducible quotient
$\wedge^r\R^d$ with the top exponent. An invariant
subspace with strictly smaller exponent must map
to zero there, while every displayed representative
maps to a unit vector.

The support spans the entire representation. A linear
form vanishing on the support vanishes on the orbit
of one support point under all positive words by
stationarity. Lemma~\ref{proj:lem:affine} extends the
vanishing to the whole affine group by polynomiality.
One may then choose the position and the plane
independently. The vectors $(1,x)^{\otimes J}$ span
the symmetric power and decomposable vectors span
the exterior power. Thus the form is zero.
Apply \cite[Theorem~2.12]{AG} in this full span.
The displayed representative has norm bounded above
and below. Linear forms applied to it give the
polynomials in the statement, with equivalent norms.
\end{proof}

\begin{prop}\label{proj:prop:angle}
Under the assumptions on $f$ in Theorem~\ref{proj:thm:image}
one has for some $C,\alpha>0$
\[
                 \Prob\{|(\wedge^r df_X)e_F|\le h\}
                                      \le C h^\alpha,\qquad 0<h<1 .
\]
Constants are uniform for the two families there.
\end{prop}
\begin{proof}
Write $L(x)=\wedge^r df_x$, with the volume coordinate
on the target. For polynomials use Lemma~\ref{proj:lem:poly}
directly. Otherwise by compactness and the germ
condition some derivative of $L$ of order at most $j_0$,
including the value, has norm at least $c>0$ at
each point of a compact neighbourhood of $K$.
Choose $J\ge j_0$ so large that
$\lambda^{J+1}<\lambda_-^{r+j_0}$.

Condition on a word $v$ of length $k$. In tail variables
expand $L(b_v+G_v x)\wedge^r G_v$ at zero to degree $J$.
For $k$ large its Taylor polynomial has coefficient norm
at least $c'\lambda_-^{(r+j_0)k}$, by applying the
inverse norm bounds to each slot of the derivative
at $b_v$ giving the lower bound. Its remainder on $K$
is at most $C\lambda^{(J+1)k}$. Here $b_v$ and the
segments used in the Taylor estimate are inside the
chosen neighbourhood for all large $k$.
The exterior direction is the normalized image of
the tail direction under $\wedge^r G_v$. The norm
before normalization is at most one. Thus in the
event in question the Taylor polynomial paired with
the tail direction has modulus at most
$h+C\lambda^{(J+1)k}$. Take $k$ a small positive
multiple of $|\log h|$ rounded down. Dividing by
the coefficient lower bound gives a positive power
of $h$ up to a constant. The tail has the original
joint law independently of $v$. Apply Lemma~\ref{proj:lem:poly}
and sum. The submersion family uses $j_0=0$ and
derivatives through order $J+2$ of $f$ suffice.
\end{proof}

\section{Projected dimensions and the cost of an initial word}\label{proj:sec:projection}

In the homogeneous lift, subtracting the bounded translation
column by a shear leaves a block diagonal product. Thus the
nonleading exponents are those of the linear part. The past
slow spaces are $\{0\}\times B$ for the linear slow spaces $B$,
since a nonzero constant coordinate cannot contract exponentially.
Given the past, the associated quotient therefore observes
$P_{B^\perp}X$.

Let $E$ be the complete past row flag of Section~\ref{proj:sec:line}.
Its $j$-plane is the orthogonal complement of the past slow
space for exponent $-c_j$. It has the stationary transpose
law by \eqref{proj:eq:equiv} and independence of the next matrix.
Write $E_j x$ for the first $j$ coordinates in a measurable
orthonormal basis adapted to $E$. Later $p_E$ conditions also
on any auxiliary choices of signs and grids. The entire
reference data must be independent of the entire address.
The projection carries the same information with these known signs.

Set $I_0=0$, and in this part of the paper use
\begin{equation}\label{proj:eq:affcost}
 I_j=I(\omega_1;E_j X\mid E),\qquad
 d_j=\frac{I_j-I_{j-1}}{c_j},\qquad a_j=\sum_{i=1}^j d_i,
                 \qquad a_0=0 .
\end{equation}
For $E$ almost surely, the law of $E_j X$ is exact
dimensional of dimension $a_j$ and the conditional law
of its last coordinate given the preceding ones has
exact dimension $d_j$ at almost every conditioning
value. This is \cite[Theorem~1.4]{Feng}. To match
notation, the conditioning partition at level $j$
there specifies the past and the coset of the slow
space, equivalently $E_j X$. Its letter entropy is
$H-I_j$ by independence of past and future. For
the conditional assertion use levels $j-1,j$ of
that theorem. In particular $0\le d_j\le1$ and
$a_d=D$.

We shall prove
\begin{equation}\label{proj:eq:saturate}
             a_j=\min(j,D)\qquad(0\le j\le d).
\end{equation}
This is precisely the stationary projection formula
of \cite[Theorem~1.3]{LPZ}. In their notation one
takes $m=j+1$ for $1\le j<d$. Readers using that theorem
may omit Section~\ref{proj:sec:dim}.

We first obtain two estimates using the numbers in
\eqref{proj:eq:affcost}, before identifying their values.

\subsection{A lower bound for a prescribed observation}

\begin{prop}\label{proj:prop:uniformmass}
For $1\le r\le d$, every orthonormal $r$-row $P$,
and every $\epsilon>0$,
\[
 \Prob\{(P_*\mu) B(PX,h)>h^{a_r-\epsilon}\}
                               \le C_\epsilon h^{b_\epsilon}
                     \qquad(0<h<1)
\]
with constants independent of $P$. This holds also
with $P$ replaced by $f$ as in Theorem~\ref{proj:thm:image}
for $r<d$, with uniform constants for its two families.
\end{prop}
\begin{proof}
The case $D=0$ is immediate and $r=d$ for orthogonal
maps follows from Theorem~\ref{proj:thm:main}. Let $D>0$
and $r<d$. Write $T=-\log h$. Use the cell prediction
method of Sections~\ref{proj:sec:predict} and~\ref{proj:sec:memory}
with the projection $P_j(n)$ of the \emph{linear}
walk and observation $P_j(n) X_n$, where $X_n$ denotes
the affine series of the future starting with letter
$n+1$. In this proof the notation $P_j(n)$ includes
$j=1$. Taking $j$ coordinates or the projected vector
in $\R^d$ is equivalent given the projection.
In the prediction at time $n$ use
\[
       j=\min\big(r,\#\{i:nc_i<(1-\eps)T\}\big),
\]
omitting terms when $j=0$. Thus the sum of the mean
log scores, up to arbitrarily small losses, is
\[
          (1-\eps)T
            \left(\sum_{j<r} I_j(1/c_j-1/c_{j+1})+I_r/c_r\right)
             =(1-\eps)T a_r
\]
up to rounding. Lipschitz tests depending on the
projection and the projected vector are obtained as
in \eqref{proj:eq:test}, extending them to a fixed bounded
ball. The time averages for the true observations
have exponential deviation bounds by
Lemma~\ref{proj:lem:memory}: the future $X_n$ has a
deterministic $O(\lambda^b)$ approximation by its
first $b$ letters. We explain how to read the required
variables from a cell for $f(X)$.

Discard the first $\eta T$ times, with $\eta>0$
arbitrarily small. For the remaining times with $j>0$,
write $G_n=U_1 D_1 V_1+U_2D_2V_2$ with the split at
$j$. Apart from exponentially small probability,
simultaneously at such times we have
\[
      \sigma_j(df_{b_v}U_1)\ge e^{-\gamma n},\quad
      \sigma_{j+1}(G_n)/\sigma_j(G_n)\le e^{-c n},\quad
      h/\sigma_j(G_n)\le e^{-\eps T/2},
              \qquad v=\omega|n ,
\]
for small $\gamma>0$. The product bounds follow from
Lemma~\ref{proj:lem:product}. For the first bound use
Proposition~\ref{proj:prop:angle} on the first $r$ left
axes, the one-time estimate of Lemma~\ref{proj:lem:memory}
for those axes, and $|X-b_v|=O(\lambda^n)$. The
absolute determinant giving the angle on the first
$r$ axes is at most a constant times the minimum
stretch there. Restriction to $j\le r$ can only
increase the minimum stretch. Take $\gamma$ smaller
than all the relevant rates, and use the union bound.

For a candidate grid cell, choose a point $x'$ of
$K$ with $f(S_v x')$ in that cell if possible, using
a default output otherwise. For fixed $T$ the choices
involve only finitely many relevant cells and words.
When the cell is true, compare the two points $x'$
and $X_n$ by first varying their long coordinates
and then their short coordinates. On any segment
used in physical space the derivative differs from
$df_{b_v}$ by $O(\lambda^n)$. On the long part the
displacement in the target is therefore at least
$\tfrac12 e^{-\gamma n}|D_1 V_1(x'-X_n)|$.
The short part costs at most $C\sigma_{j+1}(G_n)$.
It follows that
\[
      |V_1(x'-X_n)|\le
        C e^{\gamma n}(h+\sigma_{j+1}(G_n))/\sigma_j(G_n).
\]
Use $V_1^{\mathsf T}V_1 x'$ for the vector estimate.
The right space approximates $P_j(n)$ by
\eqref{proj:eq:window} outside an arbitrarily small
proportion of times, with exponentially small
failure probability. This is sufficient in the
bounded log tests. Thus Lemma~\ref{proj:lem:bet}, with
small linear tolerances and the ball comparison
following Lemma~\ref{proj:lem:neighbour}, proves the claim.
The finite tests for each $j$ are chosen from the
linear walk and the tail law independently of $f$.
\end{proof}

\subsection{Keeping the same prefix at two resolutions}

A grid below is a regular half-open cubical grid of
the indicated side. Write $p_E(Q)$ for the probability
of a cell of $E_r X$ given $E$, and similarly include
a word in the notation. There is no separation
assumption on its image.

\begin{lem}\label{proj:lem:prefix}
Fix positive $u_1,u_2$ and $\ell$ with
$\ell|\log\lambda_-|<\min(u_1,u_2)$.
Put $k=\lceil\ell\log R\rceil$ and
$v=\omega|k$. For the sampled cells $Q_i$ of
$E_r X$ at sides $R^{-u_i}$,
\begin{align}
 \log\frac{p_E(v\mid Q_i)}{p_v}
            &= k I_r+o(\log R), \label{proj:eq:gridinfo}\\
 \log p_E(Q_i\mid v)
            &=-u_i a_r\log R + k I_r+o(\log R)
                                              \label{proj:eq:relative}
\end{align}
in probability as $R\to\infty$. The same estimates
hold with auxiliary randomness independent of the
address choosing the flag and grid, provided the
flag has the indicated marginal law.
\end{lem}
\begin{proof}
Given the exact $U=E_r X$, the log likelihood
$\log(p_E(v\mid U)/p_v)$ is a sum of $k$ consecutive
stationary densities in logarithms, with mean $I_r$
per term. Indeed, after each letter the previous
quotient observation and the new one determine each
other given the letter and the past, exactly as in
\eqref{proj:eq:interval}. For affine maps simply subtract
the known translations. The new row space is that
of $E_r G_n$. The whole future is independent of
the initial flag and the evolution of the pair is
a factor of the two-sided iid process. Thus Birkhoff's
theorem applies. By \eqref{proj:eq:data} this gives the
upper bound of \eqref{proj:eq:gridinfo} for each grid.

For the lower bound, given a word of length $n<k$
and a cell centre $z$, subtract $E_r b_{\omega|n}$
and apply the minimum norm right inverse of $E_r G_n$.
Project the estimate back to a fixed closed ball
containing $K$ and all its orthogonal projections.
This also defines the tests at false candidates.
At the sampled label this estimates the orthogonal
projection of $X_n$ onto the current row space
with error at most $C R^{-u_i}\lambda_-^{-k}=o(1)$.
Take bounded Lipschitz log tests as in the previous
proof for index $r$. Their product $M(v,Q)$ has mean
one in $v$ for every fixed cell and flag. At the
sampled word and cell its logarithm divided by $k$
is at least $I_r-\eta$ with probability tending to
one for arbitrarily small $\eta$, by choosing the
test and using Birkhoff. But at the sampled values
\[
              \frac{p_E(v\mid Q)}{p_v}\ge e^{-\eta k} M(v,Q)
\]
except with probability $e^{-\eta k}$, by conditioning
on the cell and summing over the failing words. This
gives \eqref{proj:eq:gridinfo}. Finally exact dimension
and bounded neighbours give
$\log p_E(Q_i)=-u_i a_r\log R+o(\log R)$ in probability.
Bayes' rule yields \eqref{proj:eq:relative}.
For a random choice of grid the cell comparisons
are uniform by the same neighbour argument, and
all other estimates concern the marginal flag and
address. The signs of the adapted basis are immaterial
as the quotient tests use orthogonal projections.
\end{proof}

\section{Changing one entry of the flag}\label{proj:sec:shear}

In this section $r<d$ is fixed. Use $R\to\infty$ as
frequency parameter. A statement outside probability
$O(R^{-c})$ for some $c>0$ will be called a power
estimate. The exponent can depend on all fixed
tolerances. We use $R^{O(\epsilon)}$ for factors
bounded by $C_\epsilon R^{C\epsilon}$ with $C$
independent of sufficiently small $\epsilon$.
The parameter $\epsilon$ may be taken arbitrarily
small after all other parameters in the estimate are
fixed. We keep the main scale $\tau$ separate from it.

\subsection{A Fourier estimate in an orthogonal chart}

Denote the stationary full row flag law by $\nu$.
Given any orthonormal basis of $\R^d$, represent an
input flag $\zeta$ by a unit upper triangular matrix
$Z$ in that basis, the first $j$ rows spanning its
$j$-plane. This is possible when all leading minors
of an adapted orthogonal frame are nonzero.
Write $t(\zeta)=Z_{r,r+1}$. For $L\ge2$ choose a
smooth cutoff $\psi_L$ between zero and one, equal to
one when the absolute values of all the minors are
at least $2/L$, zero if some is at most $1/L$.
For instance use the squared minors.

\begin{lem}\label{proj:lem:li}
Uniformly in the orthogonal basis,
$\int(1-\psi_L)\dd\nu\le C L^{-b}$ for some $b>0$.
There exist $\theta,c_0>0$ such that, for all large
$|\xi|$ and $2\le L\le|\xi|^{c_0}$,
\begin{equation}\label{proj:eq:li}
       \left|\int e^{i\xi t(\zeta)}
                  \psi_L(\zeta)\dd\nu(\zeta)\right|
                                      \le C|\xi|^{-\theta}.
\end{equation}
\end{lem}
\begin{proof}
The first bound is \eqref{proj:eq:rowangle} in its determinant
form, using the exterior hyperplane estimate for every
$j$. We check the hypotheses of \cite[Theorem~1.7,
Definition~4.1]{Li} on $\SL_d(\R)$ for the normalized
positive returns in Section~\ref{proj:sec:angles}, now for
the transpose action. The stationary full flag law is
unchanged. Indeed the infinite product has the same
limiting flag along the return subsequence and the
return steps have a positive power moment. The split
group is algebraically simply connected.

On the enlarged chart with minors at least $1/(2L)$
in absolute value, elimination, its inverse on the
flag chart, and their derivatives through any fixed
order have bounds polynomial in $L$. This follows
by Cramer's rule and orthonormalization, or by using
the exterior coordinate ratios. In particular $t$ is
a ratio of two exterior coordinates of the $r$-plane.
It is Lipschitz there in that plane distance with
polynomial loss, by choosing consistent signs at the
two points. Varying a single $j$-plane with neighbours
fixed gives the simple tangent for index $j$.
In the triangular chart it adds a multiple of row
$j+1$ to row $j$. The derivative of $t$ with respect
to this multiple is one for $j=r$ and zero otherwise.
The speed of this coordinate relative to a normalized
simple tangent is bounded above and below by a power
of $L$ and its reciprocal, since the triangular frame
and its inverse have those bounds. Equivalently one
can complete the rows orthonormally and compare the
two coefficients by their nonzero diagonal factors.
The nonzero derivative is locally Lipschitz with
polynomial loss in smooth local sign conventions.

Thus in Definition~4.1 of \cite{Li} only the $r$th
derivative weight is active. The Lipschitz bound in
the $r$-plane gives (G1), the two-sided derivative
and its variation give (G2)--(G4), all with a
constant at most $C L^C$. The required neighbourhood
of the support lies in the enlarged chart on increasing
that constant. Extend $t$ smoothly outside this
neighbourhood. The cutoff has Lipschitz norm bounded
by a power of $L$ as well. For $c_0$ sufficiently small
these polynomial bounds are within the frequency
allowance in Li's theorem, which gives \eqref{proj:eq:li}.
For an empty support the conclusion is immediate.
\end{proof}

\subsection{Two flags with a common matrix product}

Put
\[
        s=R^{-1},\qquad h=R^{-1+\tau},\qquad
        m=\left\lfloor\frac{(1-\tau)\log R}{c_{r+1}-c_r}\right\rfloor .
\]
The positive number $\tau$ is small. Take a product
$H$ of $m$ independent matrices of the original
linear law and independent flags $\zeta_0,\zeta$ of
law $\nu$, all independent of $X$. Form the reference
flag $E=\zeta_0 H$ and the second flag $\zeta H$ by
right multiplication on row spaces. Each has exactly
the stationary law. In the adapted orthonormal reference
coordinates write
\[
       U(x)=E_r x=(U'(x),U_r(x)),\qquad V(x)=(E_{r+1}x)_{r+1}.
\]
Use $e_r$ for the last unit coordinate vector of
$\R^r$. The chart of the preceding lemma is taken
in the left singular basis of $H$.

\begin{lem}\label{proj:lem:shear}
There are $\tau_0,\beta_0>0$ such that, whenever
$0<\tau<\tau_0$ and $\epsilon>0$ is sufficiently small,
outside an event of probability $O(R^{-c})$ in
$(H,\zeta_0)$ one can choose reference signs so that
the following holds throughout $\supp\psi_{R^\epsilon}$
in the second flag variable. There is an orthonormal
$r$-row $P$ for the second plane of index $r$ with
\begin{equation}\label{proj:eq:shear}
  P x=U(x)+\Lambda\big(t(\zeta)-t(\zeta_0)\big)e_r V(x)
                       +O(R^{-1-\beta_0}|x|),\qquad
       \Lambda=\sigma_{r+1}(H)/\sigma_r(H).
\end{equation}
Here $h R^{-\epsilon}\le\Lambda\le h R^\epsilon$,
and $|t(\zeta)|+|t(\zeta_0)|\le R^{O(\epsilon)}$.
The constants $\tau_0,\beta_0$ can be fixed before
choosing small $\tau,\epsilon$.
\end{lem}
\begin{proof}
Write $H=L\Sigma W$ with $L,W$ orthogonal. Require
all singular value logarithms within $\epsilon\log R/4$
of their means per step times $m$, by
Lemma~\ref{proj:lem:product}, and all leading minors of
the reference input in the $L$-basis at least
$R^{-\epsilon}$ in modulus. These are power estimates
and give the bounds on $\Lambda$ for large $R$.
In the right basis the $r$-plane of either output
has a graph matrix $[I_r,T]$.
If $[I_r,T_0]$ is the input graph over the first $r$
left axes, then
\[
                T_{ij}=(T_0)_{ij}\sigma_j(H)/\sigma_i(H)
                          \qquad (i\le r<j),
\]
where the column indices retain their ambient numbering.
All input coefficients are polynomially bounded in
$R^\epsilon$, and $(T_0)_{r,r+1}=t$. This last equality
holds because the last of the first $r$ triangular
rows already projects to the last unit vector.

There is $b>0$ fixed so that all consecutive singular
ratios are at most $R^{-b}$, for $\tau\le1/2$ and
small $\epsilon$. All entries of $T$ except $(r,r+1)$
are bounded by $h R^{-b+O(\epsilon)}$, since their
ratios have at least one additional gap. The orthonormal
row frame $(I+TT^{\mathsf T})^{-1/2}[I,T]W$ changes
the graph matrix by $O(h^2 R^{O(\epsilon)})$.
Use this frame for each of the two $r$-planes.
The adapted orthonormal reference basis can be chosen
within $O(R^{-b+O(\epsilon)})$ of the right basis by
the corresponding graph bound for every index.
Indeed the mutually orthogonal one-dimensional
increments are given by differences of consecutive
plane projections. Apply to both $r$-frames the same
orthogonal change of output coordinates taking the
first frame to the adapted reference rows. This change
is within $O(R^{-b+O(\epsilon)})$ of the identity.
Subtract the two frames and replace the right coordinate
of index $r+1$ in the leading difference by $V(x)$.
The total error in operator norm is bounded by
$C(h R^{-b}+h^2)R^{O(\epsilon)}$. This proves
\eqref{proj:eq:shear} on choosing $\tau_0$ small compared
with $b$ and then reducing $\epsilon$.
\end{proof}

The use of $\zeta_0$ makes the reference flag exactly
stationary. The oscillatory integral will be taken
only in $\zeta$, with the reference flag, the blocks
of points and all deletions already fixed.

\division{moving}{Energy and projected dimension}{Fourier energy and projected dimension}
The change in one row becomes visible on a band of
frequencies. Two pieces with different transverse coordinates
experience different translations. Their cross term is small
after averaging over the flag, while the pieces with nearly
equal coordinates can be counted by mass.

\section{Fourier energy in a moving plane}\label{proj:sec:energy}

We separate the estimate on a single frequency band
from the dimension and probability inputs. Use the
Fourier transform with $2\pi$ in the phase. Fix a
smooth radial multiplier $\chi$ on $\R^r$ supported
where $1/2\le|\xi|\le2$, and a smooth function
$\vartheta$ on $\R$ equal to one on $[-1,1]$ and
zero outside $[-2,2]$. Rescaling the fixed annulus
by constants is allowed. For $0<\kappa<\tau$ write
\begin{equation}\label{proj:eq:split}
 L_R(\xi)=\chi(\xi/R)\vartheta(\xi_r/R^{1-\kappa}),
 \qquad
 B_R(\xi)=\chi(\xi/R)-L_R(\xi).
\end{equation}
We use $B_R$ when $|\xi_r|\gtrsim R^{1-\kappa}$.
The corresponding convolution operators have uniformly
bounded $L^1$ norms on measures. Their kernels have
arbitrarily fast decay beyond the side lengths
$R^{-1}$ in the first $r-1$ directions and
$R^{-1+\kappa}$ in the last, in the sense that the
$L^1$ tail outside the box enlarged by $A\ge1$ is
$O_M(A^{-M})$ for every $M$. This follows by scaling
the smooth multipliers or convolving the radial kernel
with the one-dimensional kernel.

\subsection{The two orders of an interacting pair}\label{band:sec:pairs}

It is useful to distinguish two kinds of mass. A piece of mass
$m_i$ has Fourier energy on a band of volume $V$ at most
$C V m_i c_i$, where $c_i$ is a local mass bound at the dual
scale. After Cauchy--Schwarz, a pair brings in both square roots.
The following accounting keeps the full saving in a bound on
neighbouring mass. It will also let us use boxes of different
eccentricities in Chapter~\ref{ch:weighted}.

\begin{lem}\label{band:lem:pairs}
Let $m_i,c_i\ge0$ on a finite set and $K_{ij}=K_{ji}\ge0$.
Write $w_i=\sqrt{m_ic_i}$. Then
\begin{align}
 \sum_i c_i (Km)_i-\sum_{i,j}K_{ij}w_iw_j
    &=\frac12\sum_{i,j}K_{ij}
       \big(\sqrt{c_i m_j}-\sqrt{c_j m_i}\big)^2 ,
                                              \label{band:eq:balance}\\
 \sum_{i,j}K_{ij}w_iw_j
    &\le\Big(\sum_i c_i\Big)\sup_i(Km)_i .    \label{band:eq:row}
\end{align}
Suppose for $0\le l\le n$ that $W_l$ are symmetric nonnegative
kernels with $(W_l m)_i\le B y^l$, $0\le y\le1$. For $0<x<1$ put
\[
  K_0=W_0,\qquad K_{l+1}=xK_l+(1-x)W_{l+1}.
\]
Then $\sup_i(K_nm)_i\le B A_n$, where
\begin{equation}\label{band:eq:layer}
 A_n=\begin{cases}
 \displaystyle\frac{(1-y)x^{n+1}-(1-x)y^{n+1}}{x-y},
                                         & x\ne y,\\[4pt]
 (1+n(1-x))x^n,                          & x=y .
 \end{cases}
\end{equation}
\end{lem}
\begin{proof}
Expand the square and reverse the indices in one of the sums.
For the last assertion iterate
$A_0=1$, $A_{l+1}=xA_l+(1-x)y^{l+1}$.
\end{proof}

For example, let $W_0$ be adjacency and for $l\ge1$ keep just
the adjacent pairs at transverse distance $t\le2^{-l}$. With
$x=2^{-\theta}$, $K_n$ dominates
$2^{-\theta}(1+2^nt)^{-\theta}$ on adjacent pairs. Indeed the
entry is one up to the last level $j$ containing the pair and is
$x^{n-j}$ at the end. When the transverse mass bound has exponent
$\alpha>0$, take $y=2^{-\alpha}$. The saving is then the smaller of
$\alpha$ and $\theta$, with a factor $1+n$ allowed at equality.
Only a bound on the \emph{sum} of the $c_i$ is required.
No comparison of $m_i/c_i$ between pieces is involved.

\subsection{The moving band}

Use the setting of Lemma~\ref{proj:lem:shear} for a retained
reference. Put
\[
                  b_*=(\tau-\kappa)/2,\qquad t_*=R^{-b_*}.
\]
A positive measure $\sigma$ of mass at most one in the
fixed spatial support $K$ is given as a sum of pieces
$\sigma_i$ of masses $m_i$. The pieces may come from
address events and need not be disjoint in space.
We also admit complex pieces $|\rho_i|\le\sigma_i$
and write $\rho=\sum_i\rho_i$. All are chosen before
the second flag variable $\zeta$. Each piece belongs
to one cube $Q$ of the grid of side $h$ in $U$,
and on it $|V-V_i|\le R^{-(d+5)\tau}$ for some $V_i$.
Let $M_i\ge m_i$ be majorants with
$\sum_i M_i\le1$, and put $M_Q=\sum_{i\in Q}M_i$,
using only indices having positive $m_i$.

\begin{lem}\label{proj:lem:band}
Take $0\le a\le r$ and $b_2>0$.
Suppose
\begin{align}
   M_Q&\le R^{O(\epsilon)} h^a,\label{proj:eq:piece1}\\
   \sup_z (U_*\sigma_i) B(z,s)&\le
            R^{O(\epsilon)}(s/h)^a M_i,\label{proj:eq:piece2}\\
   \sup_z\sum_{i\in Q,\,|V_i-z|\le t_*}m_i
               &\le R^{O(\epsilon)}h^a R^{-b_2}. \label{proj:eq:piece3}
\end{align}
Assume $\tau$ sufficiently small in terms of
$d,\beta_0$ in Lemma~\ref{proj:lem:shear}. For all
sufficiently small $\epsilon$, there is $b_3>0$
independent of $\epsilon$ such that
\begin{equation}\label{proj:eq:band}
  \int\!\!\int |B_R(\xi)\widehat{P_*\rho}(\xi)|^2
                \dd\xi\,\psi_{R^\epsilon}(\zeta)\dd\nu(\zeta)
                                     \le C R^{r-a-b_3}.
\end{equation}
Here $P$ is the orthonormal frame in \eqref{proj:eq:shear}.
\end{lem}

\begin{proof}
We first localize in $U$, then freeze the last spatial
coordinate. The order matters for the error terms.

\smallskip\noindent\hl{Localization.}
Expand the square into ordered pairs of pieces.
Call two cubes neighbours if their distance is at most
$h R^{C_1\epsilon}$, with $C_1$ a fixed sufficiently
large constant. Each has $R^{O(\epsilon)}$ neighbours.
By \eqref{proj:eq:shear} for all other pairs the distance
of the images under $P$ is at least $h/2$ for large $R$.
The inverse Fourier transform of $|B_R|^2$ at such a
difference is bounded by
$C_M R^r(1+h R^{1-\kappa})^{-M}$ for every $M$,
by \eqref{proj:eq:split}. Since $\tau>\kappa$, the sum
over all non-neighbouring pairs costs less than any
prescribed inverse power of $R$. We keep \emph{whole}
pairs of neighbouring cubes. By \eqref{proj:eq:piece1},
their total paired mass is at most
$R^{O(\epsilon)}h^a$.

\smallskip\noindent\hl{Constant displacements.}
On each retained pair replace $P x$ by
$U(x)+\Lambda(t(\zeta)-t(\zeta_0))e_r V_i$
in the Fourier exponential for the first piece and
use the corresponding expression for the second.
The total absolute error after integration is at most
\begin{equation}\label{proj:eq:freeze}
  C R^r h^a R^{O(\epsilon)}
     (R^{-\beta_0}+R^\tau R^{-(d+5)\tau}).
\end{equation}
Indeed the modulus of a change in the exponential is
at most $C R$ times the change in position, and the
band volume is $O(R^r)$. For $d\tau<\beta_0/2$
this is $O(R^{r-a-c})$ for some $c>0$ if
$\epsilon$ is sufficiently small.

\smallskip\noindent\hl{The cost within a piece.}
By the Gaussian majorant for a ball in frequency space
and \eqref{proj:eq:piece2},
\[
       \int_{|\xi|\le 2R}|\widehat{U_*\rho_i}(\xi)|^2\dd\xi
          \le R^{O(\epsilon)} R^r(s/h)^a m_i M_i .
\]
In fact the spatial Gaussian of width $s$ integrates
against $U_*\sigma_i$ to at most a constant times the
largest mass of a ball of radius $s$, by covering
successive annuli. Thus by Cauchy--Schwarz the cost
of a pair $i,j$ after removing its scalar phase is at
most
\begin{equation}\label{proj:eq:pair}
 R^{O(\epsilon)} R^r(s/h)^a w_i w_j,\qquad
                         w_i=(m_i M_i)^{1/2}.
\end{equation}
We have $\sum_i w_i\le1$ and
$\sum_{i\in Q} w_i\le M_Q$.

\smallskip\noindent\hl{The gain between pieces.}
For $|V_i-V_j|>t_*$ integration in $\zeta$ contributes
a scalar factor of modulus at most $C R^{-b_4}$
for some $b_4>0$, before the Cauchy--Schwarz estimate
in $\xi$. Indeed the frequency in \eqref{proj:eq:li} has
modulus
\[
        2\pi|\xi_r|\Lambda|V_i-V_j|
                   \ge 2\pi R^{\tau-\kappa-b_*-\epsilon}
\]
on the support of $B_R$. Choose $\epsilon$ small relative
to $c_0 b_*$ in Lemma~\ref{proj:lem:li}. The reference phase
has modulus one. Summing \eqref{proj:eq:pair} with this
factor costs at most
$R^{r-a-b_4+O(\epsilon)}$, using \eqref{proj:eq:piece1} for
each neighbour of the cube of $i$.

For the other pairs apply \eqref{band:eq:row} with $c_i=M_i$,
using the symmetric adjacency relation on the neighbouring
pairs with $|V_i-V_j|\le t_*$. For each $i$ the sum of the
$m_j$ over those neighbours is at most
$R^{O(\epsilon)}h^a R^{-b_2}$ by \eqref{proj:eq:piece3}.
Since $\sum_i M_i\le1$, the total in \eqref{proj:eq:pair}
is $O(R^{r-a-b_2+O(\epsilon)})$ on these pairs.

Both savings and that in
\eqref{proj:eq:freeze} persist after taking $\epsilon$
small enough. This proves \eqref{proj:eq:band}.
\end{proof}

The factor $(s/h)^a$ in \eqref{proj:eq:piece2} and the
factor $h^a$ in \eqref{proj:eq:piece1} give exactly $s^a$.
The remaining saving comes from the distribution
across the next coordinate. No Fourier decay of the
measure on the spatial pieces is assumed.

\section{Saturation of the projected dimensions}\label{proj:sec:dim}

We prove \eqref{proj:eq:saturate} by contradiction. Suppose
for some $1\le r<d$ that $d_r<1$ and $d_{r+1}>0$ in
\eqref{proj:eq:affcost}. Put $a=a_r$, so $a<r$.
Choose small $\tau>0$ as in Lemma~\ref{proj:lem:band}
and then fix
\begin{equation}\label{proj:eq:kappa}
                         \tau d_r<\kappa<\tau .
\end{equation}
Use $\epsilon>0$ sufficiently small after these choices.
All deletions in this section are allowed to have
probability $o(1)$, without a specified rate.

\subsection{Preparation of the pieces}

Use the stationary reference and the coordinates
$U',U,V$ of Section~\ref{proj:sec:shear}. Choose a constant
$B_0$ with $B_0|\log\lambda|>d+6$.
Take $\tau$ small enough also that
$B_0\tau|\log\lambda_-|<1-\tau$. Use words of
length $k=\lceil B_0\tau\log R\rceil$ and divide
the address space by $i=(v,Q)$ where $Q$ is the
$h$-cell of $U(X)$. The variation of $V(X)$ on a
word is at most $C\lambda^k\le R^{-(d+5)\tau}$.
Use $V_i=V(b_v)$, increasing the starting $R$ if
needed. Take $M_i=p_E(v,Q)$ before any deletions.

For clarity, the following restrictions are on the
sample in the product of the reference data and the
address. Their joint loss is $o(1)$ by the stationary
marginal of the reference flag. All estimates on the
surviving samples use the original probabilities
where not explicitly restricted. For each reference
let $\sigma_i$ be the spatial measure from the retained
part of $i$.

\begin{itemize}
\item Keep only $h$-cells with $p_E(Q)\le R^\epsilon h^a$.
By Lemma~\ref{proj:lem:prefix} keep also only samples for
which
\[
   p_E(Q\mid v)\ge R^{-\epsilon}h^a e^{k I_r},
   \qquad
   p_E(Q_s\mid v)\le R^\epsilon s^a e^{k I_r},
\]
where $Q_s$ is the $s$-cell of $U(X)$.
A ball of radius $s$ meets a bounded number of
$s$-cells. Each meeting a retained part has the
second upper bound. Thus \eqref{proj:eq:piece1} and
\eqref{proj:eq:piece2} hold, since the two factors
$e^{k I_r}$ cancel after including $p_v$.
\item Given the exact value of $U(X)$ and the reference
flag, the conditional law of $V(X)$ has dimension
$d_{r+1}>0$. Retain only samples whose conditional
mass of the interval of radius $5t_*$ about $V(X)$
is at most $R^\epsilon t_*^{d_{r+1}}$.
In particular for any interval of radius $2t_*$
the retained conditional mass is no larger than
this bound, by recentring. Integrating over any
retained $Q$ proves \eqref{proj:eq:piece3} with
$b_2=b_*d_{r+1}$, since $V_i$ differs from $V(X)$
by $o(t_*)$. The conditional probability used for
deletion refers to $U(X)$, not to the word.
\item For the small last frequencies retain samples
whose $U'$-ball of radius $s$ has probability at most
$R^\epsilon s^{a_{r-1}}$. If $r=1$ this condition is
empty. Also use the conditional law of $U_r$ given
$U'$ and the reference flag. At the sample require
the conditional probability of an interval of radius
$C h R^{C_2\epsilon}$ to be at most
$R^\epsilon(C h R^{C_2\epsilon})^{d_r}$, with $C_2$
large enough for the bound on the displacement in
\eqref{proj:eq:shear}. This again has vanishing loss.
For $d_r=0$ the bound is automatic.
\end{itemize}

These uses of conditional dimension are legitimate for
the chosen signs and charts. Given all reference data
the address still has its original law, and changing
the signs of the successive orthonormal coordinates
only reflects the conditional measures. The estimates
are statements at single radii tending to zero in a
fixed marginal distribution. Measurable conditional
kernels give measurable restrictions.

\subsection{The remaining frequencies}

Write $\sigma=\sum_i\sigma_i$. For any retained pair
of flags a box of side lengths $s,\ldots,s,R^{-1+\kappa}$
in the image under $P$ has $P_*\sigma$ mass at most
\begin{equation}\label{proj:eq:thinvol}
                   R^{O(\epsilon)}s^{a_{r-1}} h^{d_r}.
\end{equation}
Indeed the first $r-1$ coordinates differ from $U'$
by $O(R^{-1-\beta_0})$, and the last differs from
$U_r$ by at most $h R^{O(\epsilon)}$, which also
absorbs $R^{-1+\kappa}$. Use the last two restrictions,
recentring and covering a fixed multiple of a ball
by boundedly many smaller balls. Integrate first
conditionally on $U'$, then in $U'$.
By a Gaussian majorant in this rectangular frequency
box and \eqref{proj:eq:thinvol},
\[
    \int|L_R(\xi)\widehat{P_*\sigma}(\xi)|^2\dd\xi
       \le C R^{r-\kappa-a+\tau d_r+O(\epsilon)}.
\]
To justify the majorant, scale the Gaussian in the
first $r-1$ coordinates by $R$ and the last by
$R^{1-\kappa}$, and use the spatial estimate on
translates of the dual box as in Lemma~\ref{proj:lem:band}.
The strict inequality in \eqref{proj:eq:kappa} gives a
power saving. Together with \eqref{proj:eq:band} this
proves, for some $b>0$,
\begin{equation}\label{proj:eq:fullband}
  \int\|\chi(\cdot/R)\widehat{P_*\sigma}\|_2^2
                       \psi_{R^\epsilon}(\zeta)\dd\nu(\zeta)
                                          \le C R^{r-a-b}.
\end{equation}

\subsection{A band of small variation}

We claim that for an orthonormal representative $P$
of a stationary $r$-plane,
\begin{equation}\label{proj:eq:vanish}
    \E_P\left\|\mathcal F^{-1}
               [\chi(\cdot/R)\widehat{P_*\mu}]\right\|_1\longrightarrow0 .
\end{equation}
In fact the left side is independent of the chosen
orthonormal frame since $\chi$ is radial. Use the
second random flag and choose the frame of
Lemma~\ref{proj:lem:shear} on the retained pairs.
Discarding bad references and the cutoff complement
costs $o(1)$ in this averaged norm by the bounded
$L^1$ norm of the kernel. Replacing $\mu$ by
$\sigma$ also costs $o(1)$, by the integrated mass
of the deletions.

The full second plane has exactly the stationary law.
By its dimension $a$, a set of at most $R^{a+\epsilon}$
cells of side $s$ carries all but $o(1)$ of the mass
of $P_*\mu$ in expectation. Indeed keep cells of mass
at least $R^{-a-\epsilon}$ and apply exact dimension
and the neighbour comparison. The estimate remains
true for any orthonormal frame, by the uniform ball
comparison. Enlarge these cells by $R^\epsilon s$.
Outside the enlargement the $L^1$ integral for
$P_*\sigma$ costs $o(1)$ on average, by domination
and the Schwartz tails of the \emph{full} radial
kernel. On the enlargement the volume is at most
$C R^{a-r+(r+1)\epsilon}$. By Cauchy--Schwarz in
space and in the flags and Plancherel, \eqref{proj:eq:fullband}
bounds the remaining integral by
$C R^{((r+1)\epsilon-b)/2}$. Choose $\epsilon$
sufficiently small. The saving in \eqref{proj:eq:fullband}
was fixed before this choice. This proves
\eqref{proj:eq:vanish}.

\subsection{Why vanishing forces full dimension}

We give the argument since it avoids using the same
retained part of the measure at different scales.
Let $\phi$ be a smooth radial Fourier cutoff equal to
one on the unit ball and zero outside the ball of
radius two. Take $\chi(\xi)=\phi(\xi)-\phi(2\xi)$
in \eqref{proj:eq:vanish}. Write $g_{P,n}$ for the
inverse transform at the low frequency multiplier
$\phi(2^{-n}\cdot)$ applied to $P_*\mu$.
Then the expected $L^1$ distance between successive
$g_{P,n}$ tends to zero. For every fixed $A$,
\begin{equation}\label{proj:eq:invariance}
    \E_P \sup_{|z|\le A2^{-n}}
        \|g_{P,n}(\cdot+z)-g_{P,n}\|_1\longrightarrow0 .
\end{equation}
Indeed replace $n$ by $n-j$ at cost $o(1)$ for fixed
$j$, and use the kernel gradient estimate $C A 2^{-j}$
there. Then let $j$ tend to infinity.

Use a dyadic grid shifted by a common uniform vector
in $[0,1]^r$ at all levels, independent of $P$.
For a fixed positive integer $J$ the expected sum
of absolute differences at level $n+1$ between the
cell masses of $P_*\mu$ and the cell integrals of
$g_{P,n+J}$ is $O(2^{-J})$. Indeed the latter is convolution
with a signed kernel of integral one and first absolute
moment $O(2^{-n-J})$. Translation by $z$ changes a
point's cell with probability at most $C2^n|z|$
over the grid shift. Integrate against the absolute
kernel. For $g_{P,n+J}$, the sum of differences
between corresponding child positions in all parents
is bounded by its $L^1$ translation modulus at
$C2^{-n}$, by translating each child to its sibling.
Equation~\eqref{proj:eq:invariance} applies with $A=C2^J$.
Thus, first taking $n\to\infty$ and then $J\to\infty$,
the expected sum of deviations of the child masses
of $P_*\mu$ from the parent mass divided by $2^r$
tends to zero.

By uniform continuity of entropy on the finite
simplex, the mean entropy increment tends to $r\log2$.
Here children are compared in total variation after
normalizing in each parent and averaging with parent
mass. On the other hand the mean grid entropy divided
by $n\log2$ tends to $a$ by exact dimension. Indeed
the normalized sampled cell information converges in
probability, and the $O(2^{rn})$ cells on a bounded
support give uniform integrability by the exponential
tail above $r n\log2+O(1)$. Summing the increments
gives $a=r$, a contradiction.

It follows that $d_{r+1}>0$ implies $d_r=1$ for each
$r<d$. Since their sum is $D$, the increments are
ones followed by at most one fractional increment
and then zeros. This proves \eqref{proj:eq:saturate}.
Proposition~\ref{proj:prop:uniformmass} now proves the
mass estimate in Theorem~\ref{proj:thm:image}(i).
Almost sure lower dimension follows by Borel--Cantelli.
The upper pointwise bound follows from the original
exact dimension and local Lipschitz continuity, and
from the ambient upper bound $r$ almost everywhere.
Use Section~\ref{proj:sec:conclude} to obtain the moment
claim.

\division{prescribed}{Densities for a prescribed observation}{Densities for a prescribed observation}
We now assume the point dimension exceeds the target
dimension. A quantitative estimate on transverse mass permits
a small power loss. This will pay for passing from a random
projection to a fixed nonlinear map.

\section{Quantitative estimates when one more coordinate is present}\label{proj:sec:rect}

Assume $D>r$. By \eqref{proj:eq:saturate},
$a_r=r$ and $a_{r+1}>r$. Put $\kappa=\tau/2$ now.
We establish \eqref{proj:eq:piece1}--\eqref{proj:eq:piece3}
with $a=r$ and with deletion of only a power of
$R^{-1}$. The change of method in the preparation
of the pieces is necessary. Qualitative exact
dimension on a conditional measure does not provide
this rate.

\subsection{A comparison of two cells inside one word}

Fix an orthonormal $r$-row $U$. Let $v$ be the word
of length $k=\lfloor b\log R\rfloor$ for a fixed
$b>0$, and write
\[
       A(v)=\exp(-c_r k),\qquad T_v=U G_v .
\]
Here $A(v)$ is deterministic at fixed length.
There are power estimates for
\begin{equation}\label{proj:eq:ell}
 R^{-\epsilon}A(v)\le \sigma_r(G_v)\le R^\epsilon A(v),
 \qquad \sigma_r(U U_1)\ge R^{-\epsilon},
\end{equation}
where $U_1$ is the top left $r$-frame of $G_v$.
Use Lemma~\ref{proj:lem:product}, convergence of the
left space with a power estimate, and the exterior
hyperplane bound of \cite{AG} on its limiting law,
uniformly in $U$. We take $\epsilon$ small after
$b$ has been fixed. For retained words,
\begin{equation}\label{proj:eq:geovol}
 \sigma_r(T_v)\ge R^{-\epsilon}\sigma_r(G_v),\qquad
  R^{-r\epsilon}\Pi_r(v)\le\sqrt{\det(T_vT_v^{\mathsf T})}
                                     \le\Pi_r(v).
\end{equation}
These follow by using the image of the top right
$r$-space and the exterior norm.

\begin{lem}\label{proj:lem:relative}
Let $u,w$ be fixed powers of $R^{-1}$ with
$u\le w\le C\exp(-c_r k)$, both tending to zero.
In the grid of side $w$ in $U$ with sampled cell $Q$,
put $M_{v,Q}=\Prob\{\omega|k=v,\ U(X)\in Q\}$.
After deleting address probability $O(R^{-c})$,
uniformly for $U$, the surviving part from each
$(v,Q)$ has mass over every $U$-ball of radius $u$
at most
\begin{equation}\label{proj:eq:twoscale}
                   R^{O(\epsilon)} (u/w)^r M_{v,Q}.
\end{equation}
The bound also holds if $w$ is within fixed factors
of a fixed power of $R^{-1}$.
\end{lem}
\begin{proof}
Use \eqref{proj:eq:ell}. The whole projected cylinder
meets at most $C R^{O(\epsilon)}\Pi_r(v)/w^r$ cells,
by covering the ellipsoid of its first $r$ axes,
since $w\le C R^\epsilon\sigma_r(G_v)$.
Thus one can also require
\begin{equation}\label{proj:eq:coarselower}
        M_{v,Q}\ge R^{-O(\epsilon)}p_v w^r/\Pi_r(v)
\end{equation}
by discarding an additional proportion at most
$R^{-\epsilon}$, taking the constant in the exponent
large enough. This is a lower bound for the original
masses.

For a fixed word satisfying \eqref{proj:eq:ell}, project
its independent tail onto the row space of $T_v$.
Use Proposition~\ref{proj:prop:uniformmass} with $a_r=r$
at a scale $\delta=u/R$, with a sufficiently small
loss in the exponent. By deleting a power of $R^{-1}$
of the tail law, every ball of radius $\delta$ has
remaining mass at most $R^{O(\epsilon)}\delta^r$,
by recentring at a retained point and applying the
proposition at $2\delta$. The preimage of a ball
of radius $u$ in this row space under the invertible
part of $T_v$ is an ellipsoid of volume
$C u^r/\sqrt{\det(T_v T_v^{\mathsf T})}$ with
all axes at least $u$. It is covered by at most
$C(u/\delta)^r/\sqrt{\det(T_vT_v^{\mathsf T})}$
balls of radius $\delta$. By \eqref{proj:eq:geovol}
the retained cylinder in any such output ball has
mass at most $R^{O(\epsilon)}p_v u^r/\Pi_r(v)$.
Divide by \eqref{proj:eq:coarselower}, and sum the discarded
costs with weights $p_v$.
\end{proof}

\subsection{A transverse interval over a small cell}

Let $(U,V)$ be an orthonormal $(r+1)$-row with $V$
its last coordinate. Take $t_*=R^{-b_*}$ as in
Section~\ref{proj:sec:energy}, and $h=R^{-1+\tau}$.

\begin{lem}\label{proj:lem:transverse}
After deleting address probability $O(R^{-c})$,
uniformly in $(U,V)$, the retained mass in any box
\[
                 |U-z|\le C h,\qquad |V-z'|\le C t_*
\]
is at most
\begin{equation}\label{proj:eq:transverse}
                  R^{O(\epsilon)} h^r t_*^{a_{r+1}-r}.
\end{equation}
\end{lem}
\begin{proof}
Use Lemma~\ref{proj:lem:relative} with
$k=\lfloor b_*\log R/c_r\rfloor$, $w=t_*$ and $u=h$.
On a given cylinder with \eqref{proj:eq:ell}, two points
in the same $w$-cell in $U$ have distance at most
$C R^{O(\epsilon)}w$ in space. Indeed their components
perpendicular to the first $r$ left axes differ by
$O(\sigma_{r+1}(G_v))=O(R^\epsilon w)$.
Recover their difference along the first $r$ axes
by applying $(U U_1)^{-1}$ to the observed difference
after subtracting that short component.

Delete also the points violating the bound of
Proposition~\ref{proj:prop:uniformmass} for $(U,V)$ at
radius $R^{C_3\epsilon}w$ with exponent
$a_{r+1}-\epsilon$, where $C_3$ is a large fixed
constant and $\epsilon$ sufficiently small.
For any given box, collect the pairs $(v,Q)$ meeting
its retained part. The entire original masses of those
pairs in the $(U,V)$ projection lie in one ball of
the indicated radius about one retained point by
the preceding distance estimate. They sum to at most
$R^{O(\epsilon)}w^{a_{r+1}}$, since the pairs are
disjoint in address space. Apply \eqref{proj:eq:twoscale}
to bound the retained mass by this quantity times
$R^{O(\epsilon)}(h/w)^r$, covering the fixed multiple
of the ball by a bounded number of balls. This proves
\eqref{proj:eq:transverse}.
\end{proof}

\subsection{The high last frequencies}

Return to the reference flag and use the longer
of the two spatial resolutions $h>s$ for the grid
of pieces. Take $k=\lceil B_0\tau\log R\rceil$ as
in Section~\ref{proj:sec:dim}, namely with
$B_0|\log\lambda|>d+6$ and $\tau$ so small that
$B_0\tau|\log\lambda_-|<1-\tau$. Thus
$h\le C\exp(-c_r k)$.
The rounding of $k$ by one has no effect in the
preceding lemmas. Use Lemma~\ref{proj:lem:relative} with
$w=h$, $u=s$ to obtain \eqref{proj:eq:piece2}. Use
Proposition~\ref{proj:prop:uniformmass} for $U$ at a
fixed multiple of $h$ to retain only cubes satisfying
\eqref{proj:eq:piece1} for their \emph{original} masses.
Finally take the additional restriction in
Lemma~\ref{proj:lem:transverse}. This gives
\eqref{proj:eq:piece3} with $b_2=b_*(a_{r+1}-r)>0$.
The restrictions use two different prefix lengths
but refer to the same addresses. We intersect the
retained events and use the original $M_i$ throughout.

For any $|\rho|\le\mu$ lift its density relative to
$\mu$ to the address space and restrict to these
pieces. Lemma~\ref{proj:lem:band} gives a power saving
in the averaged squared $L^2$ norm of the high part
for the restriction. The spatial supports lie in
a fixed ball. Outside that ball enlarged by one the
kernel tails give arbitrarily high inverse powers
in $L^1$. Inside use Cauchy--Schwarz, and restore the
deletions in $L^1$ using the uniform kernel norm.
Consequently
\begin{equation}\label{proj:eq:high}
     \E\|\mathcal F^{-1}
                   [B_R\widehat{P_*\rho}]\|_1\le C R^{-c}
\end{equation}
for the frame constructed in Lemma~\ref{proj:lem:shear},
with any choice on the exceptional part. Here the
expectation is over both flags and the common product.
The missing part of the cutoff and the bad references
cost a power by Lemmas~\ref{proj:lem:li} and~\ref{proj:lem:shear}.
This estimate holds for any one fixed dominated measure,
independent of these variables.

\section{The frequencies near a smaller plane}\label{proj:sec:low}

To complete the argument we induct on $r$. We specify
the class of weights in the induction. Let $\cP$ be
the complex measures on $\R^d$ obtained by pushing
forward the iid address law with a factor
\[
                       \prod_{i=1}^N z_i(\omega_i),
               \qquad |z_i(a)|\le1 ,
\]
where $N$ is arbitrary and the empty product is
included. They satisfy $|\rho|\le\mu$.
At every cut $k$,
\begin{equation}\label{proj:eq:productclass}
  \rho=\sum_{|v|=k} b(v)(S_v)_*\rho',\qquad
            |b(v)|\le p_v,\qquad \rho'\in\cP .
\end{equation}
Crucially $\rho'$ is common to all words $v$. We do
not assert this for arbitrary $|\rho|\le\mu$.

The assertion $\mathcal A_r$ for $r<D$ is that for
every $\rho\in\cP$ and every orthonormal $r$-row $P$,
$P_*\rho$ has an $L^1$ density $g$ with
\begin{equation}\label{proj:eq:inductive}
                    \|g(\cdot+z)-g\|_1\le C |z|^\beta
\end{equation}
for constants $C,\beta>0$ uniform in $P,\rho$.
We can always take $\beta\le1$. We first prove an
averaged version in rank $r$, assuming $\mathcal A_{r-1}$
if $r>1$. Section~\ref{proj:sec:transfer} will close the induction.

\begin{lem}\label{proj:lem:low}
For any fixed orthonormal $r$-row $P$ and $\rho\in\cP$,
\[
           \|\mathcal F^{-1}[L_R\widehat{P_*\rho}]\|_1
                                       \le C R^{-c}
\]
uniformly in both, assuming $\mathcal A_{r-1}$ if $r>1$.
\end{lem}
\begin{proof}
For $r=1$ the multiplier is zero for large $R$.
Let $r>1$, and write $P=(P',P_r)$ with $P_r$ its
last row. Split the measure as in \eqref{proj:eq:productclass}
at
\[
               k=\lfloor (1-\kappa/2)\log R/c_r\rfloor .
\]
Except with word probability $O(R^{-c})$ we have
\begin{equation}\label{proj:eq:smaller}
 \sigma_r(G_v)\le R^{-1+5\kappa/8},\qquad
 \sigma_{r-1}(G_v)\ge R^{-1+3\kappa/8},\qquad
 \sigma_{r-1}(P' U_1)\ge R^{-\epsilon},
\end{equation}
where $U_1$ consists of the first $r-1$ left axes.
This follows as in \eqref{proj:eq:ell}, using $c_{r-1}<c_r$.
Take $\epsilon$ sufficiently small relative to $\kappa$.
Ignore the common translation within each word.

Write $A=P'G_v$ and $\ell=P_rU_1(P'U_1)^{-1}$.
On $K$,
\[
        |P_rG_v x-\ell A x|\le C R^\epsilon\sigma_r(G_v).
\]
Indeed the two rows agree on the long part of $G_v$.
We have $\|\ell\|\le R^\epsilon$ and
$\sigma_{r-1}(A)\ge R^{-1+\kappa/4}$. Put
$K_R^L=\mathcal F^{-1} L_R$. Its last derivative has
$L^1$ norm at most $C R^{1-\kappa}$, by putting
that derivative on the one-dimensional convolution
kernel in \eqref{proj:eq:split}. Replacing the last
coordinate by $\ell A x$ therefore costs $O(R^{-c})$
in the claimed norm by \eqref{proj:eq:smaller}.

The law $A_*\rho'$ has density $g_A$ with
$\|g_A(\cdot+z)-g_A\|_1\le
C(R^{1-\kappa/4}|z|)^\beta$, by $\mathcal A_{r-1}$
and an invertible change of coordinates. For every $w$,
\[
                        \int_{\R^{r-1}}
                            K_R^L(z,w+\ell z)\dd z=0.
\]
In fact its Fourier transform in $w$ is
$L_R(-\ell^{\mathsf T}\xi_r,\xi_r)$, which vanishes
because $|\xi_r|\le 2R^{1-\kappa}$ there and the full
annulus requires size at least $R/2$.
At an output point $(x,w+\ell x)$ the convolution
on the graph is therefore
\[
       \int K_R^L(z,w+\ell z)
                      \big(g_A(x-z)-g_A(x)\big)\dd z .
\]
The shear has Jacobian one. Its $L^1$ cost is bounded by
\[
 C R^{\beta(1-\kappa/4)}
       \int |z|^\beta |K_R^L(z,u)|\dd z\dd u
                                      \le C'R^{-\beta\kappa/4}.
\]
The kernel moment uses the first $r-1$ variables only,
so the one-dimensional convolution leaves that bound
unchanged up to a constant. Sum with $|b(v)|\le p_v$,
using the bounded kernel norm on the discarded words.
\end{proof}

\begin{prop}\label{proj:prop:average}
For every $\rho\in\cP$, for $\nu_r$-almost every
orthonormal row space $P$, $P_*\rho$ has an $L^1$
density $g_P$ and, with some $\alpha>0$,
\begin{equation}\label{proj:eq:avg}
      \int\sup_{|z|\le u}\|g_P(\cdot+z)-g_P\|_1
                                     \dd\nu_r(P)\le C u^\alpha
                            \qquad(0<u\le1)
\end{equation}
uniformly in $\rho$, assuming $\mathcal A_{r-1}$ if $r>1$.
\end{prop}
\begin{proof}
Take $\chi(\xi)=\phi(\xi)-\phi(2\xi)$ as in
Section~\ref{proj:sec:dim}, with $\phi$ smooth, radial,
one on the unit ball and zero outside the double ball.
By \eqref{proj:eq:high} and Lemma~\ref{proj:lem:low} the expected
$L^1$ norm of the full annular convolution is
$O(R^{-c})$. Indeed the second plane has stationary
law. The full radial convolution has the same norm
in any orthonormal frame, so the auxiliary choice
of frame at each scale disappears from this estimate.
Summing over dyadic $R$ gives absolute convergence
in $L^1$ almost everywhere for the band expansion
including the initial low frequency piece. Its weak
limit is $P_*\rho$ by the approximate identity.
The translation difference in each band is bounded
also by $C u R$ by differentiating the convolution
kernel. Sum this last bound through $R\le u^{-1/2}$
and twice the averaged band estimate above, handling
the initial piece at unit scale. This gives
\eqref{proj:eq:avg}. All suprema can be taken over countable
dense sets by translation continuity in $L^1$.
\end{proof}

\section{From stationary rows to a prescribed map}\label{proj:sec:transfer}

Assume $D>r$ and, if $r>1$, the assertion
$\mathcal A_{r-1}$. Let $f$ be as in
Theorem~\ref{proj:thm:image}, allowing also the stated
finite smoothness for submersions.
Choose a nonnegative smooth function $\varphi$ of integral
one with support in the unit ball of $\R^r$. Use the
mass-one dilations $\varphi_h$ and write
\[
      \mathcal D_h \zeta=(\varphi_h-\varphi_{h/e})*\zeta .
\]
For a word $v$ use $p_v=\prod_{i=1}^{|v|}p_{v_i}$.
The next estimate is uniform in the coefficients and
the dominated measure. It is important that \emph{one}
measure is used for all words of the given length.

\begin{prop}\label{proj:prop:transfer}
There are $\eta,b>0$ such that for $T$ large,
$h=e^{-T}$ and $k=\lfloor(1-\eta)T/c_r\rfloor$,
\begin{equation}\label{proj:eq:transfer}
 \sum_{|v|=k}p_v\|\mathcal D_h(f\circ S_v)_*\rho\|_1
                                                 \le C e^{-bT}
                         \qquad (\rho\in\cP).
\end{equation}
Thus the same bound holds for the norm of the sum
with arbitrary coefficients bounded in modulus by
$p_v$. The constants are uniform for the families
in Theorem~\ref{proj:thm:image}.
\end{prop}

\begin{proof}
Use singular coordinates
\[
           G_v=U_1 D_1 V_1+U_2D_2 V_2,
\]
where $U_1,V_1^{\mathsf T}$ are orthonormal $r$-column
frames and $D_1$ consists of the $r$ longest axes.
Choose $\eta>0$ so small that
$(1-\eta)c_{r+1}/c_r>1+4\eta$.
There is $b_0>0$ such that except for word probability
$O(e^{-b_0T})$ we have
\begin{equation}\label{proj:eq:goodscale}
    \sigma_r(G_v)\ge e^{-(1-\eta/2)T},\qquad
    \sigma_{r+1}(G_v)\le e^{-(1+3\eta)T}
\end{equation}
by Lemma~\ref{proj:lem:product}.

Choose $\gamma>0$ sufficiently small with
$16\gamma<\eta$ and $\lambda^k=o(e^{-2\gamma T})$.
We can also require, with another exponentially small
exception,
\begin{equation}\label{proj:eq:gooddf}
             \sigma_r(df_{b_v} U_1)\ge e^{-\gamma T}.
\end{equation}
Indeed the limiting $r$-plane differs from the left
$r$-plane of the word by $O(e^{-b_1 T})$ except with
exponentially small probability, by the one-time
argument of Lemma~\ref{proj:lem:memory} or its exterior
version. Moreover $|X-b_v|\le C\lambda^k$. Thus a
failure of \eqref{proj:eq:gooddf} gives
$|(\wedge^r df_X)e_F|\le C e^{-\gamma T}$
apart from that exception if $\gamma<b_1$, since
the other singular values of the derivative are bounded.
Use Proposition~\ref{proj:prop:angle}. This argument bounds
a word event by events on the full iid space, with
no selection of a continuation.

\smallskip\noindent\hl{An independent row.}
Take $P$ independently with law $\nu_r$, and discard
also pairs with $\sigma_r(PU_1)<e^{-\gamma T}$, using
\eqref{proj:eq:rowangle}. All discarded contributions are
bounded by twice their probabilities.
For a retained pair put
\[
  Q=D_1^{-1}(P U_1)^{-1}P G_v,\qquad
  H(u)=f(b_v+U_1D_1u).
\]
The row space of $Q$ is that of $P G_v$. Its rows
are well conditioned since
\[
    Q=V_1+D_1^{-1}(P U_1)^{-1}P U_2 D_2 V_2,\qquad
    \|Q-V_1\|\le e^{\gamma T}
                   \frac{\sigma_{r+1}(G_v)}{\sigma_r(G_v)} .
\]
More importantly the error \emph{in physical space} is
\begin{align}
   G_v-U_1D_1Q
       &=(I-U_1(P U_1)^{-1}P) U_2D_2 V_2, \label{proj:eq:oblique}\\
   \|G_v-U_1D_1Q\|
       &\le 2e^{\gamma T}\sigma_{r+1}(G_v).\notag
\end{align}
No ratio of the largest axis to the $r$th axis occurs
in this bound. Moving each point of the measure by a
distance $a$ costs at most $C a/h$ in $L^1$ after
$\mathcal D_h$, by the gradient norm of the kernels.
Thus replacing $f\circ S_v$ by $H\circ Q$ costs
$O(e^{-(3\eta-\gamma)T})$.

\smallskip\noindent\hl{Smoothing before the long axes.}
Under the full product of the word law and the row law,
the row space of $P G_v$ has law $\nu_r$ by stationarity,
since each multiplication on the right acts by the
transpose on columns. Consequently $Q_*\rho$ on the
retained pairs has a density $g$ almost everywhere
and one can use \eqref{proj:eq:avg} there. To see this
precisely, $Q$ is an orthonormal row frame in this
space followed by an invertible map whose inverse
norm is at most two. The $L^1$ translation modulus
at radius $u$ is bounded by that of the orthonormal
projection at radius $2u$. Integrate this nonnegative
majorant over all pairs. With $u=e^{-\eta T/8}$ replace
$g$ by $g_u=\varphi_u*g$ at averaged cost $O(u^\alpha)$
before the pushforward by $H$. This costs at most
twice as much after the pushforward and $\mathcal D_h$.
The support of $g_u$ lies strictly inside a fixed ball
on which $H$ is defined for large $T$.

\smallskip\noindent\hl{The curved change of variables.}
Write $\Psi(z)=f(b_v+U_1z)$. On the image of this
fixed ball under $D_1$, the derivative of $\Psi$
differs from $df_{b_v}U_1$ by $O(\lambda^k)$.
The mean value estimate on this convex set and
\eqref{proj:eq:gooddf} show injectivity and inverse
derivative norm at most $2e^{\gamma T}$. The second
derivative is uniformly bounded. Changing variables
first by $D_1$ gives a smooth compactly supported density
$g_1$ with
\[
      \|g_1\|_1\le1,\qquad
      \|\nabla g_1\|_1\le C/(\sigma_r(G_v)u).
\]
Under $\Psi$ the new density $g_2$ satisfies
$g_2(\Psi z)=g_1(z)/|\det d\Psi_z|$ and vanishes near
the boundary of the chart. Since
$\|\nabla\log|\det d\Psi|\|\le C e^{\gamma T}$, the
chain rule and change of variables give
\[
     \|\nabla g_2\|_1\le
            C e^{\gamma T}\big((\sigma_r(G_v)u)^{-1}
                                             +e^{\gamma T}\big).
\]
In particular the bound on $\|\mathcal D_h g_2\|_1$
given by $C h\|\nabla g_2\|_1$ is exponentially small
by \eqref{proj:eq:goodscale}. All estimates were in norm
before averaging. For each $v$ the original quantity
does not depend on the independent row, so integrating
over the latter and summing over $v$ proves
\eqref{proj:eq:transfer}.
\end{proof}

The oblique comparison \eqref{proj:eq:oblique} retains the
full map along the first $r$ axes. A Taylor remainder
at the scale of the largest axis could be much larger
than $h$ in this argument.

\begin{proof}[Completion of the induction]
For every $\rho\in\cP$, \eqref{proj:eq:productclass}
and \eqref{proj:eq:transfer} give
\[
               \|\mathcal D_{e^{-n}} f_*\rho\|_1
                                      \le C e^{-bn}.
\]
The bound holds for orthonormal projections with the
same constants for all frames and $\rho$.
Telescoping the smoothings gives an $L^1$ density
by weak convergence. For translations of size at
most $u$, bound each difference by $C u e^n$ up to
$e^n\le u^{-1/2}$ and twice the last exponential
bound afterwards, including the initial smoothing
at a fixed scale. This proves $\mathcal A_r$ in
\eqref{proj:eq:inductive}. In rank one the discarded
small-frequency multiplier vanishes and the proof
does not invoke a rank-zero assertion. The induction
therefore holds for every integer $1\le r<D$.
\end{proof}

\section{Varying the probabilities}\label{proj:sec:variation}

Continue to assume $D>r$.
We will allow the probability row to vary with the
letter position. There is no need to construct an
infinite complex product measure.

\subsection{Finite approximations}

Let $w_i=(w_i(a))_{1\le a\le M}$ now denote a complex
row at position $i\ge1$ with $\sum_a w_i(a)=1$. Put
\[
       J_N(w)=\prod_{i=1}^N\max_a \left(\frac{|w_i(a)|}{p_a}\right) .
\]
Every factor is at least one. For $N\ge1$ write
$\mu_N(w)$ for the distribution of $X$ when the
first $N$ letters use those rows and all later ones
use $p$. This is a finite linear combination of
positive measures with $|\mu_N(w)|\le J_N(w)\mu$.

Fix a sufficiently large positive integer $B$ so that
$B|\log\lambda|>2$ and $B>2/c_r$. Define the smooth
densities
\[
       g_n(w)=\varphi_{e^{-n}}* f_*\mu_{Bn}(w),
                                          \qquad n=1,2,\ldots .
\]
For a fixed $n$ these are polynomials in finitely many
row entries.

\begin{prop}\label{proj:prop:increments}
For some $a,C>0$ and every row sequence as above,
\begin{align}
 \|g_{n+1}(w)-g_n(w)\|_1&\le C e^{-an}J_{B(n+1)}(w),
                                                  \label{proj:eq:incL}\\
 \|g_n(w)\|_{C^1}&\le C e^{(r+1)n}J_{Bn}(w).
                                                  \label{proj:eq:incC}
\end{align}
For fixed $f$ all supports lie in a fixed compact set.
All estimates are uniform under the bounds in
Theorem~\ref{proj:thm:image}. Even without bounds on the
values of the maps, the support volumes are uniformly
bounded. Cover $K$ by finitely many balls with closures
in the common neighbourhood. The images of each ball
have bounded diameter by the derivative bound and
smoothing enlarges them by at most one.
\end{prop}
\begin{proof}
To apply Proposition~\ref{proj:prop:transfer} to
$\mu_{B(n+1)}(w)$, split at $k$ with $T=n$. The prefix
coefficient is at most $J_k(w)p_v$ in modulus.
The remaining measure is the \emph{same} for all these
prefixes. Divided by $J_{B(n+1)}(w)/J_k(w)$ it
belongs to $\cP$ by normalizing each letter factor
separately. This controls the change
of smoothing scale. To change the truncation at the
coarser scale use row sums one. Couple the two tails
after $Bn$ independently under their respective laws,
taking products also for complex rows. The common
prefix is used once, so the total absolute cost factor
is at most $J_{B(n+1)}(w)$. Two points with this prefix
have image distance at most $C\lambda^{Bn}$ for large
$n$, by the local derivative bound. The $L^1$ cost is
at most $C e^n\lambda^{Bn} J_{B(n+1)}(w)$ by translation
of the kernel. This proves \eqref{proj:eq:incL}, and the
supremum estimates on the kernel and its derivatives
give \eqref{proj:eq:incC}.
\end{proof}

\begin{lem}\label{proj:lem:upgrade}
Let $u_n$ be smooth functions on $\R^r$ with
uniformly bounded support volumes. If
$\|u_n\|_1\le C e^{-an}$ and
$\|u_n\|_{C^1}\le C e^{An}$ with $a,A>0$, then for
some $t>1$, $0<s<1$,
$\|u_n\|_{W^{s,t}}\le C' e^{-a'n}$ with $a'>0$.
The same holds with a common extra multiplicative
factor on the two input bounds.
\end{lem}
\begin{proof}
Take $t>1$ close enough to one that
$\|u_n\|_t^t\le\|u_n\|_\infty^{t-1}\|u_n\|_1$ decays
exponentially. For the double integral use
$\|u_n(\cdot+z)-u_n\|_t\le
\min(2\|u_n\|_t,|z|\|\nabla u_n\|_t)$.
Integration in polar coordinates bounds the seminorm
by $C_{s,t}\|u_n\|_t^{1-s}\|\nabla u_n\|_t^s$.
Take $s$ small enough. Scaling gives the last assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{proj:thm:image}(ii)]
Whenever $J_N(w)\le L e^{\eps N}$ for all $N$, with
$\eps>0$ sufficiently small, the increments satisfy
the hypotheses of Lemma~\ref{proj:lem:upgrade} with common
factor $L$. The resulting $W^{s,t}$ limit is the
density for real probability rows, by weak convergence
using the contracting prefix approximation. The set of
admissible complex sequences contains a ball about the
constant row $p$ in the affine space of bounded sequences
with row sums one, with $L=1$. On this ball the series
of polynomials converges normally and hence defines
a holomorphic map. In particular the constant-row
restriction gives the asserted real analyticity.
All constants can be used uniformly for the indicated
families by Propositions~\ref{proj:prop:angle}
and~\ref{proj:prop:transfer}.
\end{proof}

\subsection{Every centre}

\begin{proof}[Proof of Theorem~\ref{proj:thm:plane} and the distance assertion]
Lemma~\ref{proj:lem:plane} gives the density hypothesis on
the planar semigroup, and for a line \eqref{proj:eq:threshold}
is $D>1$. Use orthogonal unit rows as
a uniformly bounded polynomial family. For distance
in any dimension with $r=1$ and $D>1$, put $R=|y|$,
$A=(1+R^2)^{1/2}$ and
\[
         f_y(x)=(|x|^2-2\ip{x}{y})/A=(|x-y|^2-R^2)/A.
\]
The coefficients are uniformly bounded and the norm
of the gradient coefficients is bounded below by a
positive constant. Thus \eqref{proj:eq:incL} and
\eqref{proj:eq:incC} hold uniformly.

For the centred distance $|x-y|-R$ act on these
approximations by
\[
      (J_y g)(u)=\frac{2(u+R)}{A}\,
           g\left(\frac{u^2+2Ru}{A}\right)\ind_{\{u>-R\}} .
\]
By substitution this contracts $L^1$. For a uniformly
bounded input support, the output supports are uniformly
bounded since $|u||u+2R|\le C A$ there with $u>-R$.
On that bounded interval the prefactor and derivative
of the inside argument are uniformly bounded. The
prefactor vanishes at the left endpoint $-R$, so
Lipschitz norms are controlled also for intervals
crossing that endpoint. The proof of
Lemma~\ref{proj:lem:upgrade} works unchanged for Lipschitz
functions. We obtain the claimed estimates and
analytic dependence for the centred distance.
Indeed $L^1$ convergence identifies the transformed
density by substitution, the quadratic law having
no atom at its endpoint. Translation restores the
uncentred distance. Finally the $L^t$ bound $C$ for
a probability density supported on a set of length $l$
implies $1\le C l^{1-1/t}$, as required.
\end{proof}

\division{weighted}{Changing the source of the letters}{Changing the source of the letters}
We want to alter the law of a long string, even when
future letters depend on the past. We first allow a bounded
weight on an entire independent tail. Keeping that weight
fixed while varying the earlier word will be essential.

\section{All frequencies for a fixed weight}\label{band:sec:all}

Retain \eqref{proj:eq:finite}, Zariski density and $D>r$. In
Section~\ref{proj:sec:low} we used the way a weight splits at
shorter prefixes. Here is a different proof of the averaged
estimate. Its extra freedom matters for sources with memory.

\begin{thm}\label{band:th:averaged}
For every fixed complex measure $|\rho|\le\mu$ and every smooth
radial $\chi$ supported on $1/2\le|\xi|\le2$,
\begin{equation}\label{band:eq:annulus}
  \int\|\mathcal F^{-1}[\chi(\cdot/R)\widehat{P_*\rho}]\|_1
                           \dd\nu_r(P)\le C R^{-c}\qquad(R\ge2)
\end{equation}
for some $C,c>0$ independent of $\rho$. In particular
\eqref{proj:eq:avg} holds for this larger class. For every prescribed
$f$ in Theorem~\ref{proj:thm:image} the conclusion of
Proposition~\ref{proj:prop:transfer} holds for any one such $\rho$
common to the words. The cut at $k=\lfloor(1-\eta)T/c_r\rfloor$
works simultaneously for
\begin{equation}\label{band:eq:segment}
    e^{-(1+\delta)T}\le h\le e^{-(1-\delta)T}
\end{equation}
with the same exponential bound $C e^{-bT}$, for some $\delta,b>0$.
\end{thm}

The average of the norms is essential. For one given row space
a bounded weight may cancel a specified Fourier phase at any
frequency. In \eqref{band:eq:annulus} the weight is determined before
drawing the plane. It may change with $R$.

\subsection{A family of phases on the row flag}

Use the input chart of Lemma~\ref{proj:lem:li}. Write $Z$ for an
orthogonal matrix of rows adapted to the input flag, in any
prescribed orthonormal basis. Put
\[
  M=Z_{1:r,1:r},\qquad T^0=M^{-1} Z_{1:r,r+1:d},
       \qquad t_a=a^{\mathsf T}T^0_{\cdot,1}\quad (|a|=1).
\]
Here the columns of $T^0$ start at one. We use the same cutoff
$\psi_L$ on the leading minors as before.

\begin{lem}\label{band:lem:phase}
Uniformly in $a$, the basis and $L\ge2$, there are $\theta>0$
and $C<\infty$ such that
\[
   \left|\int e^{i\xi t_a}\psi_L\,\dd\nu\right|
                    \le C L^C (1+|\xi|)^{-\theta}.
\]
\end{lem}
\begin{proof}
The phase depends only on the $r$-plane. To vary just this
plane add $t$ times row $r+1$ to row $r$. Use the notation
\[
   \begin{pmatrix}M&y\\ b^{\mathsf T}&d_0\end{pmatrix}
       = Z_{1:r+1,1:r+1},\quad
   M_t=M+t e_r b^{\mathsf T},\quad y_t=y+t d_0 e_r,\quad
   t_a(t)=a^{\mathsf T}M_t^{-1}y_t .
\]
With $D_t=\det M_t$ and $M[r\leftarrow a^{\mathsf T}]$
denoting row replacement, the exact difference is
\begin{equation}\label{band:eq:two}
 t_a(t)-t_a(s)=
  (t-s)\frac{\det(M[r\leftarrow a^{\mathsf T}])\,
                 \det Z_{1:r+1,1:r+1}}{D_sD_t}.
\end{equation}
Indeed for $x=M^{-1}y$ the residual $y_t-M_t x$ equals
$t(d_0-b^{\mathsf T}x)e_r$. The scalar in parentheses is
$\det Z_{1:r+1,1:r+1}/D_0$ by the Schur complement. By
Cramer's rule $a^{\mathsf T}M_t^{-1}e_r$ is the first determinant
in the numerator divided by $D_t$. Subtract the two formulas
based at zero and use the affine dependence of $D_t$ on $t$.
In particular the derivative at zero has this same numerator
divided by $D_0^2$. The rotation of the two orthogonal rows
has this tangent since the shear parameter is the tangent of
the rotation angle.
The first determinant in the numerator is the pairing of the
unit exterior vector of the $(r-1)$-plane with a fixed unit test
vector up to sign. Its absolute value is one if $r=1$.
For $r>1$ the stationary hyperplane estimate used in
\eqref{proj:eq:rowangle} bounds the probability of absolute value
below $2/J$ by $O(J^{-c})$ uniformly in $a$.

Take $J=|\xi|^\gamma$, with a sufficiently small fixed $\gamma>0$.
For $J\ge L$, insert a smooth cutoff on the square of this
determinant, vanishing up to $J^{-2}$ and equal to one from
$4J^{-2}$ on. On its intersection with the original cutoff the
simple derivative just computed is bounded below in modulus by
$J^{-2}$ up to a fixed normalization. All other simple derivatives
vanish. As in Lemma~\ref{proj:lem:li} the Lipschitz bound in the
$r$-plane, the first two derivatives in local sign charts and the
cutoff norm cost at most a fixed power of $J$. This verifies
\cite[Definition~4.1]{Li} with a polynomial constant. Apply
\cite[Theorem~1.7]{Li}, reducing $\gamma$ first, and add back the
$O(J^{-c})$ in this integral. Small frequencies and $J<L$ are
handled by increasing the power of $L$. The auxiliary deletion
depending on $a$ has thus been restored before any integration
in frequency.
\end{proof}

\subsection{Finding a scale for each frequency}

Use one infinite iid past. Let $H_m$ be the product of the last
$m$ letters with the most recent on the right. The stationary row
space $\mathcal P$ can be written as the $r$-plane of
$\zeta_m H_m$ with $\zeta_m$ a stationary flag independent of
these $m$ letters. Work intrinsically on $\mathcal P$, identifying
covectors with column vectors there. For a radial smooth cutoff
$\phi$ equal to one on the unit ball and zero outside twice that
ball, use
\[
  b_m(\xi)=\sigma_{r+1}(H_m)|H_m^{-{\mathsf T}}\xi|,\qquad
  \Phi_m(\xi)=\phi\big(\sigma_{r+1}(H_m)
                  H_m^{-{\mathsf T}}\xi/R^\tau\big).
\]
Take $H_0=I$ and $0<\tau<1/4$. Each $\Phi_m$ is a linear change
of a fixed radial cutoff on this $r$-plane, so its convolution
kernel has uniformly bounded $L^1$ norm. Since $H_m$ is obtained
by adding one matrix on the left, $b_m/b_{m-1}$ and its reciprocal
are bounded by a fixed constant on nonzero frequencies. Write
\[
   D_m=\chi(\cdot/R)(\Phi_m-\Phi_{m-1}).
\]
In particular $b_m\asymp R^\tau$ on its support. For some small
$c_1>0$ all terms with $m<c_1\log R$ vanish, since
$b_m(\xi)\ge(\lambda_-/\lambda)^m|\xi|$ there on the annulus.
If $\lambda_-=\lambda$ the required spectral gap is impossible.

Use $m\le m_1=\lceil C_1\log R\rceil$ for a sufficiently large
fixed $C_1$. For each such $m\ge c_1\log R$ take singular
coordinates $H_m=L_m\Sigma W_m$ and abbreviate $\sigma_j=\sigma_j(H_m)$.
There is $b>0$, chosen independently of small $\tau$, such that
outside probability $O(R^{-c})$,
\begin{equation}\label{band:eq:ratios}
  \Lambda_i=\sigma_{r+1}/\sigma_i\le R^{-4b}\quad(i\le r),
       \qquad \sigma_{r+2}/\sigma_{r+1}\le R^{-4b}
\end{equation}
where the second condition is omitted for $r+1=d$. At $m=m_1$
also require $\Lambda_r\le R^{-2}$. These follow from the fixed
gaps and Lemma~\ref{proj:lem:product}. Reduce $b$ so $4b<1$.
At this $m$ use the cutoff $\psi_{R^\epsilon}(\zeta_m)$ in the
left basis. Its missing mass is $O(R^{-c})$. Throughout its
support the input graph $T^0$ has norm $O(R^{O(\epsilon)})$.
The output frequencies in the right basis are
\begin{align}
 W_m\xi&=(u,T^{\mathsf T}u),&
 T_{ij}&=T^0_{ij}\sigma_{r+j}/\sigma_i, \notag\\
 v&=(\Lambda_i u_i)_{i\le r},&
 b_m(\xi)^2&=|v|^2+|(T^0)^{\mathsf T}v|^2 .       \label{band:eq:lift}
\end{align}
In particular $\Phi_{m_1}=1$ on the annulus on its good event.
Since $\Phi_0$ vanishes there, telescoping leaves only
$O(\log R)$ separate estimates. All exceptions are harmless
in $L^1$ by the uniform kernel norm, including the final error
$\chi(\cdot/R)(1-\Phi_{m_1})$. We bound each term under its own
good conditions. There is no conditioning on a common good set
in the flag integral.

Fix the $m$ letters satisfying \eqref{band:eq:ratios}. Put
\begin{equation}\label{band:eq:box}
 R_i=\min(R,R^\tau/\Lambda_i),\qquad s_i=R_i^{-1},\qquad
 h_i=R^\tau s_i,\qquad V_*=\prod_i R_i,\qquad H_*=\prod_i h_i.
\end{equation}
Choose $\tau$ small compared to $b$ and then $\epsilon$ small
compared to $\tau$. We have $R_i\ge R^{4b}$ and $h_i\le R^{-3b}$.
By \eqref{band:eq:lift}, on the support of $D_m$,
\[
   |u_i|\le C R_i,\qquad |v|\ge R^{\tau-C_2\epsilon}
\]
for a fixed $C_2$. The Jacobian from $u$ to $\xi$ is bounded.
Thus in squared $L^2$ norm we may majorize $|D_m|^2$ by a
nonnegative smooth function $B(u)$ independent of $\zeta_m$,
supported where
\[
  |u_i|\le 2C R_i,\qquad |v|\ge\tfrac12 R^{\tau-C_2\epsilon}.
\]
Use a product cutoff in $u_i/R_i$ times one minus a ball cutoff in
$v/R^{\tau-C_2\epsilon}$. In the rescaled $u$ coordinates each
derivative costs at most $C R^{C_2\epsilon}$ since
$\Lambda_i R_i\le R^\tau$. Hence for every integer $N>0$
\begin{equation}\label{band:eq:kernel}
 |\check B(z)|\le C_N V_*
    (1+R^{-C_2\epsilon}\max_i R_i |z_i|)^{-N}.
\end{equation}
\subsection{Mass bounds in the dual boxes}

In the right basis let $U$ give the first $r$ coordinates and
$V$ the next. All the following preparations precede the choice
of $\zeta_m$. Write $\alpha=a_{r+1}-r>0$.
Divide $U$-space into boxes of side lengths $h_i$. Call two
boxes neighbours if their coordinate distances are at most
$R^{C_3\epsilon}h_i$ in every coordinate, where $C_3$ is a large
fixed constant. Given a box, its neighbours are contained in
one enlargement of these side lengths by $R^{O(\epsilon)}$.

\begin{lem}\label{band:lem:box}
After deleting address mass $O(R^{-c})$ one may divide the
remaining measure into pieces $\sigma_j$ of masses $m_j$,
each lying over one box and satisfying
$|V-V_j|\le R^{-(d+5)\tau}$ for some $V_j$. One has
\begin{align}
 c_j&=\sup_z \sigma_j\{x: |U_i(x)-z_i|\le s_i
                                  \text{ for all }i\},&
 \sum_j c_j&\le R^{O(\epsilon)}\prod_i(s_i/h_i),     \label{band:eq:fine}\\
 \sum_{\substack{j\ \mathrm{over\ neighbours\ of}\ Q\\
                        |V_j-z|\le t}}m_j
    &\le R^{O(\epsilon)}H_* t^\alpha
         \qquad (R^{-\tau}\le t\le1) .              \label{band:eq:tube}
\end{align}
The bound at $t=1$ holds with no restriction on $V_j$.
\end{lem}
\begin{proof}
For \eqref{band:eq:tube} use Lemma~\ref{proj:lem:transverse} with
cubic $U$-side $R^{-1}$ and transverse radii $w=R^{-l\epsilon}$
for $1\le l\le\lfloor\tau/\epsilon\rfloor$. To spell out the
change of scales in that lemma, use
$k=\lfloor(\log w^{-1})/c_r\rfloor$, $u=R^{-1}\le w$ in
Lemma~\ref{proj:lem:relative}, and apply
Proposition~\ref{proj:prop:uniformmass} to $(U,V)$ at a radius
slightly larger than $w$ by a power of $R$. For each of these
finitely many fixed exponents the tolerance in those two estimates
may be chosen small enough to lose at most $R^\epsilon$ in the
resulting bound $R^{-r}w^\alpha$. At $l=0$ use the proposition for
$U$ alone. Intersect the events. Rounding $t$ upwards costs at most
$R^{\epsilon\alpha}$, and the variation in $V$ on a piece is
$o(t)$. Cover the enlarged box by
$R^{O(\epsilon)} H_* R^r$ cubes. This proves the stated bounds,
with constants allowed to depend on $\epsilon$ and with an
exponent of loss bounded by a fixed multiple of $\epsilon$.

To make the pieces, first use words $w$ of length
$k=\lceil B_0\tau\log R\rceil$, with $B_0|\log\lambda|>d+6$.
Take $\tau$ so small that $B_0\tau|\log\lambda_-|<b$.
Each word has the required variation in $V$. Split it further
by the $U$-boxes. Put $A_w=UG_w$ and
$J_w=\sqrt{\det(A_w A_w^{\mathsf T})}$.
Here every stretch onto the target is at least $\lambda_-^k$,
much larger than $\max h_i$. Thus the number of boxes met by
this word is at most $C J_w/H_*$. Indeed the union of all such
boxes lies in a translate of a bounded dilation of the image
of the unit ball under $A_w$.

On the independent tail use Proposition~\ref{proj:prop:uniformmass}
on the row space of $A_w$ at radius $2R^{-2}$. After deleting
probability $O(R^{-c})$, every ball of radius $R^{-2}$ in this row
space has remaining mass at most $R^{-2r+O(\epsilon)}$.
Pull back a fine box through the invertible part of $A_w$.
Its volume is $C\prod_i s_i/J_w$ and its inradius at least
$R^{-1}$, since $\|A_w\|\le1$. The same volume comparison after
enlargement by $R^{-2}$ bounds the number of balls needed to
cover it. Hence $c_j\le R^{O(\epsilon)}p_w\prod_i s_i/J_w$
for every piece from this word. Multiply by the box count and
sum over words. The two estimates survive further deletions,
so the earlier restrictions for \eqref{band:eq:tube} are compatible.
\end{proof}

\subsection{Estimating the whole annulus}

Lift $\rho$ to the address space by its density relative to
$\mu$. The retained complex pieces $\rho_j$ satisfy
$|\rho_j|\le\sigma_j$. In the squared $L^2$ estimate with
multiplier majorant $B$ we have to bound the integral of
\[
  B(u)\left|\sum_j\int e^{-2\pi i(u\cdot U(x)+
                 (T^{\mathsf T}u)\cdot (W_m x)_{r+1:d})}
                                      \dd\rho_j(x)\right|^2
\]
in $u$ and in $\psi_{R^\epsilon}\dd\nu(\zeta_m)$.
All constants below are uniform in the good letters of the past.

For non-neighbours the kernel in \eqref{band:eq:kernel} applies
at a difference of the coordinates
$U(x)+T(W_m x)_{r+1:d}$. The displacement in coordinate $i$ is
at most $R^{O(\epsilon)}\Lambda_i\le R^{O(\epsilon)}h_i$.
Choose $C_3$ large enough. Then at least one coordinate of the
difference is $\ge h_i$ in modulus. By
\eqref{band:eq:kernel} the total contribution is smaller than
any prescribed inverse power, since $R_i h_i=R^\tau$.

The paired mass of neighbouring boxes is at most
$R^{O(\epsilon)}H_*$ by \eqref{band:eq:tube}. On these pairs replace
the second part of the phase of piece $j$ by
$v^{\mathsf T}T^0_{\cdot,1}V_j$. By \eqref{band:eq:ratios},
\eqref{band:eq:lift} and $|v|\le C R^\tau$ the total error is
\[
  O\big(V_* H_* R^{O(\epsilon)}
             (R^{\tau-4b}+R^{-(d+4)\tau})\big).
\]
Since $V_*H_*=R^{r\tau}$ this saves a power for sufficiently
small $\tau$ and then $\epsilon$.

Now integrate in the input flag. For a neighbouring pair $j,l$,
Lemma~\ref{band:lem:phase} with $a=v/|v|$ saves a factor at most
\[
   R^{O(\epsilon)}(1+R^\tau|V_j-V_l|)^{-\theta}.
\]
The remaining absolute integral in $u$ is bounded by
$C V_*\sqrt{m_j c_j m_l c_l}$ by Cauchy--Schwarz and the Gaussian
majorant in Section~\ref{proj:sec:energy}, rescaled in the separate
coordinates. Take $n=\lfloor\tau\log_2 R\rfloor$ in
Lemma~\ref{band:lem:pairs}, with adjacency as above, $x=2^{-\theta}$
and $y=2^{-\alpha}$. By \eqref{band:eq:fine} and
\eqref{band:eq:tube} the resulting total is bounded by
\[
 C R^{O(\epsilon)} V_* H_* \prod_i(s_i/h_i)\,
        (1+\log R)R^{-\tau\min(\theta,\alpha)}.
\]
The three volume factors cancel exactly. This completes the
squared $L^2$ bound, with some positive saving for fixed small
$\epsilon$.

\begin{proof}[Completion of the proof of Theorem~\ref{band:th:averaged}]
On a fixed ball containing all projected supports with a unit
margin, Plancherel and Cauchy--Schwarz give a power saving in
the averaged $L^1$ norm for $D_m$ on the retained parts.
For the tail of the kernel use the actual $D_m$. On the good
chart \eqref{band:eq:lift} bounds the operator norm of
$\sigma_{r+1}(H_m)H_m^{-{\mathsf T}}$ on $\mathcal P$ by
$R^{O(\epsilon)}$, and the neighbouring product has the same
bound by the ratio comparison. Each transformed low frequency
kernel is a pushforward of a fixed Schwartz kernel by a map
of norm at most $R^{-\tau+O(\epsilon)}$. Convolution with the
annular kernel preserves arbitrarily fast decay of the $L^1$
tail beyond distance one. Restore the mass deleted for this
$m$ in $L^1$, then sum over $m$. This proves
\eqref{band:eq:annulus}. The last paragraph of the proof of
Proposition~\ref{proj:prop:average} gives \eqref{proj:eq:avg}.

The oblique comparison of Section~\ref{proj:sec:transfer} now applies
to this $\rho$ without any change to the order of averaging. With
$k$ fixed, changing $h=e^{-T}$ to any scale in
\eqref{band:eq:segment} costs at most $e^{\delta T}$ in each
of the estimates involving either $h$ or $h^{-1}$. Choose
$\delta$ below the strict margins of those estimates.
\end{proof}

One consequence is a smoothing estimate for a linear operator.
For $w\in L^\infty(\mu)$ the densities of $P_*(w\mu)$ satisfy
\[
 \int\|g_{P,w}\|_{W^{s,t}}^t\,\dd\nu_r(P)
                         \le C\|w\|_\infty^t
\]
for some $s>0$, $t>1$. Indeed normalize to the unit ball.
For the $n$th dyadic band the averaged $L^1$ norm is
$O(2^{-cn})$, the supremum norm $O(2^{rn})$ and the $L^t$
norm of its gradient at most $C2^n$ times its $L^t$ norm
by a smooth larger cutoff. Thus its $L^t$ norm on the product
space decays exponentially for $t$ sufficiently near one.
Integrate the resulting translation bound with factor
$\min(1,2^n|z|)$ against the fractional difference kernel and
sum in $n$ for small $s$. The initial low frequencies have bounded
norm by the kernel estimate. In particular the exceptional set
of planes in this argument may depend on $w$.

\section{Stationary sources near an independent law}\label{source:sec:theorem}

How much dependence can be introduced into the letters without
destroying absolute continuity? We use the information shared
by the two sides of a cut. This gives a condition that does not
involve a mixing rate.

Keep the system, the reference probability vector $p$ and $D_p=D>r$
of Theorem~\ref{band:th:averaged}. Write $X(\omega)$ for the coding
map. For a stationary ergodic law $Q$ on the letters, use its
two-sided extension when taking pasts. Define
\begin{align}
 d(Q\Vert p)&=\lim_{n\to\infty} n^{-1}
     D_{\rm KL}(Q_{1:n}\Vert p^{\otimes n})
    =-h(Q)-\sum_a Q(\omega_1=a)\log p_a, \label{source:eq:rate}\\
 J(t)&=I_Q(\omega_{1-t:0};\omega_{1:t}),\qquad
 J(\infty)=\lim_{t\to\infty}J(t).
\end{align}
The colon in a subscript includes both endpoints. The last
limit is the past--future mutual information, also called the
excess entropy. For a finite alphabet it equals
$\lim_n(H_Q(\omega_{1:n})-nh(Q))$, allowing infinity
\cite{DX}. Indeed $J(t)$ is the sum of the first $t$ conditional
letter entropies minus the sum of the next $t$. After subtracting
the entropy rate in each term, the differences telescope in the
limit by monotone convergence, since the conditional entropies
decrease to the rate.

\begin{thm}\label{source:th:main}
Let $f$ satisfy the hypotheses of Theorem~\ref{proj:thm:image}.
There exists $\Delta>0$ such that for every stationary ergodic
$Q$ with $d(Q\Vert p)<\Delta$ the following hold.
\begin{enumerate}[label=(\roman*)]
\item The law of $Y=f(X(\omega))$ under $Q$ is exact dimensional
of dimension $r$.
\item If $J(\infty)<\infty$, this law is absolutely continuous.
\end{enumerate}
The threshold is common to each of the uniform families there,
in particular all orthogonal projections of rank $r$. For $r=1$
a single threshold works for distances to every point.
\end{thm}

All dimension and gap assumptions on the matrices and the point
law are made for the independent reference. There is no separation
condition and no product structure imposed on $Q$. A finite hidden
state gives finite excess entropy by conditioning at the cut.
Section~\ref{source:sec:sharp} gives a countable-state example
with arbitrarily small values of both information quantities
and no prescribed gain in integrability of the densities.

\subsection{A segment of nested grids}

Take nested dyadic grids translated at every level by the same
vector $z$, initially uniform on $[0,1]^r$. The cell of level $n$
containing $Y$ is denoted by $Y[n]$. Put
\[
 n=n_j=\lfloor(1+\xi)^j\rfloor,\qquad n'=n_{j+1},\qquad
 k=\lfloor(1-\eta)n(\log 2)/c_r\rfloor,\qquad N=B n
\]
using $\eta$ from Theorem~\ref{band:th:averaged}, a small $\xi>0$
and a sufficiently large fixed integer $B$. Ignore finitely many
initial $j$. Put $V=\omega_{1:k}$, $U=\omega_{k+1:N}$.
Take $B$ so large that $N-k\ge n$ and
$2^{n'}\lambda^N\le e^{-c n}$ for some $c>0$. For each length
$N$ word choose a single continuation and denote the resulting
observation by $\widetilde Y$. For any law the expected probability
over $z$ that $Y[n']\ne\widetilde Y[n']$ is $O(2^{n'}\lambda^N)$.
This follows from the common prefix and the coordinate boundary
test. A difference at the parent level is covered by the same event.

For a finite measure $\pi$ on labels and fine cells, denote by
$\mathcal U\pi$ its measure after keeping the labels and parent
cells, then distributing mass equally among each parent's
$2^{r(n'-n)}$ children. Write $\|\cdot\|_1$ for the sum of
absolute values on this discrete space.

\begin{lem}\label{source:lem:grid}
Use an arbitrary label determined by $V$. For a nonnegative
weight $b(v)d(u)$ on $N$-words, with $b(v)\le p_v$ and
$d(u)\le p_u$, let $\pi$ be the joint law, possibly of mass
less than one, of the label and $\widetilde Y[n']$. Then
\begin{equation}\label{source:eq:smooth}
    \E_z\|\pi-\mathcal U\pi\|_1\le C e^{-c_* n}
\end{equation}
for some $c_*>0$ independent of the label, the weights and
sufficiently small $\xi>0$.
\end{lem}
\begin{proof}
Continue after position $N$ with the independent law $p$.
The preceding boundary test allows this replacement in expectation.
The point law on the tail after $k$ is the same for every $v$
and is dominated by $\mu$. Denote it by $\rho$. For the joint law
on labels and Euclidean observations replace each
$(f\circ S_v)_*\rho$ by its smoothing at a scale
$h_-\asymp 2^{-(1+\delta/2)n}$, with $\delta$ in
\eqref{band:eq:segment}. By the boundary test the cost at level
$n'$ is $O(2^{n'}h_-)$ in expectation. Choose $\xi<\delta/4$.
Increase the smoothing scale by factors of $e$ until reaching
$h_+\asymp2^{-(1-\delta/2)n}$. By
Theorem~\ref{band:th:averaged} the total cost in joint $L^1$ is
$O(n e^{-b n\log2})$. The sum of norms in that theorem allows
all the labels without a factor for their number. Finally,
replacing the smoothed density on every parent by its average
costs $O(2^{-n}/h_+)$ in $L^1$, by integrating its gradient
along coordinate lines. The resulting fine cell law is unchanged
by $\mathcal U$. The latter is an $\ell^1$ contraction, proving
\eqref{source:eq:smooth}.
\end{proof}

\subsection{A model which joins two words}

Fix $\epsilon>0$ small enough that $8\epsilon<c_*$.
Take $\Delta<\epsilon/(2B)$ independently of $\xi$.
For $\ell=\lfloor\beta n\rfloor$, with $\beta>0$ so small that
$\beta\log M<\epsilon/2$ and $\ell\le\min(k,N-k)$, let $A,B'$
be the last $\ell$ letters of $V$ and the first $\ell$ of $U$.
The case $\ell=0$ will also be used. Define a probability law on
$N$-words by
\begin{equation}\label{source:eq:model}
 R_j(v,u)=Q(v)Q(u)\frac{Q(a,b')}{Q(a)Q(b')},
                 \qquad a=A(v),\quad b'=B'(u).
\end{equation}
Here $Q$ on words denotes the stationary marginal of the
corresponding length. Terms with a zero denominator are set to
zero. Equivalently sample $(a,b')$ jointly, then the two words
independently with their respective conditionals.
By direct cancellation of the logarithms,
\begin{equation}\label{source:eq:kl}
  D_{\rm KL}(Q_{1:N}\Vert R_j)
    = I_Q(V;U)-I_Q(A;B')\le J(N)-J(\ell).
\end{equation}
For $\ell=0$ let $J(0)=0$.

Call a word good if
\begin{equation}\label{source:eq:cut}
  Q(v)\le e^{\epsilon n}p_v,\qquad Q(u)\le e^{\epsilon n}p_u,
    \qquad Q(a),Q(b')\ge e^{-\epsilon n}.
\end{equation}
For any label from $V$, let $\pi_j$ be the joint measure of
the label and $\widetilde Y[n']$ under $R_j$ restricted to
good words, \emph{without normalization}. It follows that
\begin{equation}\label{source:eq:modelsmooth}
    \sum_j\|\pi_j-\mathcal U\pi_j\|_1<\infty
                       \quad\text{for almost every }z .
\end{equation}
Indeed split by the two boundary words. On each pair the good
restriction factors, and \eqref{source:eq:smooth} loses at most
$e^{4\epsilon n}$ by the four tests in \eqref{source:eq:cut}.
There are at most $M^{2\ell}$ pairs. In fact the sum in
\eqref{source:eq:modelsmooth} still converges with a factor
$e^{c_* n/4}$ by integration over $z$.

\begin{lem}\label{source:lem:typical}
Under $Q$, almost surely the words are eventually good and
\begin{equation}\label{source:eq:sublinear}
    \log\frac{Q(V,U)}{Q(V)Q(U)}=o(n).
\end{equation}
\end{lem}
\begin{proof}
For $V$ and the full word use Shannon--McMillan--Breiman.
For $U$ the probability that $Q(V,U)<e^{-\gamma n}Q(V)Q(U)$
is at most $e^{-\gamma n}$ for every $\gamma>0$. This gives
the lower limit $h(Q)$ for $-|U|^{-1}\log Q(U)$ as a lower
bound. For the upper bound compare $Q(U)$ with the stationary
order-$L$ Markov approximation, using the true initial $L$-block
law and the true transition given $L$ previous letters. For every
fixed $L$ the actual probability is at least $e^{-\gamma n}$
times this comparison probability except on an event of
probability at most $e^{-\gamma n}$. The normalized negative log
of the latter word law converges to the order-$L$ conditional
entropy by the ergodic theorem, subtracting two prefix sums
and using $N-k\ge n$. Initial blocks and positive transitions
range over finite sets. Let $\gamma\downarrow0$ and $L\to\infty$.
This proves the corresponding entropy limit for $U$ and hence
\eqref{source:eq:sublinear}. Apply the same prefix subtraction to
$\log p$ to get the first two tests of \eqref{source:eq:cut}.
For the last two sum the failure probabilities, bounded by
$2M^\ell e^{-\epsilon n}$.
\end{proof}
\subsection{Full dimension from a sublinear comparison}

Take $\ell=0$ and the trivial label. Fix a shift $z$ satisfying
the exponentially weighted version of \eqref{source:eq:modelsmooth}
and summability of the $Q$-probabilities of the boundary errors.
Write $P(C)=Q\{Y\in C\}$. For a sampled child $C'$ and its
parent $C$, almost surely
\begin{equation}\label{source:eq:sample}
 P(C')\le e^{o(n)}\pi_j(C'),\qquad
 \pi_j(C)\le e^{o(n)}P(C),\qquad
 |(\pi_j-\mathcal U\pi_j)(C')|\le e^{-c_* n/8}P(C')
\end{equation}
eventually, using parent marginals in the middle bound.
For the first inequality fix $\gamma>0$ and restrict $Q$ to
the event that the word is good, the boundary test succeeds and
the ratio in \eqref{source:eq:sublinear} is at most $e^{\gamma n}$.
Its child masses are at most $e^{\gamma n}\pi_j(C')$.
On this event the probability that the restricted mass of the
sampled child is smaller than $e^{-\gamma n}P(C')$ is at most
$e^{-\gamma n}$ by summing over children. The event itself holds
eventually almost surely. Let $\gamma$ decrease through a sequence.
The other two bounds follow by summing over parents or children,
using the total mass bound one or the weighted summability.

Absorb the last error into the left side of the first inequality.
Since $\mathcal U\pi_j(C')=2^{-r(n'-n)}\pi_j(C)$, this gives
\[
                 P(C')\le e^{o(n)}2^{-r(n'-n)} P(C).
\]
The errors sum to $o(n_j)$ through level $n_j$ by geometric
growth. At almost every sample, the mass of each adjacent
level-$n_j$ cell is at most $e^{o(n_j)}$ times the sampled mass,
by the bounded neighbour test. Thus balls of radius $2^{-n_j}$
have lower pointwise dimension at least $r$ along this sequence.
Monotonicity gives at least $r/(1+\xi)$ over all scales.
Use a countable sequence $\xi\downarrow0$ with the same $\Delta$,
and the usual ambient upper bound, to obtain
Theorem~\ref{source:th:main}(i).

\section{Finitely much information across a cut}\label{source:sec:finite}

A loss which is sublinear in the resolution need not be summable.
Here we use the two boundary words in \eqref{source:eq:model}.
They account for dependence near the cut, leaving only the
increase of mutual information across a fixed ratio of lengths.
For $J(\infty)<\infty$ and fixed $\beta>0$,
\begin{equation}\label{source:eq:sumkl}
          \sum_j D_{\rm KL}(Q_{1:N}\Vert R_j)<\infty .
\end{equation}
Indeed \eqref{source:eq:kl} sums increments of the nondecreasing
function $J$ on intervals $(\ell,N]$ of bounded overlap.
The index of this overlap may depend on $\xi$ and $\beta$.

\subsection{A delayed observation}\label{source:sec:delayed}

Label each word by the \emph{actual first $\ell$ letters} of $V$.
Let $\mathcal F_j$ record this label and $Y[n]$ under $Q$.
This is an increasing filtration. Let $E_j$ be the failure of
\eqref{source:eq:cut}. By Lemma~\ref{source:lem:typical} these events
occur only finitely often almost surely. For some fixed integer
$m\ge1$ each $E_j$ belongs to $\mathcal F_{j+m}$ once $j$ is large,
since $\ell_{j+m}\ge N_j$.

For nonnegative arrays let
$\mathsf H^2(a,b)=\sum_i(\sqrt{a_i}-\sqrt{b_i})^2$.
It contracts under grouping or restriction, is bounded above
by $\|a-b\|_1$, and for probability laws by $D_{\rm KL}(a\Vert b)$.
These follow from Cauchy--Schwarz, the scalar square-root
inequality and $-\log t\ge1-t$ applied to $\sqrt{b_i/a_i}$.
Fix $z$ as before, now using the new labels. Write $P_j$ for the
true joint law of this label and the child, $P_j^+$ for the
submeasure from good words only. Then
\begin{equation}\label{source:eq:hell}
  e_j=\mathsf H^2(P_j^+,\mathcal U\pi_j),\qquad
                          \sum_j e_j<\infty .
\end{equation}
To see this, first pass to the representative child under $Q$
on the same good words. The $\ell^1$ cost is at most twice the
boundary error probability. Next compare with $\pi_j$ by
restricting to good words and grouping in \eqref{source:eq:sumkl}.
Finally use \eqref{source:eq:modelsmooth}. The triangle inequality
and the square of a sum of three terms give the assertion.

\begin{lem}[Finite comparison with a delay]\label{source:lem:delay}
Use any finite segment $a\le j<l$ in this construction.
Let $p(C)$ denote the true probability of a target cell,
$B_{a,l}=\bigcup_{a\le j<l}E_j$, and $M=2^{r n_a}$.
Then
\begin{equation}\label{source:eq:tail}
 \sum_{C\text{ at level } n_l}
     \big(\sqrt{p(C)}-\sqrt{M |C|}\big)_+^2
  \le 2\sum_{j=a}^{l-1} e_j+(2m+1)Q(B_{a,l}).
\end{equation}
Here $|C|$ denotes volume. The proof only needs the delay,
the nested labels and the uniformity on children of the
comparison arrays. No summability of $Q(E_j)$ is assumed.
\end{lem}

\begin{proof}
On one atom $F$ of $\mathcal F_j$ write $p$ for the vector of
true child masses, $g$ for its good part and $u$ for the uniform
probability vector on children. Write $P=\sum_i p_i$ and
$t u$ for the comparison vector from $\mathcal U\pi_j$ on $F$.
Then
\begin{equation}\label{source:eq:parent}
 \mathsf H^2(p,Pu)\le2\mathsf H^2(p,tu)
       \le 2\big(\mathsf H^2(g,tu)+Q(F\cap E_j)\big).
\end{equation}
For the first inequality put $s=\sum_i\sqrt{p_i u_i}\le\sqrt P$.
The difference $2\mathsf H^2(p,tu)-\mathsf H^2(p,Pu)$ is
$2(\sqrt t-s)^2+2s(\sqrt P-s)$. For the second inequality
expand the square and use $p_i\ge g_i$ in the cross term.

Start with $Z_a=1$. If $Z_j=z_0$ on $F$, put on child $i$
\[
             Z_{j+1}=\min(1,z_0\sqrt{P u_i/p_i})
\]
with value zero on children of zero mass. This is measurable
at step $j+1$. The $Z_{j+1}^2$-weighted mass sent to each
child is at most $z_0^2 P u_i$. Forgetting the labels and
iterating shows that the $Z_l^2$-weighted mass of $C$ is
at most $M|C|$. On the other hand clipping at one reduces
the squared distance to one. Thus on $F$
\begin{align*}
 \int_F(1-Z_{j+1})^2\,\dd Q
      &\le \sum_i(\sqrt{p_i}-z_0\sqrt{P u_i})^2\\
      &=P(1-z_0)^2+z_0\mathsf H^2(p,Pu).
\end{align*}

Retain in this last estimate only histories with no failure
from $a$ through $j-m$, an event $L_j$ known at time $j$.
Since $L_{j+1}\subset L_j$, sum over the retained atoms and
use \eqref{source:eq:parent} to obtain
\[
 \int_{L_l}(1-Z_l)^2\,\dd Q
        \le 2\sum_{j=a}^{l-1}e_j
                      +2\sum_{j=a}^{l-1} Q(L_j\cap E_j).
\]
On each path the last count is at most $m$ times the indicator
of $B_{a,l}$, since only the first failure and the next $m-1$
positions can contribute. Restoring $L_l^c$ costs at most
$Q(B_{a,l})$ since $0\le Z_l\le1$. Finally the reverse triangle
inequality in $L^2$ on each cell bounds the left side of
\eqref{source:eq:tail} by $\E_Q(1-Z_l)^2$.
\end{proof}

For any finite union $A$ of cells at level $n_l$,
\eqref{source:eq:tail} gives
\begin{equation}\label{source:eq:absbound}
 Q(Y\in A)\le 2M|A|+4\sum_{j\ge a}e_j
                    +(4m+2)Q\Big(\bigcup_{j\ge a}E_j\Big).
\end{equation}
For fixed $a$ this extends to bounded Borel sets by the monotone
class theorem, first inside finite unions of level-$n_a$ cells.
On a null set let $a\to\infty$. This proves
Theorem~\ref{source:th:main}(ii).
For its density $g_Y$, use \eqref{source:eq:absbound} on
$\{g_Y>4M\}$ and absorb the volume term. This bounds the mass
above the threshold by
$8\sum_{j\ge a}e_j+(8m+4)Q(\bigcup_{j\ge a}E_j)$.
The errors are sums over resolutions, but the exceptional term
is the probability of a single union.

For distances apply the two parts to the normalized quadratic
observations of Section~\ref{proj:sec:variation}. On the bounded
range the map from distance to that observation is Lipschitz,
so it takes null sets to null sets. It also gives the lower
dimension bound for distance by inclusion of image balls.
All parameters used for $\Delta$ are uniform in this family.

\subsection{From rates of information to moments}\label{source:sec:rates}

There is a direct estimate in terms of the source. Write
$\ell_a=\lfloor\beta n_a\rfloor$, and use the delay $m$ large
enough for $N_j\le\ell_{j+m}$. For some $c>0$,
\begin{equation}\label{source:eq:quant}
 \int_{\{g_Y>4\cdot2^{rn_a}\}} g_Y
   \le C\left(e^{-c n_a}+J(\infty)-J(\ell_a)
                         +Q\Big(\bigcup_{j\ge a}E_j\Big)\right).
\end{equation}
Indeed the contribution to $e_j$ from entropy is at most
$3(J(\ell_{j+m})-J(\ell_j))$ by \eqref{source:eq:kl}. All but
two windows of length $m$ cancel in the sum, leaving at most
$3m(J(\infty)-J(\ell_a))$. Both other costs admit exponential
bounds after averaging the shifts by the grid estimates. To avoid
any dependence of the constant on the chosen shift, integrate the
finite comparison. Inequality~\eqref{source:eq:absbound} for the fixed Borel
set on the left holds for almost every shift, and the left side
does not depend on it. This proves \eqref{source:eq:quant}.

For example if $J(\infty)-J(t)=O(t^{-\gamma})$ and
$Q(E_j)=O(n_j^{-\gamma})$, then
$\int g_Y(\log(1+g_Y))^b<\infty$ for $0<b<\gamma$.
Exponential estimates in $t$ and $n_j$ give $g_Y\in L^{1+b}$
for some $b>0$. In both cases sum over $j$ using the geometric
growth and bounded ratios of $n_j$.

\subsection{Keeping the initial cell masses}\label{source:sec:continuity}

The preceding proof contains more information than a bound on
large values. Put
\[
 L_a=e^{-c n_a}+J(\infty)-J(\ell_a)+Q\Big(\bigcup_{j\ge a}E_j\Big)
\]
with $c$ as in \eqref{source:eq:quant}, decreasing it if necessary.
In a uniform family of observations as in
Theorem~\ref{source:th:main} the same $L_a$ works throughout.
For a law on the target, let $U_{a,z}$ keep its masses at level
$n_a$ of the translated grid and spread each uniformly on its cell.
Write $\|\cdot\|_{\TV}$ for the full variation norm.

\begin{prop}\label{source:prop:continuity}
For $J(\infty)<\infty$ the observation laws $\rho_f$ of
Theorem~\ref{source:th:main} satisfy
\begin{align}
 \E_z\|\rho_f-U_{a,z}\rho_f\|_{\TV}
     &\le C\sqrt{L_a}, \label{source:eq:approx}\\
 \|\rho_f-\rho_{f'}\|_{\TV}
     &\le C\sqrt{L_a}
       +2\,\E\min(1,2^{n_a}|Y-Y'|_1)                  \label{source:eq:couple}
\end{align}
for any coupling of their outputs. In particular the dependence
on $f$ is continuous in variation for uniform convergence on $K$
within such a family. If the two information and failure estimates
after \eqref{source:eq:quant} are exponential, the densities are
uniformly bounded in $W^{s,t}$ for some $s>0$, $t>1$.
\end{prop}

\begin{proof}
In the proof of Lemma~\ref{source:lem:delay}, the mass of a
descendant $C$ in the $Z_l^2$-weighted law is bounded by
$p(A)|C|/|A|$ for its ancestor $A$ at level $n_a$. Indeed the
initial mass there was $p(A)$, and a child receives at most its
uniform share of the current weighted mass, even after summing
over the labels. Thus the weighted law at level $n_l$ is dominated
both by the true law there and by $U_{a,z}\rho_f$. The missing
mass is at most
\[
  \E_Q(1-Z_l^2)\le 2\big(\E_Q(1-Z_l)^2\big)^{1/2}
  \le 2\left(2\sum_{j\ge a}e_j+
                       (2m+1)Q\Big(\bigcup_{j\ge a}E_j\Big)\right)^{1/2}.
\]
Twice this bounds the full variation distance at level $n_l$.
Pass to the increasing generating grids, by approximation of
Borel sets under the sum of the two laws. Average in $z$ as
in \eqref{source:eq:quant} and use Cauchy--Schwarz. This gives
\eqref{source:eq:approx}. Couple the two outputs independently
of the grid shift. If they fall in the same initial cell their
uniform replacements coincide, and otherwise the variation
cost is at most two. The probability of a boundary between
fixed outputs is at most $\min(1,2^{n_a}|Y-Y'|_1)$, proving
\eqref{source:eq:couple}.

A translate of $U_{a,z}\rho_f$ by $h$ differs from itself by
at most $2^{n_a+1}|h|_1$ in variation, by the overlap of two
cubes. Hence the density has $L^1$ translation modulus at most
$C\sqrt{L_a}+2^{n_a+1}|h|_1$. Under the exponential estimates
choose $n_a\le\frac12\log_2(1/|h|)$ maximal. Bounded ratios then
give a positive power of $|h|$. The successive smoothings at
scales $e^{-n}$ differ by $O(e^{-b n})$ in $L^1$ for some $b>0$,
and have $C^1$ norm $O(e^{(r+1)n})$. Apply
Lemma~\ref{proj:lem:upgrade} and sum.
\end{proof}

The proof of \eqref{source:eq:couple} works for two different
sources as well, with the sum of their individual errors at the
chosen resolution. For example, convergence of the word laws
on every finite prefix and a common bound $L_a\to0$ with fixed grid parameters imply
convergence of the observed laws in variation. First choose $a$,
then couple on a much longer fixed prefix, and finally let the
word laws converge.

For distances, apply the estimate first to the normalized
quadratics. This also gives continuity in variation in the centre
for the actual distance law. Indeed on the fixed compact range of
the normalized quadratics the operators $J_y$ in
Section~\ref{proj:sec:variation} act continuously in $y$ on each
fixed $L^1$ input. Check this first for a continuous input of
compact support, by dominated convergence locally in $y$, then
use the contraction. The final translation is strongly continuous.
Under the exponential assumptions the uniform Sobolev conclusion
also transfers by applying $J_y$ to the smoothing differences as
in that section.

\subsection{A second proof by conditional likelihoods}

There is also an infinite-product interpretation of the delay.
For the general conditional form of Kakutani's criterion see
Kabanov, Liptser and Shiryaev \cite{KLS}. We give the argument
because here the labels carry extra information and some
conditional probabilities may be zero.

Apply conditional Borel--Cantelli separately on each residue
class modulo $m$. As $E_j\in\mathcal F_{j+m}$ and the failures
are almost surely finite, this gives
$\sum_j Q(E_j\mid\mathcal F_j)<\infty$ almost surely.
Writing $q_j$ for the conditional distribution of the child
and $u_j$ for the uniform law, divide \eqref{source:eq:parent}
by the atom mass and sum. The term from the good part is
summable in expectation by \eqref{source:eq:hell}, so
$\sum_j\mathsf H^2(q_j,u_j)<\infty$ almost surely.
On the sampled child put $W_j=\sqrt{u_j/q_j}-1$. Then
\[
 \E_Q(W_j\mid\mathcal F_j)=-\tfrac12\mathsf H^2(q_j,u_j),
 \qquad
 \E_Q(W_j^2\mid\mathcal F_j)\le\mathsf H^2(q_j,u_j).
\]
The inequality omits children of zero conditional probability.
Retain the terms predictably for which the cumulative squared
distances through $j$ do not exceed an integer $L$.
The centred series converges by the $L^2$ martingale theorem
and the squares have finite total expectation. Let $L\to\infty$.
Thus $\sum W_j$ converges and $\sum W_j^2<\infty$ almost surely.
Expansion of the logarithm shows that the unclipped products
$\prod_{a\le j<l}(1+W_j)^2$ converge to a strictly positive finite
limit almost surely. At every finite step the same uniform
domination on target cells holds as for $Z_l^2$. Sum over the
descendants of a given cell and apply Fatou. The image weighted by
the limit is dominated by $M=2^{r n_a}$ times volume and is equivalent to
the unweighted law. This recovers absolute continuity without
the quantitative estimate \eqref{source:eq:tail}.

\section{Conditioning on a common environment}\label{source:sec:relative}

The two halves of a sequence may both determine a continuous
parameter. In that case the excess entropy is infinite. What
matters for the proof is how much dependence remains when this
parameter is given, and how much of the letter entropy is lost
by giving it.

Suppose the letters and an environment form a jointly stationary
ergodic process on standard Borel spaces. Denote the entire
two-sided environment by $e$, its sigma field by $\mathcal E$,
and the conditional letter law by $Q_e$. Put
\begin{align*}
 h_{\mathcal E}&=H(\omega_1\mid\mathcal E,\omega_i,\ i\le0),\\
 d_{\mathcal E}&=-h_{\mathcal E}-\E\log p_{\omega_1}
               =d(Q\Vert p)+h(Q)-h_{\mathcal E},\\
 J_{\mathcal E}(t)&=I(\omega_{1-t:0};\omega_{1:t}\mid\mathcal E).
\end{align*}
Here $Q$ denotes the marginal letter law. By the chain rule,
$d_{\mathcal E}$ is the limiting mean relative entropy per
letter of $Q_e$ to the independent law.

\begin{thm}\label{source:th:relative}
With the same $\Delta$ and observation hypotheses as in
Theorem~\ref{source:th:main}, suppose $d_{\mathcal E}<\Delta$.
For almost every $e$ the observation under $Q_e$ is exact
dimensional of dimension $r$. If $\sup_t J_{\mathcal E}(t)<\infty$
it is absolutely continuous and varies continuously in variation
under uniform convergence of the maps within a uniform family. One can take the same full measure
set of environments for all maps in any one of the uniform
families. Both conclusions hold also for the marginal law.
\end{thm}

\begin{proof}
We specify the changes needed in the grid argument. Use the
actual conditional marginal on \emph{each interval of sites}
in \eqref{source:eq:model} and \eqref{source:eq:cut}. In particular
the law for $U$ starts at $k+1$ in the given environment.
The estimates \eqref{source:eq:smooth} and \eqref{source:eq:modelsmooth}
apply to these deterministic arrays for each fixed $e$.

For the analogue of Lemma~\ref{source:lem:typical}, consider any
of the intervals $I=[1,k],[k+1,N],[1,N]$. We have, almost surely,
\begin{equation}\label{source:eq:conditionalword}
                 -|I|^{-1}\log Q_e(\omega_I)\longrightarrow h_{\mathcal E}.
\end{equation}
Here are details since $Q_e$ need not be stationary. For the
lower bound use the prediction $R$ which also knows the infinite
letter past before $I$. Conditional on this past and $e$, the
event $Q_e(\omega_I)>e^{\gamma n}R(\omega_I)$ has probability
at most $e^{-\gamma n}$ by summation. The logarithm of $R$ is
a sum of translates of the log of the one-letter probability
given the environment and the entire past. Its negative is
integrable with mean $h_{\mathcal E}$ per letter. Apply the
ergodic theorem, subtracting two initial sums for the moving
interval. All three lengths are comparable to $n$.

For the upper bound take the probability $S$ obtained by
predicting the first $L$ letters uniformly and the rest from
$e$ and only the preceding $L$ letters, using the true
conditional kernels. Define kernels arbitrarily on null
histories. Given $e$, the event
$Q_e(\omega_I)<e^{-\gamma n}S(\omega_I)$ has probability at most
$e^{-\gamma n}$. The ergodic theorem now gives the upper bound
$H(\omega_1\mid\mathcal E,\omega_{1-L:0})$ after $\gamma\downarrow0$.
Let $L\to\infty$, using conditional expectation convergence and
boundedness of the entropy of a row. This proves
\eqref{source:eq:conditionalword}. Apply the same argument with
ordinary ergodic averages to $\log p_{\omega_i}$. The typicality
and ratio conclusions follow. The two boundary tests still
follow by counting.

For the finite information assertion let $R_{j,e}$ be the model
just constructed. By the exact identity in \eqref{source:eq:kl}
and stationarity of the \emph{joint} law,
\[
 \E_e D_{\rm KL}((Q_e)_{1:N}\Vert R_{j,e})
                  \le J_{\mathcal E}(N)-J_{\mathcal E}(\ell).
\]
Thus the conditional divergences are summable for almost every
$e$ by bounded overlap. Choose $e$ after these tests and the
almost sure typicality test, using countably many values of
$\xi$ tending to zero. None of these choices involves the map.
Now for each map separately choose the grid shift and apply
\eqref{source:eq:sample} or \eqref{source:eq:absbound} with $Q_e$.
This proves the simultaneous claim about the laws. It makes no
common choice of typical points for different maps.
For continuity, use Proposition~\ref{source:prop:continuity} with
$J(\infty)-J(\ell_a)$ replaced by the tail sum of the divergences
for this $e$, and with $Q_e$ in the union bound. Both tails tend
to zero for the chosen environment. For the marginal integrate
the variation bound, truncated at two. For dimension use
$d(Q\Vert p)\le d_{\mathcal E}$. Integrating the conditional
laws preserves absolute continuity.
\end{proof}

\begin{ex}\label{source:ex:phase}
Take a uniform phase $s\in\R/\Z$ and the environment
$s+j\theta$ at site $j$, with $\theta$ irrational. Given $s$
use independent letters with two probabilities changed from
$p_a,p_b$ to
\[
            p_a+\delta\cos(2\pi(s+j\theta)),\qquad
            p_b-\delta\cos(2\pi(s+j\theta))
\]
for small $\delta>0$. This is a factor of the product of an
irrational rotation and an independent shift and is ergodic.
Here $d_{\mathcal E}=O(\delta^2)$ by Taylor expansion and
$J_{\mathcal E}(t)=0$. But $J(\infty)=\infty$. Indeed on
either side of the origin the averages of
\[
          (\ind_{\{\omega_j=a\}}-p_a)\exp(-2\pi\mathrm i\,j\theta)
\]
over the first $n$ sites on that side tend to
$\delta\exp(2\pi\mathrm i\,s)/2$. The conditional means give
this limit by geometric summation. The independent centred
terms have variance of the average $O(1/n)$, so use square
indices and boundedness between them. Each half therefore
knows the same uniform phase. Every partition into $k$ equal
arcs gives shared information $\log k$. Equivalently, predict
its index from the two length-$t$ averages and let $t\to\infty$.
The two predictions converge almost surely to that index, so
their mutual information tends to $\log k$.
\end{ex}

\section{Why an integrability gain can fail}\label{source:sec:sharp}

The independent law has a Sobolev density. Even very small amounts
of dependence measured as above need not preserve a specified
improvement over $L^1$.

\begin{prop}\label{source:prop:sharp}
Let $\Phi:[0,\infty)\to[0,\infty)$ be convex with $\Phi(0)=0$
and $\Phi(t)/t\to\infty$. For any $\gamma>0$ there is a stationary
ergodic source $Q$ with
\[
             d(Q\Vert p)+J(\infty)<\gamma
\]
such that the laws of all rank-$r$ orthogonal projections are
absolutely continuous and every one of their densities $g$
satisfies $\int\Phi(g)=\infty$. The divergence holds for every
locally Lipschitz observation into a positive-dimensional
Euclidean space whenever its law has a density. In particular
one can have absolute continuity at all distance centres but
no $L\log L$ density at any centre.
\end{prop}
\begin{proof}
Fix a letter $a$. Use a stationary Markov chain on the
nonnegative integers with probabilities $\pi_0=1-\varepsilon$,
$\pi_i=\varepsilon 2^{-i}$ for $i\ge1$, $0<\varepsilon<1/2$.
At state zero emit independent letters of law $p$. At all
other states emit $a$. Choose increasing integers $n_i$ as
large as necessary. From $i\ge1$ move to zero with probability
$1/(2n_i)$ and otherwise stay put. From zero move to $i\ge1$
with probability $\pi_i/(2n_i\pi_0)$ and assign the remainder
to staying at zero. Detailed balance gives stationarity and
the chain is irreducible and aperiodic. The letters form a
stationary ergodic source.

The hidden state at the cut separates the two sides. By data
processing $J(\infty)\le H(\pi)$. Conditioning on the state path
and using convexity of relative entropy gives
$d(Q\Vert p)\le\varepsilon\log(1/p_a)$. Both bounds tend to
zero independently of the $n_i$. Choose $\varepsilon$ for the
desired sum and for the common threshold in
Theorem~\ref{source:th:main}, including rank one for the distance
assertion. On the other hand
\[
     Q(a^{n_i})\ge \pi_i(1-1/(2n_i))^{n_i-1}\ge\pi_i/2 .
\]
The corresponding point set has diameter at most
$\lambda^{n_i}\operatorname{diam}K$. For each fixed observation
as in the proposition its image fits for large $i$ in a ball
of volume at most $C_f\lambda^{n_i}$, using local Lipschitz
continuity at the fixed point of $S_a$.

Choose $n_i$ so that
$\pi_i\lambda^{-n_i/2}\ge i$ and
$\Phi(\lambda^{-n_i/2})/\lambda^{-n_i/2}\ge 2i/\pi_i$.
For any fixed $f$ the average density on that ball is at least
$\lambda^{-n_i/2}$ eventually. Jensen's inequality and
monotonicity of $\Phi(t)/t$ give an integral at least $i$ there.
This proves the divergence. Take $\Phi(t)=t\log(1+t)$ for
the last assertion.
\end{proof}

The source is chosen after $\Phi$. No one integrable density can
fail every superlinear test, since one can choose a sufficiently
slowly growing test from its own tails.

\addtocontents{toc}{\protect\newpage}
\division{extensions}{Examples, attractors and returns}{Examples, attractors and returns}
We first see how small the dimension of the directions
can be. We then give a criterion for positive length using
only the covering numbers of the attractor. The last two
sections concern a sequence of intermediate observations and
the effect of a return time on the matrix law.

\section{A two-map example with a small direction measure}\label{proj:sec:example}

Take the matrices and scalar
\[
 B_0=\begin{pmatrix}1&0\\0&1/3\end{pmatrix},
 \qquad B_1=\begin{pmatrix}1&1/24\\2/3&1/3\end{pmatrix},
 \qquad a=\frac7{12}.
\]
Use the two maps
\[
 S_0 x=a B_0^{\mathsf T}x,\qquad
 S_1 x=a B_1^{\mathsf T}x+(0,1/2)^{\mathsf T},
 \qquad (p_0,p_1)=(3/4,1/4).
\]
The images of $[0,1]^2$ are contained in the unit square
with disjoint second-coordinate ranges. Indeed the first
coordinate under $S_1$ is at most $5a/3=35/36$, and
the vertical ranges are $[0,a/3]$ and $[1/2,1/2+3a/8]$.
Both maps are strict contractions since
$\|B_0\|=1$ and $\|B_1\|^2\le299/192<16/9$
by the sum of squares of the entries.

\subsection{Dimensions}

On slopes $x\in[0,1]$ the transposed linear parts act by
\[
                   x/3,\qquad \frac{2/3+x/3}{1+x/24}.
\]
The derivatives are at most $1/3$ and the two image
intervals are disjoint. The first matrix is proximal
and its finite invariant projective sets lie on the
two axes. Neither axis is taken by the second matrix
to an axis. The group conditions are satisfied.
The same irreducibility holds in the primal action by
taking annihilators. The normalized group is noncompact
by the powers of the first element.

Let $H=\log4-\tfrac34\log3$. The direction law on
the given slope interval has cylinders of diameter
at most $3^{-n}$, with typical probability
$e^{-nH+o(n)}$. Hence $\hd\nu\le H/\log3<2/3$.
For the affine products,
\[
        \log(12/7)-\tfrac14\log(4/3)\le c_1\le\log(12/7).
\]
The first inequality uses the word norm bound with
the frequency of letter 1. For the second, apply any
product of the unscaled $B_i^{\mathsf T}$ to the
first unit vector. Its first coordinate never
decreases, by nonnegativity and the top left entries.
In particular $H>c_1$. By the planar dimension theorem
of B\'ar\'any, Hochman and Rapaport
\cite[Theorem~1.2]{BHR}, applicable by the separation
and group checks above,
\[
            1<D=1+\frac{H-c_1}{c_2}\le\frac{H}{c_1}<\frac43,
          \qquad D+\hd\nu<2 .
\]
The logarithmic comparisons can be checked without
rounding using $4^{12}<3^{17}$, $7^4>3^7$ and
$7^{16}<3^{29}$.

\subsection{Energy}

In fact the $1$-energy of the point law is infinite.
Use two independent addresses and sum over the disjoint
events of sharing a specified prefix of length $k$.
For a word $v$ the two points are then at distance
at most $\sqrt2\prod_{j=1}^k a\|B_{v_j}\|$.
Consequently the energy is at least
\[
    2^{-1/2}
     \left(\frac{(3/4)^2}{a}+\frac{(1/4)^2}{2a}\right)^k
       =2^{-1/2}\left(\frac{57}{56}\right)^k .
\]
Let $k$ tend to infinity. Thus all energies of orders
at least one are infinite. Neither the hypotheses of
\cite[Theorem~1.3]{ARW} nor their proposed condition
(1.14) hold. Even using the Hausdorff dimension of the
direction law in place of the uniform exponent would
not cover this example. Yet Theorem~\ref{proj:thm:plane}
gives positive fractional Sobolev regularity for all
its line projections and all its distance laws.

\section{A packing criterion for attractors}\label{proj:sec:sets}

In this section there is no prescribed probability
on the attractor. We keep the linear Zariski density
assumption and allow arbitrary overlaps. Write $N(h)$
for the largest cardinality of an $h$-separated subset
of $K$, and $B=\limsup_{h\downarrow0}\log N(h)/|\log h|$.
Recall $\lambda,\lambda_-$ from Section~\ref{proj:sec:angles}.

\begin{thm}\label{proj:thm:set}
The following assertions hold.
\begin{enumerate}[label=(\roman*)]
\item If $\hd K\le1$, then $B=\hd K$ and
$N(h)\le C h^{-B}$ for $0<h<1$.
\item If $B>1$, then $K$ supports a self-affine
probability with Zariski dense linear semigroup,
strong separation and dimension greater than one.
In particular all line projections and all pinned
distance sets of $K$ have length bounded below by
a common positive constant. This applies also to
every centre outside $K$.
\item For every real analytic scalar $f$ with nonconstant
germ at each point of $K$,
\[
                \hd f(K)=\min(1,B).
\]
If $B>1$ the image has positive length.
\end{enumerate}
\end{thm}

The comparison with \cite[Theorem~1.2 and
Corollary~1.6]{BKK} concerns the threshold at one.
Their result on line projection dimension holds
under weaker matrix hypotheses. Here we need to
cross the threshold strictly when $B>1$, and we
also obtain a packing bound at the endpoint.
We give a quantitative form. For a nonsingleton $K$
let $D_{\rm sep}$ be the supremum of the dimensions of
Bernoulli measures on finite word subsystems with
Zariski dense matrices and strong separation on
their own attractors. We will show, with
$\Gamma=\log\lambda_-/\log\lambda\ge1$, that
\begin{equation}\label{proj:eq:packing}
 D_{\rm sep}\le\hd K\le B,\qquad
 N(h)\le C h^{-\min(D_{\rm sep},1)-\Gamma\max(D_{\rm sep}-1,0)} .
\end{equation}
In particular $D_{\rm sep}\ge 1+(B-1)/\Gamma$ when $B>1$.
The same estimates apply with any $\Gamma\ge1$
such that $\sigma_d(G_v)\ge c\|G_v\|^\Gamma$
uniformly in words $v$.

\subsection{Keeping the matrix group after selection}

For $0\le u\le d$, put $j=\lfloor u\rfloor$ and
\[
  \Phi_u(G)=\|\wedge^j G\|^{1-u+j}
                \|\wedge^{j+1}G\|^{u-j}
\]
with the second factor omitted at integers. The
zeroth power has norm one. Thus $\Phi_u$ is the
product of the first $j$ singular values times the
fractional power of the next.

\begin{lem}\label{proj:lem:markers}
If $K$ is not a singleton, there is a fixed finite
collection $\mathcal C$ of words whose copies of $K$
are pairwise disjoint, with the following properties.
\begin{enumerate}[label=(\roman*)]
\item For every fixed word $v$ the matrices
$G_vG_c$, $c\in\mathcal C$, generate a Zariski
dense semigroup.
\item There is $b>0$ such that for every $G,H\in\GL_d(\R)$
and every $0\le u\le d$,
\[
       \max_{c\in\mathcal C}\Phi_u(G G_c H)
                            \ge b\Phi_u(G)\Phi_u(H).
\]
\end{enumerate}
\end{lem}

\begin{proof}
We can reserve any prescribed finite number of
pairwise disjoint copies of $K$ as initial words.
Indeed two distinct points give two disjoint small
cylinders by following their addresses. Iteration
gives arbitrarily many. Write $w,z$ for two fixed
words with disjoint images of $K$.

First reserve initial words $t_i$, $0\le i\le M$.
Include $t_0 w,t_0 z$ and $t_i w,t_i z i$ for
each letter $1\le i\le M$. The group generated
after any common prefix contains $G_w^{-1}G_z$ and
$G_w^{-1}G_z A_i$, by taking quotients. It contains
every $A_i$. This proves (i), using again the group
property of the Zariski closure.

For (ii) consider the vector space of polynomials in
matrix entries of degree at most $2d$. Use as many
additional reserved prefixes as its dimension, and
extend each by one word so that evaluation at the
resulting matrices is a basis of the dual space.
This is possible successively, since after any
prescribed prefix the available matrices are still
Zariski dense. All copies remain disjoint.
For $1\le k\le d$ let $U_k,V_k$ be orthonormal
$k$-column frames of the first $k$ right singular
directions of $G$ and left singular directions of
$H$, respectively. One has
\[
 \|\wedge^k(G G_c H)\|\ge \|\wedge^k G\|\,
      \|\wedge^k H\|\,|\det(U_k^{\mathsf T}G_c V_k)|.
\]
This follows by evaluating between the corresponding
input and output unit exterior vectors. Take the
product of the determinant polynomials for $j,j+1$
as needed, with determinant one for $k=0$.
It is a nonzero polynomial of degree at most $2d$,
since each factor is nonzero as a polynomial.
It is therefore nonzero at some selected matrix.
Compactness of the frames and finiteness of the
degrees give a uniform positive lower bound on the
maximum absolute value. Each determinant is at most
one in modulus. Both required determinants at that
matrix are thus bounded away from zero. Interpolating
gives (ii).
\end{proof}

\subsection{Disjoint singular value sums}

We show that for any finite family $\mathcal J$
with disjoint copies $S_vK$, one has
\begin{equation}\label{proj:eq:sumphi}
             \sum_{v\in\mathcal J}\Phi_{D_{\rm sep}}(G_v)\le C
\end{equation}
with $C$ independent of the family. Consider the
alphabet of words $vc$, $v\in\mathcal J$, $c\in\mathcal C$.
Its maps have pairwise disjoint images of $K$.
For nonempty $\mathcal J$ they have Zariski dense
linear semigroup by Lemma~\ref{proj:lem:markers}(i).
This also shows that the class defining $D_{\rm sep}$ is
nonempty. The affinity dimension of this alphabet
is strictly between zero and $d$. To see strictness
at $d$, take a sufficiently small open neighbourhood
$K_\epsilon$ of points of distance less than
$\epsilon$ from $K$. Its images are disjoint and
contained in $K_{\lambda\epsilon}$, whose volume
is strictly smaller. Hence the sum of the absolute
determinants is strictly less than one.

Recall that the affinity dimension here is the zero
of the pressure, the limit of $n^{-1}\log$ of the sum
of $\Phi_u$ over $n$-fold products of this alphabet.
The limit follows from submultiplicativity. Continuity
and strict decrease follow by bounding singular values
between the $n$th powers of a positive lower and a
strictly contracting upper bound for this finite
alphabet. Its affinity dimension is at most $D_{\rm sep}$.
Indeed \cite[Theorem~1.4]{MS} gives uniform word
subsystems with Lyapunov dimensions approaching that
value, strong separation and the same Zariski closure.
Here irreducibility gives complete reducibility and
$\GL_d$ is Zariski connected, as a principal open
set in matrix space. The Lyapunov dimensions equal
the dimensions of the measures by
\cite[Theorem~1.2]{LPZ}. Alternatively use
\eqref{proj:eq:affcost}, \eqref{proj:eq:saturate} and the fact
that the point determines the first letter by
separation, so that $I_d$ equals the letter entropy.

For each ordered list $v_1,\ldots,v_n$ from $\mathcal J$
choose the intervening words $c_1,\ldots,c_{n-1}$
successively by Lemma~\ref{proj:lem:markers}(ii), using the
accumulated product on the left. A final fixed $c_n$
costs a factor bounded below uniformly in $u$ by
$\sigma_d(G_{c_n})^d$. Thus the sum at level $n$ is
bounded below by
\[
       \sigma_d(G_{c_n})^d\, b^{n-1}
                 \left(\sum_{v\in\mathcal J}\Phi_u(G_v)\right)^n .
\]
The lists give distinct strings in the new alphabet.
At $u=D_{\rm sep}$ the pressure is nonpositive. Taking
$n$th roots proves \eqref{proj:eq:sumphi}.

\begin{proof}[Proof of \eqref{proj:eq:packing} and Theorem~\ref{proj:thm:set}]
For each point of an $h$-separated set choose its
first address prefix with $\|G_v\|\le h/(3+3\diam K)$.
The resulting copies have diameter less than $h/3$
and are disjoint. Their norms are bounded below by
a fixed multiple of $h$, by minimality and the smallest
singular value of the last letter. Also
$\sigma_d(G_v)\ge\lambda_-^{|v|}\ge\|G_v\|^\Gamma$
for the indicated $\Gamma$. Hence every summand of
\eqref{proj:eq:sumphi} is bounded below by a constant times
$h^{\min(D_{\rm sep},1)+\Gamma\max(D_{\rm sep}-1,0)}$.
This proves \eqref{proj:eq:packing}, since all word
subsystems are supported on $K$.

If $D_{\rm sep}\le1$ we get equality of $D_{\rm sep},\hd K,B$,
with the stated packing bound. If $B>1$, choose a
subsystem measure of dimension greater than one and
apply Theorem~\ref{proj:thm:image} and the distance argument
of Section~\ref{proj:sec:variation}. For (iii) take a sequence
of subsystem dimensions tending to $D_{\rm sep}$ and use
Theorem~\ref{proj:thm:image}(i), with the local Lipschitz
upper bound on $K$. The singleton case is immediate.
\end{proof}

\section{Dimensions in intermediate quotients}\label{proj:sec:nested}

We now give extensions that also explain the role
of the two directions of conditioning in the proof.
The first works for an arbitrary stationary ergodic
source, including a nonatomic alphabet. The second
will allow an infinite distribution of affine maps,
as occurs on taking first returns.

Return to the notation and assumptions of
Section~\ref{proj:sec:line}. Adjoin the index $1$ to
$\mathcal J$, setting $I_1=0$. Indeed $Y_1(n)$ is
known given the past. Write $i^-$ for the preceding
index.

\begin{thm}\label{proj:thm:nested}
For all indices $1\le k<q\le l$ in this enlarged
list, the conditional law of $Y_q(0)$ given
$(\cH_0,Y_k(0))$ is almost surely exact dimensional
of dimension
\begin{equation}\label{proj:eq:nested}
                    \sum_{k<i\le q}
                         \frac{I_i-I_{i^-}}{a_i}
\end{equation}
where the sum is over the list. In particular,
for a stationary ergodic affine series with negative
top linear exponent and finite first logarithmic
moment of the matrices, their inverses and translations,
this gives the projected and conditional dimensions
in the affine information formula. There is no letter
entropy assumption.
\end{thm}

\begin{proof}
Let $\cF_n=\cH_n\vee\sigma(Y_k(n))$. By quotient
equivariance, $\cF_n$ is also $\cH_n\vee\sigma(Y_k(0))$
for $n\ge0$. It is an increasing stationary filtration.
The information of letter $n+1$ in $Y_i(n)$ given
$\cF_n$ is $I_i-I_k$, for $i>k$, by the chain rule
and nesting. All these informations are finite by
Theorem~\ref{proj:thm:conditional}. We give the changes in
the two comparisons to justify the use of this formula
at the sample.

The observed line at time zero is now $Y_q(0)$.
Use $T_n=P_q(0)G_n$ in place of $G_n$ in the
decoding. The kernel is $B_q(n)$ and the nonzero
singular values have exponents $\lambda_1,\ldots,\lambda_q$.
For the latter assertion the upper bounds follow
by projection. For the lower bounds the fast Oseledets sum through $q$ is mapped
to that sum at zero, and the projection $P_q(0)$
has a fixed positive minimum stretch on the latter.
The least stretch of $G_n$ on the fast sum through
$i\le q$ at time $n$ has exponent $\lambda_i$, by
applying the inverse theorem at zero. Use the min--max
principle. Also $\|T_n z_n\|=\|P_q(0)z_0\|\|G_n z_n\|$
for unit representatives, and the constant is positive.
For $i<q$ the leading right $i$-projection approaches
$P_i(n)$ exponentially, since the restriction to
$B_i(n)$ has norm bounded by that of $G_n$ there.
At $i=q$ the right projection is $P_q(n)$.

Use the bands for $k<i\le q$, with zero left endpoint
for $i=q$. In Section~\ref{proj:sec:predict} condition
the tests on $\cF_n$ and use the pseudoinverse of
$T_n$, after which the leading right $i$-projection
costs at most $1/\sigma_i(T_n)$ in operator norm.
The representatives of proposed lines can be taken
in ambient space. On the true line the pseudoinverse
recovers $P_q(n)z_n$ up to normalization and projecting
further loses nothing in the first $i$ coordinates.
Thus \eqref{proj:eq:decode} holds with the corresponding
singular values of $T_n$. The same argument gives
the lower bound by summing band lengths times $I_i-I_k$.

For Section~\ref{proj:sec:upper} the comparison label
at time $n$ is the cell of $[T_n P_i(n)z_n]$.
Use the fixed nonzero factor in the norm of
$T_n z_n$ and the slow bound for $G_n$ as before. The density
on an interval is now computed relative to $\cF_n$.
Its log is the sum of the one-letter log density
differences for $i$ and $k$, since both observations
are transported exactly with known intervening letters.
For the first band the comparison is exact. At the
last endpoint $N=\lceil(1+\eps)T/a_{k^+}\rceil$ use
$[T_N P_k(N)z_N]$, which is $\cF_N$-measurable and
has relative error at most $\exp(-(1+\eps)T+o(T))$.
Use an arbitrary value on undefined lines, which do
not occur eventually along typical paths. This closes
the upper comparison including the final endpoint.
Summation by parts gives \eqref{proj:eq:nested}.

For the affine assertion the homogeneous products
have the same exponents and past spaces as in
Section~\ref{proj:sec:conclude}, using only the stated
logarithmic moment and the negative top linear
exponent. In the projected affine chart, projective
distance and Euclidean distance are locally equivalent.
The coordinate projection onto a smaller quotient
is known, so the conditional dimension also gives
the dimension in the extra coordinates alone.
\end{proof}

\section{Random affine maps and returns}\label{proj:sec:borel}

We give a version in which neither the cardinality of
the alphabet nor a uniform contraction constant is
specified. It is useful even for finite systems, since
a first return to a Markov state may have arbitrary
length.

\begin{thm}\label{proj:thm:borel}
In the iid case of Theorem~\ref{proj:thm:main}(i)
take $d\ge2$ and assume
the semigroup generated by the linear support is
Zariski dense. For $1\le r<d$ and any polynomial
$f$ into $\R^r$ of generic rank $r$, the image has
exact dimension $\min(D,r)$ and satisfies
\eqref{proj:eq:mass} and \eqref{proj:eq:right}. If $D>r$
it has a $W^{s,t}$ density with $s>0$, $t>1$.
The conclusions apply also to the distance to any
point for $r=1$. The bounds are uniform for polynomial
families as in Theorem~\ref{proj:thm:image} and, separately,
for all distance centres.

When the support of the stationary point is compact
the conclusions hold for all the observations of
Theorem~\ref{proj:thm:image}. The densities in the strict
range depend analytically on small bounded changes
of the step probabilities, in the sense of multiplying
the step law by $1+u$ with $u$ small in $L^\infty$
of mean zero. This analytic assertion applies to the
polynomial and distance conclusions also for unbounded
support.
\end{thm}

\begin{proof}
We detail the modifications to the estimates, in
particular at points where using an entire original
cylinder in a bounded region would be invalid.

\smallskip\noindent\hl{Moments and angles.}
Write $c_1>0$ for the negative of the top exponent.
For some $a\in(0,1)$ and $C,c>0$ we have
\begin{equation}\label{proj:eq:decaymoment}
    \E\|G_n\|^a\le C e^{-cn},\qquad
    \sup_n\E |b_{\omega|n}|^a+\E|X|^a<\infty .
\end{equation}
Indeed some fixed product has negative expected log
norm, and hence moment of order $a$ strictly below
one for small $a$, by the positive power moment
on matrices and inverses. Split into independent
blocks and sum the translation series using independence
from the preceding product and subadditivity of
the power $a$.

The case $D=0$ in the dimension conclusions follows
by local Lipschitz continuity and triviality of the
large-mass estimate. Otherwise all group arguments
in Section~\ref{proj:sec:angles} apply to words in the
support. Images of support points under support
maps are support points by continuity and stationarity.
For positive determinant returns the support contains
all first return products of support matrices by
openness of each sign condition. These returns have
a positive power moment by the cycle argument of
Section~\ref{proj:sec:products}. For Lemma~\ref{proj:lem:poly}
the norm of the displayed representative is now
at least one, which suffices since we are estimating
small absolute values by small values after division
by the norm. Its linear quotient is nonzero at every
sample. Thus the polynomial angle bound is unchanged.

With compact support in Proposition~\ref{proj:prop:angle}
use the word bounds
\[
     \|G_k\|\le e^{-c_1 k/2},\qquad
     \sigma_d(G_k)\ge e^{-2c_d k}
\]
outside exponentially small probability. In the Taylor
estimate use $e^{-c_1/2}$ and $e^{-2c_d}$ in place of
$\lambda$ and $\lambda_-$, respectively. At every
retained word, $b_v$ is within $C\|G_v\|$ of the
support since $S_v K\subset K$. The choice of $k$
proportional to $|\log h|$ makes the word exception
a power of $h$. This proves the same angle estimate.

\smallskip\noindent\hl{Information and the prescribed plane.}
Theorem~\ref{proj:thm:nested} applied to the homogeneous
representation gives all the assertions preceding
\eqref{proj:eq:saturate} for the iid step law, with mutual
information in place of finite entropy differences.
Here the past supplies the row flag, and knowing that
flag alone gives exactly the same joint distribution
of the future and its observations.

In Proposition~\ref{proj:prop:uniformmass} the bounded
log tests can be taken Lipschitz on the entire vector
space by truncating the compact approximation in
Section~\ref{proj:sec:predict}. To obtain finite-window
concentration for $X_n$, use Lemma~\ref{proj:lem:memory}
on the homogeneous matrices. The projective point is
$[1:X_n]$. First choose a large fixed ball so that
the probability of its complement is arbitrarily
small, by \eqref{proj:eq:decaymoment}. Use the continuous
cutoff in the affine chart which is one on this ball
and zero outside its double, extended by zero at
infinity. Apply the window argument to this cutoff
and to its product with the bounded log test. Both
are Lipschitz in the projective line variable uniformly
in the letter and the row projection. The lost proportion
is controlled by the empirical mean of one minus
the cutoff, with exponentially small deviation.
Together with the right-space windows of the linear
walk this proves the required score estimate.

For $\eta T\le n\le C T$ discard events where
$|X|,|b_{\omega|n}|$ or $|X_n|$ exceeds $e^{\delta n}$
with $\delta>0$ arbitrarily small. This costs
exponentially little by \eqref{proj:eq:decaymoment}.
Use the preceding product bounds and the exponential
left-space approximation. In the polynomial case all
derivative bounds on the relevant segments now cost
at most $C e^{C\delta n}$. Thus the lower bound on
the minimum stretch follows as before by applying
the polynomial angle bound at $X$, taking $\delta$
small relative to $\gamma$. In decoding, use a
countable dense list in the ball of radius
$2e^{\delta n}$, choosing the first point whose
output is within twice the cell diameter of the
centre, with a default for failure. For compact
support use a dense list in the support. These are
measurable choices and succeed at the true cell on
the retained events. The short-axis error acquires
at most a factor $C e^{C\delta n}$, absorbed by choosing
$\delta$ small relative to the strict exponents in
that proof. Grids may be countable. This gives the
uniform mass estimate at $a_r$.

\smallskip\noindent\hl{Two resolutions with a Borel prefix.}
For a prefix $v$ write $\mathrm d\pi_k(v)$ for its
law. In Lemma~\ref{proj:lem:prefix} read the likelihood
ratio for a cell $Q$ as
$p_E(Q\mid v)/p_E(Q)$, the density of the posterior
prefix with respect to $\pi_k$. Formula~\eqref{proj:eq:data}
already allows such prefixes and the sum over failing
words in the lower bound is integration against
$\pi_k$. The minimum singular value bound now holds
with $e^{-2c_d k}$ except on a set of exponentially
small probability. Require $2c_d\ell<\min(u_1,u_2)$.
No projection to a bounded ball is needed for the
globally Lipschitz tests.

In Sections~\ref{proj:sec:energy} and~\ref{proj:sec:dim} sums
over the label $(v,Q)$ become integrals in $v$ and
sums in $Q$, with $M_i=p_E(Q\mid v)$ and $m_i$ its
retained counterpart at fixed $v$. Similarly use
the conditional finite measures of the pieces.
All masses and Fourier transforms are measurable by
kernel integration. The pair expansion uses two copies
of this index measure. Fubini is valid by the finite
frequency volume and total mass one, and the same
Cauchy--Schwarz inequalities apply, including to
$\sqrt{m_iM_i}$. Here the integrated majorant is one,
even when there are no individual positive-probability
prefixes.

Choose $B_0 c_1/2>d+6$ and $2c_d B_0\tau<1-\tau$.
Restrict the points and the tails at the finitely
many cuts in use to norm at most $R^\epsilon$.
This costs a power by \eqref{proj:eq:decaymoment}. At the
freezing cut $k$ require also $\|G_k\|\le e^{-c_1 k/2}$.
Then $|V(X)-V(b_v)|\le R^{-(d+5)\tau}$ for sufficiently
small $\epsilon$. The additional $R^\epsilon$ in the
shear error and displacement is absorbed in the
$R^{O(\epsilon)}$ factors of the proof, by increasing
the fixed neighbourhood exponent $C_1$ there.

No support bound is needed in the small-volume covering
in Section~\ref{proj:sec:dim}, since we only count cells
above a probability threshold. For the entropy limit,
the probability of sampled cell information larger
than $u$ at mesh $2^{-n}$ is at most
\[
        C e^{-a u/(2r)}+C 2^{nr} e^{-u/2}.
\]
Indeed truncate $|X|$ at $e^{u/(2r)}$ and count cells
meeting the resulting ball. This gives uniform
integrability after division by $n$, uniformly in
orthonormal projections and grid shifts. The
saturation argument therefore proves \eqref{proj:eq:saturate}
for these step laws as well.

\smallskip\noindent\hl{The power estimates.}
For Lemma~\ref{proj:lem:relative} let $M_{v,Q}$ at fixed
$v$ now be the tail probability of the cell
\emph{and} the restriction $|X_k|\le R^\epsilon$.
Thus there is no $p_v$ factor. Except for a power
exception in $v$ require also $\|G_v\|\le1$. The
ellipsoid cell count now costs an additional factor
$O(R^{r\epsilon})$, so \eqref{proj:eq:coarselower} holds
with $p_v$ omitted after the stated deletions. The
fine estimate uses the full tail mass estimate and
the same covering by $\delta$-balls as before.
Consequently \eqref{proj:eq:twoscale} holds with these
truncated majorants. In Lemma~\ref{proj:lem:transverse}
use the same convention at its own cut. All these
truncated pairs meeting the retained box now lie
in the enlarged ball since the short component is
bounded by $C R^\epsilon\sigma_{r+1}(G_v)$.
Their integrated mass is bounded by the unrestricted
mass of that ball. This explains why truncation in
the coarse lower estimate was necessary. At the
frequency cut the majorants sum over each cube to
at most its original probability. Intersect the few
tail restrictions, as in Section~\ref{proj:sec:rect}.
In the $L^2$ to $L^1$ estimate use the ball of radius
$2R^\epsilon$ for the retained points, costing
$O(R^{r\epsilon/2})$ after Cauchy--Schwarz, and use
the kernel tails outside. Choose $\epsilon$ after
the strictly positive savings. This proves
\eqref{proj:eq:high}.

In the product class $\cP$ allow any finite product
of measurable complex letter factors of modulus at
most one. Formula~\eqref{proj:eq:productclass} is an
integral with a common tail. In Lemma~\ref{proj:lem:low}
use the graph comparison first on $|x|\le R^\epsilon$,
losing at most that factor in the displacement.
Both the true and the graph convolutions on the
remaining tails cost a power by
\eqref{proj:eq:decaymoment}. Thus the graph estimate can
use the entire projected tail law in the induction.
Proposition~\ref{proj:prop:average} follows unchanged.

In Section~\ref{proj:sec:transfer} require
$\|G_v\|\le e^{-c_1 k/2}$ and in addition
$|b_v|\le e^{\delta T}$ for a small $\delta>0$.
For polynomials the derivative bounds near $b_v$
cost $C e^{C\delta T}$ and
\eqref{proj:eq:gooddf} follows by the same comparison as
in decoding. Restrict $|x|\le e^{\delta T}$ when
moving points by \eqref{proj:eq:oblique}, at total tail
cost $O(e^{-a\delta T})$. We give details of the
cutoff in the smoothing step. Restore the whole
tail before using \eqref{proj:eq:avg}, and multiply the
smoothed $g_u$ by a smooth cutoff equal to one on
the ball of radius $3 e^{\delta T}$ and zero outside
the ball of radius $4 e^{\delta T}$, with derivative
bounded by $C e^{-\delta T}$. This changes the $L^1$
norm by at most $C e^{-a\delta T}$ in difference,
since $\|Q\|\le2$ and $|\rho|\le\mu$.
The first gradient bound in the proof holds with
a changed constant. On the enlarged chart the
derivative perturbation is at most
$C e^{C\delta T-c_1 k/2}$ and the bound for the log
Jacobian derivative is at most $C e^{\gamma T+C\delta T}$.
All errors still decay exponentially by taking
$\delta$ small after $\eta,\gamma$. With compact
support one uses the original bounded chart and
the retained norm bound. This proves the induction
and \eqref{proj:eq:transfer}, with the prefix average
now an integral.

\smallskip\noindent\hl{Densities.}
The first $Bn$ factors in Section~\ref{proj:sec:variation}
are now bounded densities of integral one relative
to the step law, with $J_{Bn}$ the product of their
essential supremum norms. For the truncation change
couple two reference points $X,X'$ agreeing on the
first $Bn$ letters, multiplying by all the required
weights on the common prefix and by the extra ones
on just one tail. The $L^1$ cost is bounded by
$J_{B(n+1)}$ times the unweighted expectation
\[
        \E\min(2,C e^n |f(X)-f(X')|)\le C' e^{a'n-c'Bn}
\]
for some $0<a'\le1$ and $c'>0$. Indeed a small
positive moment of the difference in space decays
exponentially in $Bn$ by \eqref{proj:eq:decaymoment} and
independence of the remaining tails. For polynomials
use the mean value bound with polynomial growth and
Cauchy--Schwarz with $a'$ small enough. On compact
support, for nearby points use the derivative bound
on a common neighbourhood. For points a fixed distance
apart use the bound 2, so that arbitrary constant
offsets on different components do not matter.
Increase $B$ if necessary. This proves \eqref{proj:eq:incL}.
In Lemma~\ref{proj:lem:upgrade} the only use of the support
volume is to bound the gradient in $L^t$. Here one
has the additional bound $\|\nabla g_n\|_1\le
C e^n J_{Bn}$ directly from the kernel. Interpolate
with \eqref{proj:eq:incC} instead. Each approximation is a
continuous polynomial on the indicated Banach space
by multilinear integration. Normal convergence now
gives the analytic conclusion. For real perturbations
the truncations still converge weakly to the desired
image. The block moment strictly below one persists
in a small neighbourhood, and the moments of the two
tail laws are uniformly bounded. If $K$ is the original
compact support, the maps in the step support send
$K$ into $K$. Iteration starting in $K$ therefore
puts the perturbed stationary law on the same set.

\smallskip\noindent\hl{Distances.}
For a distance ball of radius $h$ at $X$ the normalized
quadratic in Section~\ref{proj:sec:variation} varies by at
most $C(1+|X|)h$. Discard $|X|>h^{-\epsilon}$
and take $\epsilon$ sufficiently small. This proves
the dimension and mass assertions. For the Sobolev
and analytic assertions, apply $J_y$ of that section
to the normalized quadratic approximations, with a
smooth output cutoff at $|u|\le 2e^n$, equal to one
at $|u|\le e^n$. Before cutoff the $L^1$ differences
are controlled by contraction. The extra error is
at most $C J_{Bn}e^{-c n}$ by
\eqref{proj:eq:decaymoment}. Indeed for $u>-R$ and
$|u|>e^n$, $|u(u+2R)|/A$ is at least $c e^n$
uniformly in the centre, and the normalized quadratic
of $X$ is bounded by $C(1+|X|^2)$. On the cutoff
interval the Lipschitz norm grows at most exponentially,
uniformly in the centre. This also bounds gradient
integrals exponentially, including the length of the
interval. The preceding interpolation again applies.
\end{proof}

\subsection{Markov sources}

For the chain of Theorem~\ref{proj:thm:main} call a loop
product at a state the product along any allowed finite
return path, using any map in the support of each
edge law. The path need not be a first return.

\begin{cor}\label{proj:cor:markov}
In the finite-state version of Theorem~\ref{proj:thm:main}(i),
suppose the linear loop products at some state generate
a Zariski dense semigroup. Then the dimension, mass
and density assertions of Theorem~\ref{proj:thm:borel} hold
also for every starting state and every initial row.
In the strict range the densities depend locally
real analytically on the positive transition probabilities
with the directed graph fixed and on the initial row,
with the edge laws held fixed.
\end{cor}

\begin{proof}
At a second state use a path from it to the given
one, any loop there, and a path back. Left and right
multiplication by the two fixed invertible products
preserve Zariski density. Starting at any state, the
successive first returns give iid affine maps with
the required moment, as in Section~\ref{proj:sec:products}
for the homogeneous matrices. Their linear support
generates a semigroup containing the loop products.
Their top exponent is negative by the strong law
for return times. The point does not change on grouping
the series. All the starting laws have the same
dimension $D$ by Theorem~\ref{proj:thm:conditional} applied
to the homogeneous Markov process given its past.
Thus Theorem~\ref{proj:thm:borel} applies at each state.
Finite mixtures preserve the conclusions. For the
large-mass bound, pass through cells and compare the
mixture mass with the sampled component mass, as in
Section~\ref{proj:sec:upper}.

We check the dependence on the transition probabilities.
The weight of a return word under a complex perturbation
relative to the original law is a product of transition
ratios $w$ with $|w|\le e^{\epsilon L}$, where $L$ is
its length in edges and $\epsilon>0$ can be arbitrarily
small. Here $w$ denotes the full product. Its integral
is one by the first return identity, extended by
normal convergence from real stochastic rows.
Nevertheless the weight need not be bounded.

Use $Bn$ whole returns for $g_n$ in the preceding proof.
These approximations are holomorphic by the exponential
moment of $L$ and normal convergence on summing over
lengths. To bound a change of smoothing scale with
$B(n+1)$ returns, write $S$ for their total length.
For $S>Kn$ use
$\E(e^{\epsilon S}\ind_{\{S>Kn\}})\le C e^{-cn}$
by taking $K$ sufficiently large at a fixed small
upper bound on $\epsilon$. For each integer $m\le Kn$
the contribution from $S=m$ is $e^{\epsilon m}$
times the Fourier coefficient of order $m$ of the
same smoothed difference with each return weighted by
\[
                         w e^{-\epsilon L} e^{itL}.
\]
Keep the whole path as a return mark, since $L$
need not be determined by the affine map. Equivalently,
condition each factor on its return map separately.
The resulting product factors still have modulus
at most one.
Consequently \eqref{proj:eq:transfer} bounds the $L^1$ norm
of each coefficient by $C e^{-bn}$, independently of
$m$. Sum and take $\epsilon K<b/2$. For the change
of truncation use the coupling from the preceding proof
and the same length split. On $S\le Kn$ it costs the
factor $e^{\epsilon Kn}$ on the unweighted estimate,
which is absorbed by decreasing $\epsilon$ further.
The coupling uses the mean-one identity before the split.
The gradient and supremum estimates are still at most
exponential since $\E e^{\epsilon S}$ is, and for the
distance cutoff one uses the same length split or
Cauchy--Schwarz with $\E e^{2\epsilon S}$. This gives
normal convergence in a common $W^{s,t}$ near the
original probabilities. The block moment argument
identifies the real limit since the return matrices
and translations have positive power moments also
under small perturbations, by Cauchy--Schwarz.
Dependence on the initial row is linear.
\end{proof}

For example, let a finite Markov chain with strictly
positive transitions emit a fixed word of length $l$
at each state, with all words of that length represented.
If the original matrices generate a Zariski dense
semigroup, the loop condition holds. Indeed words of
length divisible by $l$ are Zariski dense by the finite
translate argument. Return paths with arbitrary
intermediate states include all these products with
one fixed block on the left or on the right, according
to the convention for the emission. Even if the states
are hidden and many labels coincide, the threshold is
the dimension of the point law itself.

\division{fibres}{Information left on a fibre}{Information left on a fibre}
Return to the finite independent system.
The observation reveals very little about a sufficiently
sparse sample of distant letters. For contiguous samples
the loss is substantial, but one can identify its value up
to an error bounded in probability.

\section{What remains independent on a fibre}\label{proj:sec:sparse}

Put $Y=f(X)$ and let $g$ be its density. We use the
full address law conditioned on $Y$, so distinct
codings of one point are retained.

\begin{proof}[Proof of Theorem~\ref{proj:thm:sparse}]
For a specification $(S,u)$ let $w$ have point masses
at the prescribed letters and row $p$ elsewhere.
The law obtained is exactly the original address law
given the specification. Write $g^w$ for its image
density. Let $p_*=\min_a p_a$. For an allowed set,
$J_N(w)\le p_*^{-\kappa N}$, so the density exists
by the proof of Theorem~\ref{proj:thm:image} if $\kappa$
is small enough.

The increment $g_{j+1}(w)-g_j(w)$ only sees the
first $N=B(j+1)$ positions. The number of possibilities
is at most
\[
  \sum_{i\le\kappa N}\binom Ni M^i
     \le (N+1)\exp(N[H_2(\kappa)+\kappa\log M]),
   \qquad H_2(x)=-x\log x-(1-x)\log(1-x),
\]
for $0<\kappa<1/2$. This includes the empty specification.
Take $\kappa$ so small that
$B(H_2(\kappa)+\kappa\log(M/p_*))<a/2$
in \eqref{proj:eq:incL}. The pointwise maximum $E_j$ of
the absolute increments over the permitted restrictions
then has integral at most $C e^{-a' j}$ for some $a'>0$.
Consequently
$\sum_j e^{a'j/2}E_j(y)<\infty$ for Lebesgue almost every
$y$. In particular all the finite specifications admit
simultaneous density versions given by the telescoping
series there.

If the first specified position is at least $n$, the
approximations are unchanged as long as $Bj<n$.
Summing the remaining increments for $w$ and for the
original law gives
$|g^w(y)-g(y)|\le C'_y e^{-b n}$ uniformly in the
specifications. Enlarge $C'_y$ to include $n\le B$
using the finite number of first-level approximations.
For a finite specification Bayes' rule gives
\[
             \frac{\Prob_y\{\omega_S=u\}}
                            {\prod_{i\in S}p_{u_i}}
                      =\frac{g^w(y)}{g(y)} .
\]
There are only countably many such events and
$0<g(Y)<\infty$ almost surely. This proves the theorem.
\end{proof}

\begin{cor}\label{proj:cor:infinite}
For almost every $y$, for every $n\ge1$ and every infinite
$S\subset[n,\infty)\cap\N$ satisfying the counting
restriction in Theorem~\ref{proj:thm:sparse}, the conditional
law on the positions in $S$ has a density relative to
the product law there, lying between $1-C_y e^{-bn}$
and $1+C_y e^{-bn}$ almost everywhere. For a fixed
such $S$ the conditional laws restricted to the positions
after $n$ approach the product laws in total variation
exponentially fast.
\end{cor}
\begin{proof}
At each $y$ in the single full measure set for finite
specifications the inequalities of measures hold on
the algebra of finite cylinders of every allowed $S$.
Extend by the monotone class theorem. Passing to a
subset of positions preserves the counting condition.
\end{proof}

In particular these statements apply given the distance
from any fixed centre under the corresponding hypotheses.
Use the quadratic observation of Section~\ref{proj:sec:variation},
which generates the same conditioning field as distance.
The set of exceptional values can depend on the centre.

\section{The conditional probabilities of exact counts}\label{proj:sec:counts}

For a whole prefix, the sparse estimate does not apply.
Still the position of the observed value in a family
of densities predicts even the probabilities of atypical
counts. Put $l=M-1$ and omit the last entry of a probability
row when taking derivatives. Write $K_N$ for the count
vector of the first $l$ letters of the alphabet among the
first $N$ positions. In this section $g(q,y)$ denotes
the image density at $y$ for the constant probability
row $q$, so $g(p,y)=g(y)$. We use versions analytic
in $q$ for almost every $y$.

\begin{thm}\label{proj:thm:counts}
Under the assumptions of Theorem~\ref{proj:thm:sparse},
there is a neighbourhood of $p$ in which the following
estimate holds for almost every $y$ in the image law,
for all sufficiently large $N$, uniformly over all counts
$k$ with $q=k/N$ in that neighbourhood.
\begin{equation}\label{proj:eq:counts}
 \frac{\Prob_y\{K_N=k\}}{\Prob\{K_N=k\}}
   =
 \frac{1}{g(p,y)}\Biggl[
    g(q,y)-\frac{1}{2(N-1)}
       \sum_{a,b=1}^l \Sigma_{ab}(q)\,\partial_{ab}g(q,y)
                 \Biggr]+O_y(N^{-2}),
\end{equation}
where $\Sigma_{ab}(q)=q_a\ind_{\{a=b\}}-q_a q_b$.
\end{thm}

The row $q$ describes the observed type of the prefix,
while $p$ still describes the original infinite law.
In particular the ratio tends to one for any sequence
of types approaching $p$. The derivatives in
\eqref{proj:eq:counts} concern the image density of the full
iid system.

\subsection{A uniform polynomial estimate}

For $t\in[-\pi,\pi]^l$ set $t_M=0$ and
$m_q(t)=\sum_a q_a e^{it_a}$. Consider the density
$H_N(t,q,y)$ of the image of the original law with
the first $N$ letters weighted by
\[
          \prod_{i=1}^N \frac{q_{\omega_i}}{p_{\omega_i}}
                                            e^{it_{\omega_i}} .
\]
Equivalently it is a polynomial in these weights with
coefficients given by the densities of the original
law restricted to the finitely many prefix events.
These densities exist by domination. The coefficient
of $e^{i\ip{t}{k}}$ in $H_N$ is
\begin{equation}\label{proj:eq:coef}
    \Prob_q\{K_N=k\}\,g(p,y)
              \frac{\Prob_y\{K_N=k\}}{\Prob\{K_N=k\}},
\end{equation}
by Bayes' rule, since the change of probabilities is
constant on this event.

For almost every $y$, uniformly for real $q$ close to $p$,
there are $t_0,c>0$ such that
\begin{align}
 H_N(t,q,y)&=m_q(t)^N
       g\left(\left(q_a e^{it_a}/m_q(t)\right)_a,y\right)
                         +O_y(e^{-cN}) && (|t|\le t_0),\label{proj:eq:smallphase}\\
 H_N(t,q,y)&=O_y(e^{-cN}) && (|t|\ge t_0).\label{proj:eq:bigphase}
\end{align}
Here and below $q_M=1-\sum_{a\le l}q_a$.

To verify the estimates use the approximation
$H_{N,j}$ at scale $e^{-j}$ with the observation
determined by the first $Bj$ letters followed by an
independent original continuation. Average the remaining
phases independently, giving the explicit expression
\[
 m_q(t)^{(N-Bj)_+}\!
 \sum_{|v|=Bj}p_v\left(\prod_{i\le\min(N,Bj)}
              \frac{q_{v_i}}{p_{v_i}}e^{it_{v_i}}\right)
                   \varphi_{e^{-j}}*(f\circ S_v)_*\mu .
\]
For the difference between levels $j+1$ and $j$,
average positions beyond $B(j+1)$ first. This gives
$m_q(t)^{(N-B(j+1))_+}$ times a trigonometric polynomial.
The latter has $L^1(\dd y)$ norm at most $C e^{-a' j}$
for every real $t$ and every complex $q$ in a small
polydisc about $p$. Indeed the proof of
Proposition~\ref{proj:prop:increments} uses the same tail
for every word at the cut, and works for unnormalized
phases if at the shorter level we insert their actual
mean on the discarded positions. The cost in absolute
values is bounded by
$(\max(1,\max_a |q_a|/p_a))^{B(j+1)}$.
Shrink the polydisc to absorb this cost. The factor
from positions beyond $B(j+1)$ is taken out by
construction, without division by $m_q(t)$.

There are $O(j+1)$ possibilities for the remaining
polynomial as $N$ varies, and $O((j+1)^l)$ Fourier
coefficients. Each coefficient separately has the same
$L^1$ bound by integration. On a smaller complex
polydisc the $L^1$ norm of its pointwise supremum in
$q$ has the same bound up to a constant, by the
holomorphic submean inequality on the larger polydisc
and Fubini. Summing these bounds and a geometric
weight gives, almost everywhere in $y$,
\begin{equation}\label{proj:eq:phase}
 |H_{N,j+1}-H_{N,j}|
      \le C_y e^{-c_0 j}|m_q(t)|^{(N-B(j+1))_+}
\end{equation}
simultaneously in $N,t,q$. The initial term has the
bound $C_y |m_q(t)|^{(N-B)_+}$. For fixed $N$ the
limit is $H_N$ by weak convergence and uniqueness
of densities, first for countably many parameters
and then by continuity. Taking in the same argument
constant normalized rows in the finite approximations
$g_j$ gives the density versions $g(q,y)$ by normal
convergence for almost every $y$, with exponentially
small tails.

For real $q$ near $p$, $|m_q(t)|\le e^{-c_1|t|^2}$
on the cube, by the positive last probability and
the elementary cosine bound. Splitting at
$B(j+1)=N/2$ in \eqref{proj:eq:phase} proves \eqref{proj:eq:bigphase}.
For small $t$ and $q$ sufficiently close to $p$, the
normalized complex row is in the disc of normal
convergence. Up to the last $j$ with $Bj\le N$ the
formula for $H_{N,j}$ is exactly $m_q(t)^N$ times
$g_j$ at that row. The exponential tails of both
series prove \eqref{proj:eq:smallphase}.

\subsection{Extraction at the mean}

\begin{proof}[Proof of Theorem~\ref{proj:thm:counts}]
Take $q=k/N$ as in the statement. By Stirling's
formula $\Prob_q\{K_N=k\}\asymp N^{-l/2}$ uniformly
in a small closed neighbourhood. Extract the Fourier
coefficient in \eqref{proj:eq:coef} using
\eqref{proj:eq:smallphase}--\eqref{proj:eq:bigphase}. Expand
$g(\cdot,y)$ at $q$ through degree three. The
displacement vector is
\[
       z_a(t)=q_a(e^{it_a}-m_q(t))/m_q(t),\qquad 1\le a\le l .
\]
The integrated remainder costs at most
$C_y\int_{\R^l}|t|^4 e^{-c_1N|t|^2}\dd t
 =O_y(N^{-l/2-2})$, by uniform derivative bounds on
a smaller complex neighbourhood. Each polynomial
term after multiplication by $m_q^N$ extends to the
whole cube, with exponentially small contribution
outside $|t|\le t_0$, since at most three factors of
$m_q$ cancel.

For a monomial $\prod_{i=1}^j z_{a_i}$ the coefficient
of $m_q^N\prod_{i=1}^j z_{a_i}$ at $k$, divided by
$\Prob_q\{K_N=k\}$, is exactly the conditional mean
of $\prod_{i=1}^j(\ind_{\{\omega_i=a_i\}}-q_{a_i})$
given these counts. Indeed each centred letter removes
one ordinary factor $m_q$ and inserts its centred
Fourier transform. The conditioned sample is a
uniform permutation of the population with counts $k$.
For $j=1$ this mean is zero. For $j=2$ it is
$-\Sigma_{a_1 a_2}(q)/(N-1)$ by summing over distinct
population positions and using the vanishing one-point
sums. For $j=3$ it is $O(N^{-2})$: the sum over ordered
distinct positions is twice the sum of the products
at one position, by inclusion and exclusion of the
three pair equalities. Division by $N(N-1)(N-2)$
gives the stated order. Insert the Taylor coefficients
in \eqref{proj:eq:coef} and divide by $g(p,y)>0$.
\end{proof}

\section{Ball masses and information on fibres}\label{proj:sec:fibre}

Write $\mu_y$ for the spatial conditional law given $Y=y$
and $\Pi_r(v)=\sigma_1(G_v)\cdots\sigma_r(G_v)$.
For any indexed family of random variables $E_i$ use
$E_i=O_{\exp}(1)$ to mean
\[
          \sup_i\Prob\{|E_i|>u\}\le C e^{-cu}
                          \qquad(u\ge0)
\]
under the original sampling law. This definition is
uniform in the index. It does not put a supremum of
the random variables inside the probability.

\begin{thm}\label{proj:thm:fibre}
Under the assumptions of Theorem~\ref{proj:thm:image} with $D>r$,
for every $k\ge1$ with $v=\omega|k$ and every real
$T\ge1$ one has
\begin{align}
  \log\Prob_Y[v]&=\log p_v-\log\Pi_r(v)+O_{\exp}(1),
                                                \label{proj:eq:address}\\
  \log\mu_Y B(X,e^{-T})&=\log\mu B(X,e^{-T})+rT
                             +O_{\exp}(1).       \label{proj:eq:fibre}
\end{align}
For almost every $y$ in the image law the measure
$\mu_y$ is exact dimensional of dimension $D-r$,
satisfies \eqref{proj:eq:mass} with that dimension and has
both moment dimensions tending to $D-r$ as $q\downarrow1$.
\end{thm}

\subsection{Uniformly normalized cylinder densities}

Besides ordinary prefixes we use the antichain
$\mathcal V_T$ obtained by stopping at the first
$\sigma_r(G_v)\le e^{-T}$. Indeed multiplication by
a letter decreases this singular value by a factor
between $\lambda_-$ and $\lambda$, so
\[
      \lambda_-e^{-T}<\sigma_r(G_v)\le e^{-T},
        \qquad |v|\asymp T \quad(v\in\mathcal V_T).
\]
For a prefix or a stopping word let $g_v$ be the
density of $(f\circ S_v)_*\mu$. It exists since the
measure is dominated by $p_v^{-1} f_*\mu$.
Write $V$ for the random prefix in either family.

\begin{lem}\label{proj:lem:cylinder}
Uniformly over these families,
$\log(g_V(Y)\Pi_r(V))=O_{\exp}(1)$.
\end{lem}
\begin{proof}
The support of $g_v$ is contained up to a null set
in a set of volume at most $C\Pi_r(v)$. Indeed
$S_v K$ fits in an ellipsoid with axes $C\sigma_i(G_v)$.
It can be covered by
$C\Pi_r(v)\sigma_r(G_v)^{-r}$ balls of radius
$\sigma_r(G_v)$ by dividing the long axes. The map
is Lipschitz on $K$ by compactness. This proves the
lower tail by integration of the density on the set
where it is small, then by averaging.

For the upper tail put $N=k$ for an ordinary prefix
and $N=T$ for a stopping word. First let $1\le u\le N$.
Use the notation of \eqref{proj:eq:oblique}. There are
constants $b,C,c>0$ such that, apart from word
probability $C e^{-cu}$, we have
\begin{equation}\label{proj:eq:normgood}
  \sigma_{r+1}(G_v)/\sigma_r(G_v)\le e^{-bN},
              \qquad \sigma_r(df_{b_v}U_1)\ge e^{-\gamma u},
\end{equation}
for any sufficiently small fixed $\gamma>0$, with $c$
allowed to depend on $\gamma$. For a stopping word
apply the product and left-plane estimates over the
$O(N)$ possible lengths, each comparable to $N$.
For the derivative use the single limiting pair $(X,F)$
in Proposition~\ref{proj:prop:angle} as in \eqref{proj:eq:gooddf}.
Thus no factor $N$ multiplies the small-angle probability
at scale $e^{-\gamma u}$.

On the retained words put $\Psi(z)=f(b_v+U_1z)$,
$s=\sigma_r(G_v)$ and $s'=\sigma_{r+1}(G_v)$.
There is a local inverse $\Xi$ of $\Psi$ about $\Psi(0)$
defined on a ball of radius $c_0 e^{-2\gamma u}$.
On it the inverse has derivatives through any prescribed
finite order $L+1$ bounded by $C_L e^{C_L\gamma u}$.
Indeed on a ball of radius $c_1 e^{-\gamma u}$ the
derivative perturbation is at most half the minimum
stretch at zero for small $c_1$. The inverse function
estimate follows by a contraction with the inverse
linear part at zero. Differentiating the inverse identity
gives the higher bounds. Choose $\gamma$ small enough
that this chart contains $f(b_v+G_v x)$ for $x$ in a
fixed open ball containing $K$ and all large $N$.
The same is true with the short axes multiplied by
any $\theta\in[0,1]$.

The normalized map
\[
              T_v(x)=D_1^{-1}\Xi(f(b_v+G_v x))
\]
satisfies
\begin{equation}\label{proj:eq:jet}
           \|T_v-V_1\|_{C^L}\le C_L e^{C_L\gamma u}s'/s
\end{equation}
on this fixed ball. To prove it, replace $G_v x$ by
$U_1 D_1 V_1 x+\theta U_2 D_2 V_2 x$.
At zero parameter the result is $V_1x$.
After differentiating in $\theta$, every term has a
factor of size $O(s')$ even after taking $L$ derivatives
in $x$. The exterior multiplier $D_1^{-1}$ costs
$1/s$ only once. Integrate in $\theta$ to obtain
\eqref{proj:eq:jet}.

Choose $L$ large enough for the submersion family in
Theorem~\ref{proj:thm:image}, then $\gamma$ so small that
\eqref{proj:eq:jet} tends uniformly to zero.
Consequently $(T_v)_*\mu$ has an $L^t$ density with
uniform norm for some $t>1$. To recover $g_v$ apply
$z\mapsto\Psi(D_1 z)$, whose absolute Jacobian is
at least $2^{-r}e^{-r\gamma u}\Pi_r(v)$ on the relevant
bounded support. Thus
\[
       \Pi_r(v)^{t-1}\|g_v\|_t^t
                    \le C e^{r\gamma u(t-1)} .
\]
Integrate $g_v$ where $g_v\Pi_r(v)>e^u$ and choose
$r\gamma<1/2$ to obtain the upper tail.

For $N<u\le C_2N$ use the bound at $N$, with a change
of exponent. For $u>C_2N$ use $g_v\le g/p_v$
almost everywhere, $\Pi_r(v)\le1$ and
$p_v\ge e^{-C_3 N}$ uniformly. Take $C_2>2C_3$.
Then the event for the sampled word requires
$g(Y)>e^{u/2}$, of exponentially small probability
since $g\in L^t$ for some $t>1$. This last estimate
also covers bounded $N$ by changing constants.
\end{proof}

\subsection{Cancellation of posterior probabilities}

\begin{proof}[Proof of Theorem~\ref{proj:thm:fibre}]
The random variable $\log g(Y)$ has both exponential
tails by compact support and $L^t$ integrability.
The first assertion, also for the stopping words,
follows from
\[
               \Prob_Y[V]=p_V g_V(Y)/g(Y)
\]
evaluated at the sampled prefix. Here the notation
denotes the conditional probability of its cylinder.

Put $h=e^{-T}$ and take a grid with cells of diameter
at most $h/2$ and side comparable to $h$.
Use the sampled stopping word $V$ and the label $Q$
of the cell containing $X$. Use $p(Q)$, $p(V,Q)$ and
similar notation at the actual labels. Each word $v$
meets at most $C\Pi_r(v)h^{-r}$ cells by the same
ellipsoid count as above. Consequently, except with
probability $C e^{-u}$,
\[
       p(V,Q)\ge e^{-u}p_V h^r/\Pi_r(V).
\]
Also, except with probability $e^{-u}$,
$p(V\mid Q,Y)\ge e^{-u}p(V\mid Q)$, by summing the
small conditional probabilities given $(Q,Y)$ over
the words for which the inequality fails. Hence
\[
 p(Q\mid Y)=\frac{p(V,Q\mid Y)}{p(V\mid Q,Y)}
 \le \frac{p_V g_V(Y)}{g(Y)}
            \frac{e^u p(Q)}{p(V,Q)}
 \le \frac{g_V(Y)\Pi_r(V)}{g(Y)}e^{2u}h^{-r}p(Q).
\]
In particular the number of competing prefixes in
a cell need not be bounded.

For the other direction each $f(K\cap Q)$ lies
in a ball of volume at most $C h^r$. On $g(Y)\le e^u$
the event $p(Q\mid Y)<e^{-2u}h^{-r}p(Q)$ has
probability at most $C e^{-u}$, by integrating over
these balls and summing in $Q$. Together with
Lemma~\ref{proj:lem:cylinder} these bounds prove the
mass comparison for grid cells. For the very same
radius $h$ the ball contains the cell and meets
only boundedly many neighbours. The argument after
Lemma~\ref{proj:lem:neighbour} applies both to the original
law and conditionally on $Y$, proving \eqref{proj:eq:fibre}.

At integer $T$ Borel--Cantelli gives errors $O(\log(2+T))$
almost surely. Hence exact dimension follows by
disintegration and monotonicity between integer scales.
For the exponential estimate fix a positive rational
tolerance. By \eqref{proj:eq:fibre} and Theorem~\ref{proj:thm:main}
the joint probability of exceeding the fibre mass
threshold with this tolerance is exponentially small
at integer $T$. Markov's inequality and Borel--Cantelli
give the same statement with half the decay exponent
under $\Prob_y$ for almost every $y$. Use countably
many tolerances and monotonicity, then the moment
argument in Section~\ref{proj:sec:conclude}.
\end{proof}

\section{Conditional fluctuations}\label{proj:sec:clt}

An almost sure approximation under the joint law does
not by itself show that a Gaussian limit is unchanged
on almost every fibre. We use Theorem~\ref{proj:thm:sparse}
to prove precisely this for the products.

For an iid address put $W_0=0$ and
\[
       W_n=\left(\log p_{\omega|n},\
                 (\log\Pi_j(\omega|n))_{1\le j\le d}\right),
 \qquad
       v=\big(-H,(-C_j)_{j=1}^d\big),
\]
where $H=-\sum_i p_i\log p_i$ and $C_j=c_1+\cdots+c_j$.

\begin{thm}\label{proj:thm:clt}
Under the assumptions of Theorem~\ref{proj:thm:image} with $D>r$,
for almost every $y$ the continuous, linearly interpolated
path with values
\[
        N^{-1/2}(W_n-nv)\qquad\text{at }n/N,\quad 0\le n\le N,
\]
under $\Prob_y$ converges in distribution in the uniform
topology to the same Brownian motion as under $\Prob$.
Its covariance matrix is
$\Gamma=\lim_{N\to\infty}N^{-1}\operatorname{Cov}(W_N)$,
possibly singular. This holds on any fixed bounded time
interval. For $\log\Prob_y[\omega|n]$ the centring is
$n(C_r-H)$ and the limiting process is the first
coordinate minus the coordinate for $\log\Pi_r$.
\end{thm}

\begin{proof}
We include the moment argument so the transfer to
individual fibres is explicit. Work first with
unconditional samples and a two-sided extension.

\smallskip\noindent\hl{Stationary increments with a short approximation.}
Each increment of $W_n$ is bounded by a deterministic
constant, by invertibility and the finite alphabet.
For the $j$th exterior power let $B$ denote the product
through $n-1$ and $A$ the next exterior matrix. With
$u$ a leading right unit vector of $B$,
\[
     \left|\frac{\|BA\|}{\|B\|}-\|u^{\mathsf T}A\|\right|
              \le \|A\|\sigma_2(B)/\sigma_1(B)
\]
by rank-one approximation. Both ratios whose logarithms
are to be compared are bounded above and away from zero.
For a one-dimensional power the comparison is exact.
Replace the right line by its stationary past version
and take the logarithm. Together with the exact
one-letter probability increment this defines a
stationary bounded vector $\xi_n$. Lemmas~\ref{proj:lem:product}
and~\ref{proj:lem:memory}, in their single-time versions,
give for every finite $a\ge1$
\begin{equation}\label{proj:eq:localinc}
   \|W_n-W_{n-1}-\xi_n\|_{L^a}\le C_a e^{-b_a n}.
\end{equation}
For the stationary vector the same approximation holds
with $n$ replaced by $L$ and the approximant
$\xi_n^{(L)}$ given by the actual log norm increments
formed from just the last $L$ letters up to and
including time $n$. All these vectors are bounded
uniformly in $L$. Taking expectations of partial sums
gives $\E\xi_n=v$ by the exponent limits and bounded
increments.

\smallskip\noindent\hl{Unconditional moments.}
For any fixed order $a\ge2$, a joint cumulant of
coordinates of $\xi_n$ at times
$n_1\le\cdots\le n_a$ is bounded in absolute value
by $C_a e^{-b'_a(n_a-n_1)}$. Indeed split at a largest
consecutive gap, and approximate all variables to its
right by windows of length that gap. These windows
lie strictly after the times to the left. The resulting
cumulant is zero by independence. The error bound
follows by expanding the cumulant as a finite polynomial
in moments, using boundedness and the $L^1$ approximation.
For gap zero use boundedness alone. These elementary
cumulant identities follow by differentiating the
logarithm of the joint moment generating function
at zero, using its factorization across independent
families.

It follows by summation that every such cumulant for
a sum over $m$ successive times is $O_a(m)$. Thus
every centred even moment of order $2a$ is $O_a(m^a)$
by expanding moments into products of cumulants with
no singleton blocks. The covariance series is absolutely
summable, giving the covariance limit and the limiting
cross-covariances $\min(s,t)\Gamma$ of normalized sums.
For fixed linear combinations of finitely many normalized
partial sums the higher cumulants tend to zero by
the same summation, since their order $a>2$ gives
$O_a(N^{1-a/2})$. This proves convergence of all
finite-dimensional moments to the Gaussian ones.
The errors in \eqref{proj:eq:localinc} have summable
$L^a$ norms for every finite $a$, so normalized
moment convergence and the covariance limit hold
for $W$ as well. The same summable bound on any
interval gives the fourth moment estimate for
increments of $W$, hence tightness.

\smallskip\noindent\hl{Transfer of the moments.}
Fix a positive integer time horizon $B_0$ and an even
integer $a\ge4$. We compare all path moments of orders
at most $a$. Put $L=\lceil C_1\log N\rceil$, and
ignore indices through $m_0=\lceil C_2\log N\rceil$
where $C_2$ will be chosen much larger than $C_1$.
Replace every subsequent increment by $\xi_n^{(L)}$.
By \eqref{proj:eq:localinc} and the corresponding window
bound, the unconditional expectation of the sum
of the absolute errors after $m_0$ through $B_0 N$
is at most $N^{-3a-6}$ for $C_1$ sufficiently large
and $C_2\ge2C_1$. These error variables concern only
the one-sided address. By Markov and Borel--Cantelli,
for almost every $y$ their conditional sum of expectations
is at most $N^{-2a-3}$ eventually. Thus even in
unnormalized moments through order $a$ the total change
on this part is $o(1)$, uniformly for all partial
intervals, by the deterministic $O(N)$ bound on sums
and expansion of a difference of products.

For products of at most $a$ of the retained short
increments, at most $aL$ letters occur, all after
$m_0-L$. Choose $C_2$ so large that
$aL\le\kappa(m_0-L)$ and
$N^a e^{-b(m_0-L)}\to0$ in \eqref{proj:eq:sparse}.
For every such product its conditional expectation
differs from its ordinary expectation by at most
$C_{a,y}e^{-b(m_0-L)}$, by summing its bounded values
against the cylinder probabilities. This works also
with the constants $v$ subtracted. Expansion and
summation again give $o(1)$ error for all unnormalized
moments of the retained sums through order $a$.
Dropping the first $m_0$ increments changes the normalized
path by at most $C m_0/\sqrt N$ deterministically.
For moments the retained normalized sums have bounded
moments through order $a$ by comparison, so the same
deletion costs $o(1)$ in normalized moments.

Intersect the full sets in $y$ over even orders and
integer horizons. The Gaussian law is moment determinate,
so the finite-dimensional limits follow. For tightness
use the retained path at order four. Its unnormalized
fourth moment of an increment over any $m\ge1$ steps
is bounded by $C_y m^2$ by the uniform comparison.
After scaling and linear interpolation the corresponding
bound is $C_y|t-s|^2$, using bounded increments for
distances below the mesh. This proves tightness by the
usual moment criterion, and the removed initial part
is uniformly negligible. Finally \eqref{proj:eq:address}
and Borel--Cantelli give an almost sure error
$O(\log(2+n))$ on almost every fibre, which gives
the last assertion on the whole path.
\end{proof}

\division{positive}{Small values of the density}{Small values of the density}
An upper bound for the mass of a small set is only one
side of a comparison. We seek a lower bound for the mass of
a set of specified length in an image, or of specified probability
under a different choice of weights.

\section{Results}\label{cls:sec:results}

How little mass can a projection give to a large
subset of the projected set? Absolute continuity
gives information in the opposite direction. Even a
smooth density with full support on an interval
can vanish on a set of positive length there. For
self-affine measures we prove a lower estimate by
a power of length. In higher rank the quantity we
can use in place of length is the mass under a
second law.

Take the system \eqref{proj:eq:finite} with $d\ge2$, allowing
the row of probabilities to vary. Assume that the linear
semigroup is Zariski dense in $\GL_d(\R)$.

Thus a polynomial in matrix entries
which vanishes on all products is identically zero.
For a word $v$ write $S_v x=b_v+G_v x$ for composition
in order from the left. Let $K$ be the attractor,
$\cod$ the coding map and $\addr_p$ the iid law of
the letters of positive probability vector $p$.
Set
\[
     X=\cod(\omega),\quad \mu_p=\cod_*\addr_p,
        \qquad D_p=\dim\mu_p .
\]
We use the actual exact dimension of the point law.
There is no separation condition. In the plane,
strong irreducibility and proximality of the
transposes suffice by Section~\ref{proj:sec:angles}.

An observation $f$ of rank $r$, $1\le r<d$, will
mean a real analytic map into $\R^r$ on a neighbourhood
of $K$ such that $\wedge^r df$ has nonzero germ at
each point of $K$. This allows critical points.
Put $Y=f(X)$, $F=f(K)$ and $\rho_p=f_*\mu_p$.
For $D_p>r$ we use the density
$g_p=\dd\rho_p/\dd\Leb^r$ supplied by
Theorem~\ref{proj:thm:image}, whose precise input
is given in Section~\ref{cls:sec:inputs}. We write $|A|$
for Lebesgue measure in the target.

\subsection{Scalar observations}

\begin{thm}\label{cls:th:scalar}
Suppose $D_p>1$ and $r=1$. There are $b>0$, $C<\infty$
such that
\begin{equation}\label{cls:eq:inverse}
                     \int_F g_p(y)^{-b}\dd y\le C ,
                         \qquad 0^{-b}=+\infty .
\end{equation}
Consequently $\rho_p$ is equivalent to length restricted
to $F$. For every Borel set $A\subset F$,
\[
               \rho_p(A)\ge C^{-1/b}|A|^{1+1/b}.
\]
Both estimates hold also for $x\mapsto |x-z|$.
The constants can be taken in common for all unit
linear functionals and all $z\in\R^d$.
\end{thm}

The second estimate follows by applying H\"older
to $1=g_p^{b/(1+b)}g_p^{-b/(1+b)}$ almost everywhere
on $F$. The set $F$ has positive length and may be
disconnected. We make no assumption about its interior.

For the set consequence let $B$ be the upper box
dimension of $K$. Let $\Dstar$ be the supremum of
the dimensions of Bernoulli laws on finite systems
of words in \eqref{proj:eq:finite} whose linear parts
generate a Zariski dense semigroup and whose first
level images of their own attractor are pairwise
disjoint. This is the strong separation condition.
Use zero for the empty supremum. Put
\[
  \lambda=\max_i\|A_i\|,\qquad
  \lambda_-=\min_i\|A_i^{-1}\|^{-1},\qquad
  \Gamma=\log\lambda_-/\log\lambda .
\]

\begin{thm}\label{cls:th:slices}
Let $f$ be a scalar observation or distance to
any fixed centre. If $D_p>1$, then for $0<s<D_p-1$,
\begin{equation}\label{cls:eq:except}
 \hd\{y\in F\,\big|\,\exists\text{ open }U,\quad
      K\cap U\cap f^{-1}(y)\ne\varnothing,\quad
      \hd(K\cap U\cap f^{-1}(y))<s\}<1 .
\end{equation}
If $B>1$ then $|F|>0$ and \eqref{cls:eq:except} holds
for every $0<s<\Dstar-1$, where
\[
               \Dstar-1\ge (B-1)/\Gamma .
\]
If $\Dstar=\hd K>1$, for almost every $y\in F$
every nonempty relatively open part of the fibre
in $K$ has dimension $\hd K-1$. This includes
strong separation.
\end{thm}

The exceptional dimension can depend on $s$. In
particular we do not get the endpoint by taking
a countable union of sets of dimensions less than
one and claiming that their union still has dimension
less than one. All assertions about almost every
value are for each prescribed map.

\subsection{Comparison in arbitrary rank}

Write $\sigma\acp\rho$ for finite positive measures
if $\sigma(A)\le C\rho(A)^a$ on Borel sets for some
$C,a>0$. This is equivalent to absolute continuity
with derivative in $L^{1+c}(\rho)$ for some $c>0$.
For the forward implication take $0<a<1$ by reducing
it and apply the inequality to the set where the
derivative exceeds $t$. Its $\rho$-mass is at most
$(C/t)^{1/(1-a)}$. The converse follows from H\"older.

\begin{thm}\label{cls:th:compare}
Suppose $D_p>r$. Let $\mu_q$ be a second Bernoulli
law on a finite list of nonempty words in
\eqref{proj:eq:finite}. Assume that this list has Zariski
dense linear semigroup, that its weights $q$ are
positive and that $D_q>r$. Then for any observation
of rank $r$,
\begin{equation}\label{cls:eq:compare}
      \int_{\R^r} g_p^{-b}\dd\rho_q\le C
                         \quad\text{for some } b>0,
        \qquad \rho_q\acp\rho_p .
\end{equation}
In particular if the two lists are the same,
both comparisons hold. The two observed laws
have identical null sets and each likelihood ratio
belongs to $L^{1+c}$ of its denominator for some $c>0$.
\end{thm}

For example, even when separation makes the original
laws of two different weight vectors mutually singular,
every observation covered by the theorem erases
that singularity. No path joining the weights within
the region $D>r$ is required. For $r>1$ we do not
infer equivalence to volume on $F$.

We give several applications. In Section~\ref{cls:sec:post}
we compare probabilities of words under the conditional
laws on a fibre, with a uniform exponential tail
for the logarithmic error. Section~\ref{cls:sec:common}
gives versions for all supercritical weights at
once. For scalar observations, at almost every
value in $F$ all these symbolic conditional laws
have full support on the same fibre. On it, laws
from different weights are pairwise singular.

There is a quantitative way to see the effect of the
unobserved tail. Specify the counts of each letter
in the first $n$ positions. Before observing $Y$,
both orderings are uniform given the counts. After
observing $Y$, the affinity of the two order laws
need not tend to one. For a limiting frequency vector
of dimension exceeding $r$, Corollary~\ref{cls:cor:orders}
identifies the limit as an average of the affinities
of the projected point laws over stationary row spaces.
This result uses an exponential estimate for changing
the entire tail after a distant cut. The same argument
gives the constant term in conditional relative entropy
in \eqref{cls:eq:KL}. Example~\ref{cls:ex:two} shows that the
dimension condition at a tilted vector is substantive.

\subsection{Related work and method}

For self-similar systems Rapaport
\cite[Theorem~3.1(4), Corollary~3.2 and Remark~3.3]{RapSlices}
proved equivalence to length and pointed out the
comparison of projected measures for a class of
homogeneous planar systems with strong separation
and a restriction on the common complex ratio.
Jin and Sahlsten \cite[Proposition~8.2]{JS} derive
equivalence to volume for self-similar projections
from uniform integrability of the projected
densities. A key geometric observation there is
that a projected cylinder carries a definite
proportion of the positive set on its own scale.

Here we use upper bounds for a family of densities
to produce a bounded test at many scales. Its mean
is uniformly positive and its fine-scale oscillations
are small in the mean. There need not be an open ball
on which it is positive. The tree estimate in
Section~\ref{cls:sec:tree} converts these tests to a
power bound. For a scalar map, subtracting a constant
and dividing by a single amplitude gives compactness
even along arbitrary addresses. The vector case
requires different normalizations on different axes.
We take prefixes from the second address law, use
the comparison in rank $r-1$ on the long axes and
look for tests on the scale of the shortest retained
axis. A finite-window estimate is needed to find
enough such scales with exponentially small probability
of failure.

Throughout, $C,c$ denote positive constants which
may change. All logarithms are natural. The arguments
below use the projection and regularity results of
Chapters~\ref{ch:stationary}--\ref{ch:prescribed}. They do not use an equality between
the entropy of distinct affine products and the entropy
seen by a point.

\section{A counting lemma for conditional densities}\label{cls:sec:tree}

We will use several translated grids. The estimates in
this section hold for arbitrary nested finite partitions
of a probability space. Conditional averages on a cell
refer to the ambient probability $\mathbb P$ unless a
different law is specified. Zero-mass cells can be removed.

Fix an event $E$ with $\mathbb P(E)=z>0$. Write
$\mathbb Q=\mathbb P(\cdot\mid E)$. On a finite filtration
of length $L$ with trivial initial partition let
$x_j=\mathbb P(E\mid\mathcal F_j)$, $0\le j\le L$.
These variables are positive $\mathbb Q$-almost surely.
All cells mentioned are cells of the partitions, with
a repeated cell counted once per level.

\begin{lem}\label{cls:lem:grow}
Fix $a>0$. Say a start $j<L$ succeeds along a path if
$x_{j+m}>e^{am}x_j$ there for some $1\le m\le L-j$.
Then
\begin{equation}\label{cls:eq:price}
   (a+e^{-a}-1)\sum_{j=0}^{L-1}
     \mathbb Q\{j\text{ succeeds}\}
               \le \log(1/z).
\end{equation}
\end{lem}

\begin{proof}
Put $R_j=x_{j+1}/x_j$ along the paths of $\mathbb Q$.
Conditioning on a level $j$ cell shows
$\E_{\mathbb Q}(1/R_j\mid\mathcal F_j)\le1$. Indeed
a child of positive $E$-mass has its ambient conditional
probability multiplied by $R_j$ under $\mathbb Q$.
Children of zero $E$-mass contribute nothing. Hence
\[
 \E_{\mathbb Q}\sum_{j<L} D(R_j)\le \log(1/z),
        \qquad D(u)=\log u+u^{-1}-1 ,
\]
by telescoping the logarithms and using $x_L\le1$.
The function $D$ is nonnegative. Set
$\alpha=1-e^{-a}$, $\eta=a+e^{-a}-1>0$. The tangent
line to the exponential at $-a$ gives
\[
                 D(u)\ge \alpha(\log u-a)+\eta .
\]
To charge overlapping intervals define $W_L=0$ and,
backwards, $W_j=(\log R_j-a+W_{j+1})_+$.
Expanding the recursion shows that $W_j>0$ precisely
on success. If it is positive use the tangent inequality,
and if it is zero use nonnegativity, to get
\[
       \eta\ind_{\{W_j>0\}}+\alpha W_j
                        \le D(R_j)+\alpha W_{j+1}.
\]
Sum and take expectations.
\end{proof}

Here is the local step in a form with a finite
terminal level. Write $\E_Q$ and $\E_{Q,E}$ for averages
on $Q$ and on $Q\cap E$.

\begin{lem}\label{cls:lem:witness}
Let $0<\delta<1$, $M\ge1$, $a>0$, and let $Q$ be
a level $j$ cell with $j+M\le L$ and positive
$E$-mass. Let $u_m$ on $Q$ be measurable at level
$j+m$, $M\le m\le L-j$, with values in $[0,1]$.
Suppose
\begin{align}
 e^{aM}\E_Q(1-u_M)&\le1-\delta/2,\label{cls:eq:first}\\
 \sum_{M\le m<L-j} e^{a(m+1)}\E_Q|u_{m+1}-u_m|
       &\le\delta/8,\qquad
 \E_{Q,E}u_{L-j}\le\delta/8.\label{cls:eq:remaining}
\end{align}
Then the conditional probability of success at $j$
under $\mathbb Q$ on $Q$ is at least $\delta/4$.
\end{lem}

\begin{proof}
On paths of failure $H$, every nonnegative
$\mathcal F_{j+m}$-measurable test $v$ satisfies
\[
                 \E_{Q,E}(\ind_H v)\le e^{am}\E_Q v.
\]
Indeed, retain all level $j+m$ cells meeting $H$ in
positive $\mathbb Q$-mass. On each one $x_{j+m}/x_j$
is at most $e^{am}$. The estimate follows by summation,
even though $H$ need not be measurable at this level.
On $H$ use
\[
  1\le 1-u_M+u_{L-j}+\sum_{M\le m<L-j}|u_{m+1}-u_m|.
\]
Multiply by $\ind_H$, average on $Q\cap E$ and use
the test bound on the first term and each difference.
The last value can be bounded without the indicator.
This gives at most $1-\delta/4$.
\end{proof}

\begin{defn}\label{cls:def:witness}
A cell $Q$ of a grid admits a test against $E$ with
constants $\delta,C,\beta>0$ if some $u$ on $Q$ satisfies
\begin{equation}\label{cls:eq:test}
  0\le u\le1,\quad u=0\text{ a.e.\ on }E\cap Q,\quad
  \E_Q u\ge\delta,\qquad
  \E_Q|u-u_m|\le C e^{-\beta m}\quad(m\ge1),
\end{equation}
where $u_m$ is its average on descendants $m$ levels down.
\end{defn}

\begin{prop}\label{cls:pr:count}
Let $E$ be contained in each of $J$ root cubes of
volume $V$ in $\R^r$, with dyadic subdivisions. Suppose
that almost every point of $E$ belongs to at least
$N$ cells admitting tests with common constants, among
the first $n$ levels of these grids, counting the grids
separately. Then for $a>0$ depending only on the test
constants,
\begin{equation}\label{cls:eq:tree}
           |E|\le V\exp\left(-\frac{\delta}{4J}
                             (a+e^{-a}-1)N\right).
\end{equation}
\end{prop}

\begin{proof}
Take $|E|>0$, $0<\delta<1$, and use normalized volume
on each root. First choose $M$ large enough for the
sum in \eqref{cls:eq:remaining} using \eqref{cls:eq:test}
and any $0<a\le\beta/2$. Then reduce $a$ so
$e^{aM}(1-\delta)\le1-\delta/2$.
There are only finitely many cells to use. Select
one test on each. On the cells of positive $E$-mass
the terminal condition follows from convergence
in mean on $Q$ and vanishing on $Q\cap E$, by taking
one sufficiently large $L$ for all cells. By
Lemma~\ref{cls:lem:witness} the expected number of successes
over the grids is at least $\delta N/4$ under normalized
volume on $E$. Apply Lemma~\ref{cls:lem:grow} in each grid.
\end{proof}

We record two details for applying this estimate.
For a fixed bounded region take two large intervals
of equal length in each coordinate which both contain
that region in their interiors, with starting points
differing by one third of the length. Use all $2^r$
products. At each level the two sets of endpoints in
one coordinate are separated by one third of the
current side modulo the side. Every point is at distance
at least one eighth of the side from all faces in some
grid. In particular a ball centred there fits in a
dyadic cube with side between $16$ and $32$ times
its radius whenever the radius is small enough.

Secondly, suppose that after scaling $Q$ to a unit cube
a test has approximants $v_l$ with
\begin{equation}\label{cls:eq:lips}
    \E_Q |u-v_l|\le C e^{-\beta l},\qquad
    \Lip(v_l)\le C e^{C l},\qquad l\ge l_0.
\end{equation}
Then the last inequality of \eqref{cls:eq:test} follows
with new constants. Replace $u$ by $v_l$ before
averaging, paying at most twice the approximation
error, and use $C\sqrt r\,2^{-m}e^{Cl}$ for the
oscillation. Take $l$ a small positive multiple of
$m$, rounded down. Uniform bounds for finitely many
small $m$ follow from $0\le u\le1$.

\section{Inputs and uniformity}\label{cls:sec:inputs}

We give the estimates from Chapters~\ref{ch:stationary}--\ref{ch:prescribed} that will be
used. The constants below can be chosen separately for
the two fixed systems of Theorem~\ref{cls:th:compare}.
When products are formed using $q$, their length counts
letters of that system. A $q$-word $v$ is represented by
a specified $p$-word of length between $|v|$ and
$C|v|$. Thus for some $C$,
\begin{equation}\label{cls:eq:dominate}
             \mu_p\ge e^{-C|v|}(S_v)_*\mu_p .
\end{equation}
This uses a single cylinder at a time. There is no
assumption that the encodings of different $q$-words
give disjoint cylinders in the $p$ system.

\subsection{Smoothing estimates}

Use a nonnegative smooth radial kernel $\varphi$ supported
in the unit ball, of integral one and bounded below by
a positive constant on the half ball. Write $\varphi_h$
for the mass-one dilation to scale $h$.
Suppose $D_p>r$. By Theorem~\ref{proj:thm:image} and
Proposition~\ref{proj:prop:increments} we have

\begin{equation}\label{cls:eq:reg}
 \|g_p\|_t\le C,\quad
 \|g_p-\varphi_h*g_p\|_1\le C h^\beta,\quad
 \|\varphi_h*g_p\|_{C^1}\le C h^{-r-1}
                 \quad (0<h<1)
\end{equation}
for some $t>1$, $\beta>0$. For the middle inequality,
one can average the translation differences, using
the fractional Sobolev estimate on a bounded support.
Indeed the integral of $\|g_p(\cdot+z)-g_p\|_t^t$
over $|z|\le h$ is $O(h^{r+st})$ for regularity $s$.
Use H\"older on the support and then in $z$.
In particular the estimates are uniform for orthonormal
row projections and for submersions with bounded
$C^{L_0}$ norm and minimum stretch onto the target
bounded away from zero on a common neighbourhood
of the support. Here $L_0$ is a sufficiently large
fixed finite order. We use bounded values in
$C^{L_0}$, allowing subtraction of a constant.

One more uniformity will be useful. Suppose all the
maps have bounded derivatives up to a sufficiently
high fixed order on a common neighbourhood and
\begin{equation}\label{cls:eq:type}
 \max_{0\le i\le j_0}\|D^i(\wedge^r df)(x)\|\ge c_0>0
\end{equation}
on that neighbourhood for a fixed $j_0$. We use this
condition for analytic families. A single analytic map
with the germ hypothesis satisfies it on a smaller
neighbourhood by compactness.
The estimates \eqref{cls:eq:reg}, as well as the constants
in the increment estimates of Proposition~\ref{proj:prop:increments},
are uniform here. To detail why, the only
nondegeneracy estimate on $f$ in that proof is the
angle bound of Proposition~\ref{proj:prop:angle}.
For a prefix of length $k$ in the system in use,
expand
\[
   (\wedge^r df)(b_v+G_v x)\,(\wedge^r G_v)
\]
in the tail variable $x$. Choose $J\ge j_0$ so that
$\lambda^{J+1}<\lambda_-^{r+j_0}$, using the constants
for the system in use. The coefficient norm through
degree $J$ is at least $c\lambda_-^{(r+j_0)k}$ by
\eqref{cls:eq:type} and the inverse bounds in every slot.
The remainder is at most $C\lambda^{(J+1)k}$ on the
support. These uniform estimates are exactly those
used there, with the small-ball estimate against the
joint law of the tail point and left plane. The other
bounds on the map in the smoothing argument involve
only the neighbourhood and finitely many derivative
bounds. In particular no uniform assumption about
the size of a complex domain of analyticity is needed.

The constants can also be used near a fixed $p$ with
$D_p>r$. The proof of Section~\ref{proj:sec:variation} works
for rows at each position in a common small complex
neighbourhood in the affine hyperplane with coordinate
sum one. At real positive rows it gives the actual
density and uniform estimates. We explain openness
of the dimension condition in Section~\ref{cls:sec:set}.

\subsection{Random products}

For either iid law write $G_v=U D V$ for a singular
decomposition with columns on the left and rows on
the right. The singular values are in decreasing order.
For $n=|v|$, apart from probability $C e^{-cn}$,
\begin{equation}\label{cls:eq:gap}
           \sigma_{i+1}(G_v)/\sigma_i(G_v)\le e^{-\gamma_0 n}
                  \qquad(1\le i<d)
\end{equation}
for a fixed $\gamma_0>0$ by simplicity and the product
estimates in Sections~\ref{proj:sec:products} and~\ref{proj:sec:angles}. We use arbitrary
measurable choices of singular frames. Let $U_1$ be
the first $r$ columns, $V_1$ the first $r$ rows, and
$D_1$ the corresponding diagonal block. For each
sufficiently small $\gamma>0$,
\begin{equation}\label{cls:eq:angle}
       \sigma_r(df_{b_v} U_1)\ge e^{-\gamma n}
\end{equation}
also holds except with probability $C e^{-c_\gamma n}$,
for all large $n$. This is the prefix estimate in
Section~\ref{proj:sec:transfer}, from the angle estimate just
discussed and exponential approximation by the
prefix left plane and point. It is valid for a
$q$-prefix with the given $f$, since $K_q\subset K$.
These probability bounds are locally uniform in the
positive weights. Indeed the failure events are on
$n$ letters and their probabilities near the reference
weights increase by at most $e^{\eps n}$ for arbitrarily
small fixed $\eps$ on shrinking the neighbourhood.

Finally $K$ is Zariski dense in $\R^d$ if it is not
a singleton, by Lemma~\ref{proj:lem:affine}. The affine
semigroup is then Zariski dense in the affine group,
so a polynomial vanishing on the orbit of one point
of $K$ vanishes everywhere. This applies also to
every $S_v K$ by invertibility.

\section{The scalar case}\label{cls:sec:real}

We prove the inverse moment on the entire image.
We will also need estimates that survive a change of
scale inside an arbitrary cylinder.

\begin{lem}\label{cls:lem:family}
Let $f$ be a scalar observation, $K$ nonsingleton.
Fix $x_0\in K$. Put
\begin{equation}\label{cls:eq:norm}
  d_v=\diam f(S_vK),\qquad
  F_v(x)=\frac{f(S_vx)-f(S_vx_0)}{d_v}.
\end{equation}
All $d_v$ are positive. The $F_v$ have uniformly
bounded norms of every fixed finite order on a
common neighbourhood of $K$ and satisfy
\eqref{cls:eq:type} there with common constants.
There is $\theta>0$ such that for all $v,i$,
\begin{equation}\label{cls:eq:ratio}
    d_{vi}\ge\theta d_v .
\end{equation}
The statements are uniform for polynomials of
bounded degree whose nonconstant coefficient norm
is one.
\end{lem}

\begin{proof}
The observation cannot be constant on $S_v K$.
We justify this assertion also for analytic maps.
By the germ assumption, some derivative of one of
the orders $1,\ldots,j$ has norm at least $c>0$ at
each point of a compact neighbourhood of $K$.
Take $J\ge j$ with $\lambda^{J+1}<\lambda_-^j$.
For $|v|=n$ large let $P_v$ be the degree $J$
Taylor polynomial of $f(b_v+G_v x)-f(b_v)$ at zero.
Its coefficient norm $l_v$ satisfies
$l_v\ge c'\lambda_-^{jn}$, by applying the inverse
matrix to every slot of the relevant derivative.
On any fixed ball containing $K$ the remainder is
$O(\lambda^{(J+1)n})$ in every fixed $C^k$ norm.
For derivatives of order at most $J$ this follows
by Taylor expansion of that derivative with the
chain factors retained. Higher orders carry at
least $J+1$ chain factors. The argument of $f$ lies
in the chosen neighbourhood for all large $n$.

After division by $l_v$ every subsequential limit
along long words is a polynomial with nonconstant
coefficient norm one, and every sequence has a
convergent subsequence. Here and below we take
subsequences for the indicated finite orders, or
use a diagonal argument. Each such polynomial has
positive oscillation on $K$ and on every $S_i K$
by Zariski density. Hence $d_v\asymp l_v$ and
$d_{vi}\ge c'' l_v$ for all large $n$. This proves
positivity also for shorter words by passing to
one extension. The limits of $F_v$ along long
words are nonconstant polynomials. On a fixed
compact ball the maximum of the norms of their
derivatives of orders $1$ to $J$ is bounded below
at each point, uniformly by compactness.
This proves the assertions after including the
finitely many short words and reducing the common
neighbourhood if needed.

For a polynomial family one can simply subtract
the constant coefficient after composition, then
divide by the nonconstant coefficient norm. The
result lies in the same compact family. Its
oscillations on $K$ and the $S_iK$ are bounded
below uniformly by the same argument.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{cls:th:scalar}]
By Section~\ref{cls:sec:inputs} the density $a_v$ of
$(F_v)_*\mu_p$ satisfies \eqref{cls:eq:reg} uniformly
and is supported on $[-1,1]$. For a fixed small
$c_1>0$ put $u_v=\min(1,(a_v-c_1)_+)$. Then
\begin{equation}\label{cls:eq:mean}
    0\le u_v\le1,\qquad \int u_v\ge c_2>0 .
\end{equation}
Indeed choose $H>1$ such that the integral of
$a_v$ where $a_v>H$ is at most $1/4$, using
$t>1$. Also take $2c_1\le1/4$. The integral of
$(a_v-c_1)_+$ where $a_v\le H$ is at least $1/2$,
so $c_2=1/(2H)$ works. Applying the same truncation
to $\varphi_{e^{-l}}*a_v$ gives the approximations
in \eqref{cls:eq:lips} in normalized coordinates.

Take $y\in F$ and a small $h>0$. Following an
address of a point over $y$, take the first $v$
with $d_v\le h/16$. Then
\begin{equation}\label{cls:eq:hit}
       \theta h/16<d_v\le h/16,\qquad
       |v|\le C(1+|\log h|),\qquad p_v\ge c h^{C_1}.
\end{equation}
Here $p_v$ denotes the product probability. The upper
bound for the length uses uniform contraction and
the Lipschitz bound on $K$. In any interval $Q$ of
length $h$ with $y$ at least $h/8$ from the ends,
use the function
\[
          u(w)=u_v\big((w-f(S_vx_0))/d_v\big).
\]
Its essential support lies inside $Q$ since both $y$
and every point of $f(S_vK)$ lie at distance at most
$d_v$ from each other. Its mean on $Q$ is bounded below
by \eqref{cls:eq:mean}. The normalized estimates
\eqref{cls:eq:lips} on $Q$ follow from \eqref{cls:eq:hit}.
By the cylinder contribution to $\rho_p$, almost
everywhere on $\{u>0\}$,
\[
                      g_p(w)\ge c_1 p_v/d_v\ge c' h^{C_1}.
\]
In particular, for $E_\eps=\{w\in F:g_p(w)<\eps\}$
this is a test against $E_\eps$ whenever
$\eps^\xi\le h\le h_0$ and $\eps$ is sufficiently small,
with $\xi>0$ fixed and $\xi C_1<1$.

Use the two translated grids of Section~\ref{cls:sec:tree}.
At every level in the indicated range each point of
$E_\eps$ has a qualifying interval in at least one
grid. Thus \eqref{cls:eq:tree} gives
\begin{equation}\label{cls:eq:small}
                    |E_\eps|\le C\eps^\zeta
                         \qquad(0<\eps<1)
\end{equation}
for some $\zeta>0$. Integrate in layers to get
\eqref{cls:eq:inverse} for any $0<b<\zeta$. The same
proof works uniformly for $F_v$ as starting maps.
Indeed normalizing a descendant gives $F_{vw}$
for the word $w$, and the initial Lipschitz bounds
are uniform. It also proves
\begin{equation}\label{cls:eq:thick}
       |F\cap (y-h,y+h)|\ge c h
                         \quad(y\in F,\ 0<h\le h_0)
\end{equation}
with the same uniformities by using the positive
mean and support of the test.

It remains to pass from polynomials to distances.
For a centre $z$ write $R=|z|$ and $A=\sqrt{1+R^2}$.
On the distance set in the variable $u\ge0$ use
\[
       \psi(u)=(u^2-R^2)/A,\qquad
       \psi(|x-z|)=(|x|^2-2\ip{x}{z})/A .
\]
These polynomials in $x$ have nonconstant coefficient
norm bounded above and below. On the distance set
$\psi'(u)=2u/A$ is uniformly bounded above. For every
Borel subset $H$ of that set one has
$|\psi(H)|\ge c|H|^2$. For bounded $R$ this follows
by integrating the derivative and moving $H$ to
the origin. For $R$ larger than twice a fixed ball
radius containing $K$, the derivative is bounded
below and $|H|$ is uniformly bounded. The power
lower bound of Theorem~\ref{cls:th:scalar} for $\psi(H)$
therefore gives a uniform lower bound $c|H|^C$
for the distance law on $H$, with $C>1$.
The distance law has a density by substitution.
Taking $H$ to be the part of the distance set where
that density is below $\eps$ proves a uniform
estimate of the form \eqref{cls:eq:small} and hence
the inverse moment. Unit linear functionals are
already in the polynomial family.
\end{proof}

\division{comparison}{Comparing the observed laws}{Comparison in higher rank}
The last singular direction can be much shorter than
the first. We take sections along this direction and test
the laws at its scale. The coordinate systems depend on the
word, so the same points have to pass the test at many scales.

\section{Coordinates at a vector observation}\label{cls:sec:chart}

We turn to Theorem~\ref{cls:th:compare}. We prove it
by induction in $r$, including uniformity over
orthonormal row projections, and more generally over
families with a common neighbourhood, bounds on the
maps through sufficiently high finite order, and
\eqref{cls:eq:type} with common constants. Such families
can include smooth submersions. The input estimates
in Section~\ref{cls:sec:inputs} hold for the smooth
submersions as well. Uniformity is local in the pair
of weight vectors.

For the initial step $r=1$, the scalar result gives the
comparison for linear maps by H\"older and
\eqref{cls:eq:reg} for $q$. In fact the argument below
also proves the comparison for $r=1$ directly, with
the first $r-1$ coordinates replaced by a point.
We shall only need the induction hypothesis for
orthonormal projections.

Take a $q$-word $v$ of length $n$ satisfying
\eqref{cls:eq:gap} and \eqref{cls:eq:angle}. All claims below
are for $n$ sufficiently large. The constants in the
singular value estimates refer to the $q$-system.
Let $P=V_1$, an $r$-row frame. Fix a ball $\mathcal B$
about zero containing $K$ in its interior.
We first normalize all long axes, then choose output
coordinates which are nearly Euclidean in physical
space. The latter step is important when the angle
in \eqref{cls:eq:angle} is small.

\begin{lem}\label{cls:lem:coordinates}
There exist decreasing positive numbers
$\Delta_1,\ldots,\Delta_r$, a submersion $T_v$
on $\mathcal B$ and an injective chart $\Phi_v$ such
that, with $\Delta=\diag(\Delta_i)$,
\begin{equation}\label{cls:eq:representation}
              f(S_vx)=\Phi_v(\Delta T_v x).
\end{equation}
Put $h_v=\Delta_r$. There is $b>0$ such that for all sufficiently
small $\gamma>0$ the following hold:
\begin{align}
 \|T_v-P\|_{C^{L_0}(\mathcal B)}&\le C e^{-bn},
        & \max_{i<r}\Delta_r/\Delta_i&\le C e^{-bn},
                                             \label{cls:eq:chartest}\\
    e^{-C n}&\le h_v\le C e^{-bn},
        &h_v&\asymp \sigma_r(df_X G_v)
                        \quad(X\in S_v K).     \label{cls:eq:clock}
\end{align}
An empty maximum is zero. Signs in $P$ can be chosen
to give \eqref{cls:eq:chartest}. On a ball of radius
$R_0\Delta_1$ the chart and its inverse onto its image
have Lipschitz constants at most two and the absolute
Jacobian lies between $2^{-r}$ and $2^r$. Here $R_0$
can be any sufficiently large fixed constant, with
the starting length allowed to depend on it.
\end{lem}

\begin{proof}
Write $M=df_{b_v} U_1$, $\Psi(z)=f(b_v+U_1 z)$.
Use the chart of Section~\ref{proj:sec:fibre}. In detail,
$\|M^{-1}\|\le e^{\gamma n}$. On a ball at zero
of radius $c e^{-\gamma n}$ the derivative perturbation
is less than half the minimum stretch at zero. The
local inverse $\Xi$ exists on a ball of radius
$c'e^{-2\gamma n}$ about $f(b_v)$ by contraction
after multiplication by $M^{-1}$. Its derivatives up
to order $L_0+1$ are bounded by $C e^{C\gamma n}$
by differentiating the inverse identity. This ball
contains all $f(b_v+G_vx)$ for $x\in\mathcal B$,
and the same holds upon multiplying all short axes
by any number in $[0,1]$. At multiplier zero
$D_1^{-1}\Xi(f(S_vx))$ with that modification equals
$P x$. Differentiating in the multiplier gives
\[
  \|D_1^{-1}\Xi\circ f\circ S_v-P\|_{C^{L_0}}
       \le C e^{C\gamma n}
                         \sigma_{r+1}(G_v)/\sigma_r(G_v).
\]
There is a short-axis factor in every term and
$D_1^{-1}$ acts only once.

Take a singular decomposition
\[
                 M D_1=O\Delta R^{\mathsf T}.
\]
By the minimum and maximum stretches of $M$,
\begin{equation}\label{cls:eq:singular}
             e^{-\gamma n}\sigma_i(G_v)
                \le\Delta_i\le C\sigma_i(G_v)
                                     \qquad (1\le i\le r).
\end{equation}
The leading right $i$-space of $M D_1$ differs
from the first $i$ coordinate plane by at most
$C e^{\gamma n}\sigma_{i+1}(G_v)/\sigma_i(G_v)$
for $i<r$. Indeed on the orthogonal complement of
the coordinate plane the operator has norm at most
$C\sigma_{i+1}(G_v)$, whereas the first $i$
singular values are at least $\Delta_i$.
By subtracting successive plane projections we may
therefore choose signs so that $\|R-I\|\le C e^{-bn}$.
For $r=1$ take $R=1$. Put
\[
     T_v=R^{\mathsf T}D_1^{-1}\Xi\circ f\circ S_v,
             \qquad \Phi_v(z)=\Psi(M^{-1}O z).
\]
This gives \eqref{cls:eq:representation} and
\eqref{cls:eq:chartest}, choosing $\gamma$ small after
$L_0$. The derivative of $\Phi_v$ differs from $O$
by $O(e^{2\gamma n} R_0\Delta_1)$ on the stated ball.
This tends to zero. The mean value inequality on the
convex ball gives both Lipschitz bounds and injectivity.

For \eqref{cls:eq:clock} use \eqref{cls:eq:singular}. The
replacement of $M$ by $df_X U_1$ in $M D_1$ is a
left multiplication by $I+O(\lambda^n e^{\gamma n})$.
The omitted short block in $df_X G_v$ has norm at
most $C\sigma_{r+1}(G_v)=o(\Delta_r)$, so the last
singular values are comparable. This avoids multiplying
an error at the longest axis by the inverse shortest
axis.
\end{proof}

Along one address the point $X$ in \eqref{cls:eq:clock}
may be kept fixed. The quantity $\sigma_r(df_XG_v)$,
if positive, decreases upon taking the next letter
by a factor between the smallest letter stretch
and the largest letter norm. Consequently a dyadic
side comparable to $h_v$ with fixed comparison constants
can be assigned to only a bounded number of the
retained times along a path, even when the retained
times are not consecutive.

Let $a_v$ now denote the density of $(T_v)_*\mu_p$,
and $a_P$ that of $P_*\mu_p$. They satisfy
\eqref{cls:eq:reg} uniformly, as do the corresponding
densities for $\mu_q$ and the projections onto the
first $r-1$ coordinates of these maps when $r>1$.
The estimates on $T_v$ use the fixed ball rather
than the original chart of $f$. It follows that
\begin{equation}\label{cls:eq:TV}
                         \|a_v-a_P\|_1\le C e^{-b_1 n}
\end{equation}
for some $b_1>0$. Indeed regularize at radius $e^{-bn/2}$
and use \eqref{cls:eq:chartest} and the gradient $L^1$
norm of the kernel to compare the regularizations.

\section{Vertical sections at many times}\label{cls:sec:windows}

Write $P'$ for the first $r-1$ rows of $P$. We use
$z\in\R^{r-1}$ horizontally and $u\in\R$ vertically.
In rank one the horizontal space is a point with
unit mass. Take $R_1$ so large that $[-R_1+2,R_1-2]^r$
contains all normalized supports in Section~\ref{cls:sec:chart}.
Put $I=[-R_1,R_1]$. For an arbitrary orthonormal
$r$-row $P$ let
\[
  a_{P,m}=\varphi_{e^{-m}}*a_P,\qquad
  \tau(s)=\min(1,(s-c_*)_+).
\]
The number $c_*>0$ will be fixed shortly. Set
\begin{align*}
  A_m(P,x)&=\int_I\tau(a_{P,m}(P'x,u))\dd u,\\
  B_m(P,x)&=\int_I|a_{P,m+1}(P'x,u)-a_{P,m}(P'x,u)|\dd u .
\end{align*}
These expressions are unchanged by independent sign
changes in the rows of $P$. They are Lipschitz in
$(P,x)$ for $x$ in a fixed ball with bound $C e^{Cm}$.
Indeed $\varphi$ is radial and one can integrate
the kernels directly against $\mu_p$ using their
gradient bounds.

\begin{lem}\label{cls:lem:section}
Assume \eqref{cls:eq:compare} for the first $r-1$ rows,
uniformly in the rows, if $r>1$. Given any $\eta>0$
there exist $c_*,d_0,\beta_0>0$ such that uniformly
in $P$, for $x$ of law $\mu_q$ and all large $m$,
\begin{equation}\label{cls:eq:windowprob}
   \PP\{A_m(P,x)<4d_0\}<\eta,\qquad
   \PP\{B_m(P,x)>e^{-\beta_0 m}\}\le C e^{-c m}.
\end{equation}
\end{lem}
\begin{proof}
The density $b_P(z)=\int_I a_P(z,u)\dd u$ of the
horizontal $p$-law is at least $\kappa>0$ at
$z=P'x$ outside an event of probability less than
$\eta/4$, uniformly, by the inverse moment in
\eqref{cls:eq:compare}. For $r=1$ take $\kappa=1$.
For a nonnegative integrable function $H$ on the
horizontal space,
\begin{equation}\label{cls:eq:usebase}
        \PP\{H(P'x)>v\}\le C(\|H\|_1/v)^\theta ,
                   \qquad v>0 ,
\end{equation}
with some $\theta>0$, by \eqref{cls:eq:reg} for the
horizontal $q$-law, or directly in rank one.
By \eqref{cls:eq:reg} for $a_P$, the function
$\int_I a_P(z,u)\ind_{\{a_P(z,u)>H_0\}}\dd u$ has
$L^1$ norm at most $C H_0^{1-t}$. Choose $H_0>1$
large so it is at most $\kappa/4$ at $P'x$ except
with probability less than $\eta/4$.
Take $c_*|I|\le\kappa/4$. Then
$\int_I\tau(a_P(P'x,u))\dd u\ge\kappa/(2H_0)$
on the retained points. Replacing $a_P$ by
$a_{P,m}$ costs at most $C e^{-\beta m}$ in the
$L^1$ norm of the vertical integral of the absolute
difference. Apply \eqref{cls:eq:usebase}, fixing
$4d_0<\kappa/(2H_0)$. The same argument for
two consecutive smoothings proves the second bound
on taking $\beta_0$ small.
\end{proof}

Let $P_n$ be the first $r$ right singular rows of
the length $n$ prefix of a $q$-address and $x_n$
its tail point after $n$ letters. Singular frames are
chosen as functions of the finite word alone. For
each fixed observation we estimate the probability of
bad addresses. Uniform constants do not require a
common exceptional set for different observations.
The next lemma
addresses the dependence across times.

\begin{lem}\label{cls:lem:many}
For some $\alpha>0$ as small as needed and every
sufficiently large fixed $M$, outside probability
$C_M e^{-c_M N}$, at least $N/2$ times $n\in[N,2N]$
satisfy \eqref{cls:eq:gap}, \eqref{cls:eq:angle} and
\begin{align}
 A_M(P_n,x_n)&\ge 2d_0,\label{cls:eq:coarse}\\
 B_m(P_n,x_n)&\le 2e^{-\beta_0 m}
                   \qquad(M\le m\le\lfloor\alpha n\rfloor).
                                             \label{cls:eq:fine}
\end{align}
Here the constants of Lemma~\ref{cls:lem:section} are
taken with a sufficiently small fixed $\eta$.
\end{lem}
\begin{proof}
We spell out a finite-window argument. The following
counting observation is a variant of Lemma~\ref{proj:lem:intervals}.
Suppose a bad event assigned to an interval of letters
is determined by those letters and has probability
at most $C e^{-c l}$ for interval length $l$.
Allow a fixed number of event types per interval.
For any fixed $\xi>0$, apart from probability
$C'e^{-c'N}$, the union of bad intervals of length
at least $l_0$ in a box of length $O(N)$ has size
less than $\xi N$ if $l_0$ is sufficiently large.
In fact successively select a longest interval and
discard those meeting it. The selected disjoint
intervals have total length at least $\xi N/3$ if
the assertion fails. A specified selection has
probability at most $C^k e^{-c\xi N/3}$ by independence.
Counting the $2k$ endpoints in order, with
$k=O(N/l_0)$, costs at most
$\exp(O(N\log l_0/l_0)+O(\log N))$ including types.
Increasing $l_0$ proves the observation.

For a positive integer $l\le n$, form $P_n^{(l)}$
using only the last $l$ letters before the cut, including
letter $n$. Form $x_n^{(l)}$ using only the next
$l$ letters and a fixed terminal point of $K_q$.
It differs from $x_n$ by $O(\lambda^l)$.
Failure of the singular gaps \eqref{cls:eq:gap} on any
suffix of length $l\ge l_0$ is an interval event
as above. Outside their union, for each $l\ge l_0$
up to $n$,
\begin{equation}\label{cls:eq:windowclose}
             \|P_n-P_n^{(l)}\|\le C e^{-b_2 l}
\end{equation}
after suitable row signs. Indeed prepending one
letter changes the leading right $i$-space by at most
the condition number of that letter times the current
$i$th gap ratio. This follows by testing on the bottom
right space as in the proof of Lemma~\ref{cls:lem:coordinates}.
Use this for $i\le r$, sum over suffix lengths, and
subtract consecutive plane projections. Signs do
not affect the tests.

Choose a fixed large integer $L_1$ so that using
$l=L_1 m$ changes either test by at most
$\tfrac14 e^{-\beta_0 m}$ on these good positions,
by \eqref{cls:eq:windowclose} and the Lipschitz bounds.
Take $\alpha<1/(2L_1)$ and $l_0=L_1 M$.
The truncated frame and point use disjoint sets of
letters. For any prescribed truncated frame the
truncated point can be coupled to a fresh point
of law $\mu_q$ with error at most $C\lambda^l$.
Thus the event that the truncated $B_m$ exceeds
$\tfrac32e^{-\beta_0 m}$ has probability at most
$C e^{-cm}$ by Lemma~\ref{cls:lem:section}. It is an
interval event of length $2L_1m$. The counting
observation, applied again with $M$ sufficiently large,
handles all these lengths together. All intervals
used are inside $[1,3N]$.

For $A_M$ the truncated value falls below $3d_0$
with probability less than $\eta$ per time by the
same independent comparison. Split times into
residue classes modulo $2L_1 M$. Within each class
the events are independent. The elementary binomial
tail bound shows that the fraction of failures is
at most $2\eta$ except with probability exponentially
small in $N$, since $M$ is now fixed. Finally use a
union bound for \eqref{cls:eq:gap} and \eqref{cls:eq:angle}
on the actual prefixes of lengths $N$ through $2N$.
Take for instance $\xi=\eta=1/20$ in these arguments,
and increase the minimum $N$ to absorb rounding.
\end{proof}

\section{Tests on the scale of the last axis}\label{cls:sec:proof}

Keep the notation of Sections~\ref{cls:sec:chart}
and~\ref{cls:sec:windows}. We prove the comparison
and its asserted uniformities. Let $v$ be a retained
prefix of length $n$, $x=x_n$ the tail point, and put
\[
 z_0=(T_v x)',\qquad l_i=h_v/\Delta_i\ (i<r),\qquad
                  B_v=\prod_{i<r}[-l_i,l_i].
\]
The prime denotes the first $r-1$ coordinates.
The rectangle of interest is $(z_0+B_v)\times I$.
In the scalar case $|B_v|=1$ by convention. For a
function $b$ write
\[
       \|b\|_{v,z_0}=\frac1{|B_v|}
             \int_{z_0+B_v}\int_I |b(z,u)|\dd u\dd z .
\]
A function of $u$ alone has its ordinary $L^1(I)$ norm.

\subsection{Approximation on the rectangle}

\begin{lem}\label{cls:lem:rectangle}
For $\alpha$ small and $M$ large as in
Lemma~\ref{cls:lem:many}, outside an additional event of
probability $C e^{-cN}$, at each time $N\le n\le 2N$
satisfying \eqref{cls:eq:gap}, \eqref{cls:eq:angle},
\eqref{cls:eq:coarse} and \eqref{cls:eq:fine}, there are
functions $b_m$ for $m\ge M$ with
\begin{align}
 b_M(z,u)&=a_{P,M}(P'x,u), \label{cls:eq:initial}\\
 \|a_v-b_m\|_{v,z_0}&\le C e^{-\beta_1 m},\qquad
             \Lip(b_m)\le C e^{Cm}.             \label{cls:eq:rectreg}
\end{align}
Here $P=P_n$. The constants in \eqref{cls:eq:rectreg}
are independent of $M$.
\end{lem}
\begin{proof}
Keep the prefix fixed. Its independent tail still
has law $\mu_q$ before the tests of
Section~\ref{cls:sec:windows}. The variable $z_0$ obeys
\eqref{cls:eq:usebase} with the same type of constants,
by \eqref{cls:eq:reg} for $(T_v)'$.
For any nonnegative $H\in L^1(\R^r)$,
\[
             \int \|H\|_{v,z}\dd z\le\|H\|_1
\]
by Fubini, independently of the eccentricity of $B_v$.
Thus with $J=\lfloor\alpha n\rfloor$ we have
\[
 \begin{split}
  \|a_v-a_{P,J}\|_{v,z_0}&\le e^{-\beta_2 J},\\
  \|a_v-\varphi_{e^{-m}}*a_v\|_{v,z_0}
          &\le e^{-\beta_2 m}\qquad(m>J)
 \end{split}
\]
apart from conditional probability $C e^{-cJ}$.
Use \eqref{cls:eq:TV}, \eqref{cls:eq:reg}, the horizontal
bound just noted and a geometric sum over $m$,
with $\beta_2$ small. We can therefore impose these
requirements at all the indicated times with the
stated cost. In particular, we have not conditioned
on passing a test involving the tail.

For $m>J$ take the indicated smoothing of $a_v$ as
$b_m$. For $M\le m\le J$ take
$b_m(z,u)=a_{P,m}(P'x,u)$. The last of these differs
from $a_{P,J}(z,u)$ on our rectangle by at most
$C e^{CJ-bn}$, by \eqref{cls:eq:chartest}, since
$|z-P'x|\le C e^{-bn}$. Reduce $\alpha$ so this is
exponentially small in $J$. The sign choice in
Lemma~\ref{cls:lem:coordinates} is used for the actual
$P$ here, and leaves the preceding integral tests
unchanged. Now sum \eqref{cls:eq:fine} from $m$ to $J-1$
for the intermediate differences. This proves
\eqref{cls:eq:rectreg} with a fixed $\beta_1>0$.
\end{proof}

\subsection{Returning to physical space}

Take a smooth cutoff $0\le\chi\le1$ in the rectangle
which equals one on the half-width horizontal box
times $[-R_1+1,R_1-1]$ and vanishes near the boundary.
Use a fixed product cutoff in the variables
$((z_i-z_{0,i})/l_i)_{i<r}$ and $u$.
The vertical support of the function in \eqref{cls:eq:initial}
lies in the indicated smaller interval. By
\eqref{cls:eq:coarse}, \eqref{cls:eq:initial} and
\eqref{cls:eq:rectreg}, increasing $M$ once,
\begin{equation}\label{cls:eq:retain}
       \|\chi\,\tau(a_v)\|_{v,z_0}
                  \ge 2^{-(r-1)}2d_0-C e^{-\beta_1 M}>c>0 .
\end{equation}
Choose $R_0$ in Lemma~\ref{cls:lem:coordinates} to include
the scaled rectangles with a margin. Transport this
function as a scalar test $u_v$, without a Jacobian
factor, by
\begin{equation}\label{cls:eq:physical}
              (z,u)\longmapsto \Phi_v(\Delta(z,u))
\end{equation}
and extend by zero. Its support lies in a ball
of radius $C_0 h_v$ about $Y=f(S_vx)$, by the
Lipschitz bound and the choice $l_i\Delta_i=h_v$.
Choose a cube $Q$ as after Proposition~\ref{cls:pr:count}
containing this ball, of side comparable to $h_v$.
Since the absolute Jacobian in \eqref{cls:eq:physical}
is comparable to $\det\Delta$ and
\[
                 |B_v|\det\Delta=2^{r-1} h_v^r,
\]
the mean of $u_v$ on $Q$ is bounded below by a
positive constant. Replacing $\tau(a_v)$ by
$\tau(b_m)$ gives \eqref{cls:eq:lips}. In fact the
inverse map in \eqref{cls:eq:physical}, followed by
horizontal rescaling by $1/l_i$, has Lipschitz
constant $O(1/h_v)$, which is bounded after scaling
$Q$ to unit size. The cutoff vanishes in a collar
of the boundary, so zero extension preserves the
Lipschitz estimate. For a pair of points on opposite
sides, one can stop the segment at its first exit.
This proves the approximation claim.

The same change of variables applied to the measure
in \eqref{cls:eq:dominate} gives, almost everywhere on the
positive set of $u_v$,
\begin{equation}\label{cls:eq:testpositive}
          g_p\ge \frac{e^{-Cn}c_*}{2^r\det\Delta}
                       \ge e^{-C_2 n}.
\end{equation}
We have used one represented word, with no summation
over words.

\begin{proof}[Proof of Theorem~\ref{cls:th:compare}]
Set $\eps_N=e^{-3C_2 N}$ and
$E_N=\{y\in F:g_p(y)<\eps_N\}$. In the fixed grids
mark all cells of levels up to $C_3 N$ admitting
tests against $E_N$ with the constants just obtained.
For $C_3$ large the good addresses in
Lemmas~\ref{cls:lem:many} and~\ref{cls:lem:rectangle}
give values in at least $cN$ marked cells. Indeed
\eqref{cls:eq:testpositive} gives vanishing on $E_N$ up to a
null set, and \eqref{cls:eq:clock} bounds the multiplicity and
range of levels. Membership in at least $cN$ marked cells
defines a Borel set $H_N$ without selecting addresses, and
$\rho_q(H_N^c)\le C e^{-c'N}$.

By Proposition~\ref{cls:pr:count} applied to $H_N\cap E_N$,
its volume is exponentially small, since tests against $E_N$
work against subsets. By \eqref{cls:eq:reg} its $\rho_q$-mass
is exponentially small too. Thus $\rho_q(E_N)\le C e^{-c''N}$.
Integrate in layers, using $\rho_q(F)=1$, to get the first
assertion of \eqref{cls:eq:compare}.

Write $a=1-1/t$. Splitting at $g_p=\eps$ gives
$\rho_q(A)\le C(\eps^b+(\rho_p(A)/\eps)^a)$.
For positive mass take $\eps=\rho_p(A)^{a/(a+b)}$,
giving the comparison exponent $ab/(a+b)$.
For zero mass let $\eps\downarrow0$. The choices were uniform
under the bounds of Sections~\ref{cls:sec:inputs}
and~\ref{cls:sec:chart}, in particular over row projections.
This closes the induction, since rank one needs no horizontal
comparison.

\end{proof}

\division{change}{Changing the weights on a fibre}{Changing the weights on a fibre}
The two observed laws may have exactly the same null
sets. What happens to the conditional laws? The likelihood
of an initial word contains a correction from its tail.
We locate the letters responsible for this correction.

\section{Probabilities of the same word on a fibre}\label{cls:sec:post}

For the comparisons of conditional laws, unless otherwise indicated,
the probability vectors refer to the same list.
Set $\Pi_r(v)=\prod_{i=1}^r\sigma_i(G_v)$.
Let $g_{p,v}$ be the density of $(f\circ S_v)_*\mu_p$.
Write $p_y[v]$ for the conditional probability of
the first $n$ letters being $v$ given $Y=y$.
For the countable collection of words take versions
satisfying
\begin{equation}\label{cls:eq:bayes}
               p_y[v]=p_v\, g_{p,v}(y)/g_p(y)
                       \qquad(g_p(y)>0)
\end{equation}
almost everywhere. By Theorem~\ref{cls:th:compare}
applied to $f$ and to $f\circ S_v$, all these
probabilities have the same zero sets for two
supercritical vectors, up to null sets. The
almost everywhere convention on the fibres below
uses this common measure class.

\begin{thm}\label{cls:th:posterior}
Assume $D_p,D_q>r$. Sample with $q$ and put
$V=\omega|n$. For $u>0$,
\begin{equation}\label{cls:eq:tails}
 \addr_q\{|\log(g_{p,V}(Y)\Pi_r(V))|>u\}\le C e^{-cu}
                                           \qquad(n\ge1).
\end{equation}
The same bound holds for
$\log p_Y[V]-\log p_V+\log\Pi_r(V)$ and for
\[
              \log\frac{q_Y[V]}{p_Y[V]}-\log\frac{q_V}{p_V}.
\]
The constants are locally uniform in $p,q$.
\end{thm}

\begin{proof}
For $1\le u\le n$, use \eqref{cls:eq:gap} and
strengthen \eqref{cls:eq:angle} to
$\sigma_r(df_{b_v}U_1)\ge e^{-\gamma u}$, losing
probability $C e^{-cu}$. This is the estimate
in Lemma~\ref{proj:lem:cylinder} for the sampling law
$q$. To see local uniformity in this strengthened
form, apply the angle bound at scale $e^{-\gamma u}$
to the limiting point and plane. Approximation by
a prefix of length $\lceil C_0 u\rceil$ loses
probability exponentially small in $u$ and has
error $o(e^{-\gamma u})$ otherwise, by contraction
and the singular gap estimates summed over future
lengths. The finite test probability at the reference
weights therefore transfers to nearby weights with
a factor at most $e^{\eps u}$ for arbitrarily small
fixed $\eps$. Comparison with the length $n$ prefix
uses the same convergence bound, taking $\gamma$
small. We can ignore bounded $u$ by changing constants.

On each retained word, \eqref{cls:eq:representation} holds
with the absolute Jacobian of \eqref{cls:eq:physical}
between $2^{-r}e^{-r\gamma u}\Pi_r(v)$ and $C\Pi_r(v)$.
This uses $\det\Delta=|\det(df_{b_v}U_1)|\Pi_r(v)$.
Given the prefix, $T_v x_n$ has the normalized $q$-law.
The density of the normalized $p$-law there has a
uniform negative moment by Theorem~\ref{cls:th:compare}
for the submersions $T_v$, and a uniform positive
moment by \eqref{cls:eq:reg} and H\"older. Use the
coordinates lemma with the required higher finite order
in place of $L_0$, possible since $f$ is analytic.
Taking $r\gamma<1/2$ proves \eqref{cls:eq:tails} in this
range. The bound at $n$ covers $n<u\le A n$ for any
fixed $A$ by changing the exponent.

For larger $u$ we give the details because a uniform
estimate on the normalized charts of \emph{all} words
is not available in rank $r>1$. First $g_{p,v}\le g_p/p_v$
and $p_v\ge e^{-C n}$. The random variable $g_p(Y)$
under $q$ has a positive moment. This handles the upper
tail for $A$ large. For the lower tail we may suppose
that $e^{-u}/\Pi_r(v)\le e^{-u/2}$. Fix a small
$\xi>0$, put $N=\lfloor\xi u\rfloor$, and then choose
$A$ large enough that $N>n$. Use the good addresses
of Sections~\ref{cls:sec:windows} and~\ref{cls:sec:proof}
at times $N\le k\le2N$. The probability of their
complement is $O(e^{-cN})$ under the original
$q$-sampling. For a fixed prefix $v$ of length $n$,
the tests furnished along these addresses beginning
with $v$ now satisfy
\[
             g_{p,v}\ge e^{-C_2 k}
                      \quad\text{a.e.\ on the positive test set}.
\]
Indeed, in \eqref{cls:eq:dominate} one need only pay
the $p$-probability of the continuation from $n+1$
to $k$, then apply $f\circ S_v$. Take $2C_2\xi<1/2$.
The marking argument of Section~\ref{cls:sec:proof}
gives a set of volume at most $C e^{-c'N}$ containing
the values on these good addresses where
$g_{p,v}<e^{-u/2}$. There are at most $M^n$ choices
of $v$. After fixing $\xi$, take $A$ so large that
$(\log M)/A<c'\xi/2$. Their union still has
exponentially small volume in $u$. The excluded
address probability is paid just once. Use
\eqref{cls:eq:reg} for $\rho_q$. This proves the lower
tail and finishes \eqref{cls:eq:tails}.

The random variables $\log g_p(Y)$ and $\log g_q(Y)$
under $q$ have exponential tails by
Theorem~\ref{cls:th:compare} and \eqref{cls:eq:reg}.
Apply \eqref{cls:eq:bayes} first with $p$ and then with
$q$. The factors $\Pi_r(V)$ cancel in the difference.
\end{proof}

\begin{cor}\label{cls:cor:word}
For some $s_0,C_0,C_1>0$ and all words of length $n$,
\begin{equation}\label{cls:eq:wordcost}
 \int g_{q,v}^{1+s}g_{p,v}^{-s}
               \le C_0 e^{C_1 n\dist(s,[-1,0])}
                     \qquad(-1-s_0\le s\le s_0,\ s\text{ real}).
\end{equation}
Products on a common zero set are read as zero.
\end{cor}
\begin{proof}
Inside $[-1,0]$ the bound is H\"older. Under the
law $g_{q,v}(y)\dd y$ the tail of the absolute
log ratio above $u$ is at most
$\min(1,C e^{C'n-cu})$ by \eqref{cls:eq:tails}, applied
twice and divided by $q_v$. Integrate this bound
starting at $2C'n/c$, taking $s_0<c/2$. Interchange
$p,q$ at the other endpoint.
\end{proof}

For a first consequence fix $p,q$. For almost every
$y$, under $q_y$ the two logarithmic errors in
Theorem~\ref{cls:th:posterior} are almost surely
$O(\log(2+n))$ by Borel--Cantelli and disintegration.
In particular the likelihood ratio has the same
exponential rate as for the iid laws. We shall obtain
the constant term in the corresponding relative
entropy in Section~\ref{cls:sec:cumulants}.

\section{Changing the tail at a distant cut}\label{cls:sec:cut}

The conditional probability of an entire word need
not be close to its original probability. Yet a change
of all the letters after a long prefix has very little
effect on the observed law. We prove a form that
allows arbitrary phases before the cut. The proof
also identifies a correction for a nonlinear expression
in two likelihoods.

Throughout Sections~\ref{cls:sec:cut}--\ref{cls:sec:counts}
let $p,q$ be two fixed positive vectors with
$D_p,D_q>r$. Write
\[
                 \mathcal U=\{w:w_i>0,\ \textstyle\sum w_i=1,\
                                                  D_w>r\}.
\]
Let $w\in\mathcal U$ be a reference vector, which
may differ from both $p$ and $q$. For a word $v$
write
\begin{equation}\label{cls:eq:complex}
 F_v(s,y)=g_{q,v}(y)^{1+s} g_{p,v}(y)^{-s}
\end{equation}
using real logarithms, and zero wherever either
density is zero. By Theorem~\ref{cls:th:compare} this
convention removes only common zeros up to null
sets. For an orthonormal $r$-row $P$ write $a_{j,P}$
for the density of $P_*\mu_j$, $j=p,q,w$.
Define
\begin{align}
 C(P,s)&=\int_{\R^r} a_{q,P}^{1+s} a_{p,P}^{-s}\dd x,
     & C(w,s)&=\int_{\Gr(r,d)} C(P,s)\dd\nu_w(P).
                                                  \label{cls:eq:factor}
\end{align}
The integral in the first expression depends only
on the row space. The law $\nu_w$ is stationary
for the right action of the matrices on row spaces
with probabilities $w$. In particular $C(w,0)=C(w,-1)=1$.

\begin{thm}\label{cls:th:splice}
For each $w\in\mathcal U$ there is a complex
neighbourhood $U$ of $w$ in the hyperplane of
coordinate sum one, and $\epsilon>0$, with the
following properties.
\begin{enumerate}[label=(\roman*)]
\item $C(z,s)$ extends holomorphically in $z\in U$
and $s$ near the real segment $[-1,0]$.
For almost every $y$,
\begin{equation}\label{cls:eq:splice}
    \sum_{|v|=n} z_v F_v(s,y)
          = C(z,s) g_z(y)+O_y(e^{-c n})
\end{equation}
locally uniformly in these variables. Here $z_v$ is
the product of the entries along $v$ and $g_z$ is
the analytic continuation of the density from real
probability vectors.
\item For all $|\theta_i(j)|\le1$ and real
$z\in U$ with positive entries,
\begin{equation}\label{cls:eq:phases}
 \left\|\sum_{|v|=n} z_v \prod_{i=1}^n\theta_i(v_i)
                 (g_{p,v}-g_{q,v})\right\|_1
                             \le C e^{-c n}.
\end{equation}
\end{enumerate}
The estimates in (i) also hold on any prescribed
bounded range of imaginary parts of $s$ with
$-1-\epsilon<\Re s<\epsilon$, on reducing $U$ and
$\epsilon$ as necessary.
\end{thm}

We first prove two estimates used in the proof.
All functional estimates of complex functions use
the absolute value. In the discussion of $s$ we
always bound its imaginary part by a fixed constant.

\subsection{Truncating a likelihood ratio}

Consider three densities $a=(a_w,a_q,a_p)$ of
common bounded support in the sense that they vanish
outside a fixed ball. We suppose they have the
uniform estimates
\begin{equation}\label{cls:eq:triple}
   \max_i\|a_i\|_t\le C,\qquad
            \max_{i,j}\int a_i a_j^{-b}\le C
                                      \qquad(t>1,\ b>0),
\end{equation}
with the inverse moments integrated against $a_i$.
These hold for the projections and the sufficiently
regular normalized submersions above, by
Theorem~\ref{cls:th:compare}, using the same three laws.
For uniformity over the normalized family we use
\eqref{cls:eq:reg} and the last paragraph of the proof
in Section~\ref{cls:sec:proof}, with the derivative and
stretch bounds of Sections~\ref{cls:sec:inputs}
and~\ref{cls:sec:chart}.
Write $F_s(a)=a_q^{1+s}a_p^{-s}$. For
$0<\delta<1/4$ let $\chi_\delta$ be a piecewise
linear cutoff on $[0,\infty)$ between zero and one,
equal to one on $[2\delta,1/(2\delta)]$ and zero
outside $[\delta,1/\delta]$, linear on both intervening
intervals. Define on nonnegative triples
\[
 B_{\delta,s}(a)=\frac{F_s(a)}{a_w}
                       \prod_{i=w,q,p}\chi_\delta(a_i),
\]
extended by zero at zero entries. Its supremum and
Lipschitz constant are at most $C\delta^{-C}$, by
differentiation on the support of the cutoff.

\begin{lem}\label{cls:lem:truncate}
For sufficiently small $\epsilon>0$, uniformly when
$-1-\epsilon\le\Re s\le\epsilon$,
\begin{equation}\label{cls:eq:cutoff}
           \|F_s(a)-a_w B_{\delta,s}(a)\|_1\le C\delta^c .
\end{equation}
Also $\int F_s(a)$ is H\"older continuous in the
triple with respect to $L^1$, with common constants
under \eqref{cls:eq:triple}.
\end{lem}
\begin{proof}
Every one of the three laws gives mass $O(\delta^{c_0})$
to the region where any density is outside
$[2\delta,1/(2\delta)]$. Use the inverse moments at
the lower end, and the $L^t$ bound and H\"older at the
upper end. On $-1\le\Re s\le0$,
$|F_s|\le a_p+a_q$. A little beyond the two endpoints
use Cauchy--Schwarz with respect to $a_q$ or $a_p$.
For example
$\int (a_q/a_p)^{2\epsilon} a_q$ is uniformly bounded
for $4\epsilon\le\min(b,t-1)$ by a second application
of Cauchy--Schwarz. This proves \eqref{cls:eq:cutoff}.
The function $a_w B_{\delta,s}(a)$ on triples has
Lipschitz constant $C\delta^{-C}$ including across
the boundary. Balance the resulting $L^1$ error
against \eqref{cls:eq:cutoff}.
\end{proof}

In particular $C(P,s)$ is uniformly H\"older in $P$.
For nearby planes choose nearby orthonormal frames.
As in \eqref{cls:eq:TV}, smoothing at the square root of
their distance gives an $L^1$ difference bounded by
a power of that distance. Holomorphy in $s$ follows
either by the uniform truncation or by dominated
convergence using slightly larger exponents.

\subsection{Removing a weight of mean zero}

Let $\mathcal M(B)$ be the signed or complex image
law of $Y$ from $\addr_w$ weighted by a bounded
function $B$ on addresses. For any product
$\Theta=\prod_i\theta_i(\omega_i)$, with
$|\theta_i(j)|\le1$ and only finitely many positions
used, we have
\begin{equation}\label{cls:eq:productreg}
 \|\mathcal M(\Theta)-\varphi_h*\mathcal M(\Theta)\|_{\TV}
                                  \le C h^\beta .
\end{equation}
This is the conclusion of Section~\ref{proj:sec:transfer}
for the class of product weights there. Indeed the
telescoping bound holds uniformly for those weights
and gives the translation estimate, or just take
$h=e^{-k}$ with $k$ a positive integer throughout.
The total variation norm here is the full $L^1$ norm
for a density.

Suppose $B$ has mean zero conditional on the first
$k$ letters under $\addr_w$, and is a linear combination
of product weights as above with sum of absolute
coefficients at most $H$. Then for fixed $c_0>0$
sufficiently small,
\begin{equation}\label{cls:eq:zero}
                       \|\mathcal M(B)\|_{\TV}\le C H e^{-c_0 k}.
\end{equation}
In fact the smoothed law has norm at most
$C H\lambda^k/h$. Subtract inside each length $k$
prefix the kernel at the image of one fixed continuation.
This integrates to zero against $B$ on that prefix
and the $L^1$ kernel cost follows by the gradient bound.
Use \eqref{cls:eq:productreg} for the remainder and take
$h$ comparable to $\lambda^{k/2}$. In particular
the estimate still works with exponentially many
product weights, provided their total coefficient
cost has sufficiently small exponential rate.

\section{The finite window across the cut}\label{cls:sec:terminal}

Use the notation of Section~\ref{cls:sec:cut}. A word
$v$ of length $n$ is sampled with $w$ for the
estimates in this section. For a word $a$ let $P_a$
denote an orthonormal frame of the first $r$ right
singular rows of $G_a$. At ties use any fixed choice.

\begin{lem}\label{cls:lem:replace}
Take a small fixed $\kappa>0$ and put
$l=\lfloor\kappa n\rfloor$. Write $v^-$ for the last
$l$ letters of $v$. For all sufficiently small fixed
$\epsilon>0$ in Theorem~\ref{cls:th:splice} there exist
complex functions $B(a,b;s)$ of two $l$-letter words,
holomorphic in $s$, with $\sup|B|\le e^l$ for large
$n$, such that
\begin{align}
 \sum_{|v|=n} w_v
 \left\|F_v(s,y)\dd y-
   (f\circ S_v\circ\cod)_*
    \big(B(v^-,\omega|l;s)\addr_w\big)\right\|_{\TV}
                          &\le C e^{-c n},\label{cls:eq:replace}\\
 \left|\sum_{|b|=l} w_b B(a,b;s)-C(P_a,s)\right|
                          &\le C e^{-c n}
                              \quad(|a|=l).     \label{cls:eq:replace2}
\end{align}
\end{lem}

\begin{proof}
Except with probability $C e^{-c_1 l}$ assume
\eqref{cls:eq:gap}, \eqref{cls:eq:angle} and
$\|P_v-P_{v^-}\|\le C e^{-c_1 l}$ up to signs.
The last assertion follows by summing the suffix
gap estimates as in \eqref{cls:eq:windowclose}. These
are one-time estimates without frequency requirements.
On such words use the coordinates of
Lemma~\ref{cls:lem:coordinates}, taking sufficiently
many derivatives for all three laws. Let
$a_{i,v}$ denote the density of $(T_v)_*\mu_i$,
$i=w,q,p$. In these coordinates $F_v(s,y)\dd y$
is the pushforward of $F_s((a_{i,v})_i)$ times
volume. This holds because the exponents in
\eqref{cls:eq:complex} sum to one, so the Jacobian
appears exactly once. We can choose row signs in
both frames compatibly, since all approximations
below commute with simultaneous row sign changes.
For all three densities \eqref{cls:eq:TV} and its
frame variant give
\begin{equation}\label{cls:eq:three}
     \|a_{i,v}-a_{i,P_{v^-}}\|_1\le C e^{-c_2 l}.
\end{equation}

Put $m=\lfloor\zeta l\rfloor$ with $\zeta>0$
sufficiently small. For a frame $P$ let
$A_{P,m}=(\varphi_{e^{-m}}*a_{i,P})_i$.
For a word $b$, $x_b$ is the point given by $b$
and one fixed infinite extension. Use
\begin{equation}\label{cls:eq:function}
 B(a,b;s)=B_{\delta,s}\big(A_{P_a,m}(P_a x_b)\big),
                  \qquad\delta=e^{-\zeta' m}
\end{equation}
with $\zeta'>0$ small. In particular $B$ depends
only on the indicated letters, and it is defined
also on the exceptional words.

Here are the errors in \eqref{cls:eq:replace}. First
replace $F_s((a_{i,v})_i)$ by
$a_{w,v}B_{\delta,s}((a_{i,v})_i)$, at cost
$C\delta^c$ by Lemma~\ref{cls:lem:truncate}. Next replace
the triple inside $B_{\delta,s}$ by $A_{P_{v^-},m}$.
The $L^1$ difference of the triples is at most
$C(e^{-c_2l}+e^{-\beta m})$ by \eqref{cls:eq:three}
and \eqref{cls:eq:reg}. For a uniform $L^t$ density $a$
and nonnegative $e$,
\[
          \int a\min(1,e)\le C\|e\|_1^{1-1/t}.
\]
Thus the replacement costs at most
$C\delta^{-C}(e^{-c_2 l}+e^{-\beta m})^{1-1/t}$.
The resulting signed law is obtained by weighting
the tail of law $w$ by this function of $T_v x$,
where $x=\cod(\omega)$ is the tail point.
We replace $T_v x$ in that function by
$P_{v^-}x_{\omega|l}$. By contraction and the frame
estimates this costs at most
$C\delta^{-C}e^{Cm}e^{-c_3l}$, using the derivative
bounds on the smoothings.

All these errors are exponentially small in $l$
by taking $\zeta$ sufficiently small and then
$\zeta'$ sufficiently small. The supremum bound
can be taken to be $e^{\xi l}$ for any fixed $\xi>0$
by reducing $\zeta'$ and taking $n$ large.
On the discarded prefixes use
\eqref{cls:eq:wordcost} for the first term and this
supremum estimate for the second. Taking
$\xi<\min(1,c_1/2)$ and then $\epsilon$ sufficiently
small relative to $c_1\kappa$ absorbs both contributions.
One may use a fixed larger strip for the truncation
on good prefixes before this final reduction.
For \eqref{cls:eq:replace2} apply the same comparisons
with $P_a$ itself in place of the normalized map
$T_v$ and the same frame on both sides. There is
then no bad word or frame error. This proves the
claim for every suffix.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{cls:th:splice}]
We give the coefficient estimates in detail. Use the
address reference $\addr_w$ and write
\[
       D_k(z)=\prod_{i=1}^k z_{\omega_i}/w_{\omega_i},
               \qquad |D_k(z)|\le e^{\eta k}
\]
with $\eta>0$ as small as required by shrinking $U$.
All earlier exponential estimates averaged with $w_v$
remain valid with $|z_v|$ in place of $w_v$ upon
paying $e^{\eta n}$. Take $\kappa$ first so small
that for large $n$
\begin{equation}\label{cls:eq:cost}
                (1+2\log M)l<c_0(n-l)/3
\end{equation}
with $c_0$ from \eqref{cls:eq:zero}. Use
Lemma~\ref{cls:lem:replace} with this $\kappa$ and
finally take $\eta$ small compared with all the
exponents obtained.

By \eqref{cls:eq:replace}, the left side of
\eqref{cls:eq:splice} as a density can be replaced in
$L^1$ up to an exponential error by the law weighted
by $D_n(z)$ times the window $B$ across the cut.
Replace $B$ by its mean in the $l$ letters following
the cut. The difference has conditional mean zero given
the first $n$ letters. Expanding the window by the
indicators of its possible words and multiplying by
$D_n(z)$ gives a sum of product weights with coefficient
cost at most $2e^{\eta n+l}M^{2l}$. Thus \eqref{cls:eq:zero}
and \eqref{cls:eq:cost} justify this replacement with
exponential error. The same reasoning holds with
additional phases $\theta_i$ on the first $n$
letters. By \eqref{cls:eq:replace2} the new window
is $C(P_{v^-},s)$ up to exponential error. At
$s=-1,0$ it is one in both cases, proving
\eqref{cls:eq:phases} by subtraction.

For the first assertion, with no phases, replace
$C(P_{v^-},s)$ by
\[
                    C_l(z,s)=\sum_{|a|=l} z_a C(P_a,s).
\]
This time the difference multiplied by $D_n(z)$
has mean zero given the first $n-l$ letters, since
$\sum_i z_i=1$. Its coefficient cost is at most
$C(e^{\eta n}M^l+e^{\eta(n+l)})$.
Use \eqref{cls:eq:zero} again. We have obtained
\begin{equation}\label{cls:eq:truncated}
       C_l(z,s)\mathcal M(D_n(z))
\end{equation}
up to a total variation error $O(e^{-cn})$.

The $C_l$ converge locally uniformly at exponential
rate. Compare successive lengths by prepending
one letter, using the coordinate sum one.
Outside a suffix event of $w$-probability $C e^{-cl}$
the row space change is $O(e^{-cl})$, by
\eqref{cls:eq:gap} and the one-step argument for
\eqref{cls:eq:windowclose}. Use H\"older continuity
of $C(P,s)$ and absorb $e^{\eta(l+1)}$.
For real $z$ the limit is $C(z,s)$ in
\eqref{cls:eq:factor}: the leading right space of
an iid product converges in law to $\nu_z$, by
reversing the order and taking transposes. This
constructs the claimed holomorphic extension.

Likewise $\mathcal M(D_n(z))$ converges in $L^1$
at exponential rate. Its next increment is the
image weighted by $D_{n+1}(z)-D_n(z)$ with zero
conditional mean at $n$, so use \eqref{cls:eq:zero}
with cost at most $2e^{\eta(n+1)}$. At real $z$
the limit has density $g_z$ by weak convergence.
This also constructs its continuation. Substitution
in \eqref{cls:eq:truncated} proves the desired exponential
$L^1$ estimate.

Finally use the holomorphic submean inequality in
a slightly larger polydisc and Fubini on each
successive difference, first for the density
approximations and then for the errors in
\eqref{cls:eq:splice}. The $L^1(\dd y)$ norm of the
pointwise supremum on a smaller polydisc is still
exponentially small. Summing with a smaller positive
exponential weight gives the assertion for almost
every $y$, including local uniformity and the same
conclusion for each fixed derivative by Cauchy's
formula. Countably many polydiscs suffice. Density
versions on overlapping real neighbourhoods agree
by continuity after checking a countable dense set.
\end{proof}

\section{Relative entropy and conditional fluctuations}\label{cls:sec:cumulants}

Here and in the next section a complex power of a
positive real number uses its real logarithm.
Omit words of zero conditional mass in all sums,
using the common zero sets. For a complex parameter
$s$ define
\[
 Z(s)=\sum_i q_i^{1+s}p_i^{-s},\qquad
 w_i(s)=q_i^{1+s}p_i^{-s}/Z(s),\qquad
 Z_{n,y}(s)=\sum_{|v|=n}q_y[v]^{1+s}p_y[v]^{-s}.
\]
The middle expression is used where the denominator
does not vanish.

\begin{thm}\label{cls:th:likelihood}
At every real $s_*$ in $[-1,0]$ with
$w(s_*)\in\mathcal U$, for almost every $y$ in
the common measure class one has
\begin{equation}\label{cls:eq:renyi}
    \frac{Z_{n,y}(s)}{Z(s)^n}
        =\frac{g_p(y)^s}{g_q(y)^{1+s}}\,
                     C(w(s),s) g_{w(s)}(y)+O_y(e^{-cn})
\end{equation}
locally uniformly on a complex neighbourhood of $s_*$.
In particular the assertion holds at both endpoints.
The same full-measure set can be used at all such
$s_*$. The limiting factor is strictly positive
on the real part of these neighbourhoods, reduced
if necessary.
\end{thm}
\begin{proof}
By \eqref{cls:eq:bayes} the left side is
$g_p(y)^s/g_q(y)^{1+s}$ times the left side of
\eqref{cls:eq:splice} at $z=w(s)$. Apply
Theorem~\ref{cls:th:splice} and a countable cover.
Strict positivity of $C$ at real parameters follows
from the common positive sets of the row densities.
For simultaneous positivity of $g_z(y)$ use
Section~\ref{cls:sec:common}, which does not require
the present theorem.
\end{proof}

Let $\kl(q\Vert p)=\sum_i q_i\log(q_i/p_i)$ and
use $q_y^n,p_y^n$ for the finite distributions on
words. Taking the derivative at zero gives
\begin{align}
 \kl(q_y^n\Vert p_y^n)
   ={}& n\kl(q\Vert p) + \log\frac{g_p(y)}{g_q(y)}
          + \left.\frac{\diff}{\diff s}\log g_{w(s)}(y)
                                              \right|_{s=0}
                                                       \notag\\
      &\quad +\int \kl(a_{q,P}\Vert a_{p,P})\dd\nu_q(P)
                                     +O_y(e^{-c n}).
                                                \label{cls:eq:KL}
\end{align}
Here the divergence of densities is defined by
integrating $a_{q,P}\log(a_{q,P}/a_{p,P})$.
Indeed $C(w,0)=1$ identically, so the derivative
in the stationary law contributes nothing at zero.
Differentiation of $C(P,s)$ under the integral
is justified by the two-sided power moments in
Lemma~\ref{cls:lem:truncate}. Higher derivatives of
the logarithm in \eqref{cls:eq:renyi} give the constant
terms in all fixed cumulants. The logarithms are
analytic near zero for each of the indicated $y$
and all sufficiently large $n$ by locally uniform
convergence and the value one at zero.

\subsection{The distribution of the correction}

Let $K_n$ be the vector of counts of the first
$M-1$ letters in the prefix, and write $\bar q$
for the first $M-1$ coordinates of $q$.
For the sampled word put
\[
  R_{n,y}(v)=\log\frac{q_y[v]}{p_y[v]}-\log\frac{q_v}{p_v}.
\]
For almost every $y$, under $q_y$,
\begin{equation}\label{cls:eq:jointlimit}
 \left(\frac{K_n-n\bar q}{\sqrt n},R_{n,y}\right)
      \ \longrightarrow\ 
 \left(\mathcal N,\log\frac{g_p(y)}{g_q(y)}
                   +\log\frac{a_{q,P}(U)}{a_{p,P}(U)}\right)
                        \quad\text{in distribution}.
\end{equation}
Here $P$ has law $\nu_q$ and $U$ has density $a_{q,P}$
given $P$. The Gaussian $\mathcal N$, independent of
$(P,U)$, is centred with covariance
$\Sigma_{ij}(q)=q_i\ind_{\{i=j\}}-q_i q_j$.
In particular the spatial density of the observation
enters this correction through just a shift.

To verify \eqref{cls:eq:jointlimit}, for a row of parameters
$t$ put $t_M=0$, $m(t)=\sum q_i e^{t_i}$ and
$z_i(t)=q_i e^{t_i}/m(t)$. Then
\begin{equation}\label{cls:eq:both}
 \E_{q_y} e^{\ip{t}{K_n}+sR_{n,y}}=
  m(t)^n\frac{g_p(y)^s}{g_q(y)^{1+s}}
            \left(C(z(t),s)g_{z(t)}(y)+O_y(e^{-cn})\right).
\end{equation}
This follows by substitution, since the original
word ratio has been removed. Use $t$ purely imaginary
of order $1/\sqrt n$, subtract the mean in the exponent
and expand $\log m$ at zero. For $s$ purely imaginary
the limit of the other factor is precisely the
characteristic function of the indicated second
coordinate. Use countably many bounded ranges in
Theorem~\ref{cls:th:splice} and the continuity theorem.

\section{Exact counts and the order of the letters}\label{cls:sec:counts}

For $k=(k_1,\ldots,k_M)$ nonnegative integers of sum
$n$, let $\mathcal T_k$ be the words with these counts,
and set
\[
    H_k(s,y)=\frac{1}{|\mathcal T_k|}
                      \sum_{v\in\mathcal T_k} F_v(s,y),
         \qquad G(z,s,y)=C(z,s)g_z(y).
\]
Derivatives in $z$ use the first $M-1$ coordinates.
We regard $K_n=k$ as specifying also the redundant
last count.

\begin{thm}\label{cls:th:types}
For almost every $y$ in volume, for each compact
subset of $\mathcal U$, uniformly for $z=k/n$ in
that subset,
\begin{equation}\label{cls:eq:types}
 H_k(s,y)=G(z,s,y)-
   \frac{1}{2(n-1)}\sum_{i,j<M}\Sigma_{ij}(z)
                 \partial_{ij}G(z,s,y)+O_y(n^{-2}).
\end{equation}
This holds locally uniformly for $s$ on a complex
neighbourhood of $[-1,0]$, possibly depending on
the compact subset. In particular, for almost every
$y$ of the common measure class,
\begin{equation}\label{cls:eq:typeprob}
 \frac{p_y\{K_n=k\}}{\addr_p\{K_n=k\}}
 =\frac1{g_p(y)}
    \left(g_z(y)-\frac{\sum_{i,j<M}\Sigma_{ij}(z)
                       \partial_{ij}g_z(y)}{2(n-1)}
                  +O_y(n^{-2})\right).
\end{equation}
\end{thm}

Formula \eqref{cls:eq:typeprob} is the expansion of
Theorem~\ref{proj:thm:counts} with the locality
restriction on the type removed. The second-order term
is unchanged. The law whose tail follows the specified
prefix can be far from the type.

\begin{proof}
Use a finite cover by small neighbourhoods of real
reference vectors $w$ as in Theorem~\ref{cls:th:splice}.
Fix one such neighbourhood. For
$t\in[-\pi,\pi]^{M-1}$ put $t_M=0$ and
\[
 m_z(t)=\sum_j z_j e^{\ii t_j},\qquad
 \mathcal A_n(z,t,s,y)=\sum_{|v|=n}z_v
      e^{\ii\ip{t}{K_n(v)}}F_v(s,y).
\]
In the pairing we always omit the redundant last
coordinate. For $|t|\le t_0$ with $t_0>0$ small,
Theorem~\ref{cls:th:splice} gives
\begin{equation}\label{cls:eq:smallfreq}
 \mathcal A_n(z,t,s,y)
   =m_z(t)^n G\big((z_j e^{\ii t_j}/m_z(t))_j,s,y\big)
                                   +O_y(e^{-cn}).
\end{equation}
Indeed the normalized row is in the complex
neighbourhood and $|m_z(t)|\le1$.

We need the other frequencies after extraction of
the specified coefficient. For $|t|\ge t_0$,
\begin{equation}\label{cls:eq:bigfreq}
           \|\mathcal A_n(z,t,s,\cdot)\|_1\le C e^{-c n}.
\end{equation}
Use \eqref{cls:eq:replace} and the first centring in the
proof of Theorem~\ref{cls:th:splice}. Up to exponential
error the law is given by the weight
\[
           D_n(z)e^{\ii\ip{t}{K_n}}C(P_{v^-},s).
\]
Smooth it at radius $h$ comparable to $\lambda^{n/4}$.
The approximation cost is at most
$C e^{\eta n} M^l h^\beta$ by \eqref{cls:eq:productreg}
and expansion in the last $l$ letters. Here we take
$\kappa$ in that proof sufficiently small initially,
then $\eta$ sufficiently small. In the smoothed law,
replace the position after $k_0=\lfloor n/2\rfloor$
letters by one fixed continuation, at $L^1$ cost
$C\lambda^{k_0}/h$. In this step $z$ is real positive,
so the absolute coefficient cost is bounded.
The intervening $n-l-k_0$ letters now integrate
to $m_z(t)^{n-l-k_0}$. Its modulus is exponentially
small uniformly, since the coordinate of zero phase
and all other coordinates have probabilities bounded
away from zero. This proves \eqref{cls:eq:bigfreq}.
The order of choices above does not require a lower
bound on $t_0$ before $\eta$ is chosen.

Integrate over $|t|\ge t_0$ to extract the coefficient
at $k$ for $z=k/n$. The integrated error is still
exponentially small in $L^1(\dd y)$. For a fixed $n$
there are only polynomially many possible types.
Use the holomorphic submean bound in $s$ on a slightly
smaller domain and sum with a small exponential weight.
Thus the coefficient error is $O_y(e^{-c'n})$
simultaneously for those types. Countable compact
exhaustions suffice.

For completeness we detail the extraction from
\eqref{cls:eq:smallfreq}. Expand $G$ to order three at
$z$ with displacement
\[
             d_j(t)=z_j(e^{\ii t_j}-m_z(t))/m_z(t).
\]
The integrated remainder is $O_y(n^{-(M-1)/2-2})$,
using $|m_z(t)|\le e^{-c|t|^2}$ and
$|d_j(t)|\le C|t|$ near zero. The Taylor terms after
multiplication by $m_z(t)^n$ extend to the whole cube
as polynomials in the phases, with exponentially
small contribution outside this neighbourhood. Divide
the coefficient by $\addr_z\{K_n=k\}\asymp n^{-(M-1)/2}$
by Stirling. On the left this gives $H_k$.
For a monomial $\prod_{j=1}^h d_{i_j}$ it gives
the mean of $\prod_{j=1}^h(\ind_{\{\omega_j=i_j\}}-z_{i_j})$
in a uniform ordering of the letters of type $k$,
since each factor replaces one characteristic function
by a centred one. The first moments vanish. The second
moments are $-\Sigma_{ij}(z)/(n-1)$, by summing over
distinct population positions. The third moments
are $O(n^{-2})$, since inclusion and exclusion leaves
twice the single-position sum divided by
$n(n-1)(n-2)$. This proves \eqref{cls:eq:types}.
Set $s=-1$ and use \eqref{cls:eq:bayes} and the constant
value of $p_v$ on $\mathcal T_k$ for \eqref{cls:eq:typeprob}.
\end{proof}

\begin{cor}\label{cls:cor:orders}
Fix $p,q\in\mathcal U$. For almost every $y$ in the
common measure class of the observed laws, the following
holds uniformly for types $z=k/n$ on each compact
subset of $\mathcal U$. For each such compact set,
all large $n$ have positive conditional probability
of that type under both laws. Write $p_{y,k},q_{y,k}$
for the laws of the ordering of the $n$ letters
given both the value and the counts. Then
\begin{equation}\label{cls:eq:order}
 \sum_{v\in\mathcal T_k}q_{y,k}(v)^{1+s}p_{y,k}(v)^{-s}
                         = C(z,s)+O_y(n^{-1}).
\end{equation}
As before the sum omits common zeros. In particular
\begin{align*}
 \sum_v\sqrt{q_{y,k}(v)p_{y,k}(v)}
          &=C(z,-1/2)+O_y(n^{-1}),\\
 \kl(q_{y,k}\Vert p_{y,k})
          &=\int\kl(a_{q,P}\Vert a_{p,P})\dd\nu_z(P)
                                             +O_y(n^{-1}).
\end{align*}
If $\mu_q\ne\mu_p$, then $C(z,-1/2)<1$ for every
$z\in\mathcal U$, with a uniform gap on compact
subsets. If $\mu_q=\mu_p$, the two order laws agree
exactly whenever defined, up to a null set of values.
\end{cor}

\begin{proof}
For the almost everywhere assertion take versions
as in Section~\ref{cls:sec:common}. Positivity of the
continuous function $z\mapsto g_z(y)$ on the compact
set gives a uniform lower bound. By \eqref{cls:eq:bayes}
the left side of \eqref{cls:eq:order} equals
\[
      H_k(s,y)\,H_k(-1,y)^s/H_k(0,y)^{1+s}.
\]
Use Theorem~\ref{cls:th:types}, and Cauchy's formula
for the derivative at zero.

Equality in the Hellinger affinity bound $C(z,-1/2)\le1$
would require $P_*\mu_p=P_*\mu_q$ for $\nu_z$-almost
every plane, hence every plane in its support by weak
continuity. For each $k\ge1$ the polynomial
$\int\ip{u}{x}^k\dd(\mu_p-\mu_q)(x)$ would then vanish
on their union. This union contains the orbit under
all transposed words of any nonzero vector in one
such plane, by stationarity and positive weights.
Zariski density makes that orbit Zariski dense in
$\R^d$. Hence the polynomial is identically zero.
All moments agree, giving equality of the compactly
supported measures. Continuity in $z$ gives uniformity.
Conversely if the measures coincide then so do the
two tail densities after every prefix. The within-type
letter probabilities cancel on normalization.
\end{proof}

For instance take any strongly separated system with
two distinct supercritical vectors. Their point laws
are different since a first cylinder determines its
letter. Equation~\eqref{cls:eq:order} detects a discrepancy
between the order laws even after fixing identical
counts and the same observed value. Without the
observation both order laws would be uniform.

\division{support}{Simultaneous and exceptional slices}{Simultaneous and exceptional slices}
We first construct a set of fibres on which many
probabilities can be used at once. We then bound the size
of the exceptional set for a scalar observation and turn the
statement for conditional measures into one for sets.

\section{A common set of fibres}\label{cls:sec:common}

It is important here that equivalence for every
\emph{pair} of vectors does not by itself produce one
exceptional set for uncountably many vectors.
We use positive finite approximations as well as
analyticity. This section depends only on
Theorem~\ref{cls:th:compare} and the estimates in
Section~\ref{cls:sec:inputs}.

\begin{thm}\label{cls:th:common}
Suppose $\mathcal U\ne\varnothing$.
For a fixed observation there are versions of the
densities and conditional laws with the following
properties for Lebesgue almost every $y$.
\begin{enumerate}[label=(\roman*)]
\item Either every $g_w(y)$, $w\in\mathcal U$, is
positive or every one vanishes. These functions of
$w$ are real analytic on $\mathcal U$. The same
assertions hold separately for every prefix density
$g_{w,v}(y)$.
\item In the positive case all the conditional address
laws $w_y$ are supported on $\cod^{-1}(f^{-1}(y))$
and have the same topological support. On each
cylinder they depend real analytically on $w$.
Every $w_y$ gives full mass to addresses generic
for the iid law $\addr_w$, meaning that the frequencies
of all finite strings converge to their product
probabilities. In particular these conditional laws
are pairwise mutually singular.
\item For $r=1$, almost every $y\in F$ is in the positive
case and the common support is the entire address fibre.
The spatial conditional laws have support exactly
$K\cap f^{-1}(y)$. Under strong separation these laws
are also pairwise mutually singular.
\end{enumerate}
\end{thm}

\begin{proof}
Choose a reference row $p$ with $D_p>r$. We give the uniform
estimates for word probabilities directly. In a sufficiently
small closed box $J$ about $p$ in probability coordinates,
put $H_m(w,y;v)$ equal to the joint density approximation
for the prefix $v$ of length $k$ and the observed value.
Specifically for $Bm\ge k$ use $w$ on the first $Bm$
letters, restrict to the event $[v]$, use $p$ on the
remaining letters and smooth the observation by
$\varphi_{e^{-m}}$. Here $B$ is a large fixed integer
from Proposition~\ref{proj:prop:increments}. We may use
complex rows in a slightly larger box $J'$.
For $m\ge1$, $Bm\ge k$,
\begin{equation}\label{cls:eq:common}
 \int\sum_{|v|=k}\sup_{w\in J'}
          |H_{m+1}(w,y;v)-H_m(w,y;v)|\dd y
                          \le C e^{C_1 k-c_1 m}.
\end{equation}
Indeed prescribe the first $k$ rows by point masses,
then multiply by $w_v$. These prescriptions and the
number of words cost at most exponential in $k$.
All other rows contribute at most $e^{\epsilon B(m+1)}$
to the product bound in that proposition, for
arbitrarily small fixed $\epsilon$ in a small enough
box. Use the holomorphic submean bound from a still
larger box to put the supremum inside the integral.
This proves \eqref{cls:eq:common} and includes $k=0$.

For almost every $y$ the limits exist locally
uniformly in $w$, with exponentially small errors
for each fixed $k$. By weak convergence, the limits
at real vectors give versions of $w_v g_{w,v}(y)$.
The empty word gives $g_w(y)$. Overlaps of boxes
and consistency of cylinder masses are handled
on one full-measure set by continuity and countable
dense subsets. Use a countable cover of $\mathcal U$
by the interiors of such boxes, possible by the
openness proved in Section~\ref{cls:sec:set}.

At real vectors $H_m$ is a nonnegative sum. In the
box, for any two real rows $w,w'$,
\[
 H_m(w',y;v)\le
       \left(\max_i w'_i/w_i\right)^{Bm} H_m(w,y;v).
\]
If the limit is zero at $w$, it is therefore zero
at all sufficiently near $w'$, using the exponential
error for this fixed prefix. The positive set is
also open by continuity. Apply the pairwise
equivalence of Theorem~\ref{cls:th:compare} to a countable
dense subset and to $f\circ S_v$, including the
empty prefix. For almost every $y$, a zero and
a positive value at any two weights would then
give the same discrepancy at two weights of this
countable subset. This establishes (i), without
connectedness of $\mathcal U$.

In the positive case \eqref{cls:eq:bayes} gives consistent
cylinder probabilities. The conditional law gives zero
to every cylinder whose compact observed image misses
$y$, directly by the finite approximations. Shrinking
cylinders prove the support assertion, and (i) gives
common support. To get simultaneous genericity, fix a
finite string and a positive rational tolerance. In
a small box about $p$, a violation at word length $k$
implies a deviation from its $p$-frequency by at least
half the tolerance. This last event $\mathcal E_k$
has $\addr_p$-probability at most $C e^{-c k}$ by
splitting starting positions into residue classes
modulo the string length and using the binomial bound.
Use only occurrences fully contained in the prefix.
Choose $m=\lceil A k\rceil$ with $A$ large in
\eqref{cls:eq:common}. The sum of the limiting joint
densities over $\mathcal E_k$ then differs from
the sum of the finite approximations by an amount
whose supremum in the box has integral $O(e^{-c'k})$.
By positivity the finite sum at $w$ is bounded by
$e^{\epsilon Bm}$ times that at $p$, which integrates
to $\addr_p(\mathcal E_k)$. Shrink the box after
choosing $A$. The supremum of these errors and
exceptional masses is summable for almost every
$y$. Divide at each $w$ by its positive density
and use Borel--Cantelli. A countable cover for
each test gives (ii). Distinct vectors have
disjoint sets of generic addresses.

Finally apply Theorem~\ref{cls:th:scalar} at one
reference row to every $f\circ S_v$. Outside one
null set, $g_{w,v}(y)>0$ whenever $y\in f(S_vK)$,
by (i). Thus every neighbourhood of every address
over $y$ has positive conditional mass. The assertion
about the spatial support follows by continuity and
compactness, and under strong separation the coding
is injective. All assertions for scalar observations
also hold for distance, by the one-to-one change
between radius and squared radius off the single
endpoint.
\end{proof}

\section{A dimension gap for exceptional values}\label{cls:sec:exc}

We prove the measure part of Theorem~\ref{cls:th:slices}.
The first step supplies a positive density version
outside a set of dimension strictly below one. The
second step constructs a probability on the exact
fibre there. We retain the strict gap for each fixed
lower bound $s<D_p-1$.

We use a simple covering observation. If $b_j\ge0$
is Lipschitz on the line with
$\int b_j\le C e^{-cj}$ and $\Lip(b_j)\le C e^{Cj}$,
then for $0<a<c$ the points where $b_j>e^{-aj}$
infinitely often form a set of Hausdorff dimension
at most $1-\eta$ for some $\eta>0$.
Indeed take $H$ large and use maximal disjoint
intervals of radius $e^{-Hj}$ centred on this event.
On each interval $b_j\ge e^{-aj}/2$. Their number
is at most $C' e^{(H-c+a)j}$, and triples cover.
The dimension bound follows by summing powers
of diameters. Only the exponents matter for a
uniform gap.

\subsection{Consistent conditional laws off a small set}

Take $r=1$, $D_p>1$. For a prefix $v$, including
the empty prefix, let
\[
        h_{v,m}(y)=p_v\,(\varphi_{e^{-m}}*g_{p,v})(y).
\]
For some $\xi,c>0$,
\begin{equation}\label{cls:eq:allshort}
   b_m(y)=\sum_{k\le\xi m}\sum_{|v|=k}
                 |h_{v,m+1}(y)-h_{v,m}(y)|
       \quad\text{satisfies}\quad
       \|b_m\|_1\le C e^{-cm},\qquad
       \Lip(b_m)\le C e^{3m}.
\end{equation}
This is \eqref{cls:eq:common} for the reference row,
taking $\xi$ sufficiently small. The derivative
bound follows by summing the prefix weights for
each $k$ and using the derivative of the kernel.
By the covering observation there is a set of
dimension at most $1-\eta$ off which $b_m\le e^{-cm/2}$
eventually. Thus all $h_{v,m}$ have finite
nonnegative limits $h_v$ there and
\begin{equation}\label{cls:eq:cylapprox}
 \sum_{|v|=k}|h_{v,m}(y)-h_v(y)|\le C e^{-cm/2}
           \quad(k\le\xi m,\ \ m\text{ sufficiently large at }y).
\end{equation}
These are density versions and all consistency
identities hold by passage to the limit.

Write $h_\varnothing$ for the limit at the empty word.
For $y\in F$ with $h_\varnothing(y)=0$, the preceding
bound gives $h_{\varnothing,m}(y)\le e^{-a m}$
eventually for some fixed $a>0$ off the exceptional set.
Let $h=e^{-m}$. On the interval of radius $h/2$
about such a point the integral of $g_p$ is at most
$C h e^{-am}$ by the lower kernel bound. By
\eqref{cls:eq:thick} the interval contains a part
of $F$ of length at least $c' h$. Thus on a part
of length at least $c' h/2$ one has
$g_p\le C' e^{-am}$, with $C'$ fixed sufficiently
large. By \eqref{cls:eq:small} there are at most
$C e^{(1-a\zeta)m}$ disjoint such intervals.
Again this gives a dimension gap. We conclude that
outside a set of dimension at most $1-\eta'$ in $F$
one has $0<h_\varnothing(y)<\infty$.
There is a probability on addresses with masses
$h_v(y)/h_\varnothing(y)$. It is carried by the
actual fibre since a prefix missing $y$ in its compact
image has limit zero. Denote its pushforward by
$\mu_{p,y}$.

\subsection{Ruling out excessive concentrations on the slice}

Fix $0<s<s'<D_p-1$. Use a series of spatial scales
$e^{-j}$ and take $k=\lceil C_0 j\rceil$ large enough
that the level $k$ cylinders have diameter at most
$e^{-j}$ for large $j$. Give each word $v$ of this
length the label of the half-open cube $Q$ of side
$e^{-j}$ containing the point with one fixed extension.
Put
\[
     H_Q(y)=\sum_{v:\,\text{label }Q}h_v(y),\qquad
     t_j=e^{-s'j},\qquad
     B_j(y)=\sum_Q (H_Q(y)-t_j)_+ .
\]
The measures $\mu_{p,y}$ and the underlying address
laws are disintegrations for almost every $y$ when
we integrate. For a typical sampled word of label
$Q$ at value $Y$,
\[
     H_Q(Y)\le h_\varnothing(Y)
                   \mu_{p,Y} B(X,(3+\sqrt d)e^{-j}).
\]
All points with that label lie in the indicated
ball. Therefore for some $c'>0$,
\begin{equation}\label{cls:eq:heavy}
                        \int B_j(y)\dd y\le C e^{-c'j}.
\end{equation}
Indeed the integral is bounded by the joint
probability of $H_Q(Y)>t_j$ at the sampled label.
Choose $\epsilon>0$ with $s'+3\epsilon<D_p-1$.
The factor $h_\varnothing(Y)$ exceeds $e^{\epsilon j}$
with exponentially small probability by \eqref{cls:eq:reg}.
By Theorem~\ref{proj:thm:fibre}, with exponentially
small exception the logarithm of the conditional
ball mass is at most that of the ordinary ball mass
plus $j+\epsilon j+O(1)$. For the latter use the
large-mass estimate of Theorem~\ref{proj:thm:main}
with loss $\epsilon$. This proves \eqref{cls:eq:heavy}.

Replace all $h_v$ at this scale by $h_{v,m}$ for
$m=\lceil A j\rceil$, $A$ large so $k\le\xi m$.
The resulting function $\td B_j$ has Lipschitz
constant at most $C e^{2m}$ and
$\|\td B_j-B_j\|_1\le C e^{-cm}$ by summing the
increments of \eqref{cls:eq:allshort}. Moreover
\eqref{cls:eq:cylapprox} bounds the pointwise difference
by $C e^{-cm/2}$ eventually off the first exceptional
set. Apply the covering observation to $\td B_j$
with \eqref{cls:eq:heavy}. Thus outside a set of dimension
at most $1-\eta''$ one has $B_j(y)\le C e^{-c'' j}$
for all sufficiently large $j$, with $c''>0$.

Fix a remaining $y\in F$. Call a label heavy if
$H_Q(y)>2t_j$. Their number is at most $B_j(y)/t_j$
and their total mass before normalization is at
most $2B_j(y)$. Include also the labels within
distance $5e^{-j}$ of any heavy cube. Each cube
has only a bounded number of these neighbours, and
each added nonheavy label costs at most $2t_j$.
The total probability of the enlarged set of labels
is at most $C B_j(y)/h_\varnothing(y)$, summable in
$j$. Hence at $\mu_{p,y}$-almost every point the
ball of radius $e^{-j}$ meets only points from
nonheavy labels for all large $j$. It meets points
from only boundedly many labels in all. Its mass
is at most $C_y e^{-s' j}$. Monotonicity between
levels gives lower local dimension at least $s'$.
The mass distribution principle, or restriction to
a positive-mass set on which these bounds begin
at a common scale, gives dimension at least $s'$
for the fibre.

\subsection{Every nonempty open part}

All dimension gaps just obtained can be taken in
common for the normalized observations $F_v$ of
Lemma~\ref{cls:lem:family}. In fact \eqref{cls:eq:allshort}
uses the uniform increments from
Section~\ref{cls:sec:inputs}, and \eqref{cls:eq:small}
and \eqref{cls:eq:thick} were uniform for these maps.
In \eqref{cls:eq:heavy} the ordinary mass estimate is
unchanged. The conditional ball estimate is uniform
as well: the proof in Section~\ref{proj:sec:fibre} uses
the angle estimate of Section~\ref{cls:sec:inputs},
the bounded derivatives in the chart argument,
the common $L^t$ estimates there and the common
Lipschitz bound on the observation. Lemma~\ref{cls:lem:family}
provides all these hypotheses, to every fixed finite
order required after the choices of constants.

Apply the preceding argument to $F_v$ for all words
$v$, take the exceptional values back by the
similarities in \eqref{cls:eq:norm} and form their
countable union. This union has dimension strictly
less than one because the gap is uniform. If $x$
lies in $K\cap U$ above a remaining value $y$, one
of its cylinders $S_v K$ is contained in $U$.
The fibre of $F_v$ at the corresponding normalized
value maps into $K\cap U\cap f^{-1}(y)$ by the
invertible affine map $S_v$. This proves
\eqref{cls:eq:except}. For distances apply the result
to squared distance and use countably many compact
radius intervals avoiding zero, on which the square
root in the squared variable is Lipschitz. The single
endpoint costs no dimension.

\section{From measures to the attractor}\label{cls:sec:set}

We finish the proof of Theorem~\ref{cls:th:slices}.
We include the perturbation argument because a
measure on a separated subsystem need not see the
whole image of the original set.

\begin{lem}\label{cls:lem:lsc}
For a fixed finite list of invertible affine
contractions, the dimension of the Bernoulli law
is lower semicontinuous at every probability
vector whose positive letters generate a Zariski
dense linear semigroup. Zero coordinates at the
reference vector are allowed.
\end{lem}
\begin{proof}
The positive letters at the reference vector remain
positive nearby. For the stationary row flag $E$
independent of the point, write $E_j$ for the first
$j$-space and use orthogonal projection in the ambient
coordinates. Let $0<c_1<\cdots<c_d$ be the negatives
of the ordered Lyapunov exponents. The information
formula in Section~\ref{proj:sec:projection} gives
\begin{equation}\label{cls:eq:lsc}
 D=\sum_{j=1}^d I(\omega_1; E_j,\operatorname{proj}_{E_j}X)
                   (1/c_j-1/c_{j+1}),\qquad 1/c_{d+1}=0 .
\end{equation}
Indeed the information conditioned on the full
row flag equals that for the single indicated space,
by independence of the flag and the address.
The formula is the sum of the successive information
increments divided by the $c_j$, rearranged.

Each stationary space law is weakly continuous,
since every subsequential limit is stationary for
the limit row and that law is unique, as recalled
in Section~\ref{proj:sec:angles}. Its mean logarithmic
$j$-volume change is $-\sum_{i\le j}c_i$.
For example start the exterior line in this stationary
law independently of the future. It gives zero mass
to the slow hyperplane of almost every future by
irreducibility and nonconcentration. The mean change
per step is the same at every step by stationarity,
and the normalized changes tend in mean to the
top exterior exponent by the finite bounds on the
letters. The volume changes are continuous bounded
functions of the space for each letter, so the $c_i$
are continuous. For $j=d$ the determinant gives the
same conclusion immediately.

The joint laws in \eqref{cls:eq:lsc} vary weakly
continuously by uniform approximation of the point
by finite prefixes. Each information is lower
semicontinuous, being relative entropy with respect
to the product of the two marginals. To recall the
argument, on a compact metric space this entropy
is the supremum over continuous $h$ of
$\int h\dd\alpha-\log\int e^h\dd\beta$. Jensen gives
the upper bound for the expression. For the converse
truncate the log likelihood above and below, then
approximate each bounded truncation by continuous
functions with the same bounds in $L^1(\alpha+\beta)$.
In the present setting the joint law is dominated
by a constant times the product of its marginals
for each row, since the first letter is finite.
Thus the truncation argument applies after omitting
zero-probability letters. The coefficients in
\eqref{cls:eq:lsc} are positive and continuous, proving
the assertion.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{cls:th:slices}]
By the packing estimate in Section~\ref{proj:sec:sets},
if $B>1$ then $\Dstar\ge1+(B-1)/\Gamma$.
For $s<\Dstar-1$ choose a subsystem measure of
dimension greater than $s+1$. Enlarge its alphabet
by the original single letters, initially with
probability zero on the added labels, even if this
duplicates a map. Assign small positive probabilities
to all of them and rescale the previous probabilities
proportionally. By Lemma~\ref{cls:lem:lsc} the new law
can still have dimension greater than $s+1$.
Its support is all of $K$, because all the new maps
preserve $K$ and the list contains the original system.
Apply Theorem~\ref{cls:th:scalar} and
Section~\ref{cls:sec:exc} to that list.

If $\Dstar=\hd K>1$ take a countable sequence
$s\uparrow\hd K-1$. The upper bound for almost every
fibre is the usual slicing estimate. To see it
directly, for $t>\hd K$ cover $K$ at scales tending
to zero by balls with sums of the $t$-powers of
their diameters summable over the sequence of
covers. Each ball contributes to fibres over an
interval of length at most a constant times its
diameter, by the Lipschitz bound on $K$. Thus
the integrals of the corresponding sums of the
$(t-1)$-powers for the fibres are summable. Use
a countable sequence of $t$ to obtain the upper
bound. Finally under strong separation the equality
$\Dstar=\hd K$ follows from \cite[Theorem~1.4]{MS}
and \cite[Theorems~1.1 and 1.2]{LPZ}:
the Hausdorff dimension is the affinity dimension
and the separated word subsystems with the same
Zariski closure approximate it by Lyapunov dimensions
of Bernoulli laws, which equal their actual dimensions.
Here $\GL_d$ is Zariski connected, so the identity
component in the approximation has the required
closure. For the use of \cite{MS}, the affinity dimension
is strictly between $0$ and $d$. There are at least two
letters, and the disjoint images of a sufficiently small
open thickening of $K$ have closures inside it. This gives
$\sum_i|\det A_i|<1$ as in Section~\ref{proj:sec:sets}.
\end{proof}

\section{A genuine restriction on the tilted row}\label{cls:sec:limits}

The hypothesis on $w(s)$ in Theorem~\ref{cls:th:likelihood}
cannot simply be deleted. We give an exponential
obstruction and an explicit example where the two
endpoints are supercritical and the midpoint is not.

For a positive row $z$ let $W_n(g)$ denote the sum
of $z_v$ over all words of length $n$ giving the same
affine transformation $g$. Write $A_g$ for its
linear part, $\Pi_r(g)=\|\wedge^r A_g\|$, and
\[
 h_{\mathrm a}(z)=\lim_n H(W_n)/n,\qquad
 C_r(z)=-\lim_n n^{-1}\sum_g W_n(g)\log\Pi_r(g).
\]
Here $H$ is Shannon entropy. The first limit is by
subadditivity, and $C_r$ is the sum of the first
$r$ contraction exponents. If $F_{g,s}$ denotes
\eqref{cls:eq:complex} for any word giving $g$, put
\[
           A_n(z,s,y)=\sum_g W_n(g) F_{g,s}(y).
\]
The letter $s$ below is real.

\begin{prop}\label{cls:pr:obstruction}
For $-1\le s\le0$ and $0<\alpha\le1$,
\begin{equation}\label{cls:eq:pressurebound}
      \int A_n(z,s,y)^\alpha\dd y\le
      C\sum_g W_n(g)^\alpha\Pi_r(g)^{1-\alpha}.
\end{equation}
If $h_{\mathrm a}(z)<C_r(z)$, then for almost
every $y$ in volume, $A_n(z,s,y)\le C_y e^{-cn}$
uniformly on $[-1,0]$. In particular at any fixed
$s$ with $z=w(s)$ and this strict inequality,
$Z_{n,y}(s)/Z(s)^n$ is exponentially small for
almost every $y$ in the common class.
\end{prop}
\begin{proof}
By H\"older, $\int F_{g,s}\le1$, and its support
is contained up to a null set in $f(gK)$ of volume
at most $C\Pi_r(g)$. For the latter cover the ellipsoid
containing $gK$ by at most $C\Pi_r(g)\sigma_r(A_g)^{-r}$
balls of radius $\sigma_r(A_g)$, then use the Lipschitz
bound on $K$. Subadditivity of the $\alpha$-power
and H\"older on these supports prove
\eqref{cls:eq:pressurebound}. The same bound up to a
constant holds for the supremum in $s$, since
$F_{g,s}\le F_{g,0}+F_{g,-1}$.

Write $Z_n^*(\alpha)$ for the sum on the right.
It is submultiplicative in $n$, by grouping the
word products in two consecutive blocks and using
concavity of the power on sums and submultiplicativity
of $\Pi_r$. At $\alpha=1$ its value is one and its
derivative is
\[
                    -H(W_n)-\sum_g W_n(g)\log\Pi_r(g).
\]
This is positive at some fixed length under the
strict inequality. Thus $Z_n^*(\alpha)$ decays
exponentially for some $\alpha<1$. Use
\eqref{cls:eq:pressurebound} and Borel--Cantelli, then
\eqref{cls:eq:bayes} to pass to the conditional ratio.
\end{proof}

\begin{ex}\label{cls:ex:two}
Use the two planar maps of Section~\ref{proj:sec:example},
recalled here:
\[
  S_0 x=\frac7{12}
       \begin{pmatrix}1&0\\0&1/3\end{pmatrix}x,\qquad
  S_1 x=\frac7{12}
       \begin{pmatrix}1&2/3\\1/24&1/3\end{pmatrix}x+
                      \begin{pmatrix}0\\1/2\end{pmatrix}.
\]
Their images of the unit square have disjoint vertical
ranges, both linear norms are below $7/9$, and the
transposes are strongly irreducible and proximal.
For the last assertion any nonempty finite invariant
set for the diagonal generator lies on the two axes
and the other generator maps both axes off them.
Take as alphabet the $1024$ words of length ten.
The linear semigroup remains Zariski dense, since
finitely many translates of the closure of this
semigroup cover the original semigroup up to finitely
many elements, and $\GL_2$ is Zariski irreducible.
This alphabet still has strong separation. For every
letter row $z$ the contraction exponent per block
satisfies
\[
              10\log(9/7)\le C_1(z)\le 10\log(12/7).
\]
The second inequality follows by testing the top
left entry of the nonnegative products.

Choose a distinguished letter $a$ and split the
others into disjoint sets of $511$ and $512$ letters.
The row $p^0$ puts mass $1/8$ at $a$ and spreads the
remainder uniformly over the first set. Use the
second set for $q^0$, with the same mass at $a$.
Mix each with the uniform row in proportion
$\delta=2^{-40}$, giving positive $p,q$.
Both entropies are at least
$\tfrac78\log511>10\log(12/7)$ by concavity.
By strong separation and \cite[Theorem~1.2]{LPZ},
both dimensions exceed one. Yet for $z=w(-1/2)$
the mass off $a$ is at most
\[
               \frac{2\sqrt\delta}{(1-\delta)/8}<2^{-15}.
\]
Indeed use Cauchy--Schwarz separately on the two
sets of letters before normalization.
Thus $H(z)\le H_2(2^{-15})+2^{-15}\log1023<1$,
where $H_2$ is binary entropy in natural units.
Since $10\log(9/7)>1$, Proposition~\ref{cls:pr:obstruction}
applies. For every prescribed scalar observation
on almost every observed fibre, the Hellinger affinity
of the two conditional word laws decays exponentially
faster than the affinity of the two original word laws.
In contrast, for identical counts of supercritical
type in a fixed compact subset, the affinity in
Corollary~\ref{cls:cor:orders} stays bounded away from zero.
\end{ex}

\addtocontents{toc}{\protect\newpage}
\division{pressure}{Conditional pressure}{Conditional pressure and its parameters}
The small-ball and comparison estimates so far apply
under arbitrary overlaps. We separate the conclusions that
remain valid in that generality from those for which the
entropy of the exact affine products matters.

\section{What can be seen on one fibre?}\label{cp:sec:main}

Suppose we know the projection of a random point of
a self-affine set. How probable is a given initial
word now? Which infinite strings can still be seen,
and how large are the parts of the slice they describe?
There are two entropies in this question. There may
be many different descriptions of the same affine map.
One can see this distinction already by coding the
same system with words of length one or two.

\subsection{Setting}

We use \eqref{proj:eq:finite} in dimension $d\ge2$ with a
Zariski dense linear semigroup in $\GL_d(\R)$. Denote the
alphabet by $\cA$.

Write $K$ for the attractor, $\Sigma=\cA^\N$ for the
one-sided shift, $\pi:\Sigma\to K$ for the coding and
$[v]$ for a cylinder. The address metric is $e^{-n}$
for two sequences with longest common prefix of
length $n$. We use natural logarithms. Write
\[
 S_v=S_{v_1}\circ\cdots\circ S_{v_n},\qquad
 G_v=A_{v_1}\cdots A_{v_n},\qquad
 \Pi_j(v)=\|\wedge^jG_v\|=\prod_{i=1}^j\sigma_i(G_v),
\]
with decreasing singular values and $\Pi_0=1$.
Interpolate $\log\Pi_s$ linearly between integers
for $0\le s\le d$. The same notation applies to
the affine map $S_v$.

Let $p$ be a positive probability vector. Denote by
$\addr_p$ its iid law, by $p_v$ the product probability,
by $\mu_p$ the law of $X=\pi(\omega)$ and by $D_p$
its exact dimension. Assume
\begin{equation}\label{cp:eq:strict}
                   1\le r<d,\qquad D_p>r .
\end{equation}
Fix a real analytic map $f$ from a neighbourhood of
$K$ to $\R^r$ such that $\wedge^r df$ has nonzero
germ at each point of $K$. Write $Y=f(X)$ and let
$p_y$ denote the conditional address law given $Y=y$.
The fibre and its observed part in address space are
\[
      \Sigma_y=\{\omega:f(\pi(\omega))=y\},
               \qquad B_y=\supp p_y\subset\Sigma_y .
\]
By Theorems~\ref{proj:thm:image} and~\ref{proj:thm:fibre}, $Y$ has
a density $g_p$, and its spatial conditional law
has dimension $D_p-r$ almost surely. We say
\emph{on a typical fibre} for almost every $y$ under
this observed law. The choice of $f$ is fixed before
the exceptional values are removed.

For $r=1$ one may take length almost every $y$ in
$f(K)$, and $B_y=\Sigma_y$, by Theorems~\ref{cls:th:scalar} and~\ref{cls:th:common}. This includes distance to any
fixed point, by first using squared distance. For
$r>1$ we retain the observed measure class.

\subsection{Conditional word probabilities with arbitrary overlaps}

We first give a formula which uses only the linear
parts and the probabilities. Put
\[
             T_n(q)=\sum_{|v|=n}p_v^q\Pi_r(v)^{1-q}.
\]
For real $q$ the limit $P(q)=\lim_n n^{-1}\log T_n(q)$
exists, by submultiplicativity for $q\le1$ and
supermultiplicativity for $q\ge1$. All these numbers
are finite.

\begin{thm}\label{cp:th:local}
On a typical fibre, for $q$ in a complex neighbourhood
of one,
\begin{equation}\label{cp:eq:local}
     \sum_{|v|=n} p_y[v]^q
              = e^{nP(q)}\big(C_y(q)+O_y(e^{-cn})\big).
\end{equation}
Here $P$ has a holomorphic extension,
$P(1)=0$, $P''(1)>0$, and $C_y$ is holomorphic with
$C_y(1)=1$. The neighbourhood and $c>0$ can be
chosen independently of $y$. All zero terms are
omitted, and complex powers use real logarithms.
The error estimate holds locally uniformly, also
after any fixed number of derivatives of the
normalized sum.
\end{thm}

The entropy of the first $n$ letters on the fibre
is consequently $-nP'(1)-C_y'(1)+O_y(e^{-cn})$.
The slope is $H(p)+\Lambda_r(\addr_p)$, with
$\Lambda_r$ defined below. In particular the
constant correction can depend on the observation.
Theorem~\ref{cp:th:vector} includes joint statistics
of several conditional probabilities and singular
values. A normal approximation with error
$O_y(n^{-1/2})$ follows in Section~\ref{cp:sec:variance}.

Write $\hd$ and $\pk$ for Hausdorff and packing
dimension. For $\omega\in B_y$ consider the
accumulation set of the real sequence
\begin{equation}\label{cp:eq:info}
              -n^{-1}\log p_y[\omega|n].
\end{equation}
For a closed bounded interval $I$ let $E_y(I)$
be the set where this accumulation set is $I$
and the sequence is bounded. Singletons are allowed.

\begin{thm}\label{cp:th:spectrum}
There is an open interval about $-P'(1)$ on which
\[
      \mathcal D(\alpha)=P(q)+q\alpha,\qquad
                          -P'(q)=\alpha ,
\]
is well defined with $q$ close to one. On a typical
fibre, simultaneously for all nonempty compact
intervals $I$ in this open interval,
\begin{equation}\label{cp:eq:spectrum}
       \hd E_y(I)=\min_{\alpha\in I}\mathcal D(\alpha),
          \qquad
       \pk E_y(I)=\max_{\alpha\in I}\mathcal D(\alpha).
\end{equation}
\end{thm}

Both theorems concern the actual conditional word
probabilities with their multiplicities. There is
no separation assumption. Theorems~\ref{cp:th:local}
and~\ref{cp:th:spectrum} can be read independently
of the global formulas below.

\subsection{Which processes occur?}

Write $\Mcal$ for the compact space of shift-invariant
probabilities on $\Sigma$, with weak convergence.
For $\rho\in\Mcal$ let $W_n$ be the first $n$ letters
under $\rho$ and put
\begin{equation}\label{cp:eq:rates}
 \begin{aligned}
 h(\rho)&=\lim_n n^{-1}H_\rho(W_n),&
 \ha(\rho)&=\lim_n n^{-1}H_\rho(S_{W_n}),\\
 \Lambda_s(\rho)&=\lim_n n^{-1}\E_\rho\log\Pi_s(W_n),&
                         & 0\le s\le d .
 \end{aligned}
\end{equation}
Here $H$ is Shannon entropy. The second entropy counts
each affine map once. These limits are infima by
subadditivity. Set
\begin{align}
 F(\rho)&=h(\rho)+\Lambda_r(\rho),&
 B(\rho)&=\ha(\rho)+\Lambda_r(\rho),\label{cp:eq:FB}\\
 D(\rho)&=\max\{s\in[0,d]:\ha(\rho)+\Lambda_s(\rho)\ge0\},&
 \cK&=\{\rho\in\Mcal:B(\rho)\ge0\}.\label{cp:eq:region}
\end{align}
The function of $s$ decreases strictly, at rates
bounded above and below in absolute value.
We use $D(\rho)$ as a numerical function on stationary
laws. We make no assertion that a nonergodic
point distribution has an exact dimension.

For $|v|=n$ write $\emp_v$ for the uniform measure on
the $n$ shifts of the periodic repetition of $v$,
counting repetitions. For $\omega\in\Sigma$ let
$V(\omega)$ be the set of limit points of
$\emp_{\omega|n}$. Ordinary empirical distributions
have the same limit points, by testing on cylinders.
Write
\[
   \sat_y(C)=\{\omega\in\Sigma_y:V(\omega)=C\}.
\]

We use the following condition for our global
equalities. For each positive probability row $U$ on
$\cA^m$, take independent blocks with this law.
Let $W$ be the first block and let $X_U$ be the point
coded by the infinite concatenation, including $W$.
Write
$J(U)=I(W;X_U)$ for their mutual information,
and $T(U)=-\E_U\log|\det G_W|$. Assume
\begin{equation}\label{cp:eq:loss}
           \sup_U\big(\min\{H_U(S_W),T(U)\}-J(U)\big)=o(m).
\end{equation}
Thus we ask to recover the entropy of the
\emph{map} up to the volume cost and a uniform
sublinear error. The stronger condition
$\sup_U H(S_W\mid X_U)=o(m)$ suffices.
It holds under the strong open set
condition and also if
\begin{equation}\label{cp:eq:mult}
      \sup_{x\in K}\#\{S_v: |v|=m,\ x\in S_v K\}
                                     = e^{o(m)}.
\end{equation}
The latter allows exponential word multiplicities.
See Sections~\ref{cp:sec:map} and~\ref{cp:sec:example}.

\begin{thm}\label{cp:th:saturation}
Assume \eqref{cp:eq:loss}. On a typical fibre, the
nonempty sets $\sat_y(C)$ correspond exactly to
the nonempty compact connected subsets $C$ of
$\cK$. Simultaneously for all such $C$,
\begin{align}
       \hd \sat_y(C)&=\inf_C F,&
       \pk \sat_y(C)&=\sup_C F,\label{cp:eq:symbolic}\\
       \hd \pi\sat_y(C)&=\inf_C D-r,&
       \pk \pi\sat_y(C)&=\sup_C D-r .\label{cp:eq:physical}
\end{align}
In all four conclusions one may replace
$\sat_y(C)$ by $\sat_y(C)\cap B_y$. The same holds
after restriction to any cylinder of positive
$p_y$-mass. The limit set inclusion $V(\omega)\subset
\cK$ and all upper bounds for $\Sigma_y$ hold
without \eqref{cp:eq:loss}.
\end{thm}

For a singleton, the theorem computes the size of
the set of generic addresses for a prescribed process,
including a nonergodic process. At $B(\rho)=0$
the spatial Hausdorff and packing dimensions are
zero, yet there are addresses on the fibre, and their
dimension can be positive.

\subsection{Conditional deviations}

\begin{thm}\label{cp:th:ldp}
Under \eqref{cp:eq:loss}, on a typical fibre the
empirical process $\emp_{\omega|n}$ under $p_y$
satisfies a large deviation principle with speed $n$
and good rate function
\begin{equation}\label{cp:eq:rate}
 I_p(\rho)=
 \begin{cases}
       -h(\rho)-\displaystyle\int\log p_{\omega_1}\dd\rho,
                                          &\rho\in\cK,\\
       +\infty,                           &\rho\notin\cK .
 \end{cases}
\end{equation}
\end{thm}

Thus the rate agrees with the iid rate throughout
the allowed region, including its boundary. Outside
the region a neighbourhood eventually contains no
addresses of the fibre. Section~\ref{cp:sec:deviations}
proves a simultaneous formula including counts,
several laws and continuous weights. In
Section~\ref{cp:sec:pressure} we compute the exact
exponent of the affinity between two conditional
word laws even when the geometric interpolation
of the original probabilities has dimension below
$r$. Section~\ref{cp:sec:extend} extends
Theorem~\ref{cp:th:spectrum} using the global formulas.

\subsection{The general answer}

There is a second form of the global results without
\eqref{cp:eq:loss}. To describe the allowed set of
processes, choose an arbitrary positive probability
row on words of one length, concatenate independent
words from it and average over starting phases.
Keep the process if the actual point law of the
aligned concatenation has dimension greater than
$r$. The weak closure of this list is precisely
the set of processes that can occur as empirical
limits on a typical fibre. In particular the allowed
set is the same for every fixed observation of the
given rank. The exceptional fibres can depend on
the observation.

Theorem~\ref{cp:th:intrinsic} gives the full formulas,
keeping track of the entropy and exponents in taking
this closure. For rank one, the symbolic dimensions
and the large deviation principle use only the
projection and comparison inputs of
Section~\ref{cp:sec:inputs} and the point dimension
formula \eqref{cp:eq:lpz}. In higher rank, and for
spatial upper bounds in the general answer, we
use an information identity about the limiting
flag, \eqref{cp:eq:flag}. The simpler formulas of
Theorems~\ref{cp:th:saturation} and~\ref{cp:th:ldp}
under \eqref{cp:eq:loss} do not require it.
Sections~\ref{cp:sec:exact}--\ref{cp:sec:dualtest}
give further ways to recover the simpler formulas
using exact-product results. In particular they
apply when the total volume factor of the distinct
maps grows subexponentially or decays. The target
version checks the volume bound on almost every
ergodic component separately.

\subsection{Related questions and proof}

Saturated sets in dynamics are studied via
topological entropy by Pfister and Sullivan
\cite{PS}. For a packing entropy formula under
a compact convex constraint see Ren, Zhang and
Zhang \cite[Theorem~1.2]{RZZ}. In planar
self-affine geometry B\'ar\'any, Jordan,
K\"aenm\"aki and Rams \cite[Theorems~2.1
and 2.2]{BJKR} study Birkhoff and Lyapunov
spectra. Here the observation is held fixed
throughout the construction. Its codimension
cost in the symbolic formula is $-\Lambda_r$.
Under \eqref{cp:eq:loss} the geometric formula pays
$r$ dimensions and uses the entropy of distinct
affine maps.

To obtain
\eqref{cp:eq:local}, we expand the product of
exponentiated increments from the right. Most of the
expansion can be read from very few letters. The
remaining terms are exponentially small in mean, even
though the memory of an increment has no deterministic
cutoff. We combine the resulting renewal equation
with an estimate for signed observed measures.
To construct addresses on the fibre we instead
move between nearby laws of independent blocks.
At each change of law the prefix is kept,
and its conditional probability ratio is controlled
outside a set of summably small cost. This lets
us retain estimates for both cylinders and ordinary
balls, including at radii that depend on more than
one stage of the construction.

For the converse, take a distribution of visible
words and close it to an independent block law by
adding a short random connector. Its actual point
and flag specify a box containing every other
point with the same initial word. A large set of
observations accessible to those words therefore
forces an information lower bound, enough to
construct supercritical blocks. In rank one the
longest axis bound alone suffices for this step.

\section{Inputs from the projection problem}\label{cp:sec:inputs}

Here are the precise facts about projections used
in the pressure and spectrum arguments. They do not assume \eqref{cp:eq:loss}.
All constants called $C,c$ are positive and may
change from line to line. We keep the letter $p$
for the reference probability.

\subsection{Conditional mean zero}

For an integrable weight $H$ on addresses let
$\mathcal M(H)$ be the density of the image under
$Y$ of $H\addr_p$. It exists by domination in the
sense of absolute continuity, and
$\|\mathcal M(H)\|_1\le\E_p|H|$. Let $\mathcal F_k$
be the first $k$ letters. Suppose $H$ is a finite
sum of products of one-letter functions of modulus
at most one, with sum of absolute coefficients at
most $A$. Positions can vary with the summand.
Then, for some $a>0$ independent of $A,k,H$,
\begin{equation}\label{cp:eq:mean}
 \|\mathcal M(H)-\mathcal M(\E_p[H\mid\mathcal F_k])\|_1
                                  \le C A e^{-a k}.
\end{equation}
Indeed the difference of the weights costs at most
$2A$ since the letters are independent. Use
\eqref{cls:eq:zero}. To recall that argument,
the argument of Sections~\ref{proj:sec:low}--\ref{proj:sec:transfer} gives a smoothing error
$O(Ah^\beta)$ in $L^1$ at radius $h$ for these
weights. After smoothing, subtract on each length
$k$ cylinder the kernel centred at the observation
of one fixed continuation. The conditional mean
zero removes it, and the gradient bound on the
kernel costs $O(A\lambda^k/h)$, where
$\lambda=\max_i\|A_i\|<1$. Take $h=\lambda^{k/2}$.
It is important in \eqref{cp:eq:mean} that $A$ is a
cost for a representation by products. An arbitrary
function of all the letters need not satisfy it
with its supremum in place of $A$.

\subsection{Words and balls}

For any positive row $a$ with $D_a>r$ let $g_{a,v}$
be the density of $f(S_v X)$ with an independent
point of law $\mu_a$ in place of $X$. Thus
$g_{a,\varnothing}=g_a$. We use versions with
\begin{equation}\label{cp:eq:bayes}
                    a_y[v]=\frac{a_v g_{a,v}(y)}{g_a(y)}
\end{equation}
on the positive set of $g_a$. Theorem~\ref{cls:th:compare} gives common zero sets for the
densities of two such laws, up to null sets, and
applies to $f\circ S_v$ as well. Countably many
comparisons can always be imposed together.

If $V=\omega|n$ with sampling law $\addr_p$, then
\begin{align}
 B_{a,n}&=\log(\Pi_r(V)g_{a,V}(Y))=O_{\exp}(1),
                                                 \label{cp:eq:boundary}\\
 \log a_Y[V]&=\log a_V-\log\Pi_r(V)+O_{\exp}(1).
                                                 \label{cp:eq:cross}
\end{align}
This means that for $u>0$ the probability of an
absolute error larger than $u$ is at most $Ce^{-cu}$,
uniformly in $n$. The constants can be taken locally
uniform in $p,a$, by Theorem~\ref{cls:th:posterior}.
When $a=p$ the result also follows from
Theorem~\ref{proj:thm:fibre}. Writing $\mu_{p,y}$
for $\pi_*p_y$, we use from the latter theorem
\begin{equation}\label{cp:eq:mass}
 \addr_p\{\mu_{p,Y}B(X,e^{-t})>
               e^{-t(D_p-r-\eps)}\}\le C_\eps e^{-c_\eps t},
                        \qquad \eps>0,\quad t\ge1 .
\end{equation}
Here and below a fixed constant factor in a radius
is harmless, on reducing the error allowance.
We will explain local uniformity for the ball
estimate where it is used.

\subsection{Matrix products}

For iid positive probabilities each log singular
value divided by $n$ is within $\eps$ of its limiting
value outside probability $C_\eps e^{-c_\eps n}$.
The spectrum is simple. These facts and the plane
estimates below are recalled in
Sections~\ref{proj:sec:products} and~\ref{proj:sec:angles}. For the leading left or
right $j$-plane $U_n$, $1\le j<d$, and any fixed
$j$-plane $V$, write $[U_n,V]$ for the absolute
inner product of the corresponding unit exterior
vectors. For some $b,c>0$,
\begin{equation}\label{cp:eq:plane}
       \PP\{[U_n,V]\le h\}\le C h^b+C e^{-cn}
                                  \qquad (0<h<1).
\end{equation}
In fact the left planes of a product and a prefix
of length $k$ differ by $O(e^{-ck})$ except with
probability $Ce^{-ck}$, by summing the one-letter
estimates from the singular gaps. For right planes
use a suffix. This compares the law to the stationary
limit, which satisfies the power bound uniformly
in $V$. All choices at singular ties are immaterial
on the good events. We will use the analogous
observation estimate
\begin{equation}\label{cp:eq:angle}
           \sigma_r(df_{b_v}U_v)\ge e^{-\gamma n}
\end{equation}
outside probability $C_\gamma e^{-c_\gamma n}$
for each sufficiently small fixed $\gamma>0$.
Here $S_v x=b_v+G_vx$ and $U_v$ is an orthonormal
column frame for the first $r$ left singular
directions. See Proposition~\ref{proj:prop:angle} and Lemma~\ref{proj:lem:cylinder}. For large $n$ all $b_v$
belong to the domain of $f$.

All these inputs apply to arbitrary positive
independent blocks of a fixed length, whenever
the point dimension of that source exceeds $r$
for the observation estimates. The attractor is
unchanged. The linear semigroup of words of any
given length is again Zariski dense. Finitely many
right translates of its closure cover all original
products apart from finitely many short words,
and $\GL_d$ is Zariski irreducible.

\division{renewal}{A renewal calculation on a fibre}{A renewal calculation on a fibre}
The increments of a singular value product depend on
a long string, but most of that dependence can be removed in
mean. We first use this fact before conditioning. We then
estimate what a test on a prescribed observation can detect.

\section{A renewal expansion for increments}\label{cp:sec:renewal}

The next argument concerns a finite iid sequence. It
only uses an approximation in mean. A deterministic
bound on the memory of a matrix product increment
would be too restrictive. For a finite comparison of successive
lengths, with explicit constants and a test on cylinders, see
Chapter~\ref{ch:finite}.

Let $\xi_l$ be a vector function of $l$ letters,
$\xi_0=0$, with values in a fixed finite dimensional
real space. Assume
\begin{equation}\label{cp:eq:memory}
 \sup_l\|\xi_l\|_\infty<\infty,\qquad
 \E|\xi_l(\omega_1\ldots\omega_l)
             -\xi_{l-1}(\omega_2\ldots\omega_l)|
                            \le C e^{-b l}.
\end{equation}
For a complex vector $z$ and a word $v$ of length
$n$ put
\[
 w_{i,l}=\exp\ip{z}{\xi_l(v_{i-l+1}\ldots v_i)},
 \quad 0\le l\le i,\qquad
 W_n(v)=\prod_{i=1}^n w_{i,i},\qquad W_0=1 .
\]
The pairing is bilinear. All functions of $z$ below
are holomorphic.

\begin{lem}\label{cp:lem:renew}
On a neighbourhood of zero there are weights $A_j$
on words of length $j$, $j\ge1$, with
\begin{align}
 W_n(v)&=\sum_{j=1}^n W_{n-j}(v_1\ldots v_{n-j})
                           A_j(v_{n-j+1}\ldots v_n),\label{cp:eq:rec}\\
 \E|A_j-\ind_{\{j=1\}}|&\le C|z|e^{-c j} .        \label{cp:eq:cluster}
\end{align}
The recurrence also holds with $A_j$ at the beginning
and $W_{n-j}$ at the end.

Given $\eta>0$, on a possibly smaller neighbourhood
$W_n$ differs in $L^1$ by at most $Ce^{-c_\eta n}$
from a sum of products as in \eqref{cp:eq:mean}
of coefficient cost at most $Ce^{\eta n}$.
\end{lem}

\begin{proof}
Scan $i=n,n-1,\ldots,1$. At a step of the expansion
mark all positions in the windows so far used.
If $i$ is unmarked put $a_i=0$. Otherwise let $a_i$
be the number of consecutive marked positions ending
at $i$, including $i$ and reading to the left.
At this point the marked positions at or to the left
of $i$ are either empty or a single interval ending
at $i$, since every earlier window ends to its right.
Expand
\begin{equation}\label{cp:eq:scan}
    w_{i,i}
       = w_{i,a_i}+\sum_{l=a_i+1}^i(w_{i,l}-w_{i,l-1}).
\end{equation}
The first term adds no position. A difference adds
exactly $l-a_i$ new positions on the left.
The factors for a completed summand depend only on
the marked positions, because $w_{i,0}=1$.

Start a piece at the current rightmost unprocessed
position, with no previous mark there. The choice
of the first term gives an empty mark and a singleton
of weight one. Otherwise continue the piece until
every position marked in it has been processed. The
next step starts a new piece, even if it immediately
marks a position adjacent to the last piece. This
rule gives a unique decomposition from the right.
Every nontrivial choice in a piece depends only on
letters in the piece. Conversely any list of such
pieces gives a summand. Indeed the choices inside
each piece extend only as far as its own left
endpoint, so allowing more letters there does not
alter those choices. Summing weights on a single
piece gives $A_j$, including the empty-mark choice
at $j=1$. Summing over ordered compositions proves
both recurrences.

For a summand on $n$ letters let $k$ be the number of
differences and $m$ the number of marked positions.
When $k>0$ the number of possibilities for these
two counts is bounded by
\begin{equation}\label{cp:eq:count}
                       \binom nk\binom{m-1}{k-1}.
\end{equation}
Choose the positions of the differences and distribute
the $m$ new marks among them in positive amounts.
These choices determine all window lengths, and
we may count inadmissible choices as well.

Each first term in \eqref{cp:eq:scan} costs at most
$e^{C|z|}$ in supremum. A difference costs $C|z|$
in supremum and $C|z|e^{-b l}$ in $L^1$ by
\eqref{cp:eq:memory}. The difference windows cover
the marks. Select disjoint ones of total length at
least $m/3$ by taking a longest remaining interval
and discarding those meeting it. The discarded
intervals lie in its triple. For these selected
windows use independence and the $L^1$ bound,
and for every other factor the supremum bound.
The expected absolute value of the summand is at most
\begin{equation}\label{cp:eq:term}
              e^{C|z|n}(C|z|)^k e^{-b m/3}.
\end{equation}
In a piece started with a difference all positions
are marked. Take $n=m=j$ and sum \eqref{cp:eq:term}
with \eqref{cp:eq:count}. For $u\ge0$,
\[
       \sum_{k\ge1}\binom nk\binom{m-1}{k-1}u^k
                     \le (1+\sqrt u)^{2n},\qquad m\le n .
\]
To retain a factor $u$, apply the bound with a fixed
small $u_0>0$ and multiply by $u/u_0$ for $u\le u_0$.
This proves \eqref{cp:eq:cluster}, even with absolute
values taken before summing over choices.

For the last assertion take $\delta>0$ so small that
$\delta\log|\cA|<\eta/3$. Summing \eqref{cp:eq:term}
over $m>\delta n$ gives an exponentially small
error for $|z|$ sufficiently small. For the retained
summands sum the supremum estimates by the same
count, omitting $e^{-b m/3}$. This costs at most
\[
                 (n+1)e^{C|z|n}(1+\sqrt{C|z|})^{2n}.
\]
Each such function can be written in indicators
of its possible marked strings, with at most
$|\cA|^{\delta n}$ terms. Reducing the neighbourhood
again proves the claim.
\end{proof}

\begin{lem}\label{cp:lem:leading}
There is a holomorphic function $\lambda(z)$, with
$\lambda(0)=1$, such that
\begin{equation}\label{cp:eq:ordinary}
   \lambda(z)^{-n}\E W_n=c(z)+O(e^{-b_0 n}),
                                  \qquad c(0)=1 .
\end{equation}
For an integer $l\ge1$ let $R_l$ be a function of the
last $l$ letters and $l$ further independent letters,
by a rule independent of $n$, with $\|R_l\|_\infty\le e^{C_0l}$. There are holomorphic
$c_l(z)$ when the functions are holomorphic, with
\begin{equation}\label{cp:eq:terminal}
 \lambda(z)^{-n}\E(W_n R_l)=c_l(z)+O(e^{C_1l-b_0 n})
                                     \qquad (n\ge l).
\end{equation}
All bounds hold on a fixed neighbourhood of zero,
with $C_1$ depending on $C_0$.
\end{lem}
\begin{proof}
Put $a_j=\E A_j$. The generating function of $\E W_n$
is $1/D_z(t)$, where
\[
              D_z(t)=1-\sum_{j\ge1}a_j t^j .
\]
This is a reciprocal of a holomorphic function in
$|t|<1+\delta$ for some $\delta>0$, with $D_0(t)=1-t$.
On a smaller closed disc still larger than the unit
disc there is just one zero, simple and holomorphic
in $z$, by \eqref{cp:eq:cluster} and Rouch\'e's theorem.
Call it $1/\lambda(z)$. Subtract the pole and apply
the coefficient bound on the circle. This proves
\eqref{cp:eq:ordinary}, since $|\lambda(z)|$ is uniformly
close to one. We can also assume
$|\log\lambda(z)|\le C|z|$.

For the last assertion insert zeros as coefficients
at lengths less than $l$. In the first-piece recurrence
a piece of length $j\le n-l$ leaves the terminal
window untouched. By independence such a term factors.
Thus after multiplication of the generating function
by $D_z(t)$ the remaining coefficient at length
$n\ge l$ has modulus at most
\[
  \sum_{j>n-l}^n
      \E|A_j|\,e^{C|z|(n-j)}e^{C_0 l}
                             \le C e^{C'l-b'n}.
\]
In this estimate the terminal weight is bounded
before integrating. The numerator has norm
$O(e^{C''l})$ on a fixed circle outside the unit
circle, reduced if necessary. The same pole argument
gives \eqref{cp:eq:terminal}.
\end{proof}

\section{Conditioning the renewal expansion}\label{cp:sec:condition}

Use the iid law $\addr_p$ and the observation of
Section~\ref{cp:sec:main}. The normalization in
Lemma~\ref{cp:lem:leading} is determined before the
observation. The following estimate explains why
the same normalization survives conditioning.

Let $I_l$ depend on the first $l$ letters, and $R_l$
on positions $n-l+1,\ldots,n+l$ by a rule independent
of $n$. Assume that on a small complex ball about
zero both functions are holomorphic with supremum
bounded by $e^{C_0 l}$. The increments defining
$W_n$ satisfy \eqref{cp:eq:memory}. Write
\[
     H_{n,l}=I_l W_n R_l,\qquad
     \widehat H_{n,l}=\lambda(z)^{-n} H_{n,l}.
\]

\begin{prop}\label{cp:pr:conditional}
For all sufficiently small fixed $\kappa>0$, taking
$l=\lfloor\kappa n\rfloor$, on a sufficiently small
complex neighbourhood of zero
\begin{equation}\label{cp:eq:next}
     \|\mathcal M(\widehat H_{n+1,l})
             -\mathcal M(\widehat H_{n,l})\|_1
                                         \le Ce^{-c n}.
\end{equation}
The window length is the same in the two terms.
\end{prop}
\begin{proof}
We give the choices of constants because an
exponentially small error in a fixed word does not
suffice after arbitrary summation.

Put $m=\lfloor n/2\rfloor$. First we show that
conditioning on $\mathcal F_m$ is enough in both
terms. Choose $\eta<a/10$ in
Lemma~\ref{cp:lem:renew} using $a$ from \eqref{cp:eq:mean}.
An approximant of $W_n$ supplied there has
$L^1$ error $Ce^{-c_\eta n}$. Multiplication by
$I_l R_l$ increases this error by at most
$e^{2C_0l}$ and the coefficient cost by at most
$e^{2C_0l}|\cA|^{3l}$, by expanding just the end
functions. Taking $\kappa$ sufficiently small
and then $|z|$ small for the normalization, we get
\begin{equation}\label{cp:eq:project}
  \|\mathcal M(\widehat H_{n,l})-
         \mathcal M(\E_p[\widehat H_{n,l}\mid\mathcal F_m])\|_1
                                               \le Ce^{-cn}.
\end{equation}
Here we used \eqref{cp:eq:mean} on the approximant
and $L^1$ contraction on the error. The same proof
works for $n+1$ with $l,m$ unchanged.

Now expand $W_n$ into pieces and group each
composition by the unique piece that contains
position $m+1$. Write the positions of this
piece as $m-u+1,\ldots,m+v$ with $0\le u\le m$
and $1\le v\le n-m$. In $L^1$ we may drop
$u+v>n/4$. Indeed, before conditioning and
normalization, the absolute expectation for a
given such pair is bounded by
\[
 e^{2C_0l+C|z|n}\,\E|A_{u+v}|
\]
by bounding the two end functions, summing all
pieces on either side to the corresponding $W$,
and using the deterministic bounds on those two
products. The loss is exponentially small by
\eqref{cp:eq:cluster} even after summing over pairs
and normalizing. We can reduce $\kappa$ and $|z|$
as needed throughout.

In the remaining pairs put $k=m-u$, $N=n-m-v$.
The terminal function is contained entirely to
the right of the chosen piece. Conditional on
$\mathcal F_m$ the term is exactly
\begin{equation}\label{cp:eq:bridge}
 I_l\,\lambda^{-k}W_k\,
     \lambda^{-(u+v)}\E_p[A_{u+v}\mid\mathcal F_m]\,
     \lambda^{-N}\E_p[W_N R_l] .
\end{equation}
The piece is evaluated on the stated positions,
and the last expectation uses a fresh string.
Replace the last factor by $c_l(z)$ in
\eqref{cp:eq:terminal}. This costs $O(e^{-cn})$ in
$L^1$ after summation, since $N\ge n/4$, the
expected absolute values of the other factors
together are at most $C e^{C_0 l+C'|z|n}$, and
$C_1l$ can be taken smaller than $b_0 n/8$.

Use the identical cutoff $u+v\le n/4$ for $n+1$.
All factors of \eqref{cp:eq:bridge} now agree after
the replacement, since neither $k$ nor the chosen
piece depends on the right endpoint. Thus the
two conditional expectations differ by an
exponentially small $L^1$ error. This and
\eqref{cp:eq:project} prove the proposition.
\end{proof}

\begin{cor}\label{cp:cor:end}
Let $H_n$ be holomorphic in $z$, with values in
$L^1(\addr_p)$ and pointwise holomorphic versions
of the densities $\mathcal M(H_n)$. Suppose
for all sufficiently small fixed $\kappa>0$
the estimates
\begin{equation}\label{cp:eq:approx}
    \E_p|H_j-H_{j,l}|\le C e^{-cn},\quad
      j=n,n+1,\quad l=\lfloor\kappa n\rfloor
\end{equation}
hold on some ball about zero, with the same
end functions and a bound $C_0$ independent of
$\kappa$. Then on a smaller ball, for Lebesgue
almost every $y$,
\[
        \lambda(z)^{-n}\mathcal M(H_n)(y)
                                =D_y(z)+O_y(e^{-c'n})
\]
locally uniformly, with holomorphic $D_y$.
\end{cor}
\begin{proof}
Choose $\kappa$ by Proposition~\ref{cp:pr:conditional}
and then reduce the ball to absorb the normalization
in \eqref{cp:eq:approx}. The successive differences of
the normalized densities have exponentially small
$L^1$ norms. On each strictly smaller ball their
pointwise suprema have the same estimate in
$L^1(\dd y)$ by the holomorphic submean inequality
and Fubini. Sum with a smaller positive exponential
weight and use a countable exhaustion.
\end{proof}

\section{Two end windows for the density}\label{cp:sec:ends}

The last factor needed in \eqref{cp:eq:approx} comes
from Bayes' formula. We give the details, in
particular for densities that can be small. We use
the chart of Lemma~\ref{cls:lem:coordinates} and the
smoothing method of Section~\ref{cls:sec:terminal}.

\begin{lem}\label{cp:lem:ends}
For a fixed positive row $a$ with $D_a>r$ there
are real functions $J_l$ of the first $l$ letters
and $K_{a,l}$ of the last $l$ letters of the word
and the next $l$ letters. Their rules do not depend
on the word length $n$, and
\[
       |J_l|+|K_{a,l}|\le C l .
\]
For $1\le l\le n/4$,
\begin{equation}\label{cp:eq:ends}
 \addr_p\{|B_{a,n}-J_l-K_{a,l}|>Ce^{-c l}\}
                                  \le C e^{-c l}.
\end{equation}
The function $J_l$ is common to any fixed finite
list of such rows.
\end{lem}

\begin{proof}
For a word $v$ let $U_v$ be as in \eqref{cp:eq:angle},
$P_v$ the row frame for the leading right $r$-plane,
and
\[
                d_v=|\det(df_{b_v}U_v)|.
\]
Only sufficiently long words will matter. Write
$u,w$ for the initial and terminal $l$-letter words
of $v$ and $b$ for the next $l$ letters after $v$.
Let $x_b$ have address $b$ followed by a fixed tail.
For a map $T$ write $a_T$ for the density of
$T_*\mu_a$. Use a smooth nonnegative radial
mass-one kernel $\vphi$, supported in the unit ball,
and its dilation $\vphi_h$ to radius $h$. Write
$[s]_l$ for clipping to $[-L l,L l]$, including at
infinity. Take
\begin{equation}\label{cp:eq:enddef}
 \begin{split}
 J_l&=[-\log d_u]_l,\\
 K_{a,l}&=\big[\log((\vphi_h*a_{P_w})(P_w x_b))\big]_l,
                               \qquad h=e^{-\eta l}.
 \end{split}
\end{equation}
For short lengths at which $b_u$ might lie outside
the domain take $J_l=0$. The two small constants are
chosen below. The second expression is unchanged by
orthogonal changes of row coordinates.

Use the singular gaps, \eqref{cp:eq:angle}, and plane
convergence of Section~\ref{cp:sec:inputs}. Except
for $p$-probability $Ce^{-c l}$, a length $n$ word
$v$ satisfies the hypotheses of the chart and
\begin{equation}\label{cp:eq:align}
     |d_v-d_u|+\|P_v-P_w\|\le C e^{-c_0 l}
\end{equation}
after aligning frames. For the first term use also
$|b_v-b_u|\le C\lambda^l$. The absolute determinant
depends Lipschitz continuously on the plane, as seen
by pairing exterior vectors up to sign. Given $L$
small we can also require $d_u\ge e^{-L l/2}$ by
\eqref{cp:eq:angle} at length $l$. Thus
$|J_l+\log d_v|\le C e^{-c l}$, taking $L<c_0$.
The rate $c_0$ of approximation in \eqref{cp:eq:align}
is fixed before this last exclusion.

On the ball containing $K$, the coordinates are
\[
 f(S_v x)=\Phi_v(\Delta_v T_v x),\qquad
         \det\Delta_v=\Pi_r(v)d_v,\qquad
            \|T_v-P_v\|_{C^{L_0}}\le Ce^{-c n},
\]
where $L_0$ can be prescribed sufficiently large,
$\Delta_v$ is positive diagonal and $\Phi_v$ is
injective. In fact the proof of
Lemma~\ref{cls:lem:coordinates} gives
$|\det \diff\Phi_v|=1+O(e^{-cn})$ on the image
of interest. Its derivative differs from an
orthogonal matrix by $O(e^{2\gamma n}\|\Delta_v\|)$
with $\gamma$ small, and $\|\Delta_v\|\le C\lambda^n$.
Writing $x$ for the independent tail point of law
$\mu_p$ after $v$, change of variables gives
\begin{equation}\label{cp:eq:jac}
 B_{a,n}=-\log d_v+\log a_{T_v}(T_v x)+O(e^{-cn})
\end{equation}
for almost every tail. The sampling law of $T_v x$
has a density, and the two densities have the same
zero set up to a null set.

Here are the estimates allowing the last replacement.
For $T=T_v,P_w$, the densities $a_T$ and the
corresponding sampling densities $p_T$ satisfy
\[
 \|a_T\|_t+\|p_T\|_t\le C,\qquad
 \|a_T-\vphi_h*a_T\|_1\le C h^\beta,\qquad
 \int a_T^{-b_0}p_T\le C
\]
for some $t>1$, $\beta,b_0>0$, uniformly on the good
words. These are the submersion estimates of
Sections~\ref{cls:sec:inputs} and~\ref{cls:sec:chart}--\ref{cls:sec:proof}, including the inverse moment comparison. The submersions are uniformly
close to orthogonal projections on a common ball.
Consequently $\log a_{T_v}(T_v x)$ lies in the
clipping interval except for probability $Ce^{-c l}$,
by the inverse moment on one side and H\"older
and the $L^t$ bounds on the other.

Put $A=\vphi_h*a_{P_w}$. Smoothing both maps at the
same radius gives
\[
 \|a_{T_v}-A\|_1\le C(h^\beta+h^{-1}e^{-c_1 l}),
       \qquad \|\nabla A\|_\infty\le C h^{-r-1}.
\]
Indeed the two smoothed laws can be coupled at the
same input point, paying the $L^1$ norm of the kernel
gradient. Also $|T_v x-P_w x_b|\le Ce^{-c_1l}$ for
some $c_1>0$. Take $(r+1)\eta<c_1/2$. By Markov
on Lebesgue space followed by H\"older with $p_{T_v}$,
\[
          |a_{T_v}(T_v x)-A(P_w x_b)|\le Ce^{-c_2 l}
\]
except with conditional probability $Ce^{-c_2 l}$
for some $c_2>0$. The clipped logarithm on
$[0,\infty)$ is $e^{L l}$-Lipschitz. Choose
$0<L<\min(c_0,c_2)/2$. This proves \eqref{cp:eq:ends}
from \eqref{cp:eq:jac}. All approximation rates used
to choose $L$ were obtained with a fixed chart
angle and do not use the extra exclusion for $d_u$.
\end{proof}

In particular this comparison uses the density
\emph{sampled at the actual observation}. Proximity
of the two marginal laws in total variation alone
would not justify taking logarithms at that point.

\section{Joint cumulants on a fibre}\label{cp:sec:joint}

Fix positive rows $a_1,\ldots,a_m$ with $D_{a_i}>r$
and a vector cost $b$ on letters. In this section
$V=\omega|n$. Use the vectors
\begin{align*}
 Z_{n,y}&=\left((\log (a_i)_y[V])_{i=1}^m,\
    (\log\Pi_j(V))_{j=1}^d,\ \sum_{k=1}^n b(\omega_k)\right),\\
 Z_n&=\left((\log (a_i)_V-\log\Pi_r(V))_{i=1}^m,\
    (\log\Pi_j(V))_{j=1}^d,\ \sum_{k=1}^n b(\omega_k)\right).
\end{align*}
In the first line use only words of positive $p_y$
probability. By the common zero set assertion all
the displayed probabilities there are positive on
a typical fibre. Expectations of the two vectors
below are under $p_y$ and $\addr_p$, respectively.

\begin{thm}\label{cp:th:vector}
There is a holomorphic function $L$ on a complex
neighbourhood of zero with $L(0)=0$. For real $z$
in this neighbourhood it is given by
\begin{equation}\label{cp:eq:logmgf}
      L(z)=\lim_n \frac1n\log \E_p e^{\ip{z}{Z_n}} .
\end{equation}
On a typical fibre there is a holomorphic $C_y$
with $C_y(0)=1$ and
\begin{equation}\label{cp:eq:qpow}
 \E_{p_y}\exp\ip{z}{Z_{n,y}}
                   =e^{nL(z)}(C_y(z)+O_y(e^{-cn})).
\end{equation}
The error inside parentheses holds locally uniformly
on that neighbourhood with any fixed number of
derivatives. For real $z$ there, $C_y(z)>0$ simultaneously.
The same assertion holds for $Z_n$ under $\addr_p$, with a deterministic function in
place of $C_y$.
\end{thm}
\begin{proof}
Set $\xi_l=Z_l-Z_{l-1}$ on the same string,
$Z_0=0$. Letter contributions are bounded and
independent of the earlier letters. For the $j$th
log norm the increment on adding a letter is
$\log(\|BA\|/\|B\|)$ for the preceding product
and the new matrix in the $j$th exterior power.
This is uniformly bounded by invertibility. For
$j<d$ it differs from $\log\|u^{\mathsf T}A\|$ by
$O(\sigma_2(B)/\sigma_1(B))$, where $u$ is a leading
right unit vector of $B$. Use the rank-one
approximation and the common positive lower bound
on both arguments of the logarithm. The gap and the
right plane comparison for a suffix in
Section~\ref{cp:sec:inputs} show that discarding the
first letter costs $O(e^{-cl})$ in mean. At $j=d$
the increment is exact on one letter. This proves
\eqref{cp:eq:memory}, as in Section~\ref{proj:sec:clt}.

We thus have $W_n=\exp\ip{z}{Z_n}$. Take the branch
$L=\log\lambda$ vanishing at zero in
Lemma~\ref{cp:lem:leading}. For real $z$, $\lambda$
is real and positive by uniqueness of the pole near
one. The leading coefficient in \eqref{cp:eq:ordinary}
is also positive near zero. This proves
\eqref{cp:eq:logmgf} and the unconditional statement.

Write $z_i$ for the coordinates paired with the
first $m$ entries of the vectors. Apply
Corollary~\ref{cp:cor:end} to
\[
     H_n=W_n\exp\Big(\sum_i z_i B_{a_i,n}\Big),
     \qquad I_l=e^{\sum_i z_i J_l},\qquad
            R_l=e^{\sum_i z_i K_{a_i,l}} .
\]
These end functions have the required bounds already
on a fixed small ball. To check \eqref{cp:eq:approx}
fix $\kappa$. On the good event of
Lemma~\ref{cp:lem:ends} the cost is at most
$C e^{C|z|n-c l}$ by the exponential difference
estimate. On the complement use Cauchy--Schwarz
and \eqref{cp:eq:boundary}, since
$\E_p e^{2\sum_i |z_i||B_{a_i,n}|}\le C$ for $|z|$
small. The cost is at most $Ce^{C|z|n-c'l}$.
This works at both lengths with the same $l$.
The exponential tails also give holomorphy in
$L^1$ by domination.

Finally \eqref{cp:eq:bayes} gives exactly
\begin{equation}\label{cp:eq:unweight}
 \mathcal M(H_n)(y)=g_p(y)\prod_i g_{a_i}(y)^{z_i}
                           \E_{p_y}e^{\ip{z}{Z_{n,y}}}
\end{equation}
on the common positive set, with zero density elsewhere.
This supplies the pointwise holomorphic versions.
Divide the conclusion of Corollary~\ref{cp:cor:end} by
the nonvanishing prefactor at such $y$. At zero the
left side of \eqref{cp:eq:qpow} is one. Cauchy's
inequalities on slightly larger balls give the
derivative assertion.

For real $z$, the coefficient is nonnegative. Along
the segment from zero to $z$ it is real analytic and
equals one at zero. Choose $s\uparrow1$ with
$C_y(sz)>0$. Convexity of the log moment gives
\[
 \liminf_n n^{-1}\log\E_{p_y}e^{\ip{z}{Z_{n,y}}}
                                       \ge L(sz)/s .
\]
A zero at $z$ would force an exponential loss from
$L(z)$, impossible as $s\uparrow1$. This proves
strict positivity on the whole real ball.
\end{proof}

\begin{cor}\label{cp:cor:scalar}
Formula \eqref{cp:eq:local} holds, and
\[
 P'(1)=-H(p)-\Lambda_r(\addr_p),\qquad
 P''(1)=\lim_n\frac1n\Var_p(\log p_V-\log\Pi_r(V)).
\]
For the vector result each cumulant of fixed positive
order on a typical fibre equals $n$ times the
corresponding derivative of $L$ at zero plus the
derivative of $\log C_y$ there, with exponentially
small error.
\end{cor}
\begin{proof}
Use the single row $p$ with first parameter $q-1$ and
all other parameters zero. The unconditioned moment
is $T_n(q)$ and the conditional moment is the left
side of \eqref{cp:eq:local}. Differentiate after taking
a logarithm on a possibly $y$-dependent ball on which
the leading coefficient stays near one, using
\eqref{cp:eq:rates} for the mean. For the unconditional
variance the same argument gives in fact $nP''(1)+O(1)$.
\end{proof}

\section{Variance and word counts}\label{cp:sec:variance}

\subsection{Positive variance}

Here is a proof for the one exterior power needed
in Theorem~\ref{cp:th:local}. It uses bounded
variance to test an arbitrary deterministic word
inserted well inside a long random product.

\begin{lem}\label{cp:lem:variance}
For $1\le j<d$ and every real cost $b$ on letters,
\[
 \lim_{n\to\infty}\frac1n\Var_p
          \left(\log\Pi_j(V)-\sum_{i=1}^n b(V_i)\right)>0 .
\]
\end{lem}
\begin{proof}
Write $T(v)=\log\Pi_j(v)-\sum_i b(v_i)$. Theorem
\ref{cp:th:vector} for the unconditioned law gives
existence, and if the limit vanishes it gives
$\Var_p T(V)=O(1)$. Fix $k$. Split the middle
third of the word into disjoint blocks of length
$k$, ignoring an end remainder. The conditional
means of $T(V)-\E T(V)$ given just one such block
are orthogonal as the block varies. By Bessel's
inequality for the corresponding projections,
the sum of their squared norms is bounded. So one
block has conditional mean tending to zero in
$L^2$ as $n\to\infty$. This holds uniformly over
its possible words $v$ since $k$ is fixed and all
their probabilities are positive.

Let $L,R$ denote the independent words to its left
and right. We claim, uniformly in $k,v$ for $n$
sufficiently large relative to $k$, that
\begin{equation}\label{cp:eq:insert}
  0\le \E\big[\log\Pi_j(L)+\log\Pi_j(v)+
             \log\Pi_j(R)-\log\Pi_j(LvR)\big]\le C .
\end{equation}
Indeed the norm of the product in the exterior power,
divided by the product of the norms, is at least
\[
          |\ip{\xi_L}{M_v u_R}|,\qquad
                    M_v=\wedge^jG_v/\Pi_j(v),
\]
where $\xi_L,u_R$ are leading right and left exterior
unit vectors. Here and for $v$ take the exterior
products of singular frames of the original matrices,
also at ties. The length of $M_v u_R$ is at least
the absolute pairing of $u_R$ with a fixed leading
right vector of $M_v$. Its direction is decomposable.
Using \eqref{cp:eq:plane} first on $R$ and then on $L$
conditional on $R$, the probability of loss exceeding
$t$ is at most $Ce^{-ct}+Ce^{-cn}$. The loss is
deterministically at most $Cn$ by minimum stretches.
Integration gives \eqref{cp:eq:insert}.

For this selected block the range over $v$ of
$\E T(LvR)$ tends to zero. By \eqref{cp:eq:insert}
the range of $T(v)$ over all words of length $k$
is at most $2C$, independently of $k$. Since
$\E T(V)=n\tau+O(1)$ for some $\tau$ by the same
cumulant formula, $T(v)=|v|\tau+O(1)$ for every
word. Apply this to repeated copies and take roots.
Writing $B_v=\wedge^jG_v$ and $\ar$ for spectral
radius, we obtain
\begin{equation}\label{cp:eq:multiplicative}
       \ar(B_v)=\exp\Big(|v|\tau+\sum_i b(v_i)\Big).
\end{equation}
In particular the spectral radius is multiplicative
on words.

To see the contradiction, take a sequence of products
for which the normalized $j$th exterior matrices
converge to rank one, using the singular gaps and
compactness. Append a fixed word making the limiting
matrix have nonzero trace. This is possible by
Zariski density since the left and right limiting
lines are decomposable and a linear isomorphism can
match the two planes. A sufficiently late product
with the appended word has a simple real eigenvalue
of strictly largest modulus in this power. Call its
exterior matrix $B$. Then
\[
           (B/\ar(B))^{2n}\longrightarrow u\ell,
                    \qquad \ell(u)=1.
\]
Here $u$ is decomposable, by taking limits of
decomposable vectors with nonzero leading component.
By \eqref{cp:eq:multiplicative} and continuity of
spectral radius, $\ar(B_v)=|\ell(B_v u)|$ for every
word. Thus for $A,C$ in the original semigroup,
with $a(A)=\ell((\wedge^j A)u)$,
\[
                     a(AC)^2=a(A)^2a(C)^2 .
\]
This polynomial identity holds for all invertible
$A,C$ by applying density twice. Choose $A$ with
$a(A)=0$ and take $C=A^{-1}$. Such an $A$ exists
since $j<d$. Keep $j-1$ vectors in a basis of the
plane of $u$ and move the last one into the kernel
of the linear functional obtained by fixing those
$j-1$ vectors in $\ell$, keeping independence. This
contradicts $a(I)=1$.
\end{proof}

This proves the remaining assertion $P''(1)>0$
of Theorem~\ref{cp:th:local}. The condition $j<d$
matters since the log absolute determinant is
itself a sum of letter costs.

\subsection{A uniform normal estimate and its consequences}

Write $X_n(v)=-\log p_y[v]$ on positive words,
$M_n(q)=\sum p_y[v]^q$, and use the probability
$\nu_{n,q}(v)=p_y[v]^q/M_n(q)$. On a sufficiently
small open real interval $J$ about one put
\[
            \alpha(q)=-P'(q),\qquad \sigma(q)=\sqrt{P''(q)}>0 .
\]
In the rest of this section estimates are on a
typical fibre, uniform on compact subintervals of
$J$. Let $\Phi$ be the standard normal distribution
function.

\begin{prop}\label{cp:pr:normal}
For all $q$ in these subintervals,
\begin{equation}\label{cp:eq:BE}
 \sup_x\left|\nu_{n,q}\{X_n\le n\alpha(q)+x\sigma(q)\sqrt n\}
                           -\Phi(x)\right|=O_y(n^{-1/2}).
\end{equation}
The number of positive words with $X_n\le n\alpha(q)$
satisfies
\begin{equation}\label{cp:eq:countsharp}
       \#\{v:X_n(v)\le n\alpha(q)\}
            \asymp_y n^{-1/2} e^{n(P(q)+q\alpha(q))}.
\end{equation}
\end{prop}
\begin{proof}
Take $J\subset(0,\infty)$. This is the normal
approximation mechanism of quasi-powers
\cite{HK}. We spell out the estimate to allow
arbitrary logarithms and uniform tilting. The
characteristic function of the standardized variable
uses $M_n(q-\ii u/(\sigma\sqrt n))/M_n(q)$ and
the centring factor. By \eqref{cp:eq:local},
positivity and compactness, the normalized leading
factor is bounded away from zero along the real
interval for large $n$ and has bounded first
derivative in a complex neighbourhood. Taylor's
formula for $P$ thus bounds the difference from
$e^{-u^2/2}$ by
\[
          C_y n^{-1/2}(|u|+|u|^3)e^{-c u^2},
                            \qquad |u|\le c'\sqrt n .
\]
Indeed the cubic remainder in the exponent is at
most $u^2/4$ in modulus for sufficiently small $c'$.
Esseen's smoothing inequality, integrating this
bound against $1/|u|$ up to the stated cutoff with
remainder $O(n^{-1/2})$, proves \eqref{cp:eq:BE}.

Every interval of unit length in $X_n$ has mass
$O_y(n^{-1/2})$ under $\nu_{n,q}$. The interval of
a sufficiently large fixed length, chosen depending
on $y$ and the compact subinterval to dominate both
errors in \eqref{cp:eq:BE}, ending at
$n\alpha(q)$ has mass at least $c_y n^{-1/2}$ by
the same estimate. Sum the weight
$M_n(q)e^{q X_n}$ on the successive intervals to the
left, using $q$ bounded away from zero, and use the
last fixed interval for the lower bound.
\end{proof}

For example, if $s_n>0$, $s_n\to0$ and
$s_n\sqrt n\to\infty$, set $q_n=1-s_n$. Then
\begin{equation}\label{cp:eq:moderate}
 p_y\{X_n\ge n\alpha(q_n)\}
 \sim
 \frac{\exp(n(P(q_n)-s_n\alpha(q_n)))}
      {s_n\sigma(q_n)\sqrt{2\pi n}} .
\end{equation}
Indeed under $\nu_{n,q_n}$ the remaining integral
is the expectation of
$e^{-s_n(X_n-n\alpha(q_n))}\ind_{X_n\ge n\alpha(q_n)}$.
Replacing the standardized law by the normal costs
$O_y(n^{-1/2})$ by bounded variation. The normal
integral is asymptotic to
$1/(s_n\sigma(q_n)\sqrt{2\pi n})$ by rescaling,
and $C_y(q_n)\to1$. The left tail follows with
$q_n=1+s_n$, reversing the inequality and the sign
of $s_n$ in the exponent of \eqref{cp:eq:moderate}.
No assertion of a nonlattice local limit is needed.

\division{local}{Realizing the local spectrum}{Realizing the local spectrum}
To construct a point with specified asymptotic behaviour
one often concatenates typical strings. Here the observation
has been fixed throughout. We change the law of the whole
current prefix and check how much the change costs.

\section{Reliable prefixes of independent blocks}\label{cp:sec:blocks}

We prepare the construction on a single fibre. For
a change of the law along a path we will need
exponential bounds, including for the probability
that a spatial ball on the fibre is too heavy.

\subsection{Block laws}

Use a positive row $U$ on $\cA^k$ for independent
blocks starting at position one. Write $\addr_U$ for
this address law, $\bar U$ for its average over the
$k$ starting phases and $D_U$ for the actual dimension
of its point law. Then $\bar U$ is stationary. Write
\[
 h_U=H(U)/k=h(\bar U),\qquad
 \Lambda_j(U)=\Lambda_j(\bar U),\qquad F_U=h_U+\Lambda_r(U).
\]
The rates for an aligned concatenation are the same.
Deleting or adding at most $k$ letters at each end
costs at most $O(k)$ in the entropy or in the log
norm, by the finite alphabet and invertibility.
Mixing the phases costs at most $\log k$ in entropy.
This also proves the corresponding statements for
$\ha$, since, given the end maps, multiplication
by them is injective. The functions $\Lambda_j(U)$
are continuous on a fixed positive simplex and $D_U$
is lower semicontinuous, by the stationary flag
argument in Lemma~\ref{cls:lem:lsc}. We use
the open part
\[
                        \mathcal U_k=\{U:D_U>r\}
\]
of this simplex. Regrouping into blocks of length
a multiple of $k$ changes neither the address law
nor its stationary average.

Work with countably many rows, including all positive
rational rows in the $\mathcal U_k$, the reference
$p$ and any prescribed finite list of positive letter
rows $a_i$ with $D_{a_i}>r$. Include all regroupings.
Their observed laws are equivalent by comparison
at common multiples. On a typical fibre all the
conditional laws $U_y$ have support $B_y$. Indeed
apply the same comparison after each prefix of
length a multiple of both block lengths and use
\eqref{cp:eq:bayes}. Shorter cylinders are unions of
these. Regroupings give identical conditional laws.
These statements and all further countable
restrictions are independent of the target sets
of statistics.

Use a metric $d_*$ on $\Mcal$ given by a sum of
absolute differences of cylinder probabilities
with positive weights summing to one. For any
positive letter row $a$ write
\begin{equation}\label{cp:eq:cost}
       \ell_a(\rho)=\int\log a_{\omega_1}\dd\rho,\qquad
       \cost_a(\rho)=\Lambda_r(\rho)-\ell_a(\rho).
\end{equation}
Include $p$ among the $a_i$.

To test balls by prefixes, choose an integer $A$
with $A|\log\lambda|>2$ using the contraction
bound of Section~\ref{cp:sec:inputs}. At integer $t$
put $n=At$, $h=e^{-t}$, and label a length $n$
word by the half-open grid cube $Q$ of side $h$
containing the point of a fixed continuation.
Every continuation lies within $Ch^2$ of that point.
Write $Q^*$ for the cubes at grid distance at most
four in the maximum norm, and $U_y(Q^*)$ for the
total probability of words with labels there.
Thus for all large $t$ a ball of radius $h$ centred
at any point with label $Q$ has mass bounded by
this sum. Conversely the whole sum lies in a
ball of radius $C_d h$ about every such point.

\begin{lem}\label{cp:lem:reliable}
On a typical fibre fix a row $U$ as above, a tolerance
$\eps>0$, and $s<D_U-r$. For all sufficiently large
$n$, except for length $n$ words of $U_y$-probability
at most $e^{-cn}$, the following hold:
\begin{align}
 d_*(\emp_v,\bar U)&<\eps,\qquad
 |n^{-1}\log\Pi_j(v)-\Lambda_j(U)|<\eps
                                      \quad(1\le j\le d),\label{cp:eq:good1}\\
 |-n^{-1}\log U_y[v]-F_U|&<\eps,\qquad
 |-n^{-1}\log(a_i)_y[v]-\cost_{a_i}(\bar U)|<\eps
                                      \quad(\text{all }i),\label{cp:eq:good2}\\
 U_y(Q^*)&\le e^{-st}\qquad (n=At,\ Q\text{ the label of }v).
                                                        \label{cp:eq:good3}
\end{align}
The exponent $c>0$ can be taken locally uniform
at fixed $k,\eps,s$, on $D_U>r+s$ within
$\mathcal U_k$. The starting length may depend on
the row and $y$.

Moreover, for two such rows $U,V$ of the same
length $k$, put
\[
       \delta(U,V)=k^{-1}\max_w|\log(U(w)/V(w))|.
\]
For every $\eta>\delta(U,V)$, at sufficiently
large multiples $n$ of $k$,
\begin{equation}\label{cp:eq:ratio}
         U_y\{v:U_y[v]>e^{\eta n}V_y[v]\}
                                     \le e^{-c' n}.
\end{equation}
The exponent is locally uniform at fixed $\eta$
where the strict inequality on $\delta$ holds.
\end{lem}
\begin{proof}
First consider a fixed row. Each assertion holds
with exponentially small failure under the joint
law of word and observation. For empirical frequencies
use finitely many cylinder tests. For any fixed
string, changing a single independent block changes
its empirical frequency by $O(1/n)$, and its mean
converges to the frequency under $\bar U$. The bounded
differences inequality applies. For log norms use
Section~\ref{cp:sec:inputs} at the block alphabet.
For \eqref{cp:eq:good2} use \eqref{cp:eq:cross}, with
the $a_i$ regrouped, and the iid estimates for the
log probabilities. The difference in \eqref{cp:eq:ratio}
is handled by subtracting the two formulas
\eqref{cp:eq:cross}. Lengths not divisible by $k$
in \eqref{cp:eq:good1}--\eqref{cp:eq:good2} are treated
using the neighbouring multiples of $k$, by bounded
end changes and monotonicity of cylinder probabilities.
For \eqref{cp:eq:good3} use \eqref{cp:eq:mass} with the
larger fixed radius factor. Integrating failure
probabilities over the observation law, then applying
Markov and Borel--Cantelli with a smaller exponent,
gives the required statements on typical fibres.
Strict slack and rational thresholds allow all
parameters stated.

For clarity, we verify the local uniformity, including
when $D_U$ is only lower semicontinuous. For
\eqref{cp:eq:good1} and the unconditioned word costs
use continuity of the targets and the bound
$e^{\delta(U,V)(n+k)}$ for the change of probability
of a prefix event to a nearby row $V$. For
\eqref{cp:eq:good2} and \eqref{cp:eq:ratio} use also the
local uniformity of \eqref{cp:eq:cross}. These arguments
give exponents before choosing $y$.

At a reference row $U$ choose $s<s'<D_U-r$.
Let the failure probability for the grid test at
$s'$ under $U_y$ be at most $e^{-c_0 n}$ eventually.
Take $\eta>0$ so small that
$2A\eta<s'-s$ and $2\eta<c_0$. For nearby $V$,
except for $V_y$-mass at most $e^{-c_1n}$,
\begin{equation}\label{cp:eq:vtransfer}
                       V_y[v]\le e^{\eta n}U_y[v]
\end{equation}
at length $n$, with $c_1>0$ uniform. To remove
divisibility from \eqref{cp:eq:ratio} first apply it
at the next multiple with allowance $\eta/2$.
If \eqref{cp:eq:vtransfer} fails on a prefix, at least
half its $V_y$-mass must have failed the longer test
for large $n$. Sum over such prefixes.

Labels with $U_y(Q^*)>e^{-s't}$ carry in total
at most $e^{\eta n-c_0 n}+e^{-c_1n}$ under $V_y$,
by \eqref{cp:eq:vtransfer}. For every other label
with $V_y(Q^*)>e^{-st}$, the mass in $Q^*$ from
prefixes satisfying \eqref{cp:eq:vtransfer} is at
most $e^{\eta n-s't}$, less than half the total
there. Sum twice the failing mass in $Q^*$ over
these labels. The overlap of the neighbourhoods is
bounded by $9^d$. This gives the required uniform
exponential bound for \eqref{cp:eq:good3}.

Each local argument may use its own reference row,
since the conclusion for each given $V$ holds on
a set of full observed measure. Equivalently one
can take a countable subcover of the open parameter
region for each rational threshold and include all
the centres among the countably many rows. All
rows involved have equivalent observed laws.
\end{proof}

\section{Changing law while keeping the observation}\label{cp:sec:switch}

We give a construction in which an entire stage uses
the conditional law of a \emph{full} prefix. It would
generally give the wrong observation to start a fresh
conditional sample after the old prefix.

\begin{lem}\label{cp:lem:switch}
On the typical fibres of Lemma~\ref{cp:lem:reliable},
let $U_j$, $j\ge1$, be a sequence of the allowed
countably many supercritical rows. Specify
$\eps_j>0$ tending to zero and bounded
$s_j<D_{U_j}-r$. Let $c_j>0$ be valid exponents
in \eqref{cp:eq:good1}--\eqref{cp:eq:good3} for these
parameters. Suppose for $j\ge2$, upon regrouping the
two successive rows to a common length, one has
\begin{equation}\label{cp:eq:fine}
 \delta(U_{j-1},U_j)<d_j/2,\qquad
              0<d_j<\min(c_j/2,\eps_j/A).
\end{equation}
A typical fibre here is chosen before any of these
sequences.

In any cylinder of positive $p_y$-mass there is a
nonempty compact $E\subset B_y$ and an increasing
sequence $N_j$ of multiples of $A$ such that for
every address in $E$, for $N_{j-1}\le n\le N_j$,
the prefix satisfies \eqref{cp:eq:good1}--\eqref{cp:eq:good3}
with the parameters of stage $j$. We may start
these requirements at a sufficiently large $N_0$.
Moreover
\begin{align}
        \hd E&\ge\liminf_j F_{U_j},&
        \pk E&\ge\limsup_j F_{U_j},\label{cp:eq:symblow}\\
        \hd\pi E&\ge\liminf_j s_j,&
        \pk\pi E&\ge\limsup_j s_j.\label{cp:eq:spatlow}
\end{align}
\end{lem}
\begin{proof}
We keep subprobabilities without renormalizing after
each deletion. Specify all rows first. Start stage
one with $(U_1)_y$ restricted to the requested
cylinder and normalized. Choose $d_1$ with the
upper bounds in \eqref{cp:eq:fine}. For large $N_0$
the initial probability is dominated by
$e^{d_1N_0}(U_1)_y$. At the beginning of stage $j$
we have a subprobability dominated by
\begin{equation}\label{cp:eq:cap}
                         e^{d_jN_{j-1}}(U_j)_y .
\end{equation}
Taking $N_{j-1}$ sufficiently large, the cost of
discarding all failures of
\eqref{cp:eq:good1}--\eqref{cp:eq:good3} from $N_{j-1}$
through any $N_j$ is at most
\[
       e^{d_jN_{j-1}}\sum_{n\ge N_{j-1}}e^{-c_j n}
                                                   <2^{-j-3}.
\]
These decisions use only the first $N_j$ positions.

Take $N_j$ a sufficiently large multiple of $A$
and of the common block length for the next switch.
At this length discard also the cylinders failing
\eqref{cp:eq:ratio} from $U_j$ to $U_{j+1}$ with
$\eta=d_{j+1}/2$. By \eqref{cp:eq:cap} and
\eqref{cp:eq:ratio} the cost can be made $<2^{-j-3}$.
Require
\[
                 d_jN_{j-1}\le d_{j+1}N_j/2 .
\]
All the requirements on the starting length of
stage $j+1$ can be imposed now, including the
geometric sum bound for that stage. The retained
mass $m(v)$ at length $N_j$ satisfies
\[
          m(v)\le e^{d_{j+1}N_j}(U_{j+1})_y[v].
\]
On each such cylinder of positive retained mass
replace the continuation by the conditional law
of $(U_{j+1})_y$ on that cylinder, with total mass
$m(v)$. This proves \eqref{cp:eq:cap} for the next
stage. There is no lower bound required on the
individual mass of a retained cylinder.

All measures are carried by $B_y$. At each fixed
prefix the mass is eventually nonincreasing.
A weak limit exists by compactness and cylinder
convergence. It has mass at least $1/2$.
Normalize it to a probability $\nu$ and take $E$
to be its support. The retained conditions are
clopen at each fixed length and persist. For
every length $n$ in stage $j$ the limit on its
cylinders is bounded by $2e^{d_jN_{j-1}}(U_j)_y$,
since all later changes of continuation preserve
masses at that length before further deletions.
In particular
\begin{equation}\label{cp:eq:switchbound}
 \begin{split}
   \nu[\omega|n]&\le 2e^{-n(F_{U_j}-\eps_j-d_j)},\\
   (\pi_*\nu)B(\pi\omega,e^{-t})&\le
                2e^{-t(s_j-A d_j)}\qquad(n=At)
 \end{split}
\end{equation}
for every $\omega\in E$. For the second inequality
sum over the label neighbourhood in
\eqref{cp:eq:good3}. This works even when two nearby
points have unrelated addresses.

The lower limits in \eqref{cp:eq:switchbound} give
the Hausdorff bounds by the mass distribution
principle. For packing, at $n=N_j$ the bounds apply
simultaneously at every centre of the respective
support. Every subset of positive outer mass
therefore has upper box dimension at least the
corresponding upper limit, by covering it at these
scales. Use the countable cover characterization of
packing dimension. Constant changes of radius, or
one-letter shifts between balls and cylinders,
have no effect.
\end{proof}

\subsection{Choosing the mesh}

We record a useful way of satisfying \eqref{cp:eq:fine}.
Suppose we have successive compact paths of positive
rows in fixed block lengths, the length allowed to
change from path to path. Suppose each path has
rational endpoints and dense rational nodes along it,
and consecutive endpoints are the same address law,
possibly regrouped. For one path take a fixed small
$\eps$ and a fixed $s$ strictly below $D_U-r$ all
along it. Lemma~\ref{cp:lem:reliable} and compactness
give a common positive exponent on its rational nodes.
Choose a common $d$ as in \eqref{cp:eq:fine}. By uniform
continuity a finite sufficiently fine ordered mesh
of rational nodes including the endpoints suffices.
In our applications these are line segments at one
block length, with rational parameters.

List also the first node of the next path, even
when this repeats the last law. The incoming
$\delta$ for this change of tolerances is zero.
The same repetition permits a single extra stage
at a selected row with $s$ arbitrarily close to
its own $D_U-r$, even if other rows of the adjacent
paths have much smaller dimension. Let tolerances
tend to zero along successive paths. This procedure
requires no common lower bound on the exponents
across different block lengths.

\section{Joining blocks without losing the exponents}\label{cp:sec:join}

Two elementary approximation facts will be used
both locally and globally. Write $\Pi_j(G)$ also for
the exterior norm of a matrix. The norm cost of a
word of length $n$ and its inverse in any exterior
power is at most $Cn$ on the log scale.

\begin{lem}\label{cp:lem:join}
Let $G$ be the linear part of any length $n$ word
and let $H$ be any invertible matrix. Take $B$
independently from a fixed positive iid block law,
with length $b$ in letters, an aligned multiple.
Given $\eps>0$, for all sufficiently large such $b$
and all $1\le j\le d$,
\[
 \E\log\Pi_j(GBH)\ \ge\
       \log\Pi_j(G)+\log\Pi_j(H)-\eps n-C b .
\]
The choices are uniform in $G,H,n$ and can be
made for finitely many block laws together.
\end{lem}
\begin{proof}
Take leading exterior right and left unit vectors
$\xi_G,u_H$ by exterior products of singular frames.
For $j<d$ the norm ratio after dividing by the two
outer norms is at least
$|\ip{\xi_G}{(\wedge^j B)u_H}|$. With probability
at least $1-\delta$ this is at least
$c_\delta\Pi_j(B)$, uniformly in the outer vectors.
Indeed use \eqref{cp:eq:plane} for both singular planes
of $B$ at a sufficiently small fixed threshold and
subtract the rank-one approximation error given by
its singular gap. On failure use
$\Pi_j(GBH)\ge\Pi_j(H)/\|\wedge^j(GB)^{-1}\|$.
Take $\delta$ small compared with $\eps$ and then
$b$ large, absorbing $|\log c_\delta|$ into $Cb$.
For $j=d$ use multiplicativity.
\end{proof}

We draw two consequences. First let $W$ have an
arbitrary positive row on words of length $n$,
followed by $b$ independent letters of law $p$.
Write $U$ for the resulting length $n+b$ row. Then
\begin{equation}\label{cp:eq:connector}
 \left|\Lambda_j(U)-n^{-1}\E\log\Pi_j(W)\right|
                                   \le\eps+C b/n .
\end{equation}
Indeed iterate the lemma from the left in a
concatenation of independent copies, conditioning
on $W$ and the entire remaining string after its
connector at each step. The reverse bound is
submultiplicativity. Divide by the total length
and pass to the limit. Also $h_U=H(W)/n+O(b/n)$,
and for $n\to\infty$, $b=o(n)$,
\[
                d_*(\bar U,\E\emp_W)=o(1)
\]
uniformly in the input row, by testing fixed strings.
One can choose $b\to\infty$ sufficiently slowly that
all errors tend to zero.

Second, if $U,V$ are fixed positive block rows,
take a large common multiple $m$ of their lengths.
Use $U^{[m]},V^{[m]}$ for their laws of an aligned
$m$-word and form the single row
\begin{equation}\label{cp:eq:path}
          L_x=(1-x)U^{[m]}+x V^{[m]},\qquad 0\le x\le1 .
\end{equation}
Thus each new $m$-word chooses its own type. We have
uniformly in $x$, as $m$ tends to infinity,
\begin{align}
 \overline{L_x}&=(1-x)\bar U+x\bar V+o(1),\label{cp:eq:pathmeasure}\\
 h_{L_x}&=(1-x)h_U+x h_V+O(1/m),\label{cp:eq:pathentropy}\\
 \Lambda_j(L_x)&=(1-x)\Lambda_j(U)+x\Lambda_j(V)+o(1).
                                                       \label{cp:eq:pathrate}
\end{align}
The first line uses $d_*$ and follows from the
boundary cost for a fixed string. For the second,
revealing the type costs at most $\log 2$. For the
last, fix $\eps$ and reserve the last $b$ letters
in each $m$-word, with $b$ a common multiple from
Lemma~\ref{cp:lem:join}. Given the type, these letters
are independent of the earlier part and of later
words and have the indicated law. Iterating the
lemma gives the lower bound with error
$\eps+O(b/m)+o(1)$ from the two expectations up to
length $m-b$. Submultiplicativity gives the upper
bound from length $m$. Then let $\eps$ decrease.
This proof uses no bound on the number of different
ways to concatenate to an affine map.

\section{The local spectrum with arbitrary overlaps}\label{cp:sec:local}

\subsection{A neighbourhood of supercritical block laws}

The neighbourhood used here is independent of
the block length. This point is necessary because
the block lengths in the construction tend to infinity.

\begin{lem}\label{cp:lem:robust}
There exists $\delta_0>0$ such that every positive
row $U$ of any length $k$ with
\begin{equation}\label{cp:eq:dom}
             U(w)\le e^{\delta_0 k}p_w
                          \qquad(w\in\cA^k)
\end{equation}
has $D_U>r$.
\end{lem}
\begin{proof}
Choose $\eps>0$ with $D_p>r+4\eps$. By
Theorem~\ref{proj:thm:main}, the probability under
$p$ that the ball of radius $5e^{-t}$ at the sampled
point has $\mu_p$-mass greater than
$e^{-t(D_p-\eps)}$ is at most $Ce^{-ct}$ for
integer $t$ large. Use the prefix length
$N=k\lceil At/k\rceil$. By \eqref{cp:eq:dom},
prefix probabilities and sums of such probabilities
increase by at most $e^{\delta_0 N}$ under $U$.
Use the representative point $x_v$ of each prefix.
Outside a prefix event of $p$-probability $Ce^{-ct}$
the ball of radius $4e^{-t}$ at $x_v$ has $\mu_p$-mass
at most $e^{-t(D_p-\eps)}$, since all continuations
are within $Ce^{-2t}$. For every such $v$ the
$\mu_U$-mass of a ball of radius $e^{-t}$ at any
continuation point is at most
$e^{\delta_0 N-t(D_p-\eps)}$. Indeed sum the prefix
masses of all representatives within $3e^{-t}$ of
$x_v$. All continuations of these representatives
lie in the larger ball.
Choose $\delta_0 A<\min(c/2,\eps)$. Since $k$ is
fixed as $t\to\infty$, the exceptional probabilities
under $U$ are summable, and $D_U\ge D_p-2\eps$.
\end{proof}

Condition \eqref{cp:eq:dom} is preserved by regrouping
and by mixtures \eqref{cp:eq:path} of rows satisfying
it. We will always arrange slack before rational
approximation.

\subsection{A joint version}

Take $Z_{n,y}$ of Theorem~\ref{cp:th:vector} with
$a_1=p$. Define
\[
 \mathcal Z(\rho)=
   \left((-\cost_{a_i}(\rho))_{i=1}^m,\
        (\Lambda_j(\rho))_{j=1}^d,\ \int b(\omega_1)\dd\rho\right).
\]
The first coordinate is the limiting log probability
per letter for the reference law in our construction.

\begin{thm}\label{cp:th:joint}
Take a sufficiently small closed real ball $J_0$
about zero. For $u\in\nabla L(J_0)$ set
\[
          d(u)=L(z)-\ip{z}{u}-u_1
                              \qquad(\nabla L(z)=u,\ z\in J_0).
\]
On a typical fibre, simultaneously for every nonempty
compact connected $C\subset\nabla L(J_0)$, let $E$
consist of the addresses in $B_y$ for which
$Z_{n,y}/n$ is bounded with limit set $C$. Then
$E$ is nonempty and
\[
              \hd E=\min_C d,\qquad \pk E=\max_C d .
\]
The same assertions hold within any cylinder of
positive $p_y$-mass.
\end{thm}
\begin{proof}
The function $L$ is convex on a real ball by
\eqref{cp:eq:logmgf}. The supporting plane identity
makes $d$ well defined even at a gradient with
several preimages. In fact $d(u)+u_1$ is the
minimum of $L(z)-\ip{z}{u}$ on $J_0$, so $d$ is
continuous on the gradient image.

For the upper bound use \eqref{cp:eq:qpow} at a
parameter $z$ giving $u$. A positive word with
$Z_{n,y}/n$ near $u$ contributes
$\exp(n(u_1+\ip{z}{u}+O(\eps)))$ to that moment
in an $\eps$-ball. Thus the count there is at most
$C_y\exp(n(d(u)+O(\eps)))$. Words visiting this
neighbourhood infinitely often give the Hausdorff
bound at $u$, by summing over lengths. For packing
cover $C$ by finitely many such neighbourhoods.
Boundedness implies eventual membership in their
union. On each set with a fixed starting time this
gives the upper box bound using all large lengths.
Use countable stability and then let $\eps$ decrease.

For the lower bound first observe that for every
positive block row $U$ and real $z$ near zero,
\begin{equation}\label{cp:eq:tangent}
       h_U+\ell_p(\bar U)+\ip{z}{\mathcal Z(\bar U)}
                                                    \le L(z).
\end{equation}
Use the finite log sum inequality for
$\E_p\exp\ip{z}{Z_n}$ with the aligned word law
under $U$ and let $n$ tend to infinity through block
multiples. Conversely, at a given $z\in J_0$ take
the positive row on $n$ letters
\begin{equation}\label{cp:eq:tilt}
     Q_n(v)=\frac{p_v\exp\ip{z}{Z_n(v)}}
                         {\E_p \exp\ip{z}{Z_n}} .
\end{equation}
Since $|Z_n|\le Cn$, for sufficiently small $J_0$
it obeys \eqref{cp:eq:dom} with $\delta_0/2$. Append
an independent connector of law $p$ as in
\eqref{cp:eq:connector} and call the resulting row $U_n$.
The equality in the finite log sum inequality at
$Q_n$ and the connector estimates imply that the
left side of \eqref{cp:eq:tangent} at $U_n$ tends to
$L(z)$. This step uses only the original moments.

The slopes $\mathcal Z(\bar U_n)$ are bounded.
Every subsequential limit gives a supporting slope
of $L$ at $z$ by applying \eqref{cp:eq:tangent} also
at nearby parameters. Differentiability forces
convergence to $u$. Since
$h_U+\ell_p(\bar U)=F_U+\mathcal Z(\bar U)_1$,
we obtain
\begin{equation}\label{cp:eq:achieve}
             \mathcal Z(\bar U_n)\to u,\qquad
                           F_{U_n}\to d(u).
\end{equation}
Approximate by rational rows, preserving
\eqref{cp:eq:dom} and these limits by continuity at
each fixed block length. Supercriticality follows
from Lemma~\ref{cp:lem:robust}.

Choose a sequence in $C$ with successive distances
tending to zero and with every point of $C$ an
accumulation point. Such a sequence is obtained by
visiting finite $1/j$-nets along finite $1/j$-chains
in $C$. The equivalence classes for chain
connectivity at a fixed tolerance are open and
closed in $C$. Use \eqref{cp:eq:achieve} at these
successive targets with errors tending to zero.
Join successive rational rows by \eqref{cp:eq:path},
taking $m$ large enough that all errors in
\eqref{cp:eq:pathmeasure}--\eqref{cp:eq:pathrate} tend
to zero along the sequence. The whole path is
supercritical by \eqref{cp:eq:dom}. Its $\mathcal Z$
and $F$ values are within a vanishing error of
the respective segments between their endpoint
values. Both segments have lengths tending to zero.

Use the mesh of Section~\ref{cp:sec:switch} with $s=0$,
and Lemma~\ref{cp:lem:switch}. The tests
\eqref{cp:eq:good1}--\eqref{cp:eq:good2} put $Z_{n,y}/n$
within a vanishing error of the stage targets.
All selected nodes are visited, and no other limit
points arise. The bounds \eqref{cp:eq:symblow} give
both lower bounds, including nonemptiness.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{cp:th:spectrum}]
Use just the first component, so $L(z)=P(1+z)$,
$u=-\alpha$ and $d(u)=P(q)+q\alpha$.
The preceding proof applies verbatim to this
one-dimensional vector, or by retaining only the
corresponding tests and tilts. By Lemma~\ref{cp:lem:variance}
the gradient image contains a neighbourhood of
$P'(1)$.
\end{proof}

\division{empirical}{Empirical limits on a fibre}{Empirical limits on a fibre}
We now record the entire stationary process seen along
an address. In address space all descriptions count. For
spatial estimates a second count, over distinct maps, can
improve the bound.

\section{Upper bounds from words and from maps}\label{cp:sec:up}

We turn to stationary statistics. All statements in
this section allow arbitrary overlaps. The quantities
$h,\ha,\Lambda_j$ in \eqref{cp:eq:rates} are upper
semicontinuous as infima of continuous functions.
They are affine for finite mixtures. For entropy,
revealing the component costs at most the entropy
of the finite mixing row, before division by $n$.
Consequently $\cK$ is compact and convex and $D$
is upper semicontinuous, using the strict decrease
in \eqref{cp:eq:region}.

\begin{lem}\label{cp:lem:tile}
Given $\rho\in\Mcal$ and $\eps>0$, in a neighbourhood
$O$ of $\rho$ and for all sufficiently large $n$,
the words of length $n$ with $\emp_v\in O$ satisfy
\begin{align*}
      \#\{\text{words}\}&\le e^{n(h(\rho)+\eps)},\qquad
      \#\{\text{different maps}\}\le e^{n(\ha(\rho)+\eps)},\\
      \log\Pi_s(v)&\le n(\Lambda_s(\rho)+\eps)
                                  \qquad(0\le s\le d).
\end{align*}
\end{lem}
\begin{proof}
Here is a form also used for variational formulas.
For any probability $Q$ on words of length $n$, put
$\rho_Q=\E_Q\emp_v$. For fixed $k\le n$,
\begin{equation}\label{cp:eq:tile}
 \begin{aligned}
 \frac1nH_Q(S_v)&\le\frac1k H_{\rho_Q}(S_{W_k})+O(k/n),\\
 \frac1nH_Q(v)&\le\frac1k H_{\rho_Q}(W_k)+O(k/n),\\
 \frac1n\E_Q\log\Pi_j(v)&\le
               \frac1k \E_{\rho_Q}\log\Pi_j(W_k)+O(k/n).
 \end{aligned}
\end{equation}
Tile the word by disjoint length $k$ subwords in
each of the $k$ offsets. The two incomplete ends
cost $O(k)$. For the first line use that their maps
and the tile maps determine the product. Average
over offsets and use concavity of entropy on all
starting positions, adding the wrapping positions
to make the periodic convention exact. For log
norms use submultiplicativity and allow another
$O(k)$ before normalization for the missing cyclic
terms after averaging.

Use a convex neighbourhood defined by finitely many
cylinder tests, so that $\rho_Q$ stays in it for all
$Q$ supported on the indicated words. Take $k$
large by \eqref{cp:eq:rates} and the neighbourhood
small by finite-dimensional continuity. Take $Q$
uniform on one word for each different map, uniform
on all the words, and concentrated on one word,
respectively. Interpolate the integer log norms.
\end{proof}

For any word let $K_v=S_v K$. Its image has volume
\begin{equation}\label{cp:eq:volume}
                      |f(K_v)|\le C\Pi_r(v).
\end{equation}
Indeed cover its containing ellipsoid by
$C\Pi_r(v)\sigma_r(v)^{-r}$ balls of radius
$\sigma_r(v)$, retaining only balls meeting $K_v$.
Here $\sigma_i(v)=\sigma_i(G_v)$. Use the Lipschitz
bound on $K$. More generally, for $0<t<d-r$ let
$j=\lfloor r+t\rfloor$ and $h_v=\sigma_{j+1}(v)$.
Cover using at most $C\Pi_j(v) h_v^{-j}$ balls of
radius $h_v$. For each ball retain it in the fibre
cover if $y$ belongs to the image of its intersection
with $K_v$, using closed balls. The integral in $y$
of the sum of the $t$th powers of the retained radii
is at most
\begin{equation}\label{cp:eq:cover}
                C\Pi_j(v) h_v^{r+t-j}=C\Pi_{r+t}(v).
\end{equation}
One cover suffices per distinct map.

We describe the common exception set explicitly.
For a countable basis of open $O\subset\Mcal$ and
every length $n$, take the words with $\emp_v\in O$.
Consider the following functions of $y$:
\begin{enumerate}[label=(\roman*)]
\item the number of these words with $y\in f(K_v)$,
\item the number of different maps among these
words with $y\in f(K_v)$,
\item the total retained cost in \eqref{cp:eq:cover}
over the different maps, for each rational
$0<t<d-r$.
\end{enumerate}
At Lebesgue almost every $y$, each of these is
eventually bounded by $e^{\eps n}$ times its
integral for every $\eps>0$. This is Markov and
Borel--Cantelli, including zero integrals.
We may shrink the neighbourhoods in
Lemma~\ref{cp:lem:tile} to basis elements and apply
all the estimates on this same set of fibres.

If $B(\rho)<0$, (ii) is eventually zero on a
neighbourhood of $\rho$, by the integer count and
\eqref{cp:eq:volume}. Thus $V(\omega)\subset\cK$
for every $\omega\in\Sigma_y$. Nonemptiness and
compactness of $V(\omega)$ follow by compactness
of $\Mcal$, and connectedness follows because
successive empirical measures have distance
tending to zero. Indeed two disjoint compact
parts with positive distance could not both be
visited infinitely often without additional
accumulation points between their neighbourhoods.

For $\rho\in C$, the count (i) on a small
neighbourhood is at most $e^{n(F(\rho)+3\eps)}$
eventually. Visiting it infinitely often gives the
Hausdorff upper bound in \eqref{cp:eq:symbolic}.
Eventual membership in a finite union of such
neighbourhoods covering $C$ gives the packing bound,
as in Section~\ref{cp:sec:local}. For the spatial
Hausdorff bound take $t>D(\rho)-r$ with $t<d-r$.
Now $\ha(\rho)+\Lambda_{r+t}(\rho)<0$ and the
cost (iii) decays exponentially on a sufficiently
small neighbourhood. Sum over the infinitely many
possible visiting lengths, using tails of this sum.

For the spatial packing bound take rational
$t>\sup_C D-r$, still below $d-r$. Use a finite
cover of $C$ by neighbourhoods where (iii) decays
exponentially. Fix a length after which every
empirical measure is in the union. To estimate the
upper box dimension of the spatial set at radius
$e^{-T}$ stop each address at the first $v$ with
$h_v\le e^{-T}$. Then $h_v\asymp e^{-T}$ and
$|v|\asymp T$, by the one-letter stretch bounds.
At each length distinct maps suffice even if
other descriptions of the same map did not stop
there. Summing the retained costs for all these
lengths bounds the number of balls by $O(e^{tT})$.
Take the countable union over initial lengths.

Finally the whole fibre in $K$ has upper box
dimension at most $d-r$ for Lebesgue almost every
$y$. Cover $K$ at scale $e^{-T}$ by $O(e^{dT})$
balls, integrate the retained count using
$|f(K\cap B)|\le Ce^{-rT}$ and apply the same
argument for integer $T$. This treats the ambient
endpoint and proves all upper assertions of
Theorem~\ref{cp:th:saturation}.

\section{How much entropy of a map is needed?}\label{cp:sec:map}

The conditional information condition in
\eqref{cp:eq:loss} is used only for a lower bound.
We explain exactly what it supplies. Throughout
this section $U$ is a positive row on length $k$
words, possibly below the observation threshold.

\subsection{Regrouping and the volume bound}

The general dimension formula of Li, Pan and Zhang
\cite[Theorem~1.2 and (7)]{LPZ} gives
\begin{equation}\label{cp:eq:lpz}
    J(U)\le T(U),\qquad
    D_U=\max\{s\in[0,d]:J(U)/k+\Lambda_s(U)\ge0\}.
\end{equation}
In their notation the Furstenberg entropy is
the first-symbol information given by the point.
Here the symbols are blocks. Repeated maps can
be combined, since the conditional law of $X_U$
given $W$ depends only on $S_W$, so that
$J(U)=I(S_W;X_U)$. Zariski density for the block
alphabet was verified in Section~\ref{cp:sec:inputs}.
The attractor is nontrivial by \eqref{cp:eq:strict}.
For the endpoint as well, one can read
\eqref{cp:eq:lpz} from Section~\ref{proj:sec:projection}. With
$c_i=-k(\Lambda_i(U)-\Lambda_{i-1}(U))$ and
$a_i=\min(i,D_U)$ for $0\le i\le d$, the information
increments there give
$J(U)=\sum_{i=1}^d c_i(a_i-a_{i-1})=-k\Lambda_{D_U}(U)$.

Let $U^{[nk]}$ denote the row of $n$ consecutive
blocks. Then
\begin{equation}\label{cp:eq:regroup}
                       J(U^{[nk]})=nJ(U).
\end{equation}
Use the chain rule for the information in the
point of the first $n$ blocks. Given all preceding
blocks, undo their composition, an invertible map.
The remaining point has the original law and the
next block gives exactly $J(U)$. As $J(U^{[nk]})$
is at most the entropy of the whole affine map,
we always have
\begin{equation}\label{cp:eq:Jupper}
                J(U)/k\le\min(\ha(\bar U),-\Lambda_d(U)).
\end{equation}
Under \eqref{cp:eq:loss}, apply it at $nk$ to the
regrouped row, divide by $nk$ and let $n\to\infty$.
This gives equality in \eqref{cp:eq:Jupper} and hence
\begin{equation}\label{cp:eq:blockformula}
             D_U=D(\bar U),\qquad
          D_U>r\ \Longleftrightarrow\ B(\bar U)>0 .
\end{equation}
The implication from left to right always holds,
by \eqref{cp:eq:Jupper} and \eqref{cp:eq:lpz}.
In particular $B(\addr_p)>0$, so the constraint
has a strict point.

Under the strong open set condition the images of
a suitable bounded open set meeting $K$ are
pairwise disjoint inside it. This persists under
regrouping. Some cylinder takes $K$ inside that
open set by contraction, and can be extended to
an aligned block length. Almost every independent
block tail sees that cylinder at some aligned
position. Hence the tail point itself lies in
the open set almost surely, by forward invariance.
Its images under different first blocks lie in
disjoint open sets. Thus the point determines the
first block almost surely, giving $J(U)=H(U)$.
Under \eqref{cp:eq:mult}, given
the point, $S_W$ ranges over at most $e^{o(k)}$
possibilities. Both cases give \eqref{cp:eq:loss}.
Only the entropy equality in the strong open set
case uses that separation assumption.

\subsection{Approximation and interpolation}

\begin{lem}\label{cp:lem:approx}
Assume \eqref{cp:eq:loss}. For every $\rho\in\cK$
there are rational supercritical block laws $U$
approximating simultaneously
\begin{equation}\label{cp:eq:allrates}
 (\bar U,h_U,(\Lambda_j(U))_{j=1}^d,D_U)
           \longrightarrow
 (\rho,h(\rho),(\Lambda_j(\rho))_{j=1}^d,D(\rho)).
\end{equation}
If $U,V$ are two fixed rational supercritical block
laws, then for $L_x$ in \eqref{cp:eq:path} and every
$\eps>0$, all large common multiples $m$ give
\begin{equation}\label{cp:eq:pathdim}
                 D_{L_x}>\min(D_U,D_V)-\eps
                               \qquad (0\le x\le1).
\end{equation}
\end{lem}
\begin{proof}
First perturb $\rho$ by mixing it with a small
amount of $\addr_p$ to obtain $B>0$. Entropies and
log rates are affine on this segment, and $D$ varies
continuously there by the uniform bounds on the
slopes. It suffices to approximate this strict law,
which we still call $\rho$.

Take its $n$-word marginal with a vanishing admixture
of the positive $p$-law, followed by the independent
connector of Section~\ref{cp:sec:join}. The admixture
affects normalized entropies and log norms by $o(1)$,
by the finite bounds and the one extra bit to reveal
the component. For the row $U$ of length $k=n+b$,
\eqref{cp:eq:connector} and \eqref{cp:eq:rates} give all
the limits in \eqref{cp:eq:allrates} except the last.
Moreover
\begin{equation}\label{cp:eq:mapentropy}
                    k^{-1}H_U(S_W)\to\ha(\rho).
\end{equation}
Indeed conditioning on the connector, right
multiplication is injective, and revealing it costs
at most $b\log|\cA|=o(n)$. We can perturb each finite
row to positive rational entries before using
\eqref{cp:eq:loss}. All quantities just estimated are
continuous for this fixed length, including every
$\Lambda_j$. Now \eqref{cp:eq:loss} and \eqref{cp:eq:mapentropy}
give $J(U)/k\to\min(\ha(\rho),-\Lambda_d(\rho))$.
Thus \eqref{cp:eq:lpz} gives the last limit and
eventual supercriticality. This argument never
requires entropy continuity of the infinite
affine product process as a function of its row.

For the path, the entropy of the length $m$ map
under $L_x$ is at least the mixture of the two
corresponding entropies. Divided by $m$ these are
at least $\ha(\bar U)$ and $\ha(\bar V)$, respectively,
by aligned subadditivity. The determinant cost
per letter is exactly the mixture of the two costs.
By concavity of the minimum and \eqref{cp:eq:loss},
\[
          J(L_x)/m\ge(1-x)J(U)/k_U+x J(V)/k_V-o(1)
\]
uniformly, where $k_U,k_V$ are the original lengths.
Use \eqref{cp:eq:pathrate} and \eqref{cp:eq:lpz} at a
number just below $\min(D_U,D_V)$. The positive
margin is uniform by the fixed lower contraction
rate. This proves \eqref{cp:eq:pathdim}.
\end{proof}

We stress that \eqref{cp:eq:mapentropy} alone would
not justify computing $D_U$ with that entropy.
Distinct maps at one length may admit further
coincidences under iteration. It is the uniform
error in \eqref{cp:eq:loss} that allows us to pass
from this single block to its infinite repetitions.

\section{Prescribed sets of empirical limits}\label{cp:sec:saturated}

\begin{proof}[Completion of Theorem~\ref{cp:th:saturation}]
Fix a fibre from the common full measure set of
Sections~\ref{cp:sec:blocks} and~\ref{cp:sec:up}. Let
$C\subset\cK$ be nonempty, compact and connected.
Use finite nets and chains in $C$ as in
Section~\ref{cp:sec:local}, this time in the metric
$d_*$. At each round also visit points realizing
$\sup_C F$ and $\sup_C D$, which exist by upper
semicontinuity. This last instruction is useful since
weakly nearby targets need not have similar entropy.
Obtain a sequence $\rho_i$ with successive distances
tending to zero and limit set $C$.

For each $\rho_i$ take a rational supercritical
row $U_i$ with all the errors in \eqref{cp:eq:allrates}
less than $1/i$. Join the successive rows using
\eqref{cp:eq:path} and Lemma~\ref{cp:lem:approx}, with
errors tending to zero. Take each error in
\eqref{cp:eq:pathdim} small enough to retain
supercriticality along the whole path. Choose the
threshold $s$ for that path strictly below both
$D_U-r$ along it and the smaller endpoint value
minus $r$, tending to the latter up to an error
going to zero. This is possible by \eqref{cp:eq:pathdim}.
Add a stage at each selected node $U_i$ with $s$
within $1/i$ below $D_{U_i}-r$.

Apply the mesh procedure and Lemma~\ref{cp:lem:switch}.
The interpolated stationary measures are at distance
tending to zero from $C$, by \eqref{cp:eq:pathmeasure},
the convexity bound for $d_*$ and the small distances
of successive targets. The prescribed nodes ensure
that all of $C$ is visited in the limit. Thus the
compact set $E$ constructed inside any allowed
cylinder belongs to $\sat_y(C)\cap B_y$.
The lower limit of the successive $F$ values is
at least $\inf_C F$ by
\eqref{cp:eq:pathentropy}--\eqref{cp:eq:pathrate}, and
their upper limit is at least $\sup_C F$ by the
visits to the maximizing node. The thresholds have
lower limit at least $\inf_C D-r$ and upper limit
at least $\sup_C D-r$. Now use
\eqref{cp:eq:symblow}--\eqref{cp:eq:spatlow}. The upper
bounds were proved in Section~\ref{cp:sec:up}.
The construction also gives nonemptiness when
both lower bounds vanish.
\end{proof}

\begin{cor}\label{cp:cor:generic}
Under \eqref{cp:eq:loss}, on a typical fibre every
$\rho\in\cK$ admits generic addresses in $B_y$
satisfying simultaneously
\begin{equation}\label{cp:eq:extra}
 \frac1n\log\Pi_j(\omega|n)\to\Lambda_j(\rho),\qquad
 -\frac1n\log(a_i)_y[\omega|n]\to\cost_{a_i}(\rho)
\end{equation}
for all $j$ and the prescribed list of rows $a_i$.
Even with these restrictions their Hausdorff and
packing dimensions are $F(\rho)$, and both dimensions
of their point image are $D(\rho)-r$.
\end{cor}
\begin{proof}
Use the constant target $\rho$ in the construction.
All endpoint rates converge to the required values
and so do the interpolated rates by
\eqref{cp:eq:pathmeasure} and \eqref{cp:eq:pathrate}.
Apply the tests \eqref{cp:eq:good1}--\eqref{cp:eq:good2}.
\end{proof}

One must impose the extra limits on the constructed
addresses. Weak convergence of empirical measures
alone gives only an upper bound for the log singular
norms by \eqref{cp:eq:tile}. Also, the exponential tails
of the posterior correction apply in probability,
and give no pointwise estimate on an arbitrary
exceptional address.

\section{Conditional large deviations and mixed powers}\label{cp:sec:deviations}

Fix the finite list of letter laws of
Section~\ref{cp:sec:blocks}. For $t_i\ge0$ with
$\sigma=\sum_i t_i\le1$, a continuous real function
$\phi$ on $\Mcal$, and a set $A\subset\Mcal$ put
\begin{align*}
   Z_{n,y}(A;t,\phi)
     &=\sum_{\substack{|v|=n,\ p_y[v]>0\\\emp_v\in A}}
         e^{n\phi(\emp_v)}\prod_i (a_i)_y[v]^{t_i},\\
   R_{t,\phi}(\rho)
     &=h(\rho)+(1-\sigma)\Lambda_r(\rho)
                         +\sum_i t_i\ell_{a_i}(\rho)+\phi(\rho)\\
     &=F(\rho)-\sum_i t_i\cost_{a_i}(\rho)+\phi(\rho).
\end{align*}
The sum for $t=0$, $\phi=0$ counts all positive
words. Empty sums have logarithm $-\infty$ and
$\sup\varnothing=-\infty$.

\begin{thm}\label{cp:th:mixed}
On a typical fibre, simultaneously for all such
$t,\phi$, closed $A$ and open $O$,
\begin{align}
 \limsup_n\frac1n\log Z_{n,y}(A;t,\phi)
          &\le \sup_{\cK\cap A} R_{t,\phi},\label{cp:eq:ldup}\\
 \liminf_n\frac1n\log Z_{n,y}(O;t,\phi)
          &\ge \sup_{\cK\cap O} R_{t,\phi}.\label{cp:eq:ldlow}
\end{align}
The upper bound is unconditional. The lower bound
assumes \eqref{cp:eq:loss}. Without it, the lower
bound holds with the supremum taken over
$\bar U\in O$ for the countable supercritical
block rows of Section~\ref{cp:sec:blocks}.
\end{thm}
\begin{proof}
Use the common positive sets from \eqref{cp:eq:bayes}
and work first with the unnormalized functions
\[
  L_v(t,y)=\ind_{f(K_v)}(y)
       \prod_{i:t_i>0}\big((a_i)_v g_{a_i,v}(y)\big)^{t_i}.
\]
For $t=0$ keep the indicator. The original sum
on a typical fibre is bounded by the corresponding
sum of $L_v$ after multiplication by
$\prod g_{a_i}(y)^{-t_i}$ and insertion of $\phi$.
This factor is finite and independent of $n$.
H\"older and \eqref{cp:eq:volume} give
\begin{equation}\label{cp:eq:mixintegral}
            \int L_v(t,y)\dd y
               \le C\Pi_r(v)^{1-\sigma}
                     \exp\Big(n\sum_i t_i\ell_{a_i}(\emp_v)\Big).
\end{equation}
This includes the face $\sigma=1$.

For every basic neighbourhood of statistics sum
$L_v$ over its words. Use Markov and Borel--Cantelli
as in Section~\ref{cp:sec:up}, initially for rational
$t$ and $\phi=0$. Fix $\rho\in\cK$. By
Lemma~\ref{cp:lem:tile} take a basic neighbourhood
on which the word count and log norm are bounded
at rates $h(\rho)+\eps,\Lambda_r(\rho)+\eps$ and
the oscillations of all letter integrals and of
$\phi$ are $<\eps$. By \eqref{cp:eq:mixintegral} the
upper exponential rate there is bounded by
$R_{t,\phi}(\rho)+4\eps$. Here the exponential
Markov allowance can be made arbitrarily small.
For real $t$ write $t$ as a convex combination of
finitely many rational vectors in the simplex,
for instance its vertices. On positive words,
H\"older in the word sum gives the corresponding
convex combination of log bounds. The local
objective at the fixed $\rho$ is affine in $t$.
The continuous weight is bounded by its local
supremum, so no additional exceptional set is
needed for it. At $\rho\notin\cK$ use the
neighbourhood eventually having no words of the
fibre. A finite subcover of $A$ and then
$\eps\downarrow0$ prove \eqref{cp:eq:ldup}.

For the lower bound fix an allowed block row $U$
with $\bar U\in O$. By \eqref{cp:eq:good1} and
\eqref{cp:eq:good2}, at least half the $U_y$-mass
eventually has statistics in $O$, with $\phi$
within $\eps$ of $\phi(\bar U)$, and the indicated
probability rates within $\eps$. Each such word
has $U_y$-mass at most $e^{-n(F_U-\eps)}$. Use
their count and the simultaneous lower bounds for
$(a_i)_y[v]$, then let $\eps$ decrease. This gives
$R_{t,\phi}(\bar U)$ without \eqref{cp:eq:loss}.
Under that assumption use Lemma~\ref{cp:lem:approx}
for each $\rho\in\cK\cap O$. It preserves all
terms in the objective to arbitrary accuracy.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{cp:th:ldp}]
Use only $p$ with exponent one and $\phi=0$. The
negative of the objective on $\cK$ is nonnegative
by the finite log sum inequality. The rate in
\eqref{cp:eq:rate} is lower semicontinuous on the
compact space $\Mcal$ by closedness of $\cK$ and
upper semicontinuity of $h$. The two bounds of
Theorem~\ref{cp:th:mixed} are exactly the required
closed and open set estimates.
\end{proof}

\subsection{Counting maps separately}

In the count at $t=0$ one can also keep just one
representative of each map that has at least one
word with the requested statistics. In that case
we state the unweighted version, so the choice of
representative is immaterial. Write $N_{n,y}(A)$
for this number, still requiring a positive word.

\begin{cor}\label{cp:cor:maps}
Put $B_0=\min(\ha,-\Lambda_d)+\Lambda_r$.
On a typical fibre, for closed $A$ and open $O$,
\begin{align*}
 \limsup_n n^{-1}\log N_{n,y}(A)&\le\sup_{\cK\cap A} B,\\
 \liminf_n n^{-1}\log N_{n,y}(O)&\ge\sup_{\cK\cap O} B_0 .
\end{align*}
The first bound is valid for arbitrary overlaps,
the second assumes \eqref{cp:eq:loss}. If
$\sup_U H(S_W\mid X_U)=o(k)$ at length $k$, one
can use $B$ in both bounds.
\end{cor}
\begin{proof}
The upper bound is (ii) in Section~\ref{cp:sec:up}.
For the lower bound at an aligned length and
supercritical rational row $U$, the probability
of a map under $(U)_y$ is its unconditioned
probability times $g_{U,v}(y)/g_U(y)$ in block
notation, since the latter factor is common to
its words. Along an address the negative log
of the unconditioned map probability per letter
tends to $\ha(\bar U)$ almost surely. Indeed it
is subadditive on block strings, because two
successive maps suffice to give the product, and
the independent block shift is ergodic. Apply
Kingman's subadditive ergodic theorem and aligned
entropy convergence. The almost sure limit persists
under $U_y$ on a common typical set by disintegration.
The correction per letter tends to $\Lambda_r(U)$
for the negative log by \eqref{cp:eq:cross} and the
log norm limit. Hence for $\bar U\in O$ one obtains
at least $e^{n(B(\bar U)-o(1))}$ maps as before.
For intervening lengths use the next aligned length
and truncate, using an inner neighbourhood of
$\bar U$ and losing at most $|\cA|^k$ in the count.
Positivity is preserved by truncation.

To approximate $B(\rho)$ one must also retain
$\ha$, which may exceed $-\Lambda_d$ at saturation.
In the block construction of Lemma~\ref{cp:lem:approx}
the argument gives
$\liminf\ha(\bar U)\ge\min(\ha(\rho),-\Lambda_d(\rho))$
by \eqref{cp:eq:Jupper}. This proves the stated
lower bound. Under the stronger assumption,
\eqref{cp:eq:mapentropy} gives $J(U)/k\to\ha(\rho)$
along the approximations, so the same argument
gives the bound with $B$. Here the initial strict
perturbation of $\rho$ can be removed by affinity
of the rates.
\end{proof}

\section{An affine pressure and the cost of tilting}\label{cp:sec:pressure}

The variational answer can be computed from a sequence
of finite sums with a scalar parameter. In particular,
one can detect an exponential loss at a tilt without
assuming that the tilted law is supercritical.

For a positive letter row $z$ use the probability
$W_{n,z}(g)=\sum_{|v|=n:S_v=g}z_v$ on length $n$
maps $g$. For $0<\alpha\le1$ define
\[
     \Psi_z(\alpha)=\lim_n\frac1n\log
        \sum_g W_{n,z}(g)^\alpha\Pi_r(g)^{1-\alpha}.
\]
The limit is an infimum. Split the product into
two lengths, apply subadditivity of the $\alpha$th
power to the sum over factorizations and use
submultiplicativity of the exterior norm. The
pressure here groups coincidences at \emph{each}
length. The grouping in this formula was also
used for the upper bound of Section~\ref{cls:sec:limits}.

\begin{prop}\label{cp:pr:dual}
For all systems in Section~\ref{cp:sec:main} one has
\begin{align}
 \Psi_z(\alpha)
   &=\max_{\rho\in\Mcal}\{\alpha(h+\ell_z)(\rho)
                                   +(1-\alpha)B(\rho)\},\label{cp:eq:var}\\
 \inf_{0<\alpha\le1}\frac{\Psi_z(\alpha)}{\alpha}
   &=\max_{\rho\in\cK}(h+\ell_z)(\rho)=:J_z\le0 .\label{cp:eq:dual}
\end{align}
The last maximum is zero if and only if
$B(\addr_z)\ge0$.
\end{prop}
\begin{proof}
At fixed $n$ the logarithm of the sum is the maximum,
over all word rows $Q$, of
\[
 \alpha\big(H_Q(v)+\E_Q\log z_v\big)
       +(1-\alpha)\big(H_Q(S_v)+\E_Q\log\Pi_r(v)\big).
\]
Indeed first optimize conditionally on the map.
The conditional entropy of the word plus the
conditional mean log probability has maximum
$\log W_{n,z}(g)$ there. The remaining entropy of
the map has coefficient one, giving the assertion
by one more log sum formula.

Taking the marginals of $\rho$ gives the lower
bound in \eqref{cp:eq:var}. Conversely take maximizing
rows $Q_n$ and a subsequential limit of $\rho_{Q_n}$
from \eqref{cp:eq:tile}. For every fixed $k$ that
estimate gives an upper bound at the limit using
the length $k$ rates. Let $k\to\infty$. This proves
\eqref{cp:eq:var} without any approximation by ergodic
maximizers.

Put $a=h+\ell_z$. We have to minimize
$\max_\rho(a(\rho)+uB(\rho))$ for $u\ge0$.
For $x\le\max B$ the function
$V(x)=\max_{B\ge x}a$ is finite, concave and
nonincreasing, by affinity and upper semicontinuity.
Since $B(\addr_p)>0$, zero is interior to its domain.
A supporting line from above at zero has slope
$-u$ for some $u\ge0$. Evaluating at $B(\rho)$
gives $a(\rho)+uB(\rho)\le V(0)$, and every
nonnegative multiplier gives a maximum at least
$V(0)$. Use $u=(1-\alpha)/\alpha$.

Finally $a\le0$ with equality exactly at $\addr_z$.
Indeed equality forces $H_\rho(W_k)+
\E_\rho\log z_{W_k}=0$ for each $k$ by subadditivity
and the finite relative entropy inequality. Thus
all marginals are the specified products. The
maximum in \eqref{cp:eq:dual} is attained, giving the
criterion.
\end{proof}

\subsection{Affinity of conditional words}

Given two supercritical rows $a,b$, let
\[
 \begin{aligned}
   R(u)&=\sum_i a_i^u b_i^{1-u},&
   z_i(u)&=a_i^u b_i^{1-u}/R(u),\\
   M_{n,y}(u)&=\sum_{|v|=n}a_y[v]^u b_y[v]^{1-u},
                                       &0&\le u\le1 .
 \end{aligned}
\]
Use only words of common positive probability,
including at the endpoints. At $u=1/2$ this is
the Hellinger affinity.

\begin{cor}\label{cp:cor:affinity}
Under \eqref{cp:eq:loss}, on a typical fibre
simultaneously for $0\le u\le1$,
\begin{equation}\label{cp:eq:hell}
       \lim_n n^{-1}\log M_{n,y}(u)=
                                \log R(u)+J_{z(u)} .
\end{equation}
There is a strict exponential loss relative to the
unconditional affinity exactly when
$B(\addr_{z(u)})<0$. For arbitrary overlaps the
right side remains an upper bound on the upper
limit. Equality holds without \eqref{cp:eq:loss} at
every $u$ with $D_{z(u)}>r$.
\end{cor}
\begin{proof}
Take total power one and $\phi=0$ in
Theorem~\ref{cp:th:mixed}. The objective is
$\log R(u)+h+\ell_{z(u)}$. When the intermediate
row is supercritical use nearby rational
supercritical rows in the unrestricted lower bound.
The entropy and integrals of these letter laws
converge to the required values.
\end{proof}

Thus the local quantity deciding the presence of a
loss uses the entropy rate of the maps, while the
amount of the loss is a constrained optimization
using the entropy of the words. The distinction at
$B(\addr_{z(u)})=0$ is important. The formula
describes an exponential rate only. It does not
imply a positive lower bound on the normalized
affinity at that threshold.

\division{general}{Overlaps and block approximation}{Overlaps and block approximation}
Words of different lengths can describe the same point
with systematic redundancy. A simple example exhibits the
cost of ignoring it. We then give two ways of expressing
the bounds using more information about the system.

\section{Beyond the local spectrum}\label{cp:sec:extend}

Throughout this section assume \eqref{cp:eq:loss}.
For $0\le q\le1$ put
\[
   Q(q)=\max_{\rho\in\cK}(F(\rho)-q\cost_p(\rho)).
\]
By Theorem~\ref{cp:th:mixed}, on the same typical
fibres $Q(q)=\lim_n n^{-1}\log M_n(q)$ in the
notation of Section~\ref{cp:sec:variance}, with the
positive word convention at zero. Thus $Q=P$
where the local theorem applies on this interval,
using the simultaneous positivity proved in
Theorem~\ref{cp:th:vector}.
The maximum exists because the objective is
$h+(1-q)\Lambda_r+q\ell_p$. Define
\[
 \alpha_*=-P'(1)=F(\addr_p),\qquad
 \alpha_0=\max\{\cost_p(\rho):\rho\in\cK,\ F(\rho)=Q(0)\}.
\]
In particular $\alpha_0$ uses the \emph{largest}
cost of a maximizing process at zero, including
the possible range of costs at a corner.

\begin{thm}\label{cp:th:extend}
One has $\alpha_0>\alpha_*$. On a typical fibre
the conclusions of Theorem~\ref{cp:th:spectrum} hold
also from the left end of a sufficiently small open
interval about $\alpha_*$ up to and including
$\alpha_0$, with
\begin{equation}\label{cp:eq:extended}
 \mathcal D(\alpha)=
     \min_{0\le q\le1}(Q(q)+q\alpha)
      =\max_{\rho\in\cK,\,\cost_p(\rho)=\alpha}F(\rho)
                    \qquad(\alpha_*\le\alpha\le\alpha_0).
\end{equation}
The local formula is used to the left of $\alpha_*$.
\end{thm}
\begin{proof}
We first justify the extrema and all costs claimed
in \eqref{cp:eq:extended}. The function $Q$ is convex
and Lipschitz. For $q<1$, if $q_j\to q$ in $[0,1]$
and $\rho_j$ maximize at $q_j$, every limit point
maximizes at $q$. Along a converging subsequence,
both $h$ and $\Lambda_r$ converge to their values
at the limit. Indeed their positive linear
combination converges, each is upper semicontinuous
and the remaining letter integral is continuous.
Thus at $q<1$ the costs on the maximizers form a
compact interval, by affinity and convexity of
the maximizing set. The right derivative of $Q$
is minus the smallest such cost, and the left
derivative, when defined, is minus the largest.
For example, sandwich the difference quotient
using maximizers at $q$ and $q+\delta$ and take
subsequential limits as $\delta\downarrow0$.

Near one, $Q=P$ on the left, with strictly positive
second derivative. Therefore the negative right
derivative at zero is strictly larger than $\alpha_*$.
At one the unique maximizer is $\addr_p$ by the
relative entropy criterion. For each indicated
$\alpha$ take a minimizing $q$ in \eqref{cp:eq:extended}.
At an interior minimum the derivative bounds put
$\alpha$ in the interval of maximizing costs.
At zero the same conclusion follows from the right
derivative and the definition of $\alpha_0$.
At one one must have $\alpha=\alpha_*$. Thus a
maximizer with the desired cost always exists,
proving the formula by the opposite automatic
inequality. The resulting function is continuous,
including at $\alpha_*$ where it agrees with the
local formula on an overlap.

For the upper bounds, the number of words whose
value in \eqref{cp:eq:info} is within $\eps$ of $\alpha$
is bounded by $M_n(q)e^{nq(\alpha+\eps)}$ for all
the parameters used. Apply the infinite visits
and eventual membership arguments of
Section~\ref{cp:sec:local}.

For the lower bounds choose a chain of targets in
the given interval with successive distances tending
to zero and all points visited in the limit. At
each target in \eqref{cp:eq:extended} use its maximizing
law and Lemma~\ref{cp:lem:approx}. At a target to the
left use the scalar version of \eqref{cp:eq:achieve}.
In either case we obtain rational supercritical rows
with $\cost_p,F$ tending to the requested pairs
up to vanishing error. Join the rows by
\eqref{cp:eq:path} and \eqref{cp:eq:pathdim}. All paths
can be kept supercritical, and both statistics on
each path stay within vanishing error of their
segments by \eqref{cp:eq:pathentropy}--\eqref{cp:eq:pathrate}
and the letter integrals. Apply Lemma~\ref{cp:lem:switch}
as before, with $s=0$. This proves the two
dimension formulas and nonemptiness, also when
the interval crosses $\alpha_*$.
\end{proof}

We do not use negative powers of conditional
probabilities. Rare small values of a prefix density
would then enter the upper bound in a different way.
In particular the theorem does not assert that
$\alpha_0$ is the largest possible limiting exponent.

\section{An example with two possible word lengths}\label{cp:sec:example}

Here the extra entropy on the fibre is visible
without a variational calculation. Use the two
maps from Section~\ref{proj:sec:example},
\[
  S_0 x=\frac7{12}
       \begin{pmatrix}1&0\\0&1/3\end{pmatrix}x,\qquad
  S_1 x=\frac7{12}
       \begin{pmatrix}1&2/3\\1/24&1/3\end{pmatrix}x+
                      \begin{pmatrix}0\\1/2\end{pmatrix}.
\]
Both norms are below $7/9$ by the sum of squares
bound. The images of the unit square are inside the
square with disjoint vertical ranges. The linear
semigroup is Zariski dense. Indeed powers of the first
matrix are dense in the diagonal torus in the Zariski
topology since $7/12,7/36$ are multiplicatively
independent, by the valuations at $7$ and $3$.
For the polynomial assertion use the Vandermonde
matrix on the distinct monomial values. Thus the
closure contains $D_0 A_1 D_1 A_1 D_2$ for arbitrary
positive diagonal matrices. These products contain
an open set. Left and right diagonal scalings allow
any positive entry values with the prescribed
cross ratio $a_{11}a_{22}/(a_{12}a_{21})$.
For $D_1=\diag(t,1)$ the middle product has ratio
tending to one as $t\downarrow0$ and greater than
one at $t=1$ by the positive determinant.

Take $r=1$. Fix a positive integer $k$ and use
the length $k$ binary words as a base alphabet.
For a positive iid law $z$ on these letters put
$c(z)=-\Lambda_1(\addr_z)$ in base letters. Then
\begin{equation}\label{cp:eq:binary}
           k\log(9/7)\le c(z)\le k\log(12/7).
\end{equation}
The upper bound follows from the top left entries
and nonnegativity of the two matrices.

\subsection{Extra dimension at a zero-dimensional slice}

Now take as the actual alphabet \emph{all strings
of one or two base letters}. Independently for
each symbol choose the length with probabilities
$1-\theta,\theta$, $0<\theta<1$, then take the
indicated number of independent letters of law $z$.
Call the resulting row $U$. The point law is exactly
the original iid point law for $z$. The new linear
semigroup is still Zariski dense, as it includes the
base generators. Although the new system has exact
overlaps, at a fixed number $n$ of symbols there
are at most $n+1$ different maps through any point,
one per base length. Different base strings give
different maps by separation and strict contraction.
Thus \eqref{cp:eq:mult} holds. A string with $n+j$
base letters has $\binom nj$ descriptions at
length $n$.

The base length $N$ is $n$ plus a binomial variable.
The map determines $N$ and the base string, so its
entropy is $H(N)+n(1+\theta)H(z)$. By conditioning
also in the log norm expectation,
\[
 \begin{aligned}
 B(\addr_U)&=(1+\theta)(H(z)-c(z)),\\
 F(\addr_U)&=H_2(\theta)+(1+\theta)(H(z)-c(z)),
 \end{aligned}
\]
where $H_2$ is binary entropy. By \eqref{cp:eq:binary}
the uniform row is supercritical and a positive
row close to a point mass has $H(z)<c(z)$. By
continuity there is a positive row with equality.
Take this row for the target and a supercritical
row as reference. For length almost every observation
in the image, generic addresses for the target
exist and have both dimensions $H_2(\theta)$.
Their point image has both dimensions zero, by
Theorem~\ref{cp:th:saturation}. With $\theta=1/2$,
the entire symbolic dimension $\log2$ at this
boundary comes from the choice of cuts.

\subsection{A loss invisible to the word entropy}

Take $k=10$ and use the two positive base rows
$a,b$ of Example~\ref{cls:ex:two}. To recall
the construction, choose a common distinguished
letter and split the rest into classes of sizes
$511,512$. Before perturbation put mass $1/8$
at the distinguished letter and spread the
remaining mass uniformly on the first class for
$a$, the second for $b$. Mix each row with the
uniform row in proportion $\delta=2^{-40}$. Both
entropies exceed $10\log(12/7)$ by the lower bound
$(7/8)\log511$. The normalized geometric midpoint
has mass off the distinguished letter at most
$16\sqrt\delta/(1-\delta)$ by Cauchy--Schwarz on
each class. Its entropy is less than one, so it
is strictly subcritical by \eqref{cp:eq:binary}.

Use $\theta=1/2$ for both rows in the new alphabet.
Their normalized geometric interpolation at $u$
again has independent base letters of law $z(u)$
from Section~\ref{cp:sec:pressure}, now computed for
$a,b$. The new length probability is
$\theta(u)=R(u)/(1+R(u))$. The function
$B$ of the interpolated law changes from positive
to negative between $0$ and $1/2$. At the left
endpoint of the negative component containing
$1/2$ it is zero and $H_2(\theta(u))>0$. Just
inside this component we therefore have
\[
                F>0,\qquad B<0 .
\]
The conditional affinity has a strict exponential
loss by Corollary~\ref{cp:cor:affinity}. Counting the
words as distinct maps would miss it.

There is an independent check on the rate.
If $M_{j,y}^{\rm base}(u)$ denotes the conditional
affinity for $j$ base letters, the new affinity is
exactly
\[
      \sum_{j=0}^n 2^{-n}\binom nj M_{n+j,y}^{\rm base}(u).
\]
Indeed the cuts are independent of the infinite
base string, even after observing its point image.
Writing $\beta$ for the exponential rate on the
base alphabet, the new one is
$\log((e^\beta+e^{2\beta})/2)$ by the binomial
formula and upper and lower exponential bounds at
all lengths between $n$ and $2n$. The same identity
for the unconditional rates confirms that a strict
loss persists.

\section{A criterion at just the target process}\label{cp:sec:fh}

We now drop \eqref{cp:eq:loss} throughout. There is a
test involving just the process one wants to see.
It will also show that the paths of supercritical
block laws can always be used.

For $\rho\in\Mcal$ on the original shift put
$X_i=\pi(\omega_i\omega_{i+1}\ldots)$. Use the
projection entropy of Feng and Hu
\cite[Definition~2.1 and Theorem~2.2]{FH},
\[
 h_\pi(\rho)=H_\rho(\omega_1\mid X_2)
                        -H_\rho(\omega_1\mid X_1).
\]
Here the projection is the coding to the point in
$\R^d$, before applying $f$. Define $D_\pi(\rho)$
as in \eqref{cp:eq:region} with $h_\pi$ in place of
$\ha$. It is again a numerical bound.

\begin{lem}\label{cp:lem:projectionentropy}
The function $h_\pi$ is affine,
$0\le h_\pi\le\ha$, and $h-h_\pi$ is upper
semicontinuous. For each positive block row $U$
of length $k$,
\[
                    h_\pi(\bar U)=J(U)/k .
\]
\end{lem}
\begin{proof}
We include the needed entropy identities. Since
$X_i$ and $X_{i+1}$ determine each other given
$\omega_i$, the chain rule and stationarity give
\[
 H_\rho(W_n\mid X_{n+1})-H_\rho(W_n\mid X_1)=n h_\pi(\rho).
\]
Indeed telescope through $X_i$, putting letter $i$
first in each of the two entropies being subtracted.
The first term on the left lies between $nh(\rho)$
and $H_\rho(W_n)$, by conditioning on the entire
future for the lower bound. Thus
\begin{equation}\label{cp:eq:pient}
    h_\pi(\rho)=\lim_n n^{-1} I_\rho(W_n;X_1).
\end{equation}
This implies affinity since revealing a finite
mixture component changes a mutual information
by at most the entropy of that component.
Also $I(W_n;X_1)\le H(S_{W_n})+I(W_n;X_{n+1})$
by first revealing $S_{W_n}$, and the last
information is $o(n)$ by the same future bound.

On the stationary two-sided extension,
\[
 h-h_\pi=\inf_{m\ge0}
       H_\rho(\omega_1\mid \omega_{1-m}\ldots\omega_0,X_1).
\]
Indeed the chain rule for $H(W_n\mid X_1)$ gives
the sum of the first $n$ terms on the right, a
nonincreasing sequence, by undoing the preceding
letters. Each conditional entropy on the right
is upper semicontinuous. It is the entropy of
a finite variable minus mutual information,
which is lower semicontinuous by relative entropy
of the joint law against the product law. All the
maps to the finite strings and the point are
continuous. This proves the semicontinuity claim.

For independent blocks, \eqref{cp:eq:regroup} gives
the aligned information. For each starting phase,
reveal the incomplete first block of at most $k$
letters and invert its map on the point. What
follows is independent and aligned. Dropping the
final incomplete block costs at most another
$k\log|\cA|$. Mixing the phases costs at most
$\log k$. Equation \eqref{cp:eq:pient} gives the
last claim.
\end{proof}

\begin{cor}\label{cp:cor:roads}
For arbitrary overlaps, \eqref{cp:eq:pathdim} holds
for every pair of positive supercritical block laws.
For every $\rho$ with $h_\pi(\rho)+\Lambda_r(\rho)
\ge0$, one can attain the approximations
\eqref{cp:eq:allrates} with the last limit replaced by
$\liminf D_U\ge D_\pi(\rho)$.
\end{cor}
\begin{proof}
For a sequence of parameters $x_m\to x$ in
\eqref{cp:eq:path}, both weak convergence and entropy
convergence hold towards $(1-x)\bar U+x\bar V$.
Lemma~\ref{cp:lem:projectionentropy} gives
\[
      \liminf_m J(L_{x_m})/m
                     \ge (1-x)J(U)/k_U+xJ(V)/k_V .
\]
Use \eqref{cp:eq:pathrate} and \eqref{cp:eq:lpz}.
Compactness in $x$ gives the uniform assertion.
For the second claim use exactly the marginals
and connectors of Lemma~\ref{cp:lem:approx}, with
rational perturbations. Since weak convergence
comes with entropy convergence, the same argument
gives the desired lower bound. First mix the target
with $\addr_p$ to make the inequality strict, using
affinity and $J(p)+\Lambda_r(p)>0$, and take a
diagonal sequence to remove the perturbation.
\end{proof}

\begin{cor}\label{cp:cor:localtest}
On a typical fibre, every nonempty compact connected
$C\subset\{\rho:h_\pi(\rho)+\Lambda_r(\rho)\ge0\}$
is realized, and \eqref{cp:eq:symbolic} holds.
In \eqref{cp:eq:physical} one has the displayed upper
bounds and the lower bounds with $D_\pi$ in place
of $D$. The lower bound \eqref{cp:eq:ldlow} holds
with the supremum over that same process region
intersected with $O$.
\end{cor}
\begin{proof}
Repeat Section~\ref{cp:sec:saturated} using
Corollary~\ref{cp:cor:roads}. For the upper limit of
the spatial thresholds visit targets approaching
$\sup_C D_\pi$ in successive rounds. Attainment is
unnecessary. The mixed lower bound uses the block
part of Theorem~\ref{cp:th:mixed}.
\end{proof}

For instance, take a finite collection of
supercritical block laws. All convex combinations
of their stationary averages pass this test strictly,
as do critical mixtures obtained by adding any
other process up to the first zero. The result
concerns generic addresses for the mixture itself.

\section{A formula using only independent blocks}\label{cp:sec:envelope}

We give a second, intrinsic version of the global
results. Its parameters can be defined using
independent blocks on the original system, before
any observation is specified. In particular it
allows arbitrary exact coincidences. There is one
further input from the flag problem for some of the
upper bounds. We state the dependence precisely.

\subsection{The set of parameters}

Form the compact set
\begin{equation}\label{cp:eq:graph}
 \Gl=\cl\left\{\left(\bar U,h_U,(\Lambda_j(U))_{j=1}^d,D_U\right)
       : U\text{ rational positive of any length},\
                        D_U>r\right\}.
\end{equation}
The first coordinate has the weak topology, and all
others the usual real topology. Write
$(\rho,h',\gamma,D')$ for an element, and
$\ar_*$ for the projection onto $\Mcal$. On $\ar_*$
write
\begin{align*}
   F_*(\rho)&=\max_{\Gl(\rho)}(h'+\gamma_r),&
   D_*(\rho)&=\max_{\Gl(\rho)}D',\\
   R^*_{t,\phi}(\rho)&=\max_{\Gl(\rho)}
       \left(h'+(1-\sigma)\gamma_r\right)
                 +\sum_i t_i\ell_{a_i}(\rho)+\phi(\rho),
\end{align*}
using the compact section $\Gl(\rho)$ over $\rho$.
All three functions are upper semicontinuous.
The parameters measure successively the number
of available addresses, the attainable dimension
in space and the exponential weights. One need
not assume the maximizing rows are the same.

We have $\ar_*\subset\cK$, $F_*\le F$, $D_*\le D$,
$R^*_{t,\phi}\le R_{t,\phi}$, by \eqref{cp:eq:Jupper},
\eqref{cp:eq:lpz} and upper semicontinuity of the
original rates. Also $F_*\ge0$, $D_*\ge r$. Under
\eqref{cp:eq:loss} all inclusions and inequalities
comparing the two versions are equalities by
Lemma~\ref{cp:lem:approx}. In general $\ar_*$ is convex,
as is the projection of $\Gl$ onto its first three
coordinates. Indeed use \eqref{cp:eq:path} for two
rational rows, with rational parameters, and
Corollary~\ref{cp:cor:roads}, then take limits.

\subsection{The flag input}

For a positive block row $U$ of length $k$ let
$\cF_U$ denote the limiting flag of the
leading left singular spaces of the products of
independent blocks. We single out the identity
\begin{equation}\label{cp:eq:flag}
 J(U)=\min\big(T(U),\,I(W;X_U,\cF_U)\big).
\end{equation}
This is the affine part of \cite[Theorem~1.4]{Flag},
applied at the block alphabet, with natural logarithms.
The finite system satisfies its moment, contraction
and density hypotheses by Section~\ref{cp:sec:inputs}.
There is no common fixed point by \eqref{cp:eq:strict}.
For the normalization of the density hypothesis
see \cite[\S14.1]{Flag}. The first block can be replaced
by its affine map in either information because the
independent future supplies the point and flag
through this map. We do not use the subsequent
identification with exact product entropy from
\cite[Theorem~1.5]{Flag}.

\begin{thm}\label{cp:th:intrinsic}
Allow arbitrary overlaps. Assume \eqref{cp:eq:flag} for the
spatial upper bounds and, if $r>1$, for the remaining upper
bounds and necessity. Then on a typical fibre we have the
following conclusions.
\begin{enumerate}[label=(\roman*)]
\item The nonempty limit sets of addresses on the
fibre are exactly the nonempty compact connected
subsets $C$ of $\ar_*$. For each such $C$,
\begin{align*}
  \hd \sat_y(C)&=\inf_C F_*,&
  \pk \sat_y(C)&=\sup_C F_*,\\
  \hd\pi\sat_y(C)&=\inf_C D_*-r,&
  \pk\pi\sat_y(C)&=\sup_C D_*-r .
\end{align*}
The restrictions of Theorem~\ref{cp:th:saturation}
to $B_y$ and positive cylinders still apply.
\item Both bounds of Theorem~\ref{cp:th:mixed} hold
with $\cK,R_{t,\phi}$ replaced by $\ar_*,R^*_{t,\phi}$.
In particular the conditional large deviation
principle holds with rate
\[
  I^*_p(\rho)=
   \begin{cases}
          -\max_{\Gl(\rho)}h'-\ell_p(\rho),&\rho\in\ar_*,\\
          +\infty,&\rho\notin\ar_* .
   \end{cases}
\]
\end{enumerate}
All lower bounds hold without \eqref{cp:eq:flag}. So do
the complete symbolic and large deviation assertions when
$r=1$.
\end{thm}

\begin{proof}[Lower bounds]
Use the construction in Section~\ref{cp:sec:saturated}
twice. For the symbolic dimensions, at each node
choose a rational row approximating an element
maximizing $h'+\gamma_r$ at that node. Join by
\eqref{cp:eq:path} using \eqref{cp:eq:pathdim}, now
available by Corollary~\ref{cp:cor:roads}. This gives
both symbolic bounds, visiting also a maximizer
of $F_*$ each round. For the spatial dimensions,
use rows approximating maximizers of $D'$ instead,
and the extra endpoint stages of
Section~\ref{cp:sec:switch}. This gives both spatial
bounds. For the open set lower bound use the
rational block assertion of Theorem~\ref{cp:th:mixed}
and pass to the closure, since the displayed
objective on the tuples is continuous.
\end{proof}

The work is to show the converse. A collection of
words seen on many fibres, or covering many small
spatial cells, will itself supply an independent
block law with enough point information.

\division{products}{The information in a visible product}{The information in a visible product}
We compare a geometrically selected family of words
with independent blocks. This identifies the flag input
to the upper bounds and shows where the stronger formula
for exact products is useful.

\section{Recovering a block law from a geometric test}\label{cp:sec:recover}

\subsection{Directions at the join}

A difficulty here is the range of eccentricities
of a long cylinder. Replacing it by a ball at its
longest axis would lose all but the first exponent.
We use the actual continuation to put a box around
the cylinder, in coordinates known on the output
side of an information inequality.

Let $v$ have length $n$. Take a connector $B$ of
$b$ letters sampled with $p$, independent of the next
flag $F''$, whose distribution is arbitrary. Use $B$
also for its matrix. Given $\delta>0$, for all
sufficiently large $b$, with probability at least
$1-\delta$ the flag $G_v B F''$ has the following
property. For any point $x'$ in $K_v$,
\begin{equation}\label{cp:eq:orient}
 K_v\subset x'+\{z:|\ip{z}{e_i}|
             \le C_\delta\sigma_i(v),\ 1\le i\le d\},
\end{equation}
where $(e_i)$ is an orthonormal basis adapted to
this flag. The constants and the probability are
uniform in the word and in the next flag.

Indeed, for each $j<d$ the $j$-plane $B F''_j$
has absolute exterior pairing at least $c_\delta$
with the leading right $j$-plane of $G_v$, except
for a total error probability at most $\delta$.
Use the proof of Lemma~\ref{cp:lem:join} with the
second input a unit representative of $F''_j$,
conditioning on the latter. Dividing by the length
of its image costs at most the exterior norm used
in that estimate. Hence orthogonal projection
of $B F''_j$ onto that right plane has inverse of
norm at most $1/c_\delta$ there. To bound the
component of $G_v z$ perpendicular to
$G_v B F''_j$, subtract from $z$ the vector of
$B F''_j$ having the same first $j$ right singular
coordinates. The remaining image has norm at
most $C_\delta \sigma_{j+1}(v)|z|$. Apply this
for $z\in K-K$, and use the norm bound itself
for the first coordinate. This proves
\eqref{cp:eq:orient}.

\subsection{Two tests}

Let $Q_n$ be an arbitrary distribution on length
$n$ words, allowing zeros, and put
\[
       \gamma_{n,j}=n^{-1}\E_{Q_n}\log\Pi_j(v).
\]
Use linear interpolation in $j$. We will use one
of the following tests along a sequence $n\to\infty$.

\begin{enumerate}[label=(\alph*)]
\item\label{cp:it:obs} There is a joint law of
$v\sim Q_n$ and a variable $Y$ uniform on a
measurable subset of $\R^r$ of volume at least
$e^{-o(n)}$, with $Y\in f(K_v)$.
\item\label{cp:it:space} Fix $r<s<d$, set
$j=\lfloor s\rfloor$, and suppose the words in
the support of $Q_n$ have
$\sigma_{j+1}(v)\asymp h_n$, with the integer parts
of all the log singular values fixed at that length.
There is a joint law of $v\sim Q_n$ and a variable
$Z$ uniform on at least $e^{-o(n)}h_n^{-s}$ grid
cubes of side $h_n$ in $\R^d$, with the chosen
cube meeting $K_v$.
\end{enumerate}

\begin{prop}\label{cp:pr:recover}
For either test, pass to a subsequence where
$\E_{Q_n}\emp_v$, $H(Q_n)/n$ and $\gamma_{n,j}$
converge, with limits $\rho,h',\gamma_j$.
There is an element $(\rho,h',\gamma,D')$ of
$\Gl$. In test \ref{cp:it:space} one can take $D'\ge s$.
Test \ref{cp:it:obs} at $r=1$ uses no flag input.
\end{prop}

\begin{proof}
Take the positive row on $n+b$ letters obtained by
choosing a type, using $Q_n$ with probability
$1-\theta$ and the first $n$ letters of $p$ with
probability $\theta$, and appending an independent
$p$ connector of length $b$. Repeat this row $U$
independently forever. Write $v$ for the first
$n$ letters, $W$ for the first block including the
connector, and $X',F'$ for its point and limiting
flag, using the full concatenation. Put
$O'=(X',F')$, or just $X'$ for test \ref{cp:it:obs}
in rank one. The flag has the form
$F'=G_v B F''$ with $F''$ independent of the entire
first block. In particular no uniform estimates on
the flag laws of the varying rows $U$ are required.
The first type and the output are independent
given $v$. Thus
\begin{equation}\label{cp:eq:reveal}
 I(W;O')\ge I(v;O')
   \ge (1-\theta)I_{Q_n}(v;O')+\theta I_{p^n}(v;O'),
\end{equation}
where the subscripts mean conditioning on the type.

For the $Q_n$ type sample the auxiliary variable
from the test independently of the rest given $v$.
We claim, with $s=r$ for test \ref{cp:it:obs}, that
\begin{equation}\label{cp:eq:testinfo}
       I_{Q_n}(v;O')\ge -n\gamma_{n,s}
                   -C\delta n-o(n)-O_\delta(1).
\end{equation}
First choose $\delta$ and then $b$ as in
\eqref{cp:eq:orient}. The claim is uniform in the
continuation law at the next block.

In test \ref{cp:it:obs}, quantize $Y$ by a grid of
side $h=e^{-Mn}$, with $M$ so large that
$h\le\sigma_d(v)$ for all words. Its grid variable
$Z$ has entropy at least $r\log(1/h)-o(n)$ by the
volume assumption. We estimate $H(Z\mid O')$.
Supply in addition the success bit of
\eqref{cp:eq:orient} and the integer parts of all
log singular values, at cost $O(\log(n+1))$.
On success, the possible points of $K_v$ are
contained in one box specified by these data and
$O'$, using the upper endpoints of the singular
value bins. The frame can be chosen measurably
and signs are immaterial. Intersect the box with
$K$. Its image meets at most
\begin{equation}\label{cp:eq:cellcount}
                    C_\delta\Pi_r(v) h^{-r}
\end{equation}
target cubes. Indeed cover the box first at its
$r$th axis scale, use the Lipschitz estimate on
$K$, then subdivide to scale $h$. In rank one the
ball of radius $C\sigma_1(v)$ at $X'$ suffices,
without the flag or an exceptional event. On
failure use the whole bounded image at cost
$r\log(1/h)+O(1)$ in entropy. The lost log
volume is bounded by $Cn$ per failure. Subtract
this conditional estimate from $H(Z)$ and use
$I(v;O')\ge I(Z;O')$ by conditional independence.
This proves \eqref{cp:eq:testinfo}.

In test \ref{cp:it:space}, on success the number of
possible cubes given the same data is at most
$C_\delta\Pi_j(v)h_n^{-j}$. Cover the rotated box
by balls of radius $h_n$, each meeting a bounded
number of grid cubes. On failure use $O(n)$ in
entropy. Now $H(Z)\ge s\log(1/h_n)-o(n)$, so the
same subtraction proves \eqref{cp:eq:testinfo} using
$\log\Pi_s(v)=\log\Pi_j(v)+(s-j)\log h_n+O(1)$.

For the $p^n$ type we have the uniform estimate
\begin{equation}\label{cp:eq:pbranch}
                 I_{p^n}(v;X')\ge n(J(p)-o(1)).
\end{equation}
In fact, expand by the chain rule and undo the
maps of the preceding letters in each term.
When $l$ letters of the $p$ prefix remain, including
the present one, the joint law of this letter and
the remaining point tends weakly to the original
joint law for $p$ as $l\to\infty$, uniformly over
independent continuations in $K$, by contraction.
Lower semicontinuity of mutual information gives
a lower bound $J(p)-\eps$ for all sufficiently
large $l$ and all such continuations. This proves
\eqref{cp:eq:pbranch}.

Choose $\theta>0$ small and then $\delta$ and the
error in Lemma~\ref{cp:lem:join} sufficiently small
compared with $\theta(J(p)+\Lambda_r(p))>0$.
Take $b$ large and then $n$ large. By
\eqref{cp:eq:connector} and convergence on the $p$ branch,
$\Lambda_j(U)$ differs from
$(1-\theta)\gamma_{n,j}+\theta\Lambda_j(p)$
by arbitrarily little for all $j$ with these choices.
Here $\Lambda_j(p)=\Lambda_j(\addr_p)$.
Combining \eqref{cp:eq:reveal}--\eqref{cp:eq:pbranch}
and $\gamma_{n,s}\le\gamma_{n,r}$ gives
\[
 \frac{I(W;O')}{n+b}+\Lambda_r(U)
 \ge\theta\big(J(p)+\Lambda_r(p)\big)
           - C\delta-\eps-O_\delta((1+b)/n)-o(1)>0 ,
\]
where $\eps$ is the connector error.
For $O'=X'$ this is exactly the desired strict
inequality. With the flag use \eqref{cp:eq:flag}, noting
that $-\Lambda_d(U)+\Lambda_r(U)$ has a uniform
positive lower bound. Thus $D_U>r$ by \eqref{cp:eq:lpz}.
In test \ref{cp:it:space} the same estimates at $s$
give $J(U)/(n+b)+\Lambda_s(U)\ge-O(\theta)-o(1)$
with the errors chosen below $\theta$. Hence
$D_U\ge s-O(\theta)-o(1)$.

By the one bit for the type, the $O(b)$ connector
cost and finite cylinder tests the other parameter
errors also tend to zero. More precisely, at fixed
$\theta$ choose $\delta,\eps,b$, take $n\to\infty$
and finally let $\theta\downarrow0$, with the
connector error tending to zero.
Take a diagonal sequence and perturb the positive
rows to rational ones, using continuity for the
weak, entropy and log norm parameters and lower
semicontinuity for $D_U$. A subsequential limit
has the required properties.
\end{proof}

\section{Testing the visible words}\label{cp:sec:visible}

\subsection{From a large sum to a test}

Fix an open ball $O$ in a countable basis for
$d_*$, and rational $t$ in the simplex of
Section~\ref{cp:sec:deviations}. Use the unnormalized
sum
\[
                 L_n(y)=\sum_{|v|=n,\,\emp_v\in O}L_v(t,y).
\]
For a rational number $a$ set
$E_n=\{y:L_n(y)\ge e^{na}\}$, discarding null sets
where any density is infinite. For Lebesgue almost
every $y$, if $y\in E_n$ infinitely often, then
along those lengths $|E_n|\ge e^{-o(n)}$. Indeed
for each $\delta>0$ the sets with $|E_n|<e^{-\delta n}$
are summable. Use countably many choices of
$\delta,O,t,a$.

At these lengths choose $Y$ uniform on $E_n$ and
use the conditional distribution of $v$ given $Y$
proportional to its summand $L_v(t,Y)$. Write $Q_n$
for the marginal word law. This is test
\ref{cp:it:obs}, including for $t=0$. Denote
differential entropy by $\mathsf h$. We have
\begin{align}
 n a
 &\le \E\log L_n(Y)\notag\\
 &=H(v\mid Y)+\sum_i t_i
      \left(\E\log(a_i)_v+\E\log g_{a_i,v}(Y)\right)\notag\\
 &\le H(v)-\mathsf h(Y)+(1-\sigma)\mathsf h(Y\mid v)
                                  +\sum_i t_i\E\log(a_i)_v\notag\\
 &\le H(Q_n)+(1-\sigma)\E_{Q_n}\log\Pi_r(v)
                           +\sum_i t_i\E_{Q_n}\log(a_i)_v+o(n).
                                                    \label{cp:eq:gibbs}
\end{align}
Only positive exponents are included in the log
density terms. The first equality is conditional
finite entropy. The second step uses the information
identity for a discrete variable and a density, and
the relative entropy inequality for $Y$ given each
$v$ against $g_{a_i,v}$. At each length these
conditional laws have bounded densities on a bounded
set, since $Y$ is uniform and $v$ has finitely many
values. All positive log density parts are integrable
there. The negative parts with positive coefficients
are integrable too, since the weighted log sum of the
chosen terms has conditional mean at least
$na-n\log|\cA|$ by the first equality. The last
step uses $\mathsf h(Y)=\log|E_n|\ge-o(n)$ and
\eqref{cp:eq:volume}.

By Proposition~\ref{cp:pr:recover} there is a tuple in
$\Gl$ with $\rho\in\cl O$ for which
\[
      a\le h'+(1-\sigma)\gamma_r+\sum_i t_i\ell_{a_i}(\rho).
\]
Indeed take a converging subsequence of the finite
parameters in \eqref{cp:eq:gibbs}. The mean of empirical
measures stays in the ball by convexity. If
$\cl O\cap\ar_*=\varnothing$, the choice $t=0,a=0$
shows in particular that eventually no word of the
fibre has empirical measure in $O$. It follows that
every address of the fibre has all its limit points
in $\ar_*$.

\subsection{All parameters on one fibre}

For any basic ball we have thus bounded the upper
exponential rate of $L_n$ by the supremum of
$R^*_{t,0}$ over $\cl O\cap\ar_*$. For positive
words the normalizing factors in \eqref{cp:eq:bayes}
have zero exponential rate. To extend the upper
bound to real $t$, interpolate by H\"older among
rational points of the simplex within distance
$\eps$ of $t$. Such convex representations are
obtained, for example, by rational triangulations.
The displayed supremum is Lipschitz in $t$ whenever
the intersection is nonempty, since all slopes in
the tuple formula are uniformly bounded. Let
$\eps\downarrow0$. Continuous weights $\phi$ are
included by local suprema.

Taking arbitrarily small basis balls and using
upper semicontinuity gives the local bound at each
$\rho$. A finite cover gives the closed set bound
of Theorem~\ref{cp:th:intrinsic}(ii). For the rate
function take just the reference exponent one.
It is lower semicontinuous and nonnegative, since
$h'\le h(\rho)$ and $h(\rho)+\ell_p(\rho)\le0$.
At $t=0$ the argument for $L_n$ itself counts all
visible words, including those with zero conditional
probability. Thus the same infinite visits and
finite cover argument as in Section~\ref{cp:sec:up}
gives the symbolic upper bounds in
Theorem~\ref{cp:th:intrinsic}(i).

\subsection{Upper bounds for spatial sets}

Fix rational $r<s<d$ and write $j=\lfloor s\rfloor$.
For each basic ball $O$ and length $n$ divide the
indicated words into classes according to the integer
parts of all log singular values. There are only
$O((1+n)^d)$ classes. In a class let $h$ be the
exponential of the integer part for $j+1$. Let
$N$ count the closed grid cubes of side $h$ meeting
the union of its $K_v$.

Suppose $D_*<s$ on $\ar_*\cap\cl O$. There is a
$c>0$ such that eventually in every such class
\begin{equation}\label{cp:eq:spatialtest}
                              N h^s\le e^{-cn}.
\end{equation}
Otherwise choose lengths and classes with
$N h^s\ge e^{-o(n)}$. Take a uniform occupied cube,
then choose a word in the class whose image meets
it. Proposition~\ref{cp:pr:recover} for test
\ref{cp:it:space} gives a tuple over $\cl O$ with
$D'\ge s$, a contradiction.

Retain a cube for $y$ if its intersection with $K$
has an image containing $y$. Its retained
$(s-r)$-cost has integral at most $C h^s$. Sum
\eqref{cp:eq:spatialtest} over the polynomially many
classes. On one full measure set, for each such
$O,s$ the total retained cost decays exponentially
at all large lengths. For any $\rho$ with $D_*<s$
there is such a neighbourhood by upper
semicontinuity. Use the infinitely many visiting
lengths for Hausdorff dimension. For packing
dimension, take $s>\sup_C D_*$, cover $C$ by
finitely many such neighbourhoods and again stop
each address at the first $\sigma_{j+1}\le e^{-T}$.
Only classes with $h\asymp e^{-T}$ at lengths
comparable with $T$ are needed. As in
Section~\ref{cp:sec:up} this gives the upper box bound
$s-r$ for every fixed starting time. The ambient
endpoint was proved there as well. This completes
Theorem~\ref{cp:th:intrinsic}.

\section{Returning to exact affine products}\label{cp:sec:exact}

We now ask when the rates involving $\ha$ are exact even
without a multiplicity bound. We distinguish two additional
inputs from \cite{Flag}.

\begin{enumerate}[label=(\roman*)]
\item\label{cp:it:exact}
For any positive independent block law, equality
holds in \eqref{cp:eq:Jupper}. This is
\cite[Theorem~1.5]{Flag} for a finite alphabet,
since the entropy rate per block of the affine
products is $k\ha(\bar U)$.
\item\label{cp:it:approx}
For every stationary ergodic $\rho$ on the original
alphabet there are positive block rows $U$ for which
\begin{equation}\label{cp:eq:ergapprox}
      \bar U\to\rho,\qquad
      (h(\bar U),\ha(\bar U),\Lambda_j(U))\to
                         (h(\rho),\ha(\rho),\Lambda_j(\rho))
                                      \quad(1\le j\le d).
\end{equation}
The affine and exterior rates are part of
\cite[Theorem~14.2]{Flag}. We detail the two additional limits.
Use the two-sided extension of $\rho$ in the construction
of \cite[\S14.4.2, (14.9)]{Flag}. Along the diagonal choice
of parameters, a block of length $k$ has, with probability
$1-1/n$, the form $P\,W\,B\,G\,B'$. Here $|W|=n$,
$n/k\to1$, and conditional on this case and all the other
segments, $W$ still has law $\rho_n$, the length-$n$
marginal. Its position is then known. Conditioning from
below and disclosing the case and the extra segments from
above give
\[
 (1-1/n)H(\rho_n)\le H(U)\le
 H(\rho_n)+(k-n+k/n)\log M+O(\log k),
\]
where $M$ is the alphabet size. Indeed the segment lengths
cost $O(\log k)$ and the exceptional case costs at most
$k\log M$ before weighting. Since $h(\bar U)=H(U)/k$, this
gives the word entropy limit. A window of fixed length in
a uniformly shifted block lies entirely in $W$ with
probability tending to one. Its law there is the required
marginal by stationarity, proving weak convergence.

\end{enumerate}
The arguments to this point require neither input.
In applications below, \ref{cp:it:exact} already implies
\eqref{cp:eq:flag}. Indeed,
\[
 J(U)\le I(W;X_U,\cF_U)\le k\ha(\bar U).
\]
The second inequality follows by the regrouping argument
of \eqref{cp:eq:regroup} applied to the pair. Both coordinates
transform invertibly, and the conditional law depends only on
the product map. Take the minimum with $T(U)$.
Input~\ref{cp:it:exact} also implies \eqref{cp:eq:loss} if
$H_U(S_W)-k\ha(\bar U)=o(k)$ uniformly. This difference
vanishes if all equal-length words give distinct maps.

\subsection{Ergodic targets and the volume of distinct maps}

\begin{thm}\label{cp:th:restricted}
Using \ref{cp:it:exact}--\ref{cp:it:approx}, the following
hold.
\begin{enumerate}[label=(\alph*)]
\item Every ergodic $\rho\in\cK$ satisfies
\begin{equation}\label{cp:eq:realized}
       (\rho,h(\rho),(\Lambda_j(\rho))_j,D(\rho))\in\Gl .
\end{equation}
This also holds when almost every ergodic component
$\rho'$ of $\rho\in\cK$ satisfies
$\ha(\rho')\le-\Lambda_d(\rho')$.
\item If
\begin{equation}\label{cp:eq:detpressure}
        \lim_n n^{-1}\log\sum_{g\in\{S_v:|v|=n\}}
                                    |\det G_g|\le0 ,
\end{equation}
where $G_g$ is the linear part and each map is
counted once, then \eqref{cp:eq:realized} holds
throughout $\cK$. In particular
Theorems~\ref{cp:th:saturation}, \ref{cp:th:ldp},
\ref{cp:th:mixed}, \ref{cp:th:extend} and
Corollary~\ref{cp:cor:affinity} hold with the original
rates and without assuming \eqref{cp:eq:loss}.
\end{enumerate}
\end{thm}
\begin{proof}
For an ergodic target use \eqref{cp:eq:ergapprox}.
By input \ref{cp:it:exact} the information $J(U)/k$
tends to $\min(\ha(\rho),-\Lambda_d(\rho))$.
For strict $B(\rho)>0$ this gives \eqref{cp:eq:realized}
after rational perturbation. To see the perturbation
even at an endpoint, $J(U)/k$ is lower semicontinuous
by Lemma~\ref{cp:lem:projectionentropy} and continuity
of $h_U$, and any excess in dimension along a
converging approximation is precluded by
\eqref{cp:eq:Jupper} and upper semicontinuity of $D$.

For the component assertion approximate the ergodic
decomposition by finite mixtures of components
satisfying the stated condition. Do this in weak
topology and in the averages of $h,\ha,\Lambda_j$.
These averages give exactly the rates at $\rho$.
Indeed each rate is bounded, affine for finite
mixtures and upper semicontinuous. Jensen in the
concave direction follows also from the finite
length formulas. For the reverse inequality partition
the component space into finitely many Borel sets
of diameter tending to zero, and replace each
cell by its barycentre. The rate at $\rho$ is the
average of the rates at the barycentres by finite
affinity. They lie within vanishing distance of
each component in the respective cells by convexity
of the metric bound. Apply upper semicontinuity and
reverse Fatou. Finite mixtures with the desired
approximations now follow by finite sampling of
these bounded quantities and cylinder tests.

Approximate each chosen component by
\eqref{cp:eq:ergapprox}. Its limiting information
per letter is its entire $\ha$, by the condition
on components. Mix the finitely many rows at a
sufficiently large common length as in
\eqref{cp:eq:path}. The weak, word entropy and
exterior rates can be kept arbitrarily close to
the corresponding averages, whether or not the
individual components are supercritical. The
information per letter is bounded below by their
average up to an arbitrarily small error, by the
proof of Corollary~\ref{cp:cor:roads}. The same proof
works for any finite number of types, costing
at most the entropy of the type in \eqref{cp:eq:pathentropy}.
Hence along the approximations the limiting
information is at least $\ha(\rho)$ and the
opposite bound follows from \eqref{cp:eq:Jupper}.

In either argument if $B(\rho)=0$, mix the
approximating rows at a still longer common length
with a small proportion of $p$. This increases
the lower bound for the sum of the information
rate and the $r$th log norm rate to a positive
quantity, by the strict margin for $p$, taking
previous errors sufficiently small first. Let the
proportion decrease to zero. This gives
\eqref{cp:eq:realized} also at the boundary.

Finally the log sum inequality on distinct maps
gives $\ha(\rho)+\Lambda_d(\rho)\le0$ for all
$\rho$ under \eqref{cp:eq:detpressure}, whose limit
exists by submultiplicativity. Thus every component
passes the test. Theorem~\ref{cp:th:intrinsic} now
gives the original formulas. For
Theorem~\ref{cp:th:extend}, use \eqref{cp:eq:realized}
for the approximating rows and
Corollary~\ref{cp:cor:roads} for their joins.
\end{proof}

Consequently $\Gl$ is the closure of the tuples in
\eqref{cp:eq:realized} over ergodic members of $\cK$.
Indeed $\bar U$ is ergodic since a shift-invariant event
has probability zero or one by the block shift, equally
in every phase. Use \ref{cp:it:exact} for $D(\bar U)$ and
part (a) for the reverse inclusion.

\section{When the finite pressure gives the exact rate}\label{cp:sec:dualtest}

For $z$ a positive letter row put
\[
        J^*_z=\max_{\Gl}(h'+\ell_z(\rho))
                 =\sup_{U\,:\,D_U>r}(h_U+\ell_z(\bar U)),
\]
with positive block rows in the supremum.
Here $J_z^*\le J_z\le0$ and rational rows suffice by lower
semicontinuity of the dimension.
Theorem~\ref{cp:th:intrinsic}, with \eqref{cp:eq:flag}
if $r>1$, gives $\log R(u)+J^*_{z(u)}$ in \eqref{cp:eq:hell}.

\begin{cor}\label{cp:cor:corner}
\begin{enumerate}[label=(\roman*)]
\item With input \ref{cp:it:exact} of
Section~\ref{cp:sec:exact}, $J^*_z=0$ if and only
if $B(\addr_z)\ge0$.
\item With both inputs of that section, equality
$J^*_z=J_z$ holds if there is a minimizing
multiplier $v\ge0$ of
\[
          \Theta(v)=(1+v)\Psi_z(1/(1+v))
\]
which is zero or at which $\Theta$ is differentiable.
\end{enumerate}
\end{cor}
\begin{proof}
If $B(\addr_z)\ge0$ then by \ref{cp:it:exact}
$h_\pi(\addr_z)+\Lambda_r(\addr_z)\ge0$. Use
Corollary~\ref{cp:cor:roads} for the approximating
words. Necessity follows from \eqref{cp:eq:dual}.
This also proves (ii) when a minimizer is zero
since $\Theta(0)=0$.

By \eqref{cp:eq:var}, $\Theta$ is the upper envelope
of the lines $h(\rho)+\ell_z(\rho)+vB(\rho)$.
At a positive minimizer where it is differentiable,
every maximizing line has slope zero. There exists
an ergodic maximizer, since the rates are averages
over the ergodic decomposition, as proved in
Section~\ref{cp:sec:exact}. Thus an ergodic $\rho$
with $B(\rho)=0$ realizes $J_z$ and
Theorem~\ref{cp:th:restricted}(a) applies.
\end{proof}

At a positive corner, two maximizing lines of opposite
slopes may give a zero slope only after mixing. To replace
$J_z^*$ by $J_z$ one must still control the loss of exact
product entropy at the joins. See \eqref{cp:eq:loss} and
Theorem~\ref{cp:th:restricted} for sufficient conditions.

\division{finite}{A finite renewal estimate}{A finite comparison at consecutive lengths}
We close with a second approach to the renewal estimate.
It works directly with tests of finitely many sites and gives
one choice of all the small constants. Its notation is local
to this chapter.

\section{A test on cylinders}\label{lim:sec:test}

Take iid letters of law $p$ on an alphabet of size $c$. Index sites
from zero and take half-open intervals. If $f_j$ is a complex
function of $j$ letters, set
\[
 W_{uv}=\prod_{u\le i<v}\exp f_{i-u+1}(\omega_{[u,i+1)}),
 \qquad W_{uu}=1.
\]
Write $E_m$ for averaging over all sites from $m$ onwards. A
cylinder may prescribe letters at any subset of the sample sites.
Let $T$ be an additive map on complex functions of the sample into
a seminormed commutative group, with $\|Tg\|\le\E|g|$.

\begin{thm}\label{lim:t:result}
Fix $0<r<1$ and $\alpha>0$. There are
$0<\kappa\le1/8$, $\eta>0$ and $\eps>0$ with the following
property. Suppose $0\le x\le\eps$, $f_0=0$, $\|f_j\|_\infty\le x$
and for $j\ge1$
\[
  \E|f_j(\omega_{[0,j)})-f_{j-1}(\omega_{[1,j)})|\le 2x r^{3j}.
\]
One can choose $z\in\C$, $0<|z|\le e^{\eta/2}$, depending only
on $p$ and the word functions, for which the following holds for
every $n\ge8$.

Use $2(n+1)$ letters. Set $m=\lfloor n/2\rfloor$,
$k=\lfloor\kappa n\rfloor$ and $0\le l\le k$. For $j=n,n+1$
let $I$ depend on $[0,l)$ and $F_j$ on $[j-l,j+l)$ by the same
respective rules. Bound both by $D\le A e^{\eta n}$, $A\ge1$.
Suppose every cylinder $B$ on at most $3l+k$ sites satisfies
\[
   \|(T-TE_m)(u\ind_B)\|\le A e^{-\alpha n}|u|,
   \qquad u\in\C.
\]
Then $H_j=z^j I W_{0j}F_j$ satisfies
$\|T H_{n+1}-T H_n\|\le C(A,\eta)e^{-\eta n}$.
\end{thm}

Here $z$ is the reciprocal growth factor. The parameter of Chapter~\ref{ch:renewal} is already included in the $f_j$. Its analytic argument also
identifies limiting holomorphic coefficients. This proof compares
two lengths directly and needs tests only on indicators. The Lean
entry is \code{Scan.renewal} in namespace \code{FlagRecovery.Pressure}.
The condition on $T$ is the geometric input in the application.

\section{Scanning and cutting}\label{lim:sec:scan}

At site $i$, write $w_{i,b}=\exp f_b(\omega_{[i+1-b,i+1)})$.
Scan a word from right to left. If $b$ consecutive sites starting
at the current site and extending leftwards are already marked,
use $w_{i,b}$ or a difference $w_{i,b+d}-w_{i,b+d-1}$, $d\ge1$,
up to the available length. In the first case put $d=0$. The
sum of the choices is the whole window weight by telescoping.
Pass to the next site with depth $(b+d-1)_+$. A difference marks
its entire window, adding exactly $d$ sites. The marked sites
yet to process are always consecutive, since each window ends
at the current site and includes the entire old depth.

Start a piece at depth zero and stop the first time the depth
returns to zero. The unmarked singleton has weight one. Consecutive
pieces may be adjacent even if both are entirely marked.
Let $A_{uv}$ sum the weights of single pieces on $[u,v)$,
$u<v$. Set the other entries of $A$, and those of $W$ below
the diagonal, equal to zero. Indices range from $0$ to any fixed
upper endpoint $N$. Then
\[
 W(1-A)=1,\qquad (1-A)W=1 .
\]
The first identity takes the last piece off a word. The second
follows by finite matrix inversion. For any diagonal $D'$,
\[
 W(AD'-D'A)W=WD'-D'W .
\]
Set $D'_{ii}=\ind_{\{i>m\}}$. For $m<j$ we obtain
\begin{equation}\label{lim:e:cut}
 W_{0j}=\sum_{0\le u\le m<v\le j} W_{0u}A_{uv}W_{vj}.
\end{equation}
This is \code{Scan.at\_cut}. The implementation allows a common
choice cap $N$ even on shorter subwords. An overlong window
leaves positive depth at the end and has weight zero.
Thus changing that cap has no effect once the subword fits.

\begin{center}
\begin{tikzpicture}[x=0.71cm,y=0.65cm, every node/.style={font=\small}]
\fill[ink!7] (0,0) rectangle (5,0.75);
\fill[link!23] (5,0) rectangle (10,.75);
\fill[ink!7] (10,0) rectangle (15,.75);
\foreach \i in {0,...,15}\draw[ink!35] (\i,0)--(\i,.75);
\draw[ink] (0,0) rectangle (15,.75);
\draw[ink] (5,0)--(5,.75) (10,0)--(10,.75);
\draw[link,thick,dashed] (7,-.29)--(7,1.3);
\foreach \i/\lab in {0/0,5/u,7/m,10/v,15/j}
  \node[below] at (\i,-.25) {$\lab$};
\node[above] at (2.5,.75) {$W_{0u}$};
\node[above] at (8.6,.75) {$A_{uv}$};
\node[above] at (12.5,.75) {$W_{vj}$};
\end{tikzpicture}\par
\small The cut singles out the piece containing site $m$.
\end{center}

\section{Charging for newly marked sites}\label{lim:s:cost}

Assume $x\le1/2$. Put $H=1+2x$ and $U=8x$.
Unchanged windows have modulus at most $H$. A difference
of length $h$ has modulus at most $U$ and mean modulus
at most $U r^{3h}$. Indeed $|e^u-1|\le2|u|$ for $|u|\le1$,
so on the disk of radius $x$ the exponential has Lipschitz
constant at most four.

A completed choice path marks $M=\sum d_i$ sites. Give $d=0$
charge $H$ and each $d>0$ charge $U$. Let $P$ be the product of
these charges. The path weight has modulus at most $P$ and
\begin{equation}\label{lim:e:one}
                \text{mean modulus at most }P r^M .
\end{equation}
Indeed the difference windows cover the marks. Take a longest
remaining one and discard all that meet it, repeating until
none remain. The discarded windows are covered by the triples
of the chosen ones. The chosen windows have total length at
least $M/3$. Apply the mean estimate to just these independent
windows and the supremum estimate everywhere else.

Choose $r<a<1$ and put
\[
 h=\frac{Ua}{1-a},\qquad B=H+h,\qquad
 R=\frac r a,\quad s=RB,\quad p_*=Rh .
\]
The sum of $P a^M$ over all paths of length $j$ is at most $B^j$,
even allowing all choices of $d$ independently. If the first step
is positive this bound improves to $hB^{j-1}$. Every piece starting
with that step has $M=j$, so \eqref{lim:e:one} gives
\begin{equation}\label{lim:e:decay}
  \E|A_{0j}-\ind_{\{j=1\}}|\le p_*s^{j-1}.
\end{equation}
Paths with $M>k$ have total mean cost at most $R^{k+1} B^j$.
The rest have total supremum cost at most $a^{-k} B^j$.
Each depends on at most $k$ letters. After including $I,F_j$
each is a sum over at most $c^{3l+k}$ cylinders, with the same
modulus bound on each coefficient, apart from the end factors.
Using the two contractions on the discarded part gives
\begin{equation}\label{lim:e:test}
 \|(T-TE_m)H_j\|
 \le |z|^j D^2 B^j
   \left(A e^{-\alpha n} c^{3l+k} a^{-k}+2 R^{k+1}\right).
\end{equation}
The three estimates are \code{Scan.active\_piece},
\code{Scan.tail\_mean} and \code{Scan.retained\_test}.

\section{A scalar root and a finite difference}\label{lim:s:root}

Write $a_j=\E A_{0j}$, $j\ge1$. Let $J>1$ and $Js<q<1$.
Assume
\begin{equation}\label{lim:e:root}
  \frac{Jp_*}{1-Js}\le J-1,\qquad
  \frac{p_*}{(1-Js)^2}\le\tfrac12,\qquad
  \frac{Jp_*}{1-Js}\frac{Js/q}{1-Js/q}\le\tfrac12 .
\end{equation}
By \eqref{lim:e:decay} the map
\[
 z\ \longmapsto\ 1-\sum_{j\ge1}z^j(a_j-\ind_{\{j=1\}})
\]
maps the closed disk of radius $J$ into itself. Its Lipschitz
constant is at most $p_*\sum_{i\ge0}(i+1)(Js)^i\le1/2$.
The fixed point $z$ satisfies $\sum_{j\ge1}\alpha_j=1$
with $\alpha_j=z^ja_j$, so $z\ne0$. Put
$d_k=\sum_{j=1}^k\alpha_j-1$. The third bound in
\eqref{lim:e:root}, applied to the tails of this series, gives
\begin{equation}\label{lim:e:slack}
                \sum_{k\ge1}|d_k|q^{-k}\le\tfrac12 .
\end{equation}

Let $N=n+1$ and define
\[
 B_i=\E[z^i W_{N-i,N}F_N]\quad(0\le i\le N),\qquad
 g_i=B_i-\sum_{j=1}^i\alpha_j B_{i-j}.
\]
Here $B_i$ always carries a subscript, unlike the site price $B$.
Set $B_{-1}=0$, $\Delta B_i=B_i-B_{i-1}$. Summation by parts gives
\begin{equation}\label{lim:e:diff}
      \Delta B_i=g_i+\sum_{k=1}^i d_k\Delta B_{i-k}.
\end{equation}
In fact each $\alpha_j$ contributes $\alpha_j B_{i-j}$ to
the sum on the right, and the constant $-1$ contributes $-B_{i-1}$.
By \eqref{lim:e:slack}, if $|g_i|\le M q^i$ for all $i\le N$,
induction gives $|\Delta B_i|\le2M q^i$.

To bound $g_i$ for $i>0$, start the word with its first piece.
For each $1\le j\le i$ the contribution is the covariance
$\E UV-\E U\,\E V$ of
\[
 U=z^j A_{N-i,N-i+j},\qquad
 V=z^{i-j}W_{N-i+j,N}F_N .
\]
It vanishes for $j\le i-l$ by independence. Otherwise
$\E |U|\le 2J^N q^{j-1}$ by \eqref{lim:e:decay} and
$\|V\|_\infty\le J^N D H^N$. Thus we may take
\[
 M=4(N+1)J^{2N}D H^N q^{-l-1}.
\]
This also covers $|B_0|\le D$. The argument uses
\code{Series.normalize}, \code{Series.difference},
\code{Scan.force\_identity} and \code{Scan.terminal\_change}.

\section{The same expression at both lengths}\label{lim:s:comparison}

Set $t=\lfloor n/4\rfloor$. In \eqref{lim:e:cut} apply $E_m$ to the
weighted product. If $v-u>t$ the $L^1$ norm of the corresponding
term is at most $J^N D^2 H^N p_*s^t$ by \eqref{lim:e:decay} and
contraction. For $v-u\le t$ we have $v\le m+t\le j-l$.
The terminal window lies in the separate last factor, so
the conditional contribution equals
\[
    E_m[z^v I W_{0u} A_{uv}]\ B_{j-v}.
\]
The equality uses iid letters and the shift of the end function.
In particular the values $B_i$ used here are evaluated at the
fixed endpoint $N$, including for $j=n$.

Replace $B_{j-v}$ by $B_N$. Summing the differences in
\eqref{lim:e:diff} costs at most
\begin{equation}\label{lim:e:terminal}
 e=2NM q^{N-m-t}
   =8N(N+1)J^{2N}D H^N q^{n-m-t-l},
\end{equation}
since $j-v+1\ge N-m-t$. This works also for $l=0$.
The remaining conditional factor has mean modulus at most
$J^N D H^N(1+p_*)$. We have proved
\[
 \left\|E_mH_j-\sum_{\substack{0\le u\le m<v\\v-u\le t}}
       E_m[z^v I W_{0u}A_{uv}]\,B_N\right\|_1
 \le (N+1)^2 J^N D H^N\big((1+p_*)e+Dp_*s^t\big).
\]
The sum is identical for $j=n,n+1$. Use $T$ on the two remainders,
and \eqref{lim:e:test} on both lengths. This is the common comparison
in \code{Scan.cond\_distance}. In particular the terminal value
used to cancel the two sums is a finite expectation. The terminal
limit in the generating-function proof is unnecessary here.

\section{One choice of constants}\label{lim:s:values}

We record the order of the choices in Theorem~\ref{lim:t:result}.
Take
\[
 a=(1+r)/2,\quad \sigma=\log(a/r),\quad
 G=c+1/a,\quad \beta=\min(\alpha,\sigma/64).
\]
Choose positive $\kappa,\eta$ with
\[
 \kappa\le1/8,\qquad 5G\kappa+8\eta\le\beta,\qquad
             8\eta\le\sigma\kappa .
\]
For example, $\kappa=\min(1/8,\beta/(10G))$ and
$\eta=\min(\beta/16,\sigma\kappa/8)$ work. Put
\[
 J=e^{\eta/2},\qquad U_0=e^{\eta-\sigma},
                  \qquad q=e^{-32\beta}.
\]
Then $U_0<q<1$. Decrease $\eps\le1/2$ until $B\le J$ and
\[
 p_*\le\min\left\{\frac{(J-1)(1-U_0)}J,\,
            \frac{(1-U_0)^2}2,\,
            \frac{(1-U_0)(1-U_0/q)}{2J}\right\}.
\]
This is possible since $B=1+O(x)$ and $p_*=O(x)$.
Now $Js\le U_0$, so \eqref{lim:e:root} holds.

Write $E=e^{\eta n}$. Then $J^N,B^N,H^N\le E$,
$R^{k+1}\le E^{-8}$, $s^t\le E^{-7}$ since $t\ge n/8$ for
$n\ge8$, and $e^{-\alpha n}c^{3l+k}a^{-k}\le E^{-8}$.
As $n-m-t-l\ge n/8$, the right side of \eqref{lim:e:terminal}
is at most $8N(N+1)AE^4 e^{-4\beta n}$. In particular with
\[
 A'=8A(1+(2+1/\eta)^2)
\]
we have $e\le A'e^{-\beta n}$, using $n+2\le (2+1/\eta)E$.
It follows that \eqref{lim:e:test} costs at most $3(A')^3E^{-3}$
and the conditional comparison costs at most
$3(N+1)^2(A')^3 E^{-3}$. Thus the theorem holds with
$C(A,\eta)=6(A')^3(1+(2+1/\eta)^2)$.

The choices are checked by \code{Scan.choose\_room},
\code{Scan.radius\_pos}, \code{Scan.terminal\_rate}
and \code{Scan.absorb}. The word functions in the theorem
are the input to the formal proof. The construction of these
functions from a particular matrix cocycle and the observation
estimate remain separate questions.

\clearpage
\renewcommand{\runningtitle}{References}
\phantomsection

\addcontentsline{toc}{part}{References}
\begingroup
\small
\begin{thebibliography}{99}
\raggedright
\setlength{\itemsep}{1pt}
\bibitem{Gladden}
M. Gladden (contributor).
Observed laws and digit histories on distance fibers of random self-affine sets.
\href{https://hexagonmath.org/2612.10075v1}{Hexagon 2612.10075v1} (2026).

\bibitem{ARW}
A. Algom, F. Rodriguez Hertz and Z. Wang.
Absolutely continuous convolutions and projections
of fractal measures. \arX{2609.36035}.

\bibitem{AG}
R. Aoun and Y. Guivarc'h.
Random matrix products when the top Lyapunov exponent
is simple. \arX{1705.09593}.

\bibitem{BHR}
B. B\'ar\'any, M. Hochman and A. Rapaport.
Hausdorff dimension of planar self-affine sets and measures.
\arX{1712.07353}.

\bibitem{BJKR}
B. B\'ar\'any, T. Jordan, A. K\"aenm\"aki and M. Rams.
Birkhoff and Lyapunov spectra on planar self-affine sets.
\arX{1805.08004}.

\bibitem{BKK}
B. B\'ar\'any, A. K\"aenm\"aki and I. Kolossv\'ary.
Projections of self-affine sets onto lines. \arX{2607.14740}.

\bibitem{BQ}
Y. Benoist and J.-F. Quint.
Central limit theorem for linear groups. \arX{1603.09086}.

\bibitem{BL}
A. Brown and H. Lee.
Exact dimensionality of hyperbolic stationary measures.
\arX{2611.41830}.

\bibitem{BRH}
A. Brown and F. Rodriguez Hertz.
Entropy formula for Furstenberg entropy.
Invariance principle and exact dimensionality of
contracting stationary measures. \arX{2611.41798}.

\bibitem{RapSlices}
A. Rapaport. On self-similar measures with absolutely continuous
projections and dimension conservation in each direction.
\arX{1809.09923}.

\bibitem{Li}
J. Li. Fourier decay, renewal theorem and spectral gaps
for random walks on split semisimple Lie groups.
\arX{1811.06484}.

\bibitem{DX}
Y. Ding and X. Xiang.
An entropic characterization of long memory stationary process.
\arX{1604.05453}.

\bibitem{FH}
D.-J. Feng and H. Hu.
Dimension theory of iterated function systems.
\arX{1002.2036}.

\bibitem{Feng}
D.-J. Feng.
Dimension of invariant measures for affine iterated
function systems. \arX{1901.01691}.

\bibitem{HK}
C. Heuberger and S. Kropf.
Higher dimensional quasi-power theorem and Berry--Esseen
inequality. \arX{1609.09599}.

\bibitem{JS}
X. Jin and T. Sahlsten.
Absolute continuity of projections and dimension
conservation for self-similar sets and measures.
\arX{2609.29301}.

\bibitem{KLS}
Yu. M. Kabanov, R. Sh. Liptser and A. N. Shiryaev.
On the question of absolute continuity and singularity of probability measures.
\emph{Math. USSR-Sb.} 33 (1977), 203--221.
\href{https://doi.org/10.1070/SM1977v033n02ABEH002421}{doi:10.1070/SM1977v033n02ABEH002421}.

\bibitem{LL}
F. Ledrappier and P. Lessa.
Exact dimension of Furstenberg measures. \arX{2105.11712}.

\bibitem{LLD}
F. Ledrappier and P. Lessa.
Exact dimension of dynamical stationary measures.
\arX{2303.13341}.

\bibitem{LPZ}
J. Li, W. Pan and Z. Zhang.
Dimension of affine iterated function systems on $\R^d$.
\arX{2610.15485}.

\bibitem{MS}
I. D. Morris and C. Sert.
A variational principle relating self-affine measures to
self-affine sets. \arX{2303.03437}.

\bibitem{PS}
C.-E. Pfister and W. G. Sullivan.
On the topological entropy of saturated sets.
\emph{Ergodic Theory Dynam. Systems} (2007).
\href{https://doi.org/10.1017/S0143385706000824}{doi:10.1017/S0143385706000824}.

\bibitem{Flag}
\emph{Exact products, dimension and recovery for
real flags and self-affine measures}.
\href{https://hexagonmath.org/2612.11881v1}{Hexagon Math 2612.11881v1},
2026, 245 pp.

\bibitem{Rap}
A. Rapaport.
Exact dimensionality and Ledrappier--Young formula
for the Furstenberg measure. \arX{2007.06326}.

\bibitem{RZZ}
X. Ren, W. Zhang and Y. Zhang.
Upper capacity entropy and packing entropy of saturated
sets for amenable group actions. \arX{2112.07425}.

\bibitem{SS}
P. Shmerkin and B. Solomyak.
Absolute continuity of self-similar measures, their
projections and convolutions. \arX{1406.0204}.
\end{thebibliography}
\endgroup
\end{document}